\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,geometry,xcolor,hyperref}
\definecolor{deep}{HTML}{08685F}
\definecolor{navy}{HTML}{142F49}
\definecolor{cool}{HTML}{A3C9C9}
\definecolor{acc}{HTML}{BE662B}
\hypersetup{pdfauthor={Tom Light},colorlinks=true,linkcolor=deep,citecolor=deep,urlcolor=deep,pdftitle={A Varadhan Formula for Liouville Brownian Motion}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\D}{\mathcal D}
\newcommand{\len}{\operatorname{len}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\dd}{\mathrm d}

\newcommand{\ba}{\overline B}

\newcommand{\cA}{\mathcal A}
\newcommand{\tP}{\widetilde{\mathbb P}}
\newcommand{\tE}{\widetilde{\mathbb E}}
\newcommand{\x}{\mathsf X}
\newcommand{\ttc}{\mathsf T}
\newcommand{\crs}{\mathsf C}

\newcommand{\dt}{\mathsf d}
\newcommand{\cL}{\mathcal L}

\newcommand{\Sec}[1]{\section{\texorpdfstring{\color{navy}#1}{#1}}}
\newcommand{\Sub}[1]{\subsection{\texorpdfstring{\color{navy}#1}{#1}}}
\makeatletter
\newcommand{\step}[1]{\par\smallskip\noindent{\color{deep}\bfseries #1\@addpunct{.}}\enspace}
\makeatother
\makeatletter
\def\ps@study{%
\def\@oddhead{{\color{deep}\sffamily\scriptsize
 LIOUVILLE BROWNIAN MOTION\hfil\color{navy}\rightmark}}%
\let\@evenhead\@oddhead
\def\@oddfoot{{\color{navy}\sffamily\scriptsize
 A VARADHAN FORMULA FOR LIOUVILLE BROWNIAN MOTION\hfil \thepage}}%
\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\Part}[2]{\clearpage
 \markright{#1\quad #2}
 \phantomsection\addcontentsline{toc}{part}{\texorpdfstring{#1\quad #2}{#1. #2}}
 \noindent{\sffamily\bfseries\color{deep}\large #1\quad #2\par}
 \vspace{-5pt}\noindent{\color{deep}\rule{\linewidth}{.55pt}}\par\vspace{-9pt}}
\renewcommand{\sectionmark}[1]{}
\renewcommand{\subsectionmark}[1]{}
\begin{document}
\markright{Research draft \quad 3 January 2027}
\thispagestyle{empty}\enlargethispage{9pt}
\begin{center}
{\LARGE\bfseries\color{navy} A Varadhan Formula for Liouville Brownian Motion\par}
\vspace{6pt}
{\large Tom Light\par}
\vspace{3pt}
{\small\color{deep} Research draft \quad $\cdot$\quad 3 January 2027}
\end{center}
\begin{abstract}
For $0<\gamma<2$, the transition density of Liouville Brownian
motion with respect to Liouville area satisfies
\[
 -t^{1/(d_\gamma-1)}\log p_t(x,y)
 \ \longrightarrow\ C_\gamma D_h(x,y)^{d_\gamma/(d_\gamma-1)}
 \qquad(t\downarrow0).
\]
Here $D_h$ is the Liouville quantum gravity metric,
$d_\gamma$ its Hausdorff dimension and $C_\gamma$ a deterministic
positive constant. The limit holds almost surely, uniformly on
the flat torus and on compact sets in the plane, including the
diagonal. We first recover relative distances from the discounted
cost of reaching a small disk. We then compare successive ranges
of frequencies to show that the mean cost of crossing one fixed
annulus, divided by $\lambda^{1/d_\gamma}$, converges.
A comparison on one disk suffices for this last step, and the
torus formula in turn implies that comparison.
For $\gamma=\sqrt{8/3}$ the formula extends to the unit-area
quantum sphere. A sub-Gaussian lower bound with constants and a time
threshold common to all destinations fails there.
\end{abstract}
\Sec{Introduction}\label{sec:intro}
For ordinary Brownian motion in the plane the transition density is
\[
 p_t(x,y)=\frac{1}{2\pi t}\exp\!\left(-\frac{|x-y|^2}{2t}\right).
\]
Suppose we know $p_t(x,y)$ for one small $t$. How far apart are $x$ and $y$?
Multiplying $-\log p_t(x,y)$ by $2t$ gives $|x-y|^2$ up to the error
$2t\log(2\pi t)$, the same for every pair. Varadhan's formula
\cite{Varadhan} recovers the distance associated with a much larger
class of diffusion operators from their short-time kernels.

Appendix~\ref{sec:brownian} checks the Brownian normalization
directly from the resolvent.

We ask the same question when a random clock changes the speed of
planar Brownian motion. A single Gaussian free field (GFF) $h$ determines
both the clock and a random distance $D_h$. We keep $h$ fixed when
computing transition probabilities. Write $p_t(x,y)$ for the transition
density of Liouville Brownian motion (LBM) with respect to Liouville
area $\mu_h$ and $d=d_\gamma$ for the Hausdorff dimension of the
Liouville quantum gravity (LQG) metric \cite[Corollary 1.7]{GP}.
We use Brownian generator $\Delta/2$ and the area normalization
specified below.

\begin{theorem}[Varadhan formula]\label{thm:varadhan}
Fix $0<\gamma<2$. Let $h$ be the zero-mean GFF on the unit
flat torus or the whole-plane GFF pinned by $h_1(0)=0$.
For the same deterministic distance units in both settings,
there is a constant $C_\gamma\in(0,\infty)$ such that almost surely
\begin{equation}\label{eq:pureheat}
 \boxed{\quad t^{1/(d-1)}[-\log p_t(x,y)]\ \longrightarrow\
 C_\gamma D_h(x,y)^{d/(d-1)} \qquad (t\downarrow0)\quad}
\end{equation}
uniformly on all pairs on the torus and on $K^2$ for every
compact $K$ in the plane, including the diagonal.
\end{theorem}
The constant depends on the units used for distance and time.
The fixed-point exponent obtained in \cite{DZZ,DG} allows a factor
$t^{o(1)}$ in the logarithmic cost. Such a factor could tend to
zero or infinity.

Consider $\gamma=\sqrt{8/3}$, for which $d=4$. Suppose $y$ is twice
as far from $x$ as $z$ is, with $D_h(x,z)>0$. Formula~\eqref{eq:pureheat}
predicts that $-\log p_t(x,y)$ is about $2^{4/3}$ times $-\log p_t(x,z)$.
Thus the two densities at the \emph{same} time tell us the ratio of the
distances. Could such a ratio be correct even if \eqref{eq:pureheat}
fails? Yes. Multiplying both logarithmic costs by $\log(1/t)$ leaves
the ratio unchanged. A proof must therefore determine both the relative
distances and the scale of one distance.

\paragraph{Conventions.}
We use the Brownian generator $\Delta/2$ and fix $0<\gamma<2$.
The GFF has logarithmic singularity $\log(1/|x-y|)$.
We use circle averages $h_\varepsilon(z)$ and the area convention
$\mu_h(\dd z)=\lim_{\varepsilon\downarrow0}\varepsilon^{\gamma^2/2}e^{\gamma h_\varepsilon(z)}\,\dd^2z$
in local flat coordinates \cite{GRV,RV}.
In the plane $h$ is the whole-plane GFF pinned by $h_1(0)=0$,
and on $\mathbb T^2=\R^2/\Z^2$ it is the zero-mean GFF.
Write
\[
 q=\frac1d,\quad p=\frac1{1-q},\quad c_q=(1-q)q^{q/(1-q)},\qquad
 \xi=\gamma q,\quad Q=\frac2\gamma+\frac\gamma2,\quad a=\gamma Q.
\]
In particular $p-1=1/(d-1)$. We use the same deterministic units for
$D_h$ on all surfaces, with the reference choice specified below.

\Sub{What can be learned from one disk?}
We first let the process run for an independent exponential time with
mean $1/\lambda$. After division by $\lambda$, its density gives the
resolvent. This choice makes it easy to combine successive trips.
If their durations are $T_1,T_2$, the discount on the entire trip is
$e^{-\lambda T_1}e^{-\lambda T_2}$. For a process killed upon leaving
an open set $U$, let $p_t^U$ be its density and, for $x\ne y$, put
\begin{equation}\label{eq:input}
 g^U_{\lambda,h}(x,y)=\int_0^\infty e^{-\lambda t}p_t^U(x,y)\,\dd t,
 \qquad H^U_{\lambda,h}(x,y)=[-\log g^U_{\lambda,h}(x,y)]_+ .
\end{equation}
We set $H^U_{\lambda,h}(x,x)=0$, write $H^{\rm tor}$ for the
unkilled torus cost, and omit $h$ where convenient.

Write $B_s=B(0,s)$ for a Euclidean disk, and $D_h^U$ for the infimum
of the $D_h$-lengths of paths in $U$ joining the two points.
Killing a path at $\partial B_4$ creates a difficulty even for points
in $B_3$. A shortest path between the points may leave $B_4$.
We therefore give the lower estimate more room and the upper estimate
less room. We ask whether some deterministic nondecreasing function
$N\ge1$ satisfies, uniformly for $x,y\in\overline B_3$,
\begin{equation*}\tag{D}\label{eq:diskintro}
 D_h^{B_5}(x,y)-o_{\PP}(1)\ \le\
 \frac{H^{B_4}_{\lambda,h}(x,y)}{N(\lambda)}
 \ \le\ D_h^{B_{7/2}}(x,y)+o_{\PP}(1).
\end{equation*}
Each error is a single nonnegative random variable tending to zero
in probability as $\lambda\to\infty$ under the pinned plane law.
No rate is specified. For two sufficiently close points in the inner
disk, both internal distances equal the unrestricted distance. For
more distant points we allow a genuine gap.

\begin{theorem}[Local criterion]\label{thm:pure}
Suppose \eqref{eq:diskintro} holds. Then
\begin{equation}\label{eq:pureconstant}
 \ell_\gamma=\lim_{\lambda\to\infty}\frac{N(\lambda)}{\lambda^q}
 \in(0,\infty),\qquad C_\gamma=c_q\ell_\gamma^p ,
\end{equation}
and almost surely \eqref{eq:pureheat} holds uniformly on the torus and
on $K^2$ for each compact set $K$ in the plane, including the diagonal.
Conversely, if the uniform torus limit holds almost surely with a
deterministic $C_\gamma>0$, then \eqref{eq:diskintro} holds with
$N(\lambda)=1\vee (C_\gamma/c_q)^{1/p}\lambda^q$.
\end{theorem}
The theorem concerns the leading logarithm. It gives no multiplicative
equivalent of $p_t$. Replacing $D_h$ by $bD_h$ divides $C_\gamma$ by $b^p$.

\Sub{From relative distances to a fixed unit}
Figure~\ref{fig:route} separates the question of distance ratios from
the question of units. The last step converts the answer back to a
statement about the density at one time.

\begin{figure}[ht]
\centering\small
\newcommand{\road}[3]{\begin{minipage}[c]{.28\linewidth}\centering
{\color{deep}\bfseries #1}\par\smallskip$#2$\par\smallskip #3\end{minipage}}
\road{Identify the distance}{H_\lambda/N(\lambda)}{Compare path lengths at two frequencies.}
\hfill$\longrightarrow$\hfill
\road{Determine the scale}{N(\lambda)/\lambda^q}{Control the error over all later scales.}
\hfill$\longrightarrow$\hfill
\road{Fix the time}{-t^{p-1}\log p_t}{Choose a discount for a trip of duration $t$.}
\caption{The first step gives the one-disk comparison
\eqref{eq:diskintro}. The last two use it to determine the
coefficient and recover the heat kernel.}\label{fig:route}
\end{figure}

\step{Step 1. Which distance does the resolvent measure?}
Suppose that dividing by a deterministic number gives a limiting metric.
Why should this metric be $D_h$? One characterization of $D_h$ specifies
how much a change in the field stretches a path \cite{GM}.
Adding a constant $u$ multiplies its length by $e^{\xi u}$.
On the process side we know exactly what this addition does. It
multiplies the clock by $e^{\gamma u}$, so the cost at frequency
$\lambda$ becomes the cost at $e^{\gamma u}\lambda$. To deduce the
length rule we must compare \emph{two frequencies on the same field}.
Suppose the essential supremum of the ratio of the second
distance to the first exceeds the predicted factor. Choose a pair
whose ratio is close to this supremum. Along a geodesic for the
first metric, most of the length must then be in pieces whose ratios
are nearly maximal. In Section~\ref{sec:surgery} we change the field near one
short piece of the geodesic. Section~\ref{sec:sharp} compares the
probabilities of the original and modified fields, weighting the
possible changes by the length of the pieces.

\step{Step 2. What fixes the units?}
Comparing $\lambda$ with $s\lambda$ for each fixed $s>0$ only gives
$N(s\lambda)/N(\lambda)\to s^q$. For example
$N(\lambda)=\lambda^q\log\lambda$ for large $\lambda$ passes every
such test. To rule this out we need a comparison that remains useful
when $s$ grows with $\lambda$. Section~\ref{sec:pure} compares successive
intervals on the $\log\lambda$ axis. The important point is to keep the
old relative error unchanged when adding the costs of many short trips.
Only the cost of joining the trips and the new local errors have to be
summed over the intervals.

\step{Step 3. What discount selects time $t$?}
Let $T$ be the time to hit a small target near $y$, and set
$L=\ell_\gamma D_h(x,y)$. If $-\log\E_x e^{-\lambda T}$ is close to
$\lambda^q L$, exponential Markov gives the candidate cost
\begin{equation}\label{eq:optim}
 \sup_{\lambda>0}
 \{\underbrace{\lambda^q L}_{\text{discounted cost}}
  -\underbrace{\lambda t}_{\text{discount allowed by time }t}\}
 = c_q L^p t^{-(p-1)}.
\end{equation}
This gives only one of the needed bounds. For the other, we reweight
paths by $e^{-\lambda T}$ so that most of the reweighted paths hit
the target just before $t$. We can then use the remaining time to
pass from hitting a ball to evaluating a density at its center.

\Sub{Consequences and scope}
A reference pair suffices to recover relative distances even if $d$
is unknown. Fix $x_0\ne y_0$ and define $Y_t(x,y)=[-\log p_t(x,y)]_+$
off the diagonal and zero on it. With $R_t=1\vee Y_t(x_0,y_0)$ and
$\eta_t=\log(1/t)/(\log(1/t)+\log R_t)$, the uniform limit
\eqref{eq:pureheat} on compact sets implies
\begin{equation}\label{eq:best}
 \sup_{x,y\in K}
 \left|\left(\frac{Y_t(x,y)}{R_t}\right)^{\eta_t}
 -\frac{D_h(x,y)}{D_h(x_0,y_0)}\right|\longrightarrow0
 \qquad\text{almost surely}.
\end{equation}
Indeed $t^{p-1}R_t$ has a positive limit and $\eta_t\to1/p$.
Apply uniform continuity of $(u,v)\mapsto u^v$ on a bounded interval
of $u\ge0$ with $v$ in a compact subset of $(0,\infty)$.

Section~\ref{sec:self} dispenses with the reference
pair using two spatial averages. This requires control of pairs that
move together as time decreases.

For $\gamma=\sqrt{8/3}$, Theorem~\ref{thm:sphere} transfers the torus
limit to the unit-area quantum sphere. This brings
us to the question of Miller and Sheffield \cite[Problem 9.4]{MSII}.
At distance of order $t^{1/4}$, the predicted logarithm in
\eqref{eq:pureheat}, after scaling by $t^{1/3}$, is itself of order
$t^{1/3}$. An $o(1)$ error cannot determine the size of the density
in this regime. Theorem~\ref{thm:obstruction} shows that a lower
bound of the form in \cite[(9.1)]{MSII} fails if its constant and
time threshold must work for all destinations. This result is
independent of \eqref{eq:diskintro}.

\paragraph{How the proof of Theorem~\ref{thm:varadhan} fits together.}
The proof has two steps. Parts I and II establish
\eqref{eq:diskintro} with $N=n$, the deterministic mean defined
below. In particular, Proposition~\ref{prop:diskinput} and its
application at the end of Section~\ref{sec:diskinput} require no
limit for $n(\lambda)/\lambda^q$. Part III proves the forward
implication of Theorem~\ref{thm:pure} for any admissible $N$.
Applying it with $N=n$ gives Theorem~\ref{thm:varadhan}.

A reader interested only in the implication from one disk can
start with Section~\ref{sec:pure}. The ingredients from earlier
sections are the local analytic estimates, the strip construction,
the small-target comparison and the fixed-time calculation.
The converse uses Section~\ref{sec:order} and
Proposition~\ref{prop:diskinput}.

\paragraph{Relation to previous work.}
Maillard, Rhodes, Vargas and Zeitouni \cite[Eq.~(1.3)]{MRVZ}
considered two-sided heat kernel estimates. The almost sure
exponent at fixed endpoints was identified in \cite{DZZ,DG}.
For the $\sqrt{8/3}$-quantum sphere, \cite{AKKM} gives simultaneous
bounds up to powers of logarithms. Ding, Dub\'edat and Gwynne
\cite[Remark 2.9]{Gwy} discuss approximating LQG distances using
LBM. Here the logarithm of the transition density itself recovers
distance. The field can also be recovered from area \cite{BSS}.

The planar comparisons and variance argument build on
\cite{DD,DDDF}. The expected occupation measure under the discounted
crossing law plays the role of length along a minimizing path.
For metric identification we use the optimal comparison principle
of \cite{GM}. A closer precedent for the perturbation argument is
Ding and Gwynne \cite[Sections 4--5]{DGunique}. Their argument
compares field laws after local modifications and counts
collections of balls, without requiring geodesic confluence.
Here the two metrics come from different frequencies. A finite
sequence of intermediate frequencies forces a strict improvement
in every eligible annulus. We modify one cell at a time and
weight it by the length of the original geodesic in that cell.

The normalization problem has a counterpart for Liouville first
passage percolation (LFPP). Section~\ref{sec:pure} compares
the bounds in \cite{DGpoly,DevLFPP} with the summable errors
needed for the LBM crossing cost.

\Sub{Fixing the distance unit}
One can measure the cost of crossing an annulus without choosing
a pair of endpoints. We choose the starting point for which the trip
is easiest, and stop at the first point on the outer circle. Taking
an expectation over fields then gives a deterministic unit.
For the estimates we work with a zero-boundary GFF $h^0$ in $B(0,16)$.
Take planar Brownian motion $B$ with generator $\Delta/2$ and its Liouville
clock $A$. Write $\tau_K$ for first entrance in $K$, $\sigma_U$ for first
exit from $U$, and $\E_x$ for Brownian expectation at fixed field.
Set $D=B(0,2)$, $I=\ba(0,1)$,
\begin{equation}\label{eq:X}
 u(x)=\E_x e^{-\lambda A_{\sigma_D}},\qquad
 \crs_\lambda=-\log\max_{x\in I}u(x),\qquad \x_\lambda=1+\crs_\lambda .
\end{equation}
For each $\lambda>0$ let $b(\lambda)$ be a fixed lower quantile of
$\x_\lambda$, chosen in Section~\ref{sec:quant}. The letter $C$ denotes
deterministic constants which may change from line to line.
We use $C_h$ for finite constants that may depend on the field.

Return now to the unit flat torus
with its zero-mean GFF, circle-average chaos and conservative LBM.
Write $\rho$ for the flat distance. Define
\[
 n(\lambda)=\E\x_\lambda,\qquad
 t\lambda_t=n(\lambda_t),\qquad \beta(t)=n(\lambda_t).
\]
Here $\x_\lambda$ is the reference disk cost in \eqref{eq:X}.
Use distance units in which, in the reference zero-boundary field
on $B(0,16)$, the expected LQG distance from the closed unit disk
to the radius-two circle is one. This convention is independent
of the torus sample.

We use $\E$ without a subscript for expectation over fields. The
constant one in $\x_\lambda$ keeps the normalization positive even
at low frequencies. To use Theorem~\ref{thm:pure} it suffices to
verify \eqref{eq:diskintro} with $N=n$. Monotonicity follows directly
from \eqref{eq:X}. We first estimate fluctuations
of the crossing cost, then identify a limit on the torus.
\begin{theorem}[Annular costs and tightness]\label{thm:ann}
For some $c,C,\delta>0$ and all $\lambda>0$,
\begin{align}
 \PP\big[|\log(\x_\lambda/b(\lambda))|>s\big]&\le C e^{-cs^2}
       &&(s\ge0),\label{eq:tails}\\
 b(s\lambda)&\le C(1+s^\delta b(\lambda)) &&(0<s\le1).\label{eq:power}
\end{align}
Moreover $\log b(\lambda)/\log\lambda\to q$ at infinity.
For each fixed bounded disk or annulus the costs $H_\lambda^U/b(\lambda)$
are tight locally uniformly as $\lambda\to\infty$. Every limit is supported
on continuous metrics inducing the Euclidean topology.
\end{theorem}

The next statement gives the distance and the dependence on a
\emph{fixed} frequency multiplier $s$. Its first limit, with a
simultaneous extension to continuous field shifts on suitable
subsequences, supplies the input to Proposition~\ref{prop:diskinput}.
The second limit uses the implicit time scale $\beta(t)$ and can
be obtained before showing that $n(\lambda)/\lambda^q$ converges.
\begin{theorem}[Single-frequency and single-time recovery]\label{thm:main}
For each $0<\gamma<2$, the function $n$ is regularly varying
at infinity with index $q$. In probability over the field,
\begin{align}
 \frac{H^{\rm tor}_{s\lambda}(x,y)}{n(\lambda)}
   &\longrightarrow s^q D_h(x,y),\label{eq:mainres}\\
 \frac{-\log p_t(x,y)}{\beta(t)}
   &\longrightarrow (1-q)q^{q/(1-q)}D_h(x,y)^{1/(1-q)}.\label{eq:mainheat}
\end{align}
The first convergence as $\lambda\to\infty$ is uniform on all
pairs and locally uniform in $s>0$. The second as $t\downarrow0$
is locally uniform off the diagonal. In particular for any fixed
distinct $x_0,y_0$, in the latter topology,
\begin{equation}\label{eq:rat}
 \left(\frac{[-\log p_t(x,y)]_+}{[-\log p_t(x_0,y_0)]_+}\right)^{1-q}
 \longrightarrow \frac{D_h(x,y)}{D_h(x_0,y_0)}.
\end{equation}
Use the zero function when the denominator vanishes.
\end{theorem}

In these units the coefficient in Theorem~\ref{thm:varadhan}
is determined by a single reference experiment. By
\eqref{eq:pureconstant} with $N=n$ we obtain
\[
 C_\gamma=c_q\left(\lim_{\lambda\to\infty}
                     \lambda^{-q}\E\x_\lambda\right)^p .
\]
This representation does not evaluate the constant in closed form.

\Sub{Which quantities are random?}
It helps to distinguish three quantities that describe passage through
the same annulus. Let $h^0$ denote the reference zero-boundary field.
We first compute the best discounted probability at this field. The
quantity $\x_\lambda$ in \eqref{eq:X} is a function of $h^0$, even
though the Brownian paths have been integrated out. Two summaries
of this same random variable play different roles.
\[
 \underbrace{b(\lambda)}_{\text{a lower quantile of }\x_\lambda}
 \ \asymp\
 \underbrace{n(\lambda)}_{\text{the mean of }\x_\lambda},
 \qquad
 \underbrace{\frac{\x_\lambda}{n(\lambda)}}_{\text{random crossing cost in mean units}} .
\]
The comparison on the left follows by integrating the two tails in
\eqref{eq:tails}. It does not assert that $b(\lambda)/n(\lambda)$
tends to one. We use a quantile to control the probability of an
unusually cheap crossing. We take the mean when we need to compare
different subsequences in the same units.

Why does the mean work for that purpose? Suppose a subsequence
satisfies $\x_{\lambda_j}/b(\lambda_j)\Rightarrow c_* L$, where $L$
is the reference crossing distance with $\E L=1$. The same tails
give uniform integrability, and hence
\[
  \frac{n(\lambda_j)}{b(\lambda_j)}\longrightarrow c_*,
  \qquad
  \frac{\x_{\lambda_j}}{n(\lambda_j)}\ \Longrightarrow\ L .
\]
Thus different subsequences could have different constants $c_*$ and
still give the same limit in mean units. The work lies in identifying
$L$. We relate a reference crossing to point-to-point costs in
\eqref{eq:crosslimit}.

We use one more convention throughout the paper. When the ambient
space is clear we write $D_h(x,y;U)$ and $D_h^U(x,y)$ interchangeably.
For sets $E,F$, the notation $D_h(E,F;U)$ means the infimum of
$D_h(x,y;U)$ over $x\in E,y\in F$. A statement about uniform
convergence on a family of pairs uses a common error over that family.

\clearpage
\markright{Contents}
\begingroup\linespread{.95}\small\setlength{\parskip}{0pt}\tableofcontents\endgroup
\Part{I}{From crossing probabilities to distances}
\Sec{Local analytic facts and conventions}\label{sec:local}
In \eqref{eq:X} we choose the starting point after seeing the field.
Later we will change the clock on a small disk and optimize again.
Both operations require estimates valid for every starting point in
a single environment. We record these estimates here. Compact
patches in local estimates lie in the interior of the field domain.
\Sub{Clocks, rescaling and regularity}
We use Brownian motion with generator $\Delta/2$. Its Liouville
clock $A$ is the positive continuous additive functional with
Revuz measure $\mu=\mu_h$. We use a strict version, defined under
$\PP_x$ for every $x$ in the same field sample. This convention
concerns the starting points available after fixing the field.
The Brownian null set may depend on the start.

For a continuous addition $f$ the new clock has differential
$e^{\gamma f(B_s)}\,\dd A_s$. For a translation and dilation of ratio $r$,
the circle-average convention gives
\begin{equation}\label{eq:scale}
 \mu_h(z+r\,\dd w)=r^a\mu_{h(z+r\cdot)}(\dd w).
\end{equation}
In fact the area element contributes $r^2$ and the regularization
contributes $r^{\gamma^2/2}$. Rotations preserve both factors. 
More generally, let $\psi:O\to O'$ be a fixed conformal
bijection and $h$ a zero-boundary GFF on $O'$. Then
$h\circ\psi$ is a zero-boundary GFF on $O$ and the pullback
of $\mu_h$ is $|\psi'|^a\mu_{h\circ\psi}$ by
\cite[Theorem 1.4]{SW}. The factor and its
reciprocal are bounded on the compact patches used below.
Brownian conformal time change transports the clock with this
measure. Indeed the occupation identity below and conformal
invariance of the planar Green function give its potential
from every start, which determines the continuous additive
functional up to indistinguishability.

\paragraph{One choice of the local measure.}
Choose deterministic circle-average radii decreasing to zero along
which the chaos converges almost surely against a countable
convergence-determining family of compactly supported tests in
each of the countably many reference charts. Such a choice follows
by diagonal extraction from convergence in probability. On this
event all continuous additions work simultaneously. Their multipliers
converge uniformly on compact sets and the local masses are bounded.
For each additional fixed similarity, uniqueness of the limit in
probability identifies the two versions of the transported measure
in \eqref{eq:scale}. The sequences of radii in the two coordinates
need not coincide. Apply this first to the reference fields, then
multiply by the continuous factors. The same reasoning applies to
each fixed coupling of two fields differing by a continuous function.

There is a related version issue for internal LQG distances. Suppose
two coupled whole-plane fields, each a GFF plus a continuous function,
agree on a fixed open chart. Select one by an independent fair coin.
The selected field is again a whole-plane GFF plus a continuous
function. Its restriction to the chart does not depend on the coin.
Locality for the selected field \cite[Section 1.2]{GM} therefore forces
the two internal metrics to agree almost surely. This argument also
applies after matching a continuous difference by extension from
a smaller closed chart. It justifies local comparisons under the
couplings used below.

\paragraph{Mass on small balls.}
Before adding a continuous function, we have on compact patches
for $1<m<4/\gamma^2$
\begin{equation}\label{eq:mom}
 \E\mu(B(z,r))^m\le C_m r^{am-\gamma^2m^2/2}.
\end{equation}
This follows from \cite[Theorem 2.14]{RV} and Gaussian covariance
comparison. After rescaling a ball to unit size its covariance
is bounded above by that of a fixed log-correlated field plus
the variance $\log(1/r)+O(1)$ of an independent constant.
The Wick factor for that constant contributes
$r^{-\gamma^2 m(m-1)/2}$ in addition to the area factor $r^{2m}$.
The deterministic conversion from Wick to circle normalization
is bounded on compact patches.

We need the mass of a ball whose center can depend on the field.
Cover all balls of radius $r$ by $O(r^{-2})$ balls of radius $2r$,
each original ball contained in one of them. Bounding the $m$th
power of the maximum by the sum of $m$th powers and choosing
$m=2/\gamma$ gives
\[
 \E\sup_z\mu(B(z,r))\le C r^{a-\gamma^2m/2-2/m}
      = C r^\chi,\qquad \chi=(2-\gamma)^2/2.
\]
Thus, for $0<\eta<\chi$, the constant
$M=1+\sup_{z,0<r\le1}r^{-\eta}\mu(B(z,r))$ has finite mean by
dyadic summation. Balls are restricted to a fixed compact
enlargement. After a continuous addition $M$ is still finite
almost surely. On the unit square \eqref{eq:mom} holds up to the
boundary for variance-normalized Dirichlet chaos. The covariance
has the same upper bound there. The circle-normalized measure is
bounded by a constant times this measure, since the regular part
of the variance is bounded above. Only on interior compacts will
we use a lower bound on the conversion factor.

\paragraph{Clocks from all starting points.}
On the zero-mean torus we use the construction in
\cite[Sections 2.2--2.3]{MRVZ}, with the constant change of
normalization described in Section~\ref{sec:point}. See also
\cite{GRV,AK} for the construction of Liouville clocks.
The torus clock increases strictly. Indeed a nontrivial initial
flat interval would make the right inverse at time zero positive.
The time-changed process starts continuously at $x$ and
Brownian motion on the torus does not return to $x$ at a positive
time. The Markov property at rational times then excludes every
flat interval.

On a disk with a slightly larger buffer, use a fixed similarity
to fit the larger disk in the torus. Couple the Dirichlet
projections on it. On the smaller disk the two fields differ by
a continuous function, possibly correlated with that projection.
The multiplication and scaling rules give a strict, strictly
increasing clock there. An exhaustion and a countable cover
suffice. To see consistency, let $O$ be a bounded regular patch,
write $G_O$ for the Green kernel of killed Brownian motion, and
recall the defining occupation identity for bounded $v$,
\begin{equation}\label{eq:occupation}
 \E_x\int_0^{\sigma_O}v(B_s)\,\dd A_s
 =\int_O G_O(x,y)v(y)\,\mu(\dd y).
\end{equation}
Here is a way to remove any exceptional starting points in the
potential identity. For $v\ge0$ omit the Brownian time interval
$[0,s]$, where $s>0$. By the Markov property the remaining
expectation equals the killed Brownian semigroup at time $s$
applied to the potential. This semigroup has a density against
area, so the almost-everywhere Revuz identity suffices. By
the semigroup law this replaces $G_O$ on the right by the
integral of the killed heat kernel from $s$ to infinity.
Let $s\downarrow0$ on both sides by monotone convergence.
The clock has no initial atom.

In particular the expected clock to exit $B(z,cr)$ is at most
$C_c M r^\eta$ uniformly in the starting point, by summing the
logarithmic kernel over dyadic shells. On an overlap, two clocks
with this same potential for $v=1$ have difference a continuous
martingale up to exit, by conditioning the terminal difference
at each time. It has finite variation and starts at zero, hence
vanishes. This also shows that the local construction depends
only on the prescribed measure. Exhaustion gives
\eqref{eq:occupation} up to exit by monotone convergence for
$v\ge0$. The expected total clock is finite by the mass bound
and $G_O(x,y)\le C_O(1+\log^+(1/|x-y|))$. This applies also to
the square with its variance-normalized clock.
The measure has full support. Start at the center of any
interior ball. The strictly increasing clock has positive
expectation at exit, so the ball has positive mass by
\eqref{eq:occupation}.
Killed survival functions with continuous boundary data are continuous
up to a regular boundary. Indeed on a small interior ball their difference
from the harmonic replacement is bounded by $C\lambda Mr^\eta$ for
data in $[0,1]$. At a regular boundary point, stop first on
leaving a small neighborhood or exiting the domain. The discount
costs at most the same error, and the chance of leaving the
neighborhood first tends to zero as the start approaches the
boundary point. These arguments apply also to a clock multiplied
by a bounded nonnegative Borel function, including the indicator
of the complement of a ball. On any event of positive probability
before exit the discounted probability is strictly positive, since
the clock up to exit is finite almost surely.

\paragraph{Choosing a starting point from the field.}
We record why both an optimized probability and the occupation
measure used in differentiating it can be evaluated measurably.
Allow $O$ also to be the torus minus a closed disk of positive
radius. Its killed Green function satisfies the same logarithmic
bound in flat distance. Up to time one use the free heat kernel,
and afterwards use the uniform positive chance of hitting the
disk in one time unit and the bounded time-one density.

Let $\tau=\sigma_O$, let $F$ be fixed boundary data in $[0,1]$,
and put $H_0(x)=\E_x F(B_\tau)$,
$u(x)=\E_x[e^{-\lambda A_\tau}F(B_\tau)]$. Write
$\mathcal R_\lambda v(x)=\E_x\int_0^\tau e^{-\lambda A_s}v(B_s)\,\dd A_s$.
For bounded Borel $v$,
\begin{equation}\label{eq:response}
 \begin{aligned}
 u(x)&=H_0(x)-\lambda \mathcal R_\lambda H_0(x),\\
 \E_x\!\left[e^{-\lambda A_\tau}F(B_\tau)
                 \int_0^\tau v(B_s)\,\dd A_s\right]
       &=\mathcal R_\lambda(uv)(x).
 \end{aligned}
\end{equation}
In the first identity expand $1-e^{-\lambda A_\tau}$ as
$\int_0^\tau\lambda e^{-\lambda A_s}\,\dd A_s$. In both identities
condition at inverse clock times and use the strong Markov property.

For clarity, write $G$ for integration against $G_O$ and $\mu$.
The mass bound gives uniformly bounded $L^2(\mu)$ rows. The
operator is self-adjoint and nonnegative, by integrating the
killed heat kernel factored at half time. Expanding the discount
from the other end gives
$(I+\lambda G)\mathcal R_\lambda v=Gv$, as detailed at the start of
Lemma~\ref{lem:small}. Substitution at each $x$ gives
\[
 \mathcal R_\lambda v(x)=
 \langle G_O(x,\cdot),(I+\lambda G)^{-1}v\rangle_{L^2(\mu)} .
\]
Put $J=1+\lambda\|G_O\|_{L^2(\mu\otimes\mu)}$. Expand the inverse
as $J^{-1}\sum_{n\ge0}(I-(I+\lambda G)/J)^n$. The operator in
parentheses has norm at most $1-1/J$, and each partial sum in
the pairing uses only integrals of Borel functions against
products of $\mu$. This proves joint measurability in the field,
frequency and start, including for bounded jointly Borel tests.
The continuous payoffs used for optimization therefore admit
a measurable maximizing point on each fixed compact set, by
the measurable maximum theorem. The identities also apply
separately to each possible maximizer.
\Sub{Two comparison rules}
If the clock is multiplied by a factor between $m$ and $M'$,
any cost $-\log\E[e^{-\lambda A_\tau}\ind_{\mathcal E}]$, where the
Brownian event $\mathcal E$ is fixed, lies between the old costs at
$m\lambda$ and $M'\lambda$. These costs are nonnegative, nondecreasing
and concave in $\lambda$ by H\"older's inequality. Infima over possible
starting points preserve these three properties. For any such cost $Y$
with or without the addition of one,
\begin{equation}\label{eq:concavity}
 \min(1,t)Y(\lambda)\le Y(t\lambda)\le\max(1,t)Y(\lambda).
\end{equation}
Taking a fixed quantile on each side preserves \eqref{eq:concavity}.

For later use, consider a disk of radius $16r$ centered at $z$,
and a fixed compact template in its rescaled interior. Decompose
the field into its zero-boundary projection in the disk and a
harmonic remainder $L$. We use the two bounds
\[
 \Var L(z)=\log(1/r)+O(1),\qquad
 \PP[\sup |L-L(z)|>v]\le C e^{-cv^2},\quad v\ge0 .
\]
For a Dirichlet field the center is the average on the boundary
circle of the projection disk. The variance follows by integrating
the log singularity. For the oscillation subtract the two Green
kernels and rescale to the fixed template. The constant
$\log(1/r)$ cancels in increments. The remaining covariance has
uniformly bounded mixed derivatives on a compact enlargement,
so the canonical distance of the increments is bounded by a
constant times rescaled Euclidean distance. Gaussian chaining
and concentration give the stated bound.

For a whole-plane GFF or a torus GFF take the Dirichlet projection
modulo constants. Pinning adds only a spatial constant to the
harmonic part and leaves its increments unchanged. Equivalently,
use the covariance of zero-mass tests in the preceding calculation.
For the center use the covariance of the pinned field integrated
on the boundary circle. Its difference from the log kernel is
bounded on compact patches, since the potential of the fixed
pinning circle or of torus area is bounded there. The estimates
therefore still hold. The projections on disjoint enlarged disks
are independent. The harmonic remainder is independent of the
projection for an ambient zero-boundary field. We make no such
assumption for the extra constant imposed by a pinning.

By \eqref{eq:scale} and monotonicity, local costs are consequently
sandwiched by the corresponding fresh costs at parameters
\begin{equation}\label{eq:alpha}
 \lambda r^a e^{\gamma\inf L},\qquad
 \lambda r^a e^{\gamma\sup L}.
\end{equation}
Fixed changes of template or of conformal coordinates on interior
patches introduce factors bounded by $e^{C+S}$ and $e^{-C-S}$,
where $\PP[S>s]\le Ce^{-cs^2}$. For the conformal comparison used
below, restrict each ambient field to a slightly enlarged patch,
couple the two zero-boundary parts by the conformal map, then use
the harmonic remainders. The comparison is made separately for each
member of a finite family.

\Sub{A Gaussian estimate for overlapping annuli}
Two later arguments test the field on annuli whose sets of
radii can overlap. For independent tests the probabilities
multiply. The next estimate shows what we lose when
each block is correlated with several others. We give the
proof here because the same estimate is useful after conditioning
on the radial part of the field.
\begin{lemma}[Product estimate for Gaussian blocks]\label{lem:purgaussian}
Let $X_i$, $i\in I$, be finitely many jointly Gaussian blocks,
each generated by countably many centered Gaussian variables.
Suppose that linear observables of unit variance in blocks $i,j$
have absolute correlation at most $a_{ij}=a_{ji}\ge0$, with $a_{ii}=1$.
Set $P=\max_i\sum_j a_{ij}$. For nonnegative measurable $f_i$,
\[
 \E\prod_{i\in I}f_i(X_i)
 \le \prod_{i\in I}\big(\E f_i(X_i)^P\big)^{1/P}.
\]
\end{lemma}
\begin{proof}
For finite blocks, choose an orthonormal basis in their respective
Gaussian linear spans, discarding redundant coordinates.
In these coordinates the blocks have the form $L_i G$ for a
common standard Gaussian vector $G$, with $L_i L_i^\top=I$.
The correlation bound gives
$\|\sum_i L_i^\top y_i\|^2\le \sum_{i,j}a_{ij}|y_i||y_j|
\le P\sum_i |y_i|^2$.

For smooth bounded $f_i$ bounded away from zero, with bounded
derivatives, let $u_i(s,\cdot)$ be the Euclidean heat evolution
of $f_i^P$ under $\Delta_{\rm Eucl}/2$. Set
$U(s,x)=\prod_i u_i(s,L_i x)^{1/P}$. With
$y_i=\nabla\log u_i(s,L_i x)$ the chain rule gives
\[
 (\partial_s-\tfrac12\Delta_{\rm Eucl})U
 =\tfrac12 U\left(P^{-1}\sum_i|y_i|^2-
     P^{-2}\left|\sum_i L_i^\top y_i\right|^2\right)\ge0 .
\]
Hence $\E U(1-s,G_s)$ is nonincreasing for $0\le s\le1$,
where $G_s$ is standard Brownian motion started at zero. This
gives $U(1,0)\ge\E U(0,G)$. Approximation by uniformly bounded
smooth functions gives the result for bounded measurable functions
in finite dimensions. For countable blocks, approximate each
bounded function by its conditional expectations on the first
finitely many coordinates and use bounded martingale convergence.
Truncation finishes the proof.
\end{proof}

\paragraph{Notation used in several sections.}
The table separates the two time parameters, the random crossing
costs, and the deterministic choices of units. All the costs in
the middle rows integrate out the Brownian path at fixed field.
\begin{center}
\begingroup\small
\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{.235\linewidth}p{.705\linewidth}@{}}
\hline
\textbf{Symbol} & \textbf{Meaning}\\ \hline
$d,q,p,\xi$ & $d=d_\gamma$, $q=1/d$, $p=1/(1-q)$ and $\xi=\gamma q$.\\
$Q,a,\chi$ & $Q=2/\gamma+\gamma/2$, $a=\gamma Q$ and $\chi=a-2\gamma$.\\
$\E_x,\E$ & Expectation for the process from $x$ given the field, and expectation over fields, respectively.\\
$A_s,t,\lambda$ & Liouville clock at Brownian time $s$, diffusion time $t$, and discount frequency $\lambda$.\\
$A_\lambda^U(x,y)$ & Cost of hitting a small disk about $y$ before leaving $U$, defined in Section~\ref{sec:point}.\\
$g^U_\lambda,H^U_\lambda$ & Killed resolvent and its truncated log cost in \eqref{eq:input}. The superscript $\mathrm{tor}$ means no killing on the torus.\\
$\x_\lambda,\ttc_\lambda$ & Annulus and two-way strip costs, each including one.\\
$b(\lambda),B(\lambda)$ & Lower and upper quantiles of $\x_\lambda$.\\
$n(\lambda),\beta(t)$ & Mean $\E\x_\lambda$ and its value at $t\lambda_t=n(\lambda_t)$.\\
$N(\lambda)$ & Any normalization satisfying \eqref{eq:diskintro}. In Section~\ref{sec:pure} we write $n$ for such a function.\\
$M_s,\Phi(s)$ & Subsequence limits of the torus cost at $s\lambda_j$ in units $b(\lambda_j)$ and of $b(s\lambda_j)/b(\lambda_j)$.\\
$v,V,J$ & Log frequency, left endpoint of $[V,2V]$, and annular width in steps of $\log128$ in Section~\ref{sec:pure}.\\
$A,\omega,\zeta$ & Trial coefficient, logarithmic tolerance and additive tolerance in \eqref{eq:purtest}.\\
\hline
\end{tabular}
\endgroup
\end{center}

\Sec{Crossing comparisons for a killed clock}\label{sec:quant}
A good starting point for crossing one annulus may be far from
every good starting point for the next. To concatenate estimates
we propagate a lower bound on a \emph{function} through a chain of
rectangles. Each rectangle must admit passage in both directions,
but we can optimize the two starting points separately.

Use the reference field in \eqref{eq:X}. Our rectangle and its
two end sets are
\[
 P=(-7,7)\times(-1,1),\qquad R=[5,6]\times[-4/5,4/5],\qquad L=-R.
\]
For $L\to R$ put
\[
 T_+=-\log\sup_{x\in L}\E_x[
 e^{-\lambda A_{\tau_R}}\ind_{\{\tau_R<\sigma_P\}}].
\]
Define $T_-$ by interchanging $L,R$, and set
$\ttc_\lambda=1+\max(T_+,T_-)$. Each directional cost satisfies
\eqref{eq:concavity}, hence so does $\ttc_\lambda$ by taking
the maximum after adding one. We need no concavity of the maximum.
In a copy of the template we use the actual surrounding field.
A longitudinal crossing is a continuous path joining the end sets
inside $P$.

\begin{lemma}[Transverse transfer]\label{lem:transfer}
Let $v$ be continuous, nonnegative and excessive for Brownian
motion in $P$ discounted by $e^{-\lambda A}$. That is, for
every stopping time $\tau$,
\[
 v(x)\ge\E_x[e^{-\lambda A_\tau}v(B_\tau)\ind_{\{\tau<\sigma_P\}}].
\]
Suppose a continuous path in $[-4,4]\times[-1,1]$ joins the two
horizontal sides of $P$ and, except at its endpoints, stays
in $P$ where it satisfies $v\ge m>0$. There is then a longitudinal
crossing on which $v\ge m e^{-\ttc_\lambda}$.
\end{lemma}
\begin{proof}
Write $K$ for the image of the given path. Every longitudinal
crossing hits $K$ in $P$. We recall why this works for paths
with self-intersections. Restrict the crossing to a left-to-right
subpath in the central rectangle. For left-to-right and
bottom-to-top paths $\alpha,\beta$ in a closed rectangle,
the map $(s,t)\mapsto\alpha(s)-\beta(t)$ on $[0,1]^2$ must
vanish. Otherwise on the boundary it is homotopic through
nonzero vectors to $(2s-1,1-2t)$ by linear interpolation,
using the sign of one coordinate on each side. This contradicts
zero winding for a map extending to the square without a zero.

Consider the discounted probability of reaching $K$,
\[
 w(x)=\E_x[e^{-\lambda A_{\tau_K}}\ind_{\{\tau_K<\sigma_P\}}].
\]
Hitting $K$ precedes reaching the opposite end set on every
successful trip. Thus $\sup_L w\ge e^{-T_+}$ and
$\sup_R w\ge e^{-T_-}$. Put $d_*=e^{-\ttc_\lambda}$.
The extra one in $\ttc_\lambda$ gives a point with $w>d_*$
in each end set.

Start at such a point and stop on leaving its component of
$\{w>d_*\}\cap(P\setminus K)$. This set is open by the interior
continuity argument of Section~\ref{sec:local}. If the exit lies
in $P\setminus K$, the remaining discounted probability of hitting
$K$ is at most $d_*$. On $\partial P$ the payoff is zero, even at
an endpoint of $K$. If these were the only possibilities, the
strong Markov property would give $w\le d_*$ at the start.
Hence there is positive probability of exit on $K\cap P$.
Choose one such stopped path from each end set. By excessivity
at $\tau_K$, $v\ge mw$ on $P\setminus K$. The two paths therefore
have $v\ge m d_*$ up to their contacts. Join the contacts along
the given transverse path inside $P$.
\end{proof}

\begin{figure}[tb]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(417,154)(0,-14)
\put(0,124){\makebox(202,12){\small\bfseries\color{navy}Two-way transfer}}
\put(215,124){\makebox(202,12){\small\bfseries\color{navy}Four transfers around a ball}}
\linethickness{0.7pt}
\color{cool}
\put(3,63){\framebox(196,28){}}
\put(17,65.8){\framebox(14,22.4){}}
\put(171,65.8){\framebox(14,22.4){}}
\put(255,68){\framebox(126,18){}}
\put(255,14){\framebox(126,18){}}
\put(282,-13){\framebox(18,126){}}
\put(336,-13){\framebox(18,126){}}
\color{navy}
\put(18,98){$L$}\put(175,98){$R$}
\put(99,111){$K$}
\put(318,50){\circle{18}}
\put(318,50){\makebox(0,0){\small $V$}}
\linethickness{1.6pt}
\color{acc}
\qbezier(97,49)(120,77)(100,108)
\qbezier(315,55)(302,70)(311,108)
\color{deep}
\qbezier(24,76)(63,93)(109.3,81)
\qbezier(108.7,73)(149,65)(178,78)
\qbezier(265,76)(317,86)(371,74)
\qbezier(265,22)(304,16)(371,26)
\qbezier(293,3)(285,56)(295,100)
\qbezier(344,3)(353,49)(342,101)
\end{picture}
\vspace{1pt}
\caption{The orange path contains a transverse subarc at high potential. On the
left, two paths to it give a longitudinal connection. On the right,
successive longitudinal paths intersect in the four corner squares
and enclose the unit disk $V$.
The thin outlines are the template boundaries.}
\label{fig:layouts}
\end{figure}

\paragraph{Two fixed layouts.}
We give a placement rule that works also at unequal scales.
For a horizontal copy of scale $r$ centered at $c$ and a vertical
one of scale $s$ centered at $d$, suppose
\[
 |c_1-d_1|+s\le4r,\qquad |c_2-d_2|+r\le4s .
\]
The rectangle of overlap has horizontal coordinates within $4r$
of $c_1$ and vertical coordinates within $4s$ of $d_2$.
Since the end sets begin at axial distances $5r$ and $5s$,
either longitudinal crossing contains the required transverse path
for the other copy. Take the last contact with one edge of the
overlap before the first contact with its opposite edge.
The two longitudinal crossings intersect by the rectangle argument
above.

In the first layout use four copies of scale one centered at the
midpoints of the sides of $[-3,3]^2$, with axes along the sides
as in Figure~\ref{fig:layouts}. The placement rule holds at all
four corners. Starting with a transverse lower bound in one
strip we can apply Lemma~\ref{lem:transfer} four times, once per
strip, to a function excessive in all four. The resulting
crossings contain a connected barrier separating $\ba(0,1)$
from infinity. Indeed choose one intersection in each corner
square and follow each crossing between its two chosen intersections
in cyclic order. Straighten these four portions inside their convex
strips and move the vertices to the corners of the square within
the overlaps. This deforms the closed walk to the square without
touching $\ba(0,1)$. Its winding number about any point of that
disk therefore has absolute value one.

For the second layout we want two separate ways of crossing $P$.
For an integer $m$ use horizontal copies at scale $s=11/(6m)$, with centers $6s$
apart from $(-5.5,0.45)$ to $(5.5,0.45)$, and a vertical copy
at each midpoint. Repeat at height $-0.45$. Each lane consists
of $m_*=2m+1$ strips satisfying the placement rule for consecutive
copies. Fix $m$ so large that $16s<0.4$. All the disks of radius
$16s$ about the centers fit inside $P$, and disks from different
lanes are disjoint. The first and last strips in each lane lie
inside $L$ and $R$, respectively.

Let $v$ be the discounted probability of reaching $R$ before
leaving $P$, equal to one on $R$. This function is continuous by
Section~\ref{sec:local} and excessive in every small strip.
Indeed, up to the hit use the Markov property, and after the hit
the remaining payoff is at most one. Start with a longitudinal
crossing of the last strip, where $v=1$, and transfer backwards
to the first. With $\ttc^{(j)}_\lambda$ the actual costs in one
lane, the two directions give
\[
 T_+\le\sum_{j=1}^{m_*-1}\ttc^{(j)}_\lambda,\qquad
 T_-\le\sum_{j=2}^{m_*}\ttc^{(j)}_\lambda,\qquad
 \ttc_\lambda\le\sum_{j=1}^{m_*}\ttc^{(j)}_\lambda .
\]
For $T_-$ use the potential of $L$ and start the transfers there.
The unused terminal strip in either sum pays for the extra one
in $\ttc_\lambda$. The last bound holds for \emph{each} lane.
A large cost thus requires a large cost in both lanes, where
we can use independent Dirichlet fields for a prescribed pair
of copies.

The next comparison goes from the annulus to a single strip.
A favorable subpath of an annular crossing can occur at different
places in different fields. We first give a finite list of
possible locations. Positive association will then give one
deterministic location with high success probability.

\begin{lemma}[High quantile comparison]\label{lem:rsw}
For every $\beta>0$ there are $p_0>0$ and $K<\infty$ such that
for every $\lambda>0$,
\[
 \PP[\x_\lambda\le t]\ge1-p_0,\quad t\ge1
 \quad\Longrightarrow\quad
 \PP[\ttc_\lambda>Kt]\le\beta .
\]
\end{lemma}
\begin{proof}
\step{A finite list of possible subpaths}
Following the conformal rectangle argument of \cite{DD,DDDF},
we construct triples $(V_i,K_i,K_i')$ with
$\overline V_i\subset D\setminus I$ and $K_i,K_i'$ disjoint closed
disks in $V_i$. Every path from $I$ to $\partial D$ contains
a subpath in some $V_i$ from $K_i$ to $K_i'$. For each triple
a conformal map on a neighborhood of $\overline V_i$ sends
$\overline V_i$ into $P$ and the two disks into the interiors
of $L,R$, respectively.

At the first visit to radius $3/2$, follow the path to its first
displacement $l=1/10$ in maximum norm. Such a displacement
precedes the terminal hit. Choose one of four rotations so
the first coordinate increases by $l$, and take as origin a
point of a fixed finite net within $l/100$ of the visit.
Consider the ellipse centered at $(l/2,0)$ with horizontal
and vertical semiaxes $l/5,3l$. On the whole path portion
$|y|\le1.1l$. In this band the left and right arcs are the
graphs
\[
 x_\pm(y)=l/2\pm(l/5)\sqrt{1-y^2/(9l^2)} .
\]
The initial horizontal coordinate is at most $.01l$ and the
final one at least $.99l$. Both graphs take values in
$[.3l,.7l]$. From the last left contact before the first right
contact to that right contact, the path stays in the closed
ellipse. This ellipse has positive clearance from both $I$
and $\partial D$.

For each pair of contact points on the two closed arcs, map
the ellipse conformally to the ellipse with semiaxes $(5.5,1/2)$
centered at zero, sending the chosen points to its left and
right tips. Riemann maps and disk automorphisms allow the
two boundary matches. Both boundaries are analytic, so the map
and inverse extend by reflection, giving a univalent map on a
neighborhood of the closed ellipse. The target ellipse lies
strictly inside $P$ and its tips are interior to $L,R$.
Choose $V_i$ a slightly enlarged open ellipse whose closure
still has the stated inclusions, then take sufficiently small
closed disks around the two contacts. Their interiors give a
product neighborhood of the pair. Compactness of the product of
the two arcs gives a finite subcover. The enlargement ensures
that even the contact points lie in the open crossing domain.

\step{Counting attempts at a fixed location}
Write
\[
 Z_i(\lambda)=\sup_{x\in K_i}\E_x\left[
      e^{-\lambda A_{\tau_{K_i'}}}\ind_{\{\tau_{K_i'}<\sigma_{V_i}\}}
      \right].
\]
We claim
\begin{equation}\label{eq:subarc}
 \max_I u\le C\sum_i Z_i(\lambda).
\end{equation}
For each $i$ start an attempt on entering $K_i$, end it on
leaving $V_i$, and repeat up to $\sigma_D$. Each attempt
finishes before $\sigma_D$ since $\overline V_i\subset D$.
If $N_i$ attempts start, the strong Markov property gives
\[
 \E_x N_i\,\inf_{z\in K_i}\E_z\sigma_{V_i}
 \le \E_x\sigma_D .
\]
Indeed sum the expected durations, first for finitely many
attempts. The infimum is positive by the clearance of $K_i$.
Thus the expected count is bounded uniformly in $x\in I$.

One attempt contains the subpath found above. Its first hit of
$K_i'$ after entrance may come even earlier than the end of the
subpath. The discount from that entrance to the hit is at least
the discount up to $\sigma_D$. Sum these local discounts over
all successful attempts and locations. Given an entrance, the
expected local discount with the success indicator is at most
$Z_i(\lambda)$ by the strong Markov property. This proves
\eqref{eq:subarc} without treating the chosen subpath times
as stopping times.

\step{Choosing one location}
Let $N$ be the number of triples and take $C_0>0$ with
$CN e^{-C_0}<1$. If every event
\[
 F_i=\{-\log Z_i(\lambda)>t+C_0\}
\]
occurs, then $\max_Iu<e^{-t}$, so $\x_\lambda>t$. We show
\[
 \prod_i\PP(F_i)\le\PP\Big(\bigcap_i F_i\Big)\le p_0 .
\]
The right inequality is the hypothesis. The left uses positive
association for the reference zero-boundary field.

The supremum in $Z_i$ can be taken on a countable dense
set by continuity. For measurability apply \eqref{eq:response}
in the regular domain $V_i\setminus K_i'$ with boundary value
one at the target and zero on $\partial V_i$.

Represent the reference field, in the sense of distributions,
by integrating space-time white noise against a positive constant
times the killed Brownian heat kernel at time $s/2$ on $B(0,16)$,
for noise time $s>0$. The semigroup identity gives the Dirichlet
Green covariance with the appropriate constant. Project the noise on normalized
indicators of cells in finite partitions of windows bounded
away from time zero. Use increasing projection spaces with
dense union in the noise $L^2$ space. At one stage the coordinates
$G_j$ are independent standard normals and their contributions
to the field are $G_j\phi_j$ with $\phi_j$ smooth and nonnegative
on the patches.

To see that $\PP(F_i\mid G)$ has an increasing version, form
an independent field $\widehat h$ from a fresh noise with
coordinates $\widehat G_j$ in the same projection. At a
prescribed vector $y$ use the field
\[
 \widehat h+\sum_j(y_j-\widehat G_j)\phi_j
 =\underbrace{\widehat h-\sum_j\widehat G_j\phi_j}_{\text{independent remainder}}
       +\sum_j y_j\phi_j .
\]
The right side gives the conditional law at $G=y$ by
orthogonality. On the left, for almost every fresh sample,
the clock multiplication rule applies to all the displayed
smooth additions at once. Increasing $y$ coordinatewise
increases the clock and decreases every success probability,
even after optimizing the start. Averaging the failure indicator
over the fresh noise thus gives the increasing version. Apply the
product-measure Harris inequality to these conditional
probabilities and pass to the limit by bounded martingale
convergence. This proves the claimed association.

\step{Transport to the strip}
Some deterministic $i$ now has $\PP(F_i)\le p_0^{1/N}$.
The index may depend on $\lambda,t$. Couple the source and a
second reference field by matching the Dirichlet parts on a
slight enlargement of $V_i$ and its conformal image as in
Section~\ref{sec:local}. Choose a deterministic $K_0\ge1$
so that, except with probability at most $\beta/4$,
the target clock pulled back to $V_i$ is at most $K_0$ times
the source clock up to exit. This choice is uniform over the
finite list. The derivative and its inverse are bounded on the
compact patches and the two harmonic remainders have tight
suprema there.

A successful source path maps to a path starting in $L$ that
reaches $R$ before leaving $P$, possibly before the mapped
terminal hit. On the clock comparison event we therefore have
\[
 e^{-T_+(\lambda)}\ge Z_i(K_0\lambda),\qquad
 T_+(\lambda)\le K_0[-\log Z_i(\lambda)]
\]
by \eqref{eq:concavity}. Take $p_0$ small enough that
$p_0^{1/N}<\beta/4$. A union bound gives
$\PP[T_+>K_0(t+C_0)]\le\beta/2$. Reflection gives the same
bound for $T_-$. Since $t\ge1$, a final union bound proves the
claim with $K=1+K_0(1+C_0)$.
\end{proof}

\paragraph{Changing scale in a chain of strips.}
Figure~\ref{fig:chain} gives the two connections we use repeatedly.
At scale $s$ choose the grid point of $s\Z^2$ nearest a given
point, and do the same at $2s$. Orient the two strips at right
angles. The centers differ by at most $3s/2$ in each coordinate.
At scales $s$ and $2s$, respectively, the offset plus
the other half-width is at most $3.5s$ and $2.5s$,
below the allowed $4s$ and $8s$. At the same scale
one may move by a grid step, inserting a perpendicular strip
at the same center if needed. The transfers work in either
direction.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(420,128)
\put(0,112){\makebox(194,12){\small\bfseries\color{navy}One change of scale}}
\put(206,112){\makebox(214,12){\small\bfseries\color{navy}Connecting successive rings}}
\linethickness{.7pt}
\color{cool}
\put(10,43){\framebox(168,24){}}
\put(97,22){\framebox(12,84){}}
\put(16,45.4){\framebox(12,19.2){}}
\put(160,45.4){\framebox(12,19.2){}}
\put(98.2,28){\framebox(9.6,6){}}
\put(98.2,94){\framebox(9.6,6){}}
\color{navy}
\put(119,90){\makebox(62,12)[l]{\footnotesize scale $s$}}
\put(13,29){\makebox(65,12)[l]{\footnotesize scale $2s$}}
\linethickness{1.55pt}
\color{deep}
\qbezier(22,52)(71,72)(100,57)
\qbezier(100,57)(134,43)(166,56)
\color{acc}
\qbezier(103,31)(96,54)(104,70)
\qbezier(104,70)(110,82)(103,97)
\linethickness{.65pt}
\color{cool}
\put(232,15){\framebox(90,12){}}
\put(232,87){\framebox(90,12){}}
\put(235,12){\framebox(12,90){}}
\put(307,12){\framebox(12,90){}}
\put(263,45){\framebox(28,4){}}
\put(263,65){\framebox(28,4){}}
\put(265,43){\framebox(4,28){}}
\put(285,43){\framebox(4,28){}}
\linethickness{1.4pt}
\color{deep}
\put(241,21){\framebox(72,72){}}
\put(267,47){\framebox(20,20){}}
\put(277,57){\circle*{3}}
\color{acc}
\put(287,67){\line(1,0){26}}
\put(313,67){\line(0,1){26}}
\put(313,93){\vector(1,0){92}}
\put(287,67){\circle*{4}}
\put(313,93){\circle*{4}}
\color{navy}
\put(328,47){\makebox(84,12)[l]{\footnotesize outer ring}}
\put(328,79){\makebox(84,12)[l]{\footnotesize continuation}}
\put(0,0){\makebox(194,12){\footnotesize A crossing in either strip reaches the other.}}
\put(210,0){\makebox(201,12){\footnotesize The next list reuses the smaller ring.}}
\end{picture}
\caption{The left panel shows the placement bound of $3s/2$
in both coordinates. Nested grids give offsets at most $s$.
On the right the orange route joins matching corners by short
steps, turning at right angles. The inner ring is enlarged for
visibility. Widths and lengths on the right are schematic. In the construction
the ratio of the two ring scales is $1/128$.}
\label{fig:chain}
\end{figure}

Here is the resulting bound for a small target of radius $r$ at
$y$, starting from $x$ with $|x-y|>r$. Start with a finest
dyadic scale $s_f\in[r/200,r/100]$. A strip nearest $y$
lies in the target, where the hitting potential equals one.
Ascend the nearest grids at $y$ to a scale comparable with
$|x-y|$, move to the nearest grid point to $x$ in a bounded
number of steps, and descend at $x$. Finish with the four
strips of the first layout about the last site, reached by
boundedly many steps. They enclose $x$. All the strips are
within $C|x-y|$ of the endpoints.

Let $U$ be a killing domain containing the target, the strips
and $B(x,10s_f)$. Write $\ttc^{\rm loc}_\lambda$
for the cost computed in the actual field on each such strip,
counting repeated visits with multiplicity.
The hitting potential is excessive even when a strip meets
the target, by stopping at the first hit. If the expected
discount to exit $B(x,10s_f)$ is at least $1/2$, then
\begin{equation}\label{eq:striproute}
 -\log\E_x\!\left[e^{-\lambda A_{\tau_{\ba(y,r)}}}
           \ind_{\{\tau_{\ba(y,r)}<\sigma_U\}}\right]
 \le \log 2+\sum_{\text{strips in the chain}}\ttc^{\rm loc}_\lambda .
\end{equation}
Indeed, each application of Lemma~\ref{lem:transfer} pays for
one strip, and the path from $x$ must meet the final barrier
before exiting that ball. There are boundedly many terms per
scale. The argument uses only the displayed geometric conditions
and the local discount bound.

\Sub{Quantiles and their tails}
Let $b(\lambda),B(\lambda)$ be the $\pi_0$ and $1-\pi_0$
quantiles of $\x_\lambda$, using the left inverse of the
distribution function. We choose $\pi_0\in(0,1/4)$ below.
In particular
\[
 \PP[\x_\lambda<b(\lambda)]\le\pi_0,\qquad
 \PP[\x_\lambda\le B(\lambda)]\ge1-\pi_0 .
\]
These conventions allow atoms. Both quantiles are nondecreasing
and finite, and $b\ge1$.
\begin{lemma}\label{lem:tails}
For all sufficiently small fixed $\pi_0$, the bound
\eqref{eq:power} holds and $b(\lambda)\ge c\lambda^\delta$
for $\lambda\ge1$, after possibly decreasing $\delta>0$. Also
\[
 \PP[\x_\lambda< e^{-s} b(\lambda)]
 +\PP[\ttc_\lambda> e^s B(\lambda)]\le C e^{-c s^2},
 \qquad \lambda>0,\quad s\ge0 .
\]
There is a uniformity in the argument that will be needed
again. For fixed $1/\sqrt2<\alpha<1$ the constants and starting
threshold of the recursion \eqref{eq:rec} are independent of
$\pi_0$. For the upper tail the recursion holds with $B(\lambda)$
replaced by \emph{any} deterministic positive function $a_{\rm ref}(\lambda)$.
If $\sup_\lambda\PP[\ttc_\lambda>e^s a_{\rm ref}(\lambda)]\to0$ as
$s\to\infty$, it therefore has a Gaussian upper bound in $s$.
\end{lemma}
\begin{proof}
A cheap annular crossing must be cheap at several successive
circles. An expensive strip must be expensive along both lanes.
In each case we will use independence for two prescribed
smaller copies, then sum over the possible pairs.

\step{Growth of the lower quantile}
Use six concentric circles, called gates, with distinct radii
between $1.1$ and $1.9$ in increasing order. Cover each by
closed disks of a fixed small radius $r_0$ centered on it.
Take $r_0$ so small that the enlarged $16r_0$-disks lie in
$D\setminus I$ and are disjoint across distinct gates. The
$2r_0$-disks at each gate stop short of the next gate.
Write $X_{ij}$ for the cost $\x$ at frequency $\lambda$ in
copy $j$ of gate $i$, using the actual field. We have
\begin{equation}\label{eq:gates}
 \crs_\lambda\ \ge\ \sum_{i=1}^6\min_j(X_{ij}-1).
\end{equation}
Indeed on first reaching a gate choose a covering disk by a
deterministic rule. From the hit to exit from its doubled disk
the conditional expected discount is at most
$\exp(-\min_j(X_{ij}-1))$. These time intervals are ordered
and disjoint. Drop the other discounts and apply the strong
Markov property successively, starting with the last gate.

Write $\widehat X_{ij}(t)$ for the same cost in the fresh
reference field of this copy at frequency $t$.
Let $N_0$ bound the number of disks per gate. Restrict
$\pi_0$ so that $15N_0^2\pi_0^2<\pi_0/4$. For this $\pi_0$
choose $s_0\in(0,1)$ so small that, except with probability
at most $\pi_0/4$, all $X_{ij}\ge\widehat X_{ij}(s_0\lambda)$ by
\eqref{eq:alpha}. The probability that two different gates each
have a fresh cost strictly below $b(s_0\lambda)$ is at most
$15N_0^2\pi_0^2$ by independence across gates. The two failure
bounds are unconditional. Thus except with probability less
than $\pi_0$, at least five gates pay $b(s_0\lambda)-1$ each.
By \eqref{eq:gates} and the lower quantile convention,
\[
 b(\lambda)-1\ge5\big(b(s_0\lambda)-1\big).
\]

For $s_0^{n+1}<t\le s_0^n$, monotonicity and iteration give
\[
 b(t\lambda)-1\le5^{-n}(b(\lambda)-1)
             \le5 t^\delta(b(\lambda)-1)
\]
for $0<\delta<\min(1,\log 5/\log(1/s_0))$. This proves
\eqref{eq:power}. Also $b(1)>1$. Indeed at each start in $I$
the expected clock up to exit is positive by the Green formula
and full support, so the survival at frequency one is strictly
below one. By continuity its maximum on $I$ is strictly below
one as well. Thus $\x_1>1$ almost surely, giving the strict
quantile bound by right continuity of the distribution function.
Taking $t=1/\lambda$ in the preceding display proves the lower
growth bound.

\step{Two recursions}
Fix $1/\sqrt2<\alpha<1$, and put
\[
 f_-(s)=\sup_{\lambda>0}\PP[\x_\lambda<e^{-s}b(\lambda)],
 \qquad
 f_+(s)=\sup_{\lambda>0}\PP[\ttc_\lambda>e^s B(\lambda)].
\]
We show that for $f$ equal to either function and all sufficiently
large $s$,
\begin{equation}\label{eq:rec}
 f(s)\le K f(\alpha s)^2+K e^{-cs^2},
\end{equation}
with constants and starting threshold independent of $\pi_0$.

For the lower tail, \eqref{eq:gates} implies
$\x_\lambda\ge\min_j X_{ij}$ at every gate. Use the first two.
Outside an event of probability $Ce^{-cs^2}$, all lower
frequency multipliers in \eqref{eq:alpha} for their copies are
at least $e^{-(1-\alpha)s}$. Hence \eqref{eq:concavity} gives
\[
 X_{ij}\ge e^{-(1-\alpha)s}\widehat X_{ij}(\lambda).
\]
On the lower-tail event each of the two gates must then have
a fresh cost below $e^{-\alpha s}b(\lambda)$. Sum the probabilities
for prescribed pairs of fresh copies on the two gates to get
\eqref{eq:rec}.

For the upper tail replace $B$ by $a_{\rm ref}$ in the definition of
$f_+$ and in this argument. On the upper-tail event in each lane
some actual strip cost must exceed $e^s a_{\rm ref}(\lambda)/m_*$. Outside an event of probability
$Ce^{-cs^2}$ all upper frequency multipliers for the strips
are at most $e^{(1-\alpha)s}/m_*$, which is at least one for
large $s$. Thus each such strip must have fresh cost at the
original $\lambda$ exceeding $e^{\alpha s} a_{\rm ref}(\lambda)$ by
\eqref{eq:concavity}. For every prescribed pair from different
lanes the enlarged disks are disjoint. The fresh fields in
this pair are independent, so summing over the pairs gives
\eqref{eq:rec}. In both recursions we sum unconditioned
probabilities. Conditioning on the bounds for the harmonic
parts could destroy the independence used here.

\step{Starting the recursions}
For the quantile bounds return to $a_{\rm ref}=B$.
Take $d_0>0$ with $K d_0<1/4$ and use Lemma~\ref{lem:rsw}
with $\beta<d_0/2$. Require in addition that
$\pi_0<\min(d_0/2,p_0)$ for its threshold $p_0$. Then
$f_-(0)\le\pi_0$ and $f_+(s)\le\beta$ for all $s$ large enough,
by applying that lemma at $t=B(\lambda)$. The choice of
$\pi_0$ is now fixed.

For general $a_{\rm ref}$ the assumed convergence to zero supplies the
same starting bound for its upper tail. In each case
choose $s_*$ so large that \eqref{eq:rec} applies, the function under
consideration satisfies $f(s_*)\le d_0/2$ and $K e^{-c s_*^2/2}\le d_0/2$.
Take $0<c'<c/2$ small enough that
$e^{-c'(s_*/\alpha)^2}\ge1/2$. By monotonicity
$f(s)\le d_0 e^{-c's^2}$ on $[s_*,s_*/\alpha]$.
If the bound holds at $\alpha s$ and $s\ge s_*/\alpha$, then
\[
 f(s)\le Kd_0^2 e^{-2c'\alpha^2s^2}+K e^{-cs^2}
       \le (d_0/4+d_0/2)e^{-c's^2}
\]
since $2\alpha^2>1$. Induction on successive geometric intervals
and an increase of the constant for $s<s_*$ finish the proof.
\end{proof}

\Sec{Occupation, detours and the variance bound}\label{sec:var}
Lemma~\ref{lem:tails} measures a cheap crossing in units of the
lower quantile $b(\lambda)$ and an expensive strip in units of
the upper quantile $B(\lambda)$. How far apart can these units
be? We will bound the variance of $\log\x_\lambda$. The Gaussian
variance inequality asks how much the cost changes when we
perturb the field. A perturbation supported in a ball reveals
the expected time a surviving path spends there. Removing the
clock in that ball will give us an upper bound on this mean.

Fix $\lambda>0$ and any maximizing start $x$ in \eqref{eq:X}.
The probability law
\[
 \frac{\dd\tP_x}{\dd\PP_x}
       =\exp(\crs_\lambda-\lambda A_{\sigma_D})
\]
favors paths that exit quickly in the Liouville clock. Define
their normalized occupation measure by
\begin{equation}\label{eq:nu}
 \nu(v)=\frac{\lambda}{\x_\lambda}\tE_x
             \int_0^{\sigma_D}v(B_s)\,\dd A_s .
\end{equation}
For a closed ball $V$ write $Y_V=\int_0^{\sigma_D}\ind_V(B_s)\,\dd A_s$
and let $\crs_\lambda^{(-V)}$ be the optimized cost when the clock
is suppressed in $V$. Then
\begin{equation}\label{eq:influence}
 \nu(V)\le(\crs_\lambda-\crs_\lambda^{(-V)})/\x_\lambda .
\end{equation}
Indeed, keep $x$ fixed and multiply the clock in $V$ by $t\ge0$.
The cost
\[
 c_x(t)=-\log\E_x\exp\{-\lambda(A_{\sigma_D}-Y_V+tY_V)\}
\]
is concave. Since $0\le Y_V\le A_{\sigma_D}$, we may
differentiate under the expectation near one. This gives
\[
 \x_\lambda\nu(V)=\lambda\tE_xY_V=c_x'(1)\le c_x(1)-c_x(0)
                   \le\crs_\lambda-\crs_\lambda^{(-V)} .
\]
The last inequality allows a new starting point after removal.
Applying the same calculation to the entire clock gives
$\nu(1)\le\crs_\lambda/\x_\lambda\le1$.

\begin{lemma}[Removing a ball]\label{lem:hole}
Let $V=\ba(z,r)$ meet $D$, $0<r<1/100$. Use the four strips about
$z$ of scale $r$ in the first layout of Section~\ref{sec:quant}.
For their actual two-way costs $\ttc_i$,
\begin{equation}\label{eq:detour}
 0\le \crs_\lambda-\crs_\lambda^{(-V)}
 \le \sum_{i=1}^4\ttc_i+C+\log(1+|\log r|).
\end{equation}
\end{lemma}
\begin{proof}
Write $u^-$ for the survival function after removal. Extend both
$u$ and $u^-$ as one outside $D$. They are continuous by
Section~\ref{sec:local}, even when $V$ meets $\partial D$.
Put $m=\max_V u^-$. Starting from $w\in D\setminus V$, stop
on hitting $V$ or leaving $D$. The two clocks agree until then,
so
\[
 0\le u^-(w)-u(w)\le m\PP_w[\tau_V<\sigma_D].
\]
For $|w-z|\ge 2r$ this probability is at most $1-\theta$, where
$\theta=\log 2/\log(6/r)$, by the annulus formula in $B(z,6)\supset D$.
Thus $u^-\le u+m$ everywhere, with the better bound
$u^-\le u+(1-\theta)m$ at distance at least $2r$ from $z$.

\step{Finding a transverse path}
There is a path from $V$ to the exterior of $z+[-4r,4r]^2$
on which $u^-\ge(1-\theta/2)m$. Start at a point attaining $m$.
If it lies in $D$, stop Brownian motion when $u^-$ first falls
to $(1-\theta/2)m$ or on exiting $D$, whichever happens first.
The expected discounted terminal value of $u^-$ in the modified
clock is $m$. There must be a positive chance to exit $D$ first,
since otherwise this expectation is at most $(1-\theta/2)m$.
Take one such path and continue outside $D$, where $u^-=1$.
If the starting point is already outside $D$, use just this
exterior path.

Suppose the path first meets the boundary of the square on its
right side. Go back to its last visit to the line of first
coordinate $z_1+2r$ before this contact. The intervening subpath
crosses the right strip transversely, with second coordinate within
$4r$ of $z_2$. At every point of this subpath,
\[
 u\ge u^--(1-\theta)m\ge\theta m/2 .
\]
The other sides give the same conclusion by rotation.

\step{Surrounding the ball}
The extended $u$ is excessive on each strip. Indeed stop at the
earlier of the test time and exit from $D$. If exit comes first,
the subsequent discounted payoff can only decrease since $u=1$
at exit and $u\le1$ everywhere. For a start outside $D$ this
last bound suffices on its own. Starting with the transverse
path, apply Lemma~\ref{lem:transfer} around the four strips.
On the resulting barrier $S$,
\[
 u\ge (\theta m/2)\exp(-\textstyle\sum_i\ttc_i)=:\rho_*m .
\]
In particular $u^-\le(1+\rho_*^{-1})u$ on $S$.
The barrier separates $V$ from the unbounded component of its
complement. For starts in that component the same inequality
holds by stopping on $S$ or on exiting $D$, since the clocks
agree up to this stop.

It remains possible that the maximizer of $u^-$ on $I$ lies
in a bounded component. Then $I$ meets $S$. Indeed all bounded
components lie in $z+[-7r,7r]^2$, which cannot contain the
connected disk $I$. Consequently $\max_I u\ge\rho_*m$ and
$\max_I u^-\le\max_I u+m\le(1+\rho_*^{-1})\max_I u$ in this
case as well. Taking logarithms and using
$\log(1+2/\theta)\le C+\log(1+|\log r|)$ proves \eqref{eq:detour}.
This includes balls meeting either distinguished circle.
\end{proof}

\Sub{A Gaussian variance estimate}
For each fixed $\lambda$ choose a measurable maximizing start
$x$, using the continuity and measurability in
Section~\ref{sec:local}. With boundary value one,
\eqref{eq:response} gives
\[
 \nu(v)=\frac{\lambda\mathcal R_\lambda(uv)(x)}{\x_\lambda u(x)}
\]
for bounded Borel $v$. Thus the tilted occupation measure at this
start is also a measurable function of the field.

We will measure concentration of $\nu$ at scale $2^{-k}$ by
\[
 R_k=\iint\ind_{\{|z-w|\le2^{-k}\}}\,\nu(\dd z)\nu(\dd w).
\]
A pair $z,w$ contributes once for each $k$ with $2^{-k}\ge|z-w|$.
The number of contributions grows logarithmically as the two
points approach each other, just as the field covariance does.
We claim
\begin{equation}\label{eq:poincare}
 \Var(\log\x_\lambda)\le C\gamma^2
           \left(1+\sum_{k\ge0}\E R_k\right),\qquad
 R_k\le\sup_z\nu(\ba(z,2^{-k})) .
\end{equation}
The second bound uses $\nu(1)\le1$. All the estimates on $\nu$
below hold for any maximizing start.

\step{Differentiating along a Gaussian coordinate}
Write $h^0=\sum_j g_j\phi_j$ in real Dirichlet eigenmodes on
$B(0,16)$. Here the $g_j$ are independent standard normals and
$\phi_j=(2\pi/\omega_j)^{1/2}e_j$, where the $e_j$ are orthonormal
in area and $-\Delta e_j=\omega_j e_j$. Put $F=\log\x_\lambda$.
By Jensen at the origin,
$\x_\lambda\le1+\lambda\E_0 A_{\sigma_D}$, whose field expectation
is finite by the Green formula and the local mass estimate.
Thus $F\in L^2$ since $(\log t)^2\le C t$ for $t\ge1$.

Fix $j$ and hold all other coordinates fixed. For almost every
such choice there is a full Gaussian measure set of values of
$g_j$ on which the common chaos construction works, by Fubini.
Starting at any one such value, define the clock at displacement
$t$ by the multiplier $e^{\gamma t\phi_j}$. This represents the
original functional almost everywhere on the line, since
Section~\ref{sec:local} gives the same speed measure and hence
the same survival function there. By \eqref{eq:concavity} it
gives a Lipschitz version of $F$ with constant
$\gamma\|\phi_j\|_\infty$.

At a point of differentiability take any maximizing $x$ there.
The log of one plus the cost at this \emph{fixed} start touches
$F$ from above, so the derivatives coincide. Differentiating
the Brownian expectation gives
\[
 \partial_j F=\frac{\gamma\lambda}{\x_\lambda}
      \tE_x\!\int_0^{\sigma_D}\phi_j(B_s)\,\dd A_s
      =\gamma\nu(\phi_j).
\]
Indeed, for small displacements the derivative of the exponential
inside the expectation is bounded by a constant times
$A_{\sigma_D}e^{-c A_{\sigma_D}}$ for some $c>0$. Thus this
calculation needs no differentiability of the selected start.
Intersect the full-probability events over $j$.

\step{Summing the derivatives}
Let $F_N=\E[F\mid g_1,\ldots,g_N]$ and write $\Var_j$ for
variance in coordinate $j$ alone. Tensorization, Jensen in the
averaged coordinates and the one-dimensional Gaussian
Poincar\'e inequality give
\[
 \Var F_N\le\sum_{j\le N}\E\Var_j F_N
      \le\sum_{j\le N}\E\Var_j F
      \le\gamma^2\E\sum_{j\le N}\nu(\phi_j)^2.
\]
Since $F_N\to F$ in $L^2$, the full series bounds the variance.

To evaluate it let $k_t$ be the ordinary Dirichlet heat kernel
on $B(0,16)$ for the generator $\Delta$ in this calculation.
For $\epsilon>0$ we have
\[
 \sum_j e^{-\epsilon\omega_j}\nu(\phi_j)^2
 =2\pi\iint\left(\int_\epsilon^\infty k_t(z,w)\,\dd t\right)
                 \nu(\dd z)\nu(\dd w).
\]
The damped expansion is absolutely convergent uniformly on
$\overline D^2$, by Cauchy--Schwarz on the diagonal heat
kernel sums. The inner integral is at most
$C(1+\log^+(1/|z-w|))$, by the free heat kernel up to time
one and exponential decay thereafter. Bound the logarithm by
$C\sum_{k\ge0}\ind_{\{|z-w|\le2^{-k}\}}$. Monotone convergence
of the squared coefficients as $\epsilon\downarrow0$ proves
\eqref{eq:poincare}.

\Sub{The fine scales}
For a ball $V=\ba(z,2^{-k})$ let $L_V=\sup_{w\in D}\E_wY_V$.
We first estimate $Y_V$ under ordinary Brownian motion. For
$n\ge1$, ordering the clock times and applying the Markov
property at the first one gives
\[
 \E_x Y_V^n=n\,\E_x\int_0^{\sigma_D}
    \ind_V(B_s)\,\E_{B_s}[Y_V^{n-1}]\,\dd A_s\le n! L_V^n .
\]
Here the inner expectation is for a fresh path. To justify
conditioning under $\dd A_s$, change variables to the clock
level and stop at its inverse. Continuity of the clock excludes
any contribution from ties. The inequality follows by induction.

For $L_V>0$ the series gives $\E_x e^{Y_V/(2L_V)}\le2$.
The price of changing to the tilted law is its relative entropy,
\[
 \operatorname{Ent}(\tP_x\mid\PP_x)
     =\crs_\lambda-\lambda\tE_x A_{\sigma_D}\le\crs_\lambda .
\]
Indeed Jensen applied under $\tP_x$ to the exponential divided
by the likelihood ratio gives
\[
 \frac{\tE_xY_V}{2L_V}\le
 \operatorname{Ent}(\tP_x\mid\PP_x)+\log 2\le\x_\lambda .
\]
The normalization in \eqref{eq:nu} cancels this last factor,
leaving $\nu(V)\le2\lambda L_V$. If $L_V=0$ then $Y_V=0$
almost surely under both laws.

Put $M_j=\sup_z\mu(D\cap\ba(z,2^{-j}))$. The Green formula gives
\[
 \sup_V L_V\le C\Big((1+k)M_k+\sum_{j>k}M_j\Big),\qquad
 \E R_k\le C\lambda(1+k)2^{-\chi k}.
\]
For the first estimate split the logarithmic kernel about the
start into dyadic scales. Up to index $k$ each integral uses at
most the mass of $V\cap D$, and at each finer index $j$ it uses
at most $M_j$. For the second estimate use
$\E M_j\le C2^{-\chi j}$ from \eqref{eq:mom}, bounding
closed balls by open balls of twice the radius.
Fix $\kappa>1/\chi$. When $k>\kappa\log_2\lambda$ we obtain
$\E R_k\le C(1+k)2^{-(\chi-1/\kappa)k}$, exponentially
small in $k$. For bounded $\lambda$ the mass estimate alone
bounds the whole sum in \eqref{eq:poincare}.

\Sub{The remaining scales}
For larger balls the entropy estimate still contains the large
factor $\lambda$. Instead we bound the cost of going around
a ball and divide by the cost of the whole crossing. The
numerator uses an upper quantile and the denominator a lower
one. Keep track of the loss by putting
\[
 \Lambda_\lambda=\sup_{0<t\le\lambda}B(t)/b(t).
\]
This is finite for each $\lambda$, since $B$ is nondecreasing
and $b\ge1$. We first work with this finite number and obtain
a bound independent of $\lambda$ only at the end.

\step{The strips at one scale}
Take $\lambda\ge2$ and $k\le\kappa\log_2\lambda$ sufficiently
large. Use a square mesh of spacing $2^{-k}$ so each ball of
radius $2^{-k}$ meeting $D$ lies in one of $O(2^{2k})$
deterministic balls of radius $r=2^{1-k}$ meeting $D$.
Around each larger ball place the four strips of
Lemma~\ref{lem:hole}. We will test their fresh fields at the
same deterministic frequency $\lambda_k=\lambda2^{-\alpha_0 k}$,
where $0<\alpha_0<\chi$.

Choose $\epsilon_0>0$ with
$\gamma(2+2\epsilon_0)<a-\alpha_0$, possible since $a-2\gamma=\chi$.
For a strip centered at $z$ the harmonic center value $L(z)$
has variance $k\log2+O(1)$. Its probability of exceeding
$(2+\epsilon_0)k\log2$ is at most
$C2^{-(2+\epsilon_0)^2k/2}$. The chance that
$\sup|L-L(z)|>\epsilon_0 k\log2$ on the strip is at most
$Ce^{-ck^2}$. Thus except with probability $Ce^{-ck}$, all
the upper parameters in \eqref{eq:alpha} satisfy
\[
 \lambda r^a e^{\gamma\sup L}
     \le 2^a\lambda\,2^{-(a-\gamma(2+2\epsilon_0))k}
     \le\lambda_k .
\]

For any fixed small $\epsilon>0$, Lemma~\ref{lem:tails} gives
an upper bound $2^{\epsilon k}B(\lambda_k)$ for each fresh
strip cost at $\lambda_k$, with failure probability $Ce^{-ck^2}$.
Take the union bound before using the harmonic estimates.
No conditioning on the center values is needed. By
$B(\lambda_k)\le\Lambda_\lambda b(\lambda_k)$,
\eqref{eq:power} and the lower tail of $\x_\lambda$, except
with probability $Ce^{-ck}$ we have
\begin{align*}
 \max_{\text{strips}}\ttc_i
 &\le C 2^{\epsilon k}\Lambda_\lambda
        \big(1+2^{-\delta\alpha_0 k}b(\lambda)\big),\\
 \x_\lambda&\ge 2^{-\epsilon k} b(\lambda).
\end{align*}
Apply \eqref{eq:influence} and \eqref{eq:detour} to the
enlarged covering balls. On this event, by inclusion, each
original ball $V$ satisfies
\[
 \nu(V)\le C\Lambda_\lambda\,2^{2\epsilon k}
       \big(b(\lambda)^{-1}+2^{-\delta\alpha_0 k}\big).
\]
Here $\log(1+|\log r|)\le C_\epsilon 2^{\epsilon k}$ and
$\Lambda_\lambda\ge1$. Since $k\le\kappa\log_2\lambda$,
Lemma~\ref{lem:tails} gives
$b(\lambda)^{-1}\le C 2^{-\delta k/\kappa}$. Choose $\epsilon$
so that $\delta'=\min(\delta\alpha_0,\delta/\kappa)-2\epsilon>0$.
Using $R_k\le1$ also on the exceptional event gives
\begin{equation}\label{eq:middle}
 \E R_k\le Ce^{-ck}+\min\{1,C\Lambda_\lambda 2^{-\delta' k}\}.
\end{equation}
The boundedly many omitted scales cost at most one each.

\step{Closing the quantile estimate}
The loss from $\Lambda_\lambda$ now enters only through the
number of scales on which we use $R_k\le1$. Use this bound up
to $k=\lceil(\log_2\Lambda_\lambda)/\delta'\rceil$ and sum
the geometric tail in \eqref{eq:middle} for the remaining
indices up to $\kappa\log_2\lambda$. Together with the fine
scales and \eqref{eq:poincare} this gives, for every $\lambda>0$,
\begin{equation}\label{eq:closure}
 \Var(\log\x_\lambda)\le C(1+\log\Lambda_\lambda).
\end{equation}
For either log quantile at frequency $t$, each closed half-line
from that quantile has probability at least $\pi_0$. Thus
Chebyshev's inequality bounds its distance from $\E\log\x_t$
by $\pi_0^{-1/2}\sqrt{\Var(\log\x_t)}$, even if there is an atom.
Using \eqref{eq:closure} at each $0<t\le\lambda$ gives
\[
 \log^2\!\big(B(t)/b(t)\big)\le
 4\pi_0^{-1}\Var(\log\x_t)\le C_{\pi_0}(1+\log\Lambda_\lambda).
\]
The supremum of the left side is $(\log\Lambda_\lambda)^2$.
This bounds $\Lambda_\lambda$ uniformly. Returning to
\eqref{eq:middle} and the fine-scale bound gives
$\E R_k\le Ce^{-ck}$ uniformly in $\lambda$. In particular
\begin{equation}\label{eq:full}
 \sup_{\lambda>0}\Lambda_\lambda<\infty,\qquad
 \sup_{\lambda>0}\sum_{k\ge0}\E R_k<\infty .
\end{equation}
We will need the decay in $k$ again in Section~\ref{sec:compact}.
A uniform bound on the sum alone would allow its contribution
to move to finer and finer scales as $\lambda$ grows.

Lemma~\ref{lem:tails} now gives the upper tail of
$\ttc_\lambda/b(\lambda)$ and the lower tail of
$\x_\lambda/b(\lambda)$. To obtain the upper tail of $\x_\lambda$,
use a horizontal strip centered at $(1.2,0)$ of scale $0.22$.
Its left end lies in $I$ and the right end outside $D$.
Every successful left-to-right path must first exit $D$, so
$\x_\lambda$ is at most the actual two-way strip cost. By
\eqref{eq:alpha} and \eqref{eq:concavity} this is at most the
fresh strip cost at $\lambda$ times a factor with Gaussian
upper tail for its logarithm. Splitting the log threshold
between the two factors proves \eqref{eq:tails}.

\Sub{A square-root comparison for the normalization}
The next comparison will be useful for a statement about a single
heat time. Put $\overline b(\lambda)=\E\x_\lambda=n(\lambda)$.
It is nondecreasing and concave on $[0,\infty)$, starts from one
and is comparable to $b$ by \eqref{eq:tails}. We claim
\begin{equation}\label{eq:root}
 \overline b(s\lambda)\le C\sqrt{s}\,\overline b(\lambda)
 \qquad (s\ge1,\ \lambda>0).
\end{equation}

For a large integer $m$ join the origin to $(3,0)$ by a
horizontal chain of $m+1$ strips of scale $r=1/(2m)$ with
centers spaced $6r$ apart, and a transverse strip at each
midpoint. The first horizontal strip fits inside $I$ and the
last lies outside $D$. Transfer the exterior value one of $u$
back along the chain as in Section~\ref{sec:quant}. This
bounds $\crs_\lambda$ by the sum of $2m+1$ strip costs.

For each strip the harmonic part $L$ in its Dirichlet
decomposition is independent of the fresh field. By
\eqref{eq:alpha}, the upper tail and \eqref{eq:full}, its
conditional expected cost given $L$ is at most
$C\overline b(\lambda r^a e^{\gamma\sup L})$. The frequency
multiplier satisfies
\[
 \E\big[r^a e^{\gamma\sup L}\big]\le C r^2.
\]
Indeed at the strip center $z$ one has
$\Var L(z)=\log(1/r)+O(1)$. Tilting by $e^{\gamma L(z)}$
after normalization shifts the increments $L(w)-L(z)$ by
$\gamma\operatorname{Cov}(L(w)-L(z),L(z))$. This shift is
uniformly bounded, since the $\log(1/r)$ term in the difference
of the two Green kernels cancels on subtracting the center
value. The centered increments have a uniform Gaussian tail
for their supremum. Hence the expectation is at most
$C r^{a-\gamma^2/2}=C r^2$.

Apply Jensen to $\overline b$ for each strip, then sum.
By \eqref{eq:concavity},
\[
 \overline b(\lambda)\le 1+C m\overline b(C\lambda/m^2)
                    \le C' m\overline b(\lambda/m^2).
\]
Apply this at $s\lambda$ with $m=\lceil\sqrt s\rceil$. Since
$s/m^2\le1$, monotonicity proves \eqref{eq:root} for large $s$.
For bounded $s$ use \eqref{eq:concavity} directly.

\Sec{From annuli to pointwise resolvents}\label{sec:point}
To concatenate journeys from one point to another we replace the
destination by a small disk. We choose its radius so that, on the
scale of this disk, the expected loss from discounting tends to
zero. This gives a uniform comparison of nearby starting points.
The logarithmic singularity of the Green kernel then costs only
$O(\log\log\lambda)$ in the passage from disks back to points.

Let $U$ be a bounded disk or annulus, or the open unit square
for the exponent calculation. On disks and annuli we use the
pinned field or a buffered planar or flat torus chart. Any
continuous addition here is bounded on $\overline U$. In the
square we may take either the variance-normalized or the
circle-normalized zero-boundary chaos.
In each case the mass bound of Section~\ref{sec:local} holds
for $\mu(B(z,r)\cap U)$ up to the boundary. The comparisons
of fields on the grid use only interior compact sets.

Fix $K\Subset U$. Work on a slightly
larger compact neighborhood of $K$ inside $U$, with a finite set
of connecting paths if needed. Constants may depend on
this choice. Fix $0<\eta<\chi$, $\kappa>1/\eta$, and put
$r_\lambda=\lambda^{-\kappa}$. Denote the hitting cost by
\[
 A_\lambda^U(x,y)=-\log\E_x
 [e^{-\lambda A_{\tau_{\ba(y,r_\lambda)}}}
       \ind_{\{\tau_{\ba(y,r_\lambda)}<\sigma_U\}}].
\]
Only sufficiently large $\lambda$ are used here. We first
identify the pointwise resolvent and bound the density on
separated sets. These two steps are independent of the annular
estimates. We then compare the disk with its center and bound
the effect of moving the start by one target radius.
\begin{lemma}[Small targets]\label{lem:small}
Almost surely, for all sufficiently large $\lambda$, uniformly on $K^2$,
\begin{equation}\label{eq:res}
 |H_\lambda^U-A_\lambda^U|\le C(1+\log\log\lambda),\qquad
 A_\lambda^U(x,y)\le A_\lambda^U(x,z)+A_\lambda^U(z,y)+C
 \quad (z\in K).
\end{equation}
\end{lemma}
\begin{proof}
\step{One Green kernel for two occupation measures}
We first specify the kernel versions, since we will use them
at points selected from the field. For $m$ equal to area or to
$\mu$, let $C_s=s$ or $C_s=A_s$, respectively, and put
\[
 R_\lambda^m f(x)=\E_x\int_0^{\sigma_U}
             e^{-\lambda A_s} f(B_s)\,\dd C_s .
\]
For $m=\mu$ this is the LBM resolvent by the inverse time
change. For either choice $R_0^m$ has kernel $G_U$ against $m$.
Write $G$ for the operator $R_0^\mu$. For bounded nonnegative
$f$ we have
\[
 (I+\lambda G)R_\lambda^m f=R_0^m f.
\]
Indeed insert
$1-e^{-\lambda A_s}=\lambda\int_0^s e^{-\lambda(A_s-A_v)}\,\dd A_v$,
interchange the two integrals and use the strong Markov property
at inverse clock times, followed by the occupation formula.
Consequently both discounted operators have the same kernel
$g_\lambda$ against their respective measures, with
\begin{equation}\label{eq:green}
 0\le g_\lambda\le G_U,\qquad
 G_U(x,y)-g_\lambda(x,y)=
 \lambda\int G_U(x,z)g_\lambda(z,y)\,\mu(\dd z).
\end{equation}
To see the assertion pointwise, the power mass bound gives a
uniform $L^2(\mu)$ bound on $G_U(x,\cdot)$ and continuity in $x$
in this norm by cutting out a small neighborhood of the pole.
The operator $G$ is bounded, self-adjoint and nonnegative, the
last property following by integrating the killed Brownian heat
kernel and factoring it at half time. Solve the operator equation
in $L^2(\mu)$ and substitute the solution back at each $x$.
Fubini shows that the correction to $G_U(x,y)$ is
\[
 \lambda\langle G_U(x,\cdot),(I+\lambda G)^{-1}
                   G_U(y,\cdot)\rangle_{L^2(\mu)} .
\]
This is continuous and symmetric, including at $x=y$. Hence the
corrected kernel is continuous off the diagonal, where positivity
in the weak sense and domination by $G_U$ pass from test functions
to points. Close to the pole it diverges, so $H_\lambda$ extends
continuously by zero. Increasing the clock decreases $g_\lambda$
and increases $H_\lambda$ pointwise.
For this comparison use occupation in ordinary Brownian time,
first against nonnegative continuous tests, then use continuity
off the diagonal. Enlarging the domain has the opposite effect.
Stopping the occupation integral on leaving a set separated from
the pole gives the discounted mean value property there, first
for tests supported near the pole and then by continuity. For a
pole inside the set, discarding the initial occupation gives the
corresponding lower bound. In the latter assertion we use stopping
surfaces separated from the pole and evaluate away from the pole.

\step{Agreement with the heat kernel}
Let $\mathcal H$ be the nonnegative generator of the symmetric
killed time change on $L^2(\mu)$, so $P_t=e^{-t\mathcal H}$.
One can see symmetry directly. For each $\lambda>0$ the
resolvent is symmetric by \eqref{eq:green}. Testing against
pairs of continuous compactly supported functions and using
Laplace uniqueness and right continuity gives symmetry of
the transition operators. The sub-Markov property then gives
$L^2$ contraction, and path continuity gives strong continuity
first on those tests and then by density. The preceding
calculation gives
$(\mathcal H+\lambda I)^{-1}=G(I+\lambda G)^{-1}$, first
on bounded tests and then on $L^2$. Its norm is bounded by
$\|G\|$ down to $\lambda=0$. Thus there is a spectral gap,
and $\mathcal H^{-1}=G$ by taking the norm limit.
Writing $P_t=G\mathcal H P_t$ and using
$\|\mathcal H P_t\|_{2\to2}\le1/(et)$ gives
$\|P_t\|_{2\to\infty}\le C_h/t$, with $L^2$ rows continuous in
the starting point. Factoring at $t/2$ gives a continuous kernel
bounded by $C_h t^{-2}$, with exponential decay at large times.
A middle factor of positive duration gives continuity in time
by the spectral theorem. \step{Identifying the transition laws at every start}
These kernels represent the diffusion
for every start. Indeed they are sub-Markov everywhere by full
support. For continuous compactly supported tests, integration
in $t$ against $e^{-\lambda t}$ gives
a continuous function by bounded convergence. It agrees with the
strict resolvent $\mu$-almost everywhere, hence everywhere by
continuity. Uniqueness of Laplace transforms and right continuity
in $t>0$ identify the transition laws at each start.

For pointwise equality of the kernels themselves, fix $u>0$.
The semigroup identity gives, for $x\ne y$,
\[
 \int_u^\infty e^{-\lambda t}p_t^U(x,y)\,\dd t
 = e^{-\lambda u} P_u[g_\lambda(\cdot,y)](x)
 \le g_\lambda(x,y).
\]
The equality and inequality hold first almost everywhere and then
off the diagonal by continuity, using the continuous $L^2$ rows
and full support. For a lower bound on the limit as $u\downarrow0$,
replace $g_\lambda(\cdot,y)$ on the right of the equality by its
minimum with a positive constant. The minimum extends continuously
at the pole. Right continuity of the killed process from $x$ gives
the corresponding truncated value at $x$. Letting the constant
increase proves the identity in \eqref{eq:input}. This argument
requires no estimate for the probability of crossing an annulus.

\step{Travel through a fixed distance}
We will also need a bounded density on separated sets. We give
an argument independent of the crossing estimates
\eqref{eq:tails}--\eqref{eq:power}, since it will be used in
both directions of Theorem~\ref{thm:pure}. For LBM on the flat
torus, let $T_{x,r}$ be the first exit time from the flat ball
of radius $r$ centered at the start $x$. By
\cite[Sections 2.2--2.3 and Lemma 4.4]{MRVZ}, for a deterministic
$b_{\rm ex}>1$, almost surely for all sufficiently small $r$,
\[
 \sup_x\PP_x[T_{x,r}\le r^{b_{\rm ex}}]\le 1/3 .
\]
The cited estimate has limiting upper bound $1/4$ for the
zero-mean torus field. Its Wick normalization and our circle
normalization differ by a deterministic constant by translation
invariance. Increasing the exit exponent absorbs this constant.

On a buffered patch match the Dirichlet parts of the field
and a torus field, as in Section~\ref{sec:local}. In torus
coordinates the clock on the smaller closed patch dominates
$m_0>0$ times that torus clock. The lower bound $m_0$ may depend
on the sample and includes any fixed coordinate factor.
It remains positive after any continuous addition on the patch.
To travel a fixed small flat distance $\delta$ inside the patch
by time $t$, the torus process must travel this distance by time
$t/m_0$. Put $r=(t/m_0)^{1/b_{\rm ex}}$. This requires at least
$\lfloor\delta/r\rfloor$ successive exits from balls of radius
$r$, recentered at each exit point, each in time at most
$r^{b_{\rm ex}}$. The strong Markov property bounds the probability
by $3^{-\lfloor\delta/r\rfloor}$. A finite cover of the starting
compact by smaller patches with a common positive margin gives,
for each fixed $\delta>0$ and all sufficiently small $t$,
\begin{equation}\label{eq:shortexit}
 \sup_{x\in K}\PP_x[T_{x,\delta}\le t]
     \le \exp(-c_{h,\delta}t^{-1/b_{\rm ex}}).
\end{equation}
Here $T_{x,\delta}$ is the first LBM displacement of size $\delta$
before killing, set to infinity if there is none. It suffices to
bound the probability for a smaller $\delta$ within the patch
margin. Coordinate changes affect only the constant.
If $|x-y|\ge2\delta$ and $x,y\in K$, every intermediate point
in the heat kernel convolution at $t/2$ is at least $\delta$
from one endpoint. By symmetry and the density bound on the
other factor,
\[
 p_t^U(x,y)\le 2 C_h (t/2)^{-2}
              \sup_{w\in K}\PP_w[T_{w,\delta}\le t/2].
\]
This gives boundedness for $0<t\le1$ and uniform integrability
at zero on separated pairs.

\step{The kernel on the target circle}
Write $r=r_\lambda$. For $|w-y|=r$ we have
$c\le g_\lambda(w,y)\le C\log(1/r)$. For the lower bound use
\eqref{eq:green} on $B(y,2r)$. Its ordinary Green function from
$w$ to $y$ is a positive constant. The correction is at most
$C\lambda M r^\eta$ by integrating the product of two scaled log
singularities whose poles are separated by $r$. This tends to zero.
Inside the sphere use the lower bound from stopping on exit
and $\E_x e^{-\lambda A_{\sigma_{B(y,r)}}}\ge1-C\lambda M r^\eta$.
In particular the kernel is positive there. From elsewhere in
the connected domain a path has positive probability of reaching
the sphere with finite clock, giving strict positivity everywhere
off the diagonal.
Outside, stop at entrance to the sphere. With $u_y(w)$ denoting
$\exp(-A_\lambda^U(w,y))$, we obtain
\[
 c u_y(w)\le g_\lambda(w,y)\le C\log(1/r)\,u_y(w)
             \qquad (|w-y|\ge r).
\]
Since $A_\lambda^U\ge0$, taking the positive part of the log
cost preserves this error. Inside the target $A_\lambda^U=0$
and the kernel lower bound suffices.

\step{Changing the starting point by one target radius}
For $z,y\in K$ the values of $u_y$ on $\ba(z,r)$ are comparable by a constant independent
of $\lambda$. For $|z-y|\le 5r$, use a fixed positive Brownian
probability of hitting the target before leaving a ball of radius
$10r$ about $y$, losing at most $C\lambda M r^\eta$ in discount.
Otherwise let $O=B(z,2r)$ and $H$ be the harmonic extension of
$u_y|_{\partial O}$. By \eqref{eq:green} or the stopped clock formula,
\[
 0\le H(w)-u_y(w)\le\lambda\int_O G_O(w,v)H(v)\,\mu(\dd v).
\]
For $w\in\ba(z,r)$, the Poisson formula gives
$H(v)/H(w)\le Cr/\dist(v,\partial O)$. When $|v-z|\ge3r/2$,
the disk Green function satisfies
$G_O(w,v)\le C\dist(v,\partial O)/r$ by its explicit formula,
so this factor cancels. In the remainder integrate
$C(1+\log^+(r/|w-v|))$ by the mass bound.
The right side is at most $C\lambda M r^\eta H(w)$.
Thus $H/2\le u_y\le H$ on $\ba(z,r)$ eventually. Ordinary
Harnack, together with the near-target case, gives
$\inf_{\ba(z,r)}u_y\ge c u_y(z)$.
Stop at the first visit to $\ba(z,r)$ and count only successes
after this visit. This gives
$u_y(x)\ge c\exp(-A_\lambda^U(x,z))u_y(z)$ even if the path
has already touched the final target, proving \eqref{eq:res}.
\end{proof}

We next keep separate two kinds of random constants. The harmonic
part of the field on every grid disk can be bounded once for all
frequencies. The fresh Dirichlet costs only need a moment bound
at each deterministic frequency. In particular, their product
is tight as the frequency varies. Keeping the two factors separate
will also be useful when averaging over frequencies.
\begin{prop}[Bounds with a common field factor]\label{prop:bounds}
For every such chart and compact set there are deterministic
$\zeta>0$, $b_0>0$, $\theta>0$, an almost surely finite field factor $W\ge1$ common to all frequencies, and random variables
$Y_\lambda\ge1$ with $\sup_{\lambda\ge2}\E Y_\lambda^m<\infty$
for each finite $m>0$, such that eventually almost surely
\begin{equation}\label{eq:holder}
 (W Y_\lambda)^{-1}|x-y|^{b_0}-\lambda^{-\theta}
 \le H^U_\lambda(x,y)/b(\lambda)
 \le W Y_\lambda(|x-y|^\zeta+\lambda^{-\theta})
\end{equation}
uniformly on $K^2$. If $V\Subset U$ is an open subchart
containing $K$, the cost of exiting $V$ from any $x\in K$,
with no condition on the exit location, is at least
$b(\lambda)/(W Y_\lambda)$ eventually. The random factors may be
enlarged to handle any fixed finite family of these assertions.
\end{prop}

\begin{proof}
\step{Uniform control of the grid}
Consider all dyadic scales $s=2^{-j}$ smaller than a fixed chart margin.
At each scale use $O(2^{2j})$ copies of each template on the grid
$s\Z^2$ and both axial orientations. Include any fixed-scale
templates needed to connect a finite net. For some constants
$0<\alpha_1<\chi$ and $\alpha_2>a+2\gamma$, all effective parameters
are bounded simultaneously between
\[
 W_0^{-1}\lambda 2^{-\alpha_2 j}
 \quad\hbox{and}\quad W_0\lambda 2^{-\alpha_1 j}
\]
with $W_0<\infty$ almost surely. This follows by the Gaussian union
bound used for \eqref{eq:middle}, in both directions, and
Borel--Cantelli. It is a bound on the harmonic pieces for the given
environment, so $W_0$ has no $\lambda$ dependence.

Take $W_0\ge1$ and use \eqref{eq:concavity} to move it outside
the cost. For a copy $i$ at level $j$, write
$\widehat T_{ij},\widehat X_{ij}$ for its two-way strip and
annular costs, including one, in the actual rescaled Dirichlet
projection. Put $t_{lj}=\lambda 2^{-\alpha_l j}$ for $l=1,2$ and
\[
 Y_\lambda=1\vee\sup_{i,j}2^{-\epsilon j}
 \max\left\{\frac{\widehat T_{ij}(t_{1j})}{b(t_{1j})},
            \frac{b(t_{2j})}{\widehat X_{ij}(t_{2j})}\right\}.
\]
The supremum is countable and uses deterministic test frequencies.
By Lemma~\ref{lem:tails} and \eqref{eq:full}, for fixed
$\epsilon>0$ and large $v$,
\[
 \PP[\log Y_\lambda>v]\le C\sum_j
      2^{2j}\exp(-c(v+\epsilon j\log 2)^2)
      \le C_\epsilon e^{-c'v^2}.
\]
This proves the asserted moment bound without independence across
the grid. Both factors can be chosen measurably, with $Y_\lambda$
jointly measurable in the field and $\lambda$ by \eqref{eq:response}.
Moreover $Y_\lambda\le2Y_{2^n}$ for $2^n\le\lambda\le2^{n+1}$
by monotonicity and \eqref{eq:concavity}. Thus all the factors
are finite on one event.

Take $j\le\kappa\log_2\lambda+C_1$, with $C_1$ a fixed integer
large enough to include the finest grid below. For a sufficiently small fixed
$\epsilon$, \eqref{eq:power} and $b(\lambda)\ge c\lambda^\delta$
give, for each actual template at this scale,
\begin{equation}\label{eq:grid}
 \ttc^{\rm loc}_\lambda/b(\lambda)\le W Y_\lambda 2^{-\zeta j},
 \qquad
 \x^{\rm loc}_\lambda/b(\lambda)\ge
      (W Y_\lambda)^{-1}2^{-b_0j}.
\end{equation}
Indeed the two quantile ratios satisfy
\[
 \frac{b(t_{1j})}{b(\lambda)}
 \le C\big(2^{-\delta j/\kappa}+2^{-\alpha_1\delta j}\big),
 \qquad
 \frac{b(t_{2j})}{b(\lambda)}\ge 2^{-\alpha_2 j}.
\]
Use $1/b(\lambda)\le C 2^{-\delta j/\kappa}$ for the first
and \eqref{eq:concavity} for the second. Thus we may take
$0<\zeta<\min(\alpha_1\delta,\delta/\kappa)-\epsilon$,
$b_0>\alpha_2+\epsilon$ and $W=C W_0$. Include any finitely
many macroscopic copies at level zero in both factors, absorbing
their fixed scale changes into $W_0$.

\step{Connecting the two points}
For $|x-y|\le r_\lambda$ the hitting cost is zero. For nearby
points farther apart use \eqref{eq:striproute} with $r=r_\lambda$
and the grids of Figure~\ref{fig:chain}. The last discount is
at least $1-C\lambda M s_f^\eta\ge1/2$ eventually. With $j_0$
the coarsest level used, \eqref{eq:grid} gives
\[
 A_\lambda^U(x,y)/b(\lambda)\le
 \frac{\log 2}{b(\lambda)}
 +C W Y_\lambda\sum_{j\ge j_0}2^{-\zeta j},
 \qquad 2^{-j_0}\asymp |x-y|.
\]
For large separations join the two chains by a fixed finite
mesh of paths connecting a cover of $K$ in $U$ with positive
clearance. This adds only finitely many top-scale costs, giving
the upper bound after enlarging $W$.

\step{A compulsory annular crossing}
If $|x-y|>10r_\lambda$, choose the largest dyadic $s\le |x-y|/10$
below the fixed margin. The nearest grid center to $x$ is within
$s/\sqrt2$ of $x$, so $x$ belongs to its inner disk and the
target is outside its doubled disk. By \eqref{eq:grid},
\[
 A_\lambda^U(x,y)/b(\lambda)
    \ge (WY_\lambda)^{-1}s^{b_0}-1/b(\lambda).
\]
The capped $s$ is bounded below by a fixed multiple of $|x-y|$.
For smaller separations use nonnegativity. Take
$0<\theta<\min(\delta,\kappa b_0,\kappa\zeta)$ and enlarge $W$.
Then $b(\lambda)\ge c\lambda^\delta$ absorbs the subtraction
and the $O(1+\log\log\lambda)$ error of \eqref{eq:res}.
This proves \eqref{eq:holder}.

For the exit bound cover $K$ by finitely many fixed inner
disks whose doubled disks lie in $V$. Here we need a
\emph{multiplicative} estimate, so we must absorb the one
in the cost of each annulus. Its crossing in LBM time
requires a displacement of at least its inner radius $\delta_0$.
By \eqref{eq:shortexit} its expected discount is at most
\[
 \exp(-c_h t^{-1/b_{\rm ex}})+\exp(-\lambda t)
\]
uniformly over starts in its inner disk. Take
$t=\lambda^{-b_{\rm ex}/(1+b_{\rm ex})}$. Thus the crossing
cost without the one is at least $c'_h\lambda^{1/(1+b_{\rm ex})}$
eventually. It is then at least half the cost including one,
so the fixed-scale lower bound of \eqref{eq:grid} gives the
claimed exit estimate after enlarging $W$.
\end{proof}

The grid estimates give both tightness and a deterministic
exponent for the normalization. To identify the latter it suffices
to know an exponent for one fixed pair in one domain.
\begin{cor}\label{cor:point}
The tightness assertion in Theorem~\ref{thm:ann} holds and
$b(\lambda)=\lambda^{q+o(1)}$.
\end{cor}
\begin{proof}
Write $D_\lambda=H_\lambda^U/b(\lambda)$. Symmetry and
\eqref{eq:res} give, uniformly on $K^4$,
\[
 |D_\lambda(x,y)-D_\lambda(x',y')|
 \le D_\lambda(x,x')+D_\lambda(y,y')
      +O((1+\log\log\lambda)/b(\lambda)).
\]
Thus \eqref{eq:holder} gives boundedness and equicontinuity in
probability as $\lambda\to\infty$. In any locally uniform limit
in law the triangle inequality holds by \eqref{eq:res}.
Adjoin the tight factors $W Y_\lambda$ for a countable compact
exhaustion along a further subsequence. The lower bounds pass
to the joint limit and give strict positivity off the diagonal.

To exclude sequences escaping to the boundary, choose open sets
$K\Subset V\Subset V'\Subset U$. For $x\in K$ and $y\notin V'$
stop on $\partial V$, where the ordinary Green kernel to $y$ is
uniformly bounded. Hence
\[
 g_\lambda^U(x,y)\le C\exp(-b(\lambda)/(W Y_\lambda))
\]
by the exit estimate. After normalization this gives positive
limiting separation of $K$ from $U\setminus V'$. One can pass
the inequality on each compact subset of the latter with the
\emph{same} factor, and then exhaust it. This proves compatibility
with the Euclidean topology throughout $U$.

To identify the exponent take two fixed distinct points $x,y$
in the open unit square $U$ with the zero-boundary field.
We specify the conventions for applying \cite[Theorem 1.1]{DZZ}.
Use the variance-subtracted clock of \cite[Eq.~(32)]{DZZ}
and denote its speed measure by $\mu^{\rm v}$. The circle
area $\mu^\circ$ of \cite[Eq.~(27)]{DZZ} satisfies
\[
 \mu^\circ(\dd z)=w(z)\mu^{\rm v}(\dd z),\qquad
 w(z)=\operatorname{crad}_U(z)^{\gamma^2/2}.
\]
Indeed for an interior circle of radius $\epsilon$ the variance
is $\log(1/\epsilon)+\log\operatorname{crad}_U(z)$, where
$\operatorname{crad}_U$ denotes conformal radius. For the
\emph{same transition law}, a density expressed against circle
area is multiplied by $w(y)$ to obtain its density against
$\mu^{\rm v}$. This deterministic positive factor at $y$ does
not affect the exponent. We use the symmetric density against
the clock's speed measure. The estimates through
\eqref{eq:holder} work directly with either clock. Both mass
bounds hold up to the boundary, and comparisons of the clocks
use $w$ and $1/w$ only on interior compact sets.

Write $\chi_{\rm DZZ}$ for the graph-distance exponent in
\cite[Theorem 1.1]{DZZ}. The heat-cost exponent there is
$\chi_{\rm DZZ}/(2-\chi_{\rm DZZ})$, and
$\chi_{\rm DZZ}=2/d$. Indeed the mass threshold $\delta^2$
of \cite{DZZ} corresponds to $\varepsilon=\delta^2$ in
\cite[Theorem 1.1 and preceding paragraph]{DG}, whose exponent
in $\varepsilon$ is $1/d$. At positive times the symmetric
semigroup identity expresses the density at our two starts
as the inner product of their half-time rows, so this value
is determined by the two transition laws. Consequently at the chosen
pair the off-diagonal heat cost is $t^{-1/(d-1)+o(1)}$ almost
surely. Bounding the Laplace integral between those for exponents
$1/(d-1)\pm\epsilon$ gives $H_\lambda^U(x,y)=\lambda^{1/d+o(1)}$.
Indeed the minimum of
$\lambda t+t^{-b'}$ is of order $\lambda^{b'/(1+b')}$ and
a factor-two interval at its minimizer gives the reverse bound.
The contribution after a fixed small positive time is exponentially
small by the Green bound. By \eqref{eq:holder} the ratio
$H_\lambda^U(x,y)/b(\lambda)$ stays bounded above and bounded
away from zero in probability as $\lambda\to\infty$. Truncate the ratio below at $\lambda^{-1}$
before taking logs. Its log divided by $\log\lambda$ then tends
to zero in probability, and the truncation is inactive with
probability tending to one. Since $b$ is deterministic this
identifies its exponent.
\end{proof}

\Sub{Changes of coordinates}
For a fixed similarity $\psi(w)=z+rw$, $r>0$, the exact rule
\eqref{eq:scale} gives
\begin{equation}\label{eq:similar}
 H^{\psi U}_{\lambda,h}(\psi x,\psi y)
       =H^U_{\lambda,h\circ\psi+Q\log r}(x,y).
\end{equation}
There is no extra factor on the right since a planar Green kernel
is invariant when the clock measure is transported.

\Sec{The torus kernel and compactness at one frequency}\label{sec:compact}
We work with the zero-mean GFF on the unit flat torus. Write
$\rho$ for flat distance. To define $D_h$, couple the field in
a buffered chart to a planar field through their common Dirichlet
part. The difference on a smaller closed chart is continuous,
including the pinning constants. Use the planar internal length
rule there. These rules agree on overlaps by locality and coordinate
change \cite{GM,GMCC}, as in Section~\ref{sec:local}. Take the
infimum of the resulting path lengths between two points. Locally
this gives the chart distance, since leaving a larger chart from
a compact subdisk costs a positive amount. Thus $D_h$ induces the
flat topology and is a geodesic metric by compactness.

We aim to take almost sure subsequential limits of resolvent
costs on the probability space of this field. We first establish
the kernel estimates needed both for compactness and for the
passage from resolvents to heat densities.
\Sub{From a discounted hitting time to a density}\label{sec:spectral}
Fix an environment. Suppose that for some $c>0$ and sufficiently
large $\kappa$ the hitting costs satisfy
\begin{equation}\label{eq:missing}
 \lambda^{-q} A_\lambda(x,y)\longrightarrow L(x,y)
              = c D_h(x,y)
 \quad\text{uniformly on pairs}.
\end{equation}
Here $A_\lambda$ is minus the log of the discounted probability
of hitting the closed flat ball of radius $\lambda^{-\kappa}$
about $y$, with no killing. Then locally uniformly off the diagonal,
\begin{equation}\label{eq:varadhan}
 t^{q/(1-q)}[-\log p_t(x,y)]
   \longrightarrow (1-q)q^{q/(1-q)}L(x,y)^{1/(1-q)}.
\end{equation}
The hypothesis \eqref{eq:missing} is stronger than the normalized
conclusion in Theorem~\ref{thm:main}. We give the direct implication
to isolate the effect of the normalization.

\step{Kernel versions and bounds}
The following estimates hold independently of \eqref{eq:missing}.
Put $\mu=\mu_h$, $m=\mu(\mathbb T^2)$ and let $\Pi$ denote
averaging with respect to $\mu/m$. Let $P_s$ be the transition
operators of the time change. We first compute their Laplace
transforms on continuous tests.

Let $G^0$ be the flat Green kernel for $-\Delta/2$, centered
against area. Subtract its $\mu/m$ averages in each variable
and add back its double average. Write $G$ for the resulting
kernel and its operator on $L^2(\mu)$. Its rows are uniformly
bounded in $L^2(\mu)$ and their differences are bounded in this norm by
$C_h\rho(x,y)^\alpha$ when $0<2\alpha<\min(\eta,2)$, where
$0<\eta<\chi$ is the mass exponent in Section~\ref{sec:local}.
Indeed the difference of the two log singularities is at most
\[
 C\rho(x,y)^\alpha
  \big(\rho(x,z)^{-\alpha}+\rho(y,z)^{-\alpha}\big)
\]
in absolute value. Integrate its square using the power mass
bound. The regular part is smooth locally and centering
preserves these estimates.

We derive the centered inverse from the killed calculation on
a small disk. This also keeps track of the constant mode.
For bounded continuous $f$ write
\[
 u(x)=\E_x\int_0^\infty e^{-\lambda A_s}f(B_s)\,\dd A_s .
\]
Thus $\|u\|_\infty\le\|f\|_\infty/\lambda$. In a flat disk $O$
let $H_0$ be the ordinary harmonic extension of $u|_{\partial O}$,
and let $G_O$ act against $\mu$ in $O$. Stop on leaving $O$.
By \eqref{eq:response} and the killed resolvent identity,
\[
 u=H_0+\mathcal R^O_\lambda(f-\lambda H_0)
   =H_0+G_O(f-\lambda u)\qquad\text{on }O.
\]
Here $\mathcal R^O_\lambda$ denotes the discounted occupation up to exit.
The identities hold also for bounded signed boundary data by
linearity. The second representation proves continuity of $u$
in every disk and gives $-\Delta u/2=(f-\lambda u)\mu$ in
distributions on the torus. Testing against one gives
$\lambda\Pi u=\Pi f$. Taking $f=1$, the bound $u\le1/\lambda$,
continuity and full support imply $u=1/\lambda$ everywhere.
Since $\lambda u(x)=1-\E_x e^{-\lambda A_\infty}$ in this case,
the clock diverges almost surely from every start.

For general $f$, $G^0$ inverts the equation up to a
constant. Centering the output with respect to $\mu/m$ yields
\[
 u-\Pi u=G(f-\lambda u).
\]
Indeed the input measure has total mass zero and the difference
of two distributional solutions on the torus is constant.

The centered operator is nonnegative. Pairing it with a bounded
real $v$ on both sides amounts to integrating $G^0$ against
two copies of $(v-\Pi v)\mu$. In the heat integral for $G^0$
the constant term vanishes, and the remaining integral at
each time is a square norm by factoring at half time. The
logarithmic bound near zero time after integration, and
exponential decay of the centered kernel at large time, justify
Fubini. Extend to $L^2(\mu)$ by boundedness.

Solving for $u$ gives the symmetric operator
$\Pi/\lambda+G(I+\lambda G)^{-1}$ on continuous tests.
As in Lemma~\ref{lem:small}, Laplace uniqueness and path
continuity give symmetry of $P_s$ at each time. Conservation
gives invariance of $\mu$, hence $L^2$ contraction by Jensen.
Path continuity gives strong continuity on continuous tests
and then by density. Thus $P_s=e^{-s\mathcal G}$ for a
nonnegative self-adjoint generator, with
\[
 (\lambda I+\mathcal G)^{-1}
       =\Pi/\lambda+G(I+\lambda G)^{-1},\qquad
 v-\Pi v=G\mathcal G v\quad(v\in\operatorname{Dom}\mathcal G).
\]
The first formula extends to $L^2(\mu)$ by density.
For the second take $v=(\lambda I+\mathcal G)^{-1}f$.
The spectral bound
$\|\mathcal G P_{s/2}\|_{2\to2}\le 2/(es)$ gives
$\|P_{s/2}\|_{2\to C^\alpha}\le C_h/s$ for $0<s\le1$.
Factoring at $s/2$ gives a continuous density with
\[
 p_s(x,y)\le C_h s^{-2},\qquad
 |p_s(z,y)-p_s(y,y)|\le C_h s^{-2}\rho(z,y)^\alpha,
 \qquad p_s(y,y)\ge 1/m .
\]
The last inequality follows from Cauchy--Schwarz and conservation.
Continuity in positive time follows by leaving a middle semigroup
factor between two fixed positive times.

The disk calculation gives continuity of the strict resolvent
on continuous tests. Thus the all-start identification in
Lemma~\ref{lem:small} applies here as well. It needs only full
support, continuity of the two resolvents on tests and right
continuity in time. The uniform exit bound in that proof and
the semigroup split give a bounded density on separated pairs
for $0<s\le1$. For larger times use the semigroup at time one.

Consequently the Laplace integral is continuous off the diagonal.
The operator identity above gives, for $x\ne y$,
\[
 g^{\rm tor}_\lambda(x,y)=\frac{1}{\lambda m}+G(x,y)
  -\lambda\langle G(x,\cdot),(I+\lambda G)^{-1}
                                  G(y,\cdot)\rangle_{L^2(\mu)} .
\]
The correction is continuous even on the diagonal, so the kernel
identity extends from almost every pair by full support.
In particular $g_1^{\rm tor}\le C_h(1+\log^+(1/\rho))$.
Positivity off the diagonal follows by stopping on a small
circle about the pole as in Lemma~\ref{lem:small}.
Thus $H_\lambda^{\rm tor}$ is continuous, including its extension
by zero at the diagonal, and measurable in the field by the
inverse series in Section~\ref{sec:local}.
Joint continuity for positive frequencies follows off the
diagonal by dominated convergence on separated pairs. At a
diagonal point bound the costs on any compact frequency
interval by the cost at its upper endpoint.
This also gives a measurable choice of the heat kernel.
For $x\ne y$ the finite measure $p_{-\log v}(x,y)\,\dd v$
on $(0,1)$ has moments $g^{\rm tor}_{n+1}(x,y)$, $n\ge0$.
Its integrals against continuous tests on $[0,1]$ are measurable
by polynomial approximation. Averages over shrinking intervals
recover the density by continuity. Apply this on a countable
dense set of times and pairs and use joint continuity, also at
the spatial diagonal. The same reasoning works for killed kernels.

These arguments also apply to a continuous positive multiple
of the speed measure. On the compact torus such a multiplier is
bounded above and bounded away from zero.

\step{Choosing a frequency}
Take $\kappa>1/\eta$ with $\kappa\alpha>2(1-q)$.
Replacing the target radius by a fixed multiple changes the hitting
cost by $O(1)$, using the near-target Brownian estimate in
Lemma~\ref{lem:small} after hitting the larger ball. Increasing
$\kappa$ further therefore costs at most $O(\log\lambda)$ by
dyadic steps.
Cover any nonempty closed set $K$ by $O(\lambda^{2\kappa})$ target balls
centered in $K$. If $T_K$ is its LBM hitting time, \eqref{eq:missing}
and a union bound give
\[
 \E_x e^{-\lambda T_K}
 \le \exp\{-\lambda^q(L(x,K)-o(1))\}.
\]
For $L(x,K)$ bounded away from zero, exponential Markov with
$\lambda=(qL(x,K)/t)^{1/(1-q)}$ gives
\[
 -t^{q/(1-q)}\log\PP_x[T_K\le t]
 \ge (1-q)q^{q/(1-q)}L(x,K)^{1/(1-q)}-o(1).
\]
Take $K$ to be a small closed ball about $y$, with radius less
than half the separation of the pairs under consideration.
Any path ending in the concentric ball of half the radius must
have hit $K$ by time $t$. Restart at this first hit, testing
against nonnegative functions supported in the smaller ball.
The separated-set kernel bound, continuity and full support give
$p_t(x,y)\le C_{h,K}\PP_x(T_K\le t)$, with a constant uniform
in the center at fixed radius. Shrink the radius after taking
the time limit. Uniform continuity of $L$ gives the desired
lower bound on the heat cost.

\step{Turning a Laplace estimate into an arrival window}
We give the time change of measure once, allowing the scale
to depend on the pair. Suppose $T$ is the hitting time of
a small target, $\Lambda>0$, $b=t\Lambda\to\infty$, and
\begin{equation}\label{eq:tiltcommon}
 -b^{-1}\log\E_x e^{-s\Lambda T}=s^q l+o(1)
\end{equation}
locally uniformly for $s>0$. For a family of pairs assume the error
is uniform over the family on every compact $s$-interval in
$(0,\infty)$, $\inf b\to\infty$ and $l$ stays
in a compact subinterval of $(0,\infty)$. Hold the target fixed
when varying $s$.

Fix $0<\theta<1$ and set $s=(ql/\theta)^p$. Under the law with
density $e^{-s\Lambda T}/\E_x e^{-s\Lambda T}$, Taylor expansion
at $v=0$ gives, for small fixed $v$ of either sign,
\[
 b^{-1}\log\tE_x e^{v b(T/t-\theta)}
 =l\{s^q-(s-v)^q\}-v\theta+o(1)\le C v^2+o(1).
\]
The linear terms cancel since $qls^{q-1}=\theta$.
For $0<\varepsilon<\min(\theta,1-\theta)$ use exponential
Markov at $\pm v$ with $0<v<\varepsilon/(2C)$ sufficiently small.
The tilted probability of $|T/t-\theta|>\varepsilon$ is at most
$2e^{-c_\varepsilon b}$ eventually. Undoing the tilt on the
remaining window gives
\[
 \PP_x[|T/t-\theta|\le\varepsilon]
 \ge (1-2e^{-c_\varepsilon b})
       \exp\{-b(s^ql-s(\theta-\varepsilon)+o(1))\}.
\]
Suppose that for these arrivals the density at $y$ from the
hit point in the remaining time is at least a fixed $c>0$.
By the strong Markov property the density $p_t(x,y)$ is at
least $c$ times this probability. To justify evaluation at $y$,
first test near $y$, then use continuity at positive remaining
times and full support. Since $s^q l-s\theta=c_q l^p\theta^{1-p}$,
sending $\varepsilon\downarrow0$ and
then $\theta\uparrow1$ gives, uniformly,
\begin{equation}\label{eq:tiltout}
 -b^{-1}\log p_t(x,y)\le c_q l^p+o(1).
\end{equation}

In the present application take $\Lambda=t^{-p}$,
$b=t^{1-p}$, $l=L(x,y)$ and target radius $\Lambda^{-\kappa}$.
For separated pairs \eqref{eq:missing} and the fixed-factor radius
comparison give \eqref{eq:tiltcommon}. On the arrival window
the spatial H\"older error is at most
$C_{h,\theta,\varepsilon}t^{-2}\Lambda^{-\kappa\alpha}=o(1)$
by our choice of $\kappa$. The diagonal bound leaves at least
$1/(2m)$ for the remaining density. This proves the other
inequality of \eqref{eq:varadhan}.

\Sub{An estimate without averaging}\label{sec:one}
We now use the annular estimates. They give the order
of the heat cost at a single time even before the exact limiting
metric has been identified.

\step{From charts to the torus}
First, \eqref{eq:res} holds for the full torus, allowing a finite
environment constant in the comparison with $H^{\rm tor}$.
Indeed the lower Green comparison and Harnack calculation in
Lemma~\ref{lem:small} are local, and for $\lambda\ge1$ we have
the logarithmic upper bound just proved for $g_1^{\rm tor}$.
In particular hitting costs satisfy the triangle inequality up
to a bounded additive error, uniformly in the points.

Second, \eqref{eq:holder} holds on the torus with flat distance
for both $A_\lambda$ and $H_\lambda^{\rm tor}$, with changed
constants and possibly smaller $\theta$. To see this, cover the
torus by interiors of finitely many compact subdisks $K$ in
flat disks $U$. For $x,y\in K$ let $E_\lambda(x,U)$ be the
cost of exiting $U$ from $x$. By splitting according to whether
the target is reached before exit,
\[
 \min\{A^U_\lambda(x,y),E_\lambda(x,U)\}-\log 2
 \le A_\lambda(x,y)\le A^U_\lambda(x,y).
\]
Use Proposition~\ref{prop:bounds} and \eqref{eq:res} in each
chart, bounding $E_\lambda(x,U)$ from below by the cost to
exit a slightly smaller disk still containing $K$. This proves
both bounds for pairs at distance below a fixed Lebesgue number.
For the remaining pairs, concatenate a bounded number of short
links for the upper bound. For the lower bound every path to the
target must leave a fixed neighborhood of its start. Indeed, for
any fixed $d_0>0$, cover the torus by finitely many smaller disks
inside disks of diameter less than $d_0$. The same exit estimate
bounds the cost of flat displacement $d_0$ from below by
$b(\lambda)/(W Y_\lambda)$, with factors as in
Proposition~\ref{prop:bounds}. Only a finite family of estimates
was used. The additive errors divided by $b(\lambda)$ are absorbed
by decreasing $\theta$, using Lemma~\ref{lem:tails}.

\begin{prop}[Uniform off-diagonal order]\label{prop:single}
Let $\lambda_t$ solve $t\lambda_t=\overline b(\lambda_t)$,
and put $\beta(t)=\overline b(\lambda_t)$. Then
$\beta(t)=t^{-1/(d-1)+o(1)}$. For every $\rho_0>0$ and
$\varepsilon>0$ there are deterministic $0<c<C<\infty$ such
that for all sufficiently small $t$,
\[
 \PP\big[c\beta(t)\le -\log p_t(x,y)\le C\beta(t)
       \ \text{for all } \rho(x,y)\ge\rho_0\big]\ge 1-\varepsilon ,
\]
where $\rho$ is flat distance. The constants may depend on
$\rho_0,\varepsilon,\gamma$. This assertion does not put all
sufficiently small times on a single high probability event.
\end{prop}
\begin{proof}
The ratio $\overline b(\lambda)/\lambda$ is strictly decreasing
since $\overline b$ is concave and $\overline b(0)=1$.
It goes to zero by \eqref{eq:root}. Corollary~\ref{cor:point}
and \eqref{eq:tails} then give the exponent, since
$\overline b(\lambda)\asymp b(\lambda)=\lambda^{q+o(1)}$.
By the torus bounds above, for every sufficiently large deterministic
$\lambda$, with probability at least $1-\varepsilon/4$, all costs
of flat displacement $\rho_0/4$ exceed $c_1\overline b(\lambda)$
and all target costs are at most $C_1\overline b(\lambda)$.
Here $c_1,C_1$ are deterministic, independent of $\lambda$.
Take $\kappa$ large as in the preceding subsection.

Let $C_2$ denote the constant in \eqref{eq:root}.
For the heat kernel upper bound use $\lambda=s\lambda_t$ with
a small fixed $s>0$. On the event just specified for this
$\lambda$, the probability of having moved $\rho_0/4$ by time
$t/2$ is at most
\[
 \exp\{(s/2-c_1\sqrt{s}/C_2)\beta(t)\}
\]
by exponential Markov and \eqref{eq:root} with factor $1/s$.
Choose $s$ so the coefficient is negative. In the semigroup
integral at $t/2$ the intermediate point must be at least
$\rho_0/2$ from one endpoint. Apply the displacement estimate
from that endpoint, using symmetry, and the polynomial kernel
bound from the other.
The random constant in that bound can be bounded deterministically
outside an event of probability $\varepsilon/4$, and
$|\log t|=o(\beta(t))$.

For the reverse bound let $\lambda=S\lambda_t$ with $S$ large
and fixed. Let $T$ be the first LBM hit of the $\lambda^{-\kappa}$
target ball. Uniformly in the endpoints, with probability at least
$1-\varepsilon/4$ over the field,
\[
 \PP_x[T\le t/2]\ge \E_x e^{-\lambda T}-e^{-\lambda t/2}
 \ge \exp(-C_1 C_2\sqrt S\,\beta(t))-\exp(-S\beta(t)/2).
\]
Choose $S$ so the first exponential dominates. On this event of
early hitting, the heat kernel for the remaining time is bounded
below by $1/(2\mu_h(\mathbb T^2))$ as above. Its random bound and
the H\"older constant can be controlled outside a further event
of probability $\varepsilon/4$. Taking logarithms proves the result.
\end{proof}

\begin{prop}[Unaveraged metric limits on the torus]\label{prop:tor}
As $\lambda\to\infty$, the functions $H_\lambda^{\rm tor}/b(\lambda)$
are tight in the uniform topology. Every limit in law is supported
on geodesic metrics inducing the flat topology.
\end{prop}
\begin{proof}
Put $D_\lambda=H_\lambda^{\rm tor}/b(\lambda)$.
The two comparisons in \eqref{eq:res} give a triangle inequality
for $D_\lambda$ with a uniform additive error tending to zero
almost surely. By symmetry, changing the endpoints from $x,y$
to $x',y'$ then changes the value by at most
$D_\lambda(x,x')+D_\lambda(y,y')+o(1)$.
The upper bound of \eqref{eq:holder} with tight factors gives
tightness in the uniform topology. Any limit in law satisfies
the triangle inequality. Adjoin the tight factor $W Y_\lambda$
along a further subsequence and pass the lower bound to the
joint limit. The limiting distance is strictly positive off the
diagonal. Continuity and compactness give the topology assertion.

For the midpoint assertion take any closed separator $K$ between
$x$ and the target ball about $y$. Cover $K$ by $N\le C r_\lambda^{-2}$
balls of radius $r_\lambda$ with centers $z_i$ on $K$. By stopping
at the separator and using the local comparison of hitting
probabilities on each ball,
\[
 A_\lambda(x,y)\ge\min_i\{A_\lambda(x,z_i)+A_\lambda(z_i,y)\}
       -\log N-C .
\]
Indeed the discount up to contact with $K$ in the $i$th ball is
no greater than the discount up to the first visit to that ball.
The estimate holds for every separator in a fixed environment.
Take the level set of $H_\lambda^{\rm tor}(x,\cdot)$ at half
$H_\lambda^{\rm tor}(x,y)$. When $H_\lambda^{\rm tor}(x,y)$
exceeds a sufficiently large multiple of $1+\log\log\lambda$
plus a finite environment constant, this level separates $x$
from the entire target. Indeed for $w$ in the target we have
$A_\lambda(w,y)=0$, so \eqref{eq:res} bounds $H_\lambda^{\rm tor}(x,w)$
from below by $H_\lambda^{\rm tor}(x,y)-O_h(1+\log\log\lambda)$.
For the minimizing $z_i$ the separator estimate gives
$H_\lambda^{\rm tor}(z_i,y)\le H_\lambda^{\rm tor}(x,y)/2+
O_h(\log\lambda)$, and the reverse bound up to the same error
follows from \eqref{eq:res}. Hence the continuous functional
\[
 \min_z\left\{\left|D(x,z)-D(x,y)/2\right|
           +\left|D(z,y)-D(x,y)/2\right|\right\}
\]
at $D=D_\lambda$ tends to zero uniformly in $x,y$, since
$\log\lambda=o(b(\lambda))$. In the small cost case use $z=x$.
Its maximum over $x,y$ is also continuous in the uniform norm,
so every limiting metric has exact midpoints almost surely.
A compact metric space with exact midpoints is geodesic by dyadic
subdivision.
\end{proof}

\Sub{Compactness with the field held fixed}
Why do we need another compactness argument? Take independent
standard normal coordinates $g_1,g_2,\ldots$ of the field.
The variables $g_n$ have the same law and bounded variance,
yet no deterministic subsequence is Cauchy in probability.
Each new index uses a different coordinate. To rule out
this behavior for our costs we return to
the occupation measure of Section~\ref{sec:var}. A uniform bound
on its expected energy controls variance. Here we need more.
The contribution of the high Fourier modes to that energy must
tend to zero uniformly in frequency. This will give approximation
in $L^2$ by functions of a fixed finite set of modes.

\begin{prop}[Subsequences on the original space]\label{prop:strong}
From every deterministic sequence $\lambda_n\to\infty$ one can extract a
deterministic subsequence along which
\[
 (s,x,y)\longmapsto
 H^{\rm tor}_{s\lambda_n}(x,y)/b(\lambda_n)
\]
converges almost surely locally uniformly on
$(0,\infty)\times(\mathbb T^2)^2$. The limit $M_s(x,y)$ is a
measurable function of the field. Almost surely every $M_s$ is
a geodesic metric and $s\mapsto M_s(x,y)$ is nondecreasing and
concave for every pair. This does not imply $M_s=s^q M_1$.
\end{prop}
\begin{proof}
We first prove $L^2$ compactness of the logarithm of a normalized
cost for two fixed disks. The estimates in this part can depend
on the disks. Only after proving compactness do we shrink the
disks to approximate a point cost in probability.

\step{Two fixed disks}
Fix disjoint closed coordinate disks $I_*,K_*$ of positive radii
with positive separation. Put
\[
 X^*_\lambda=1-\log\max_{x\in I_*}
             \E_x e^{-\lambda A_{\tau_{K_*}}},\qquad
 f_\lambda=\log(X^*_\lambda/b(\lambda)).
\]
Here $\tau_{K_*}$ is the first hit by ordinary Brownian motion
on the torus. Write $u_\lambda(x)=\E_x e^{-\lambda A_{\tau_{K_*}}}$,
equal to one on $K_*$. We claim that
\[
 \sup_{\lambda\ge2}\PP[|f_\lambda|>v]\le C e^{-cv^2},\qquad v\ge0 .
\]
For the lower tail, cover $I_*$ by the inner disks of finitely
many annuli whose outer disks avoid $K_*$. A path to $K_*$
must exit the corresponding outer disk, so $X^*_\lambda$ is
at least the minimum of the local costs including the additive
one. For the upper tail, take a straight lift of a shortest flat
segment between the centers. Place a chain of strips along it
as in the second layout of Section~\ref{sec:quant}, with centers
six strip scales apart and a transverse strip at each midpoint.
Take sufficiently many links so that each enlarged template
lies in a chart and the two terminal strips fit inside the
respective disks. The potential $u_\lambda$ is excessive even
on a strip meeting $K_*$. Transfer the terminal value one
backwards by Lemma~\ref{lem:transfer}. This bounds $X^*_\lambda$
by one plus the sum of the strip costs.

Each comparison uses a fixed finite collection of charts.
By \eqref{eq:alpha} and \eqref{eq:concavity} the actual costs
are within factors $e^{\pm(C+S)}$ of the fresh costs at
$\lambda$, where $S$ has a Gaussian upper tail. This includes
the Gaussian constant enforcing zero spatial mean. The claim
follows from Lemma~\ref{lem:tails} and \eqref{eq:full} by a
union bound. No independence of the correction and the fresh
field is needed. In particular the $f_\lambda$ have uniformly
bounded second moments.

\step{Occupation near the diagonal}
Choose a measurable maximizer of $u_\lambda$ on $I_*$, using
Section~\ref{sec:local}. At this start the tilted law has
density $\exp(X^*_\lambda-1-\lambda A_{\tau_{K_*}})$ with
respect to ordinary Brownian motion. Use this law in
\eqref{eq:nu} to define $\nu_*$ at
this start, with $\tau_{K_*}$ in place of $\sigma_D$ and
$X^*_\lambda$ in place of $\x_\lambda$. Its mass is at most
one, and \eqref{eq:influence} holds by the same concavity
argument. We will show that for $k\ge0$,
\begin{equation}\label{eq:uniftail}
 \sup_{\lambda\ge2}\E\iint\ind_{\{\rho(z,w)\le2^{-k}\}}\,
       \nu_*(\dd z)\nu_*(\dd w)\le C e^{-ck}.
\end{equation}
The only change in the detour argument is that we must reach
$K_*$ before returning to a small ball, even though Brownian
motion can wind around the torus. We first give the needed
estimate for ordinary Brownian motion, without discount.

Choose $R>0$ smaller than one tenth of both the radius of $K_*$
and the injectivity radius. For $r<R/4$, starting at flat
distance at least $2r$ from $z$, the probability of reaching
$K_*$ before $\ba(z,r)$ is at least $c/(1+|\log r|)$.
Indeed if the starting distance is below $R$, first reach
distance $R$ before the small ball. By the planar annulus
formula this has probability at least $\log 2/\log(R/r)$.
If the distance is already at least $R$, omit this step.
Afterwards there is a uniform positive chance to reach the interior of $K_*$ while
avoiding $\ba(z,R/2)$. Indeed the complement is path connected,
the target has an interior point there, and a tube around such
a connecting path works also for nearby centers and starts.
Use Brownian full support and compactness of the set of pairs
at distance at least $R$. An earlier hit of $K_*$ counts as success.

Let $V=\ba(z,r)$, let $u^-$ denote the potential after
suppressing the clock in $V$, and put $m_V=\max_V u^-$.
Both potentials are extended as one on $K_*$.
The estimate just proved gives
\[
 u^-(w)-u_\lambda(w)\le (1-\theta_r)m_V
   \quad\text{if }\rho(w,z)\ge 2r,\qquad
 \theta_r=c/(1+|\log r|).
\]
In fact a gain requires hitting $V$ before $K_*$, and its
conditional value there is at most $m_V$. Choose $r$ small
enough that the square $z+[-7r,7r]^2$ lies in a flat chart
and cannot contain either fixed disk. As in Lemma~\ref{lem:hole}, start
at a maximizer on $V$ and follow a path with
$u^-\ge (1-\theta_r/2)m_V$ until it reaches the boundary of
$z+[-4r,4r]^2$. If it hits $K_*$ first, continue inside $K_*$,
where both potentials equal one. The transverse subarc now
has $u_\lambda\ge\theta_r m_V/2$. The four transfers give a
barrier inside the larger square. It separates $V$ from the
exterior of this square even on the torus, since a path from
$V$ must cross the barrier before leaving the chart. If a
maximizer of $u^-$ on $I_*$ lies in a component enclosed by the
barrier, connectedness and the size of $I_*$ give a point of
$I_*$ on the barrier. For a start in the exterior component,
stop on hitting the barrier or $K_*$, whichever comes first.
The two clocks agree up to this stop.
The final comparison in Lemma~\ref{lem:hole} thus gives
\eqref{eq:detour}, uniformly in $z$. This includes detours
meeting either fixed disk.

To check the summability needed here, put
$R_k^*=\iint\ind_{\{\rho(z,w)\le 2^{-k}\}}\,\nu_*(\dd z)\nu_*(\dd w)$.
Our choice $\kappa>1/\eta$ implies $\kappa>1/\chi$.
For $k>\kappa\log_2\lambda$ the entropy
argument in Section~\ref{sec:var} gives
\[
 \E R_k^*\le C\lambda(1+k)2^{-\chi k}
           \le C(1+k)2^{-(\chi-1/\kappa)k}.
\]
Indeed the ordinary Green kernel killed on $K_*$ is bounded
by $C(1+\log^+(1/\rho))$. Up to time one integrate the free
heat kernel. For the tail, the free kernel at time one has
a positive minimum and a finite maximum on the torus. Thus
there is a uniform positive probability of hitting $K_*$
within one time unit, and factoring out the last time unit
bounds the killed density by a constant times a geometrically
decreasing survival probability.

For $k\le\kappa\log_2\lambda$ repeat the grid argument for
\eqref{eq:middle} with the lower tail for $X^*_\lambda$ proved
above. In the $O(2^{2k})$ enlarged templates the center
variances are $k\log 2+O(1)$ by Section~\ref{sec:local}.
The effective parameters are at most $\lambda 2^{-\alpha_0 k}$
outside an event of probability $Ce^{-ck}$ for some
$\alpha_0>0$. For fixed sufficiently small $\epsilon>0$, the
same union bound, \eqref{eq:full} and \eqref{eq:power} give,
outside a further event of probability $Ce^{-ck}$,
\[
 X^*_\lambda\ge 2^{-\epsilon k}b(\lambda),\qquad
 \max_i\ttc_i\le C2^{\epsilon k}
       \big(1+2^{-\delta\alpha_0 k}b(\lambda)\big).
\]
Here the maximum is over the strips needed for the covering
balls. Divide the detour bound by $X^*_\lambda$ and use
$b(\lambda)^{-1}\le C2^{-\delta k/\kappa}$.
Taking $2\epsilon<\min(\delta\alpha_0,\delta/\kappa)$ absorbs
also the term $O(1+\log(1+k))$ in that bound. Since
$R_k^*\le\sup_z\nu_*(\ba(z,2^{-k}))\le1$, this proves
\eqref{eq:uniftail} after increasing $C$ for finitely many
coarse scales.

\step{Removing the high Fourier modes}
Let $(e_j)$ be real mean-zero Fourier modes orthonormal for
flat area, with $-\Delta e_j=\omega_j e_j$. In our convention
\[
 h=\sum_j g_j\phi_j,\qquad
 \phi_j=(2\pi/\omega_j)^{1/2}e_j,
\]
where the $g_j$ are independent standard normals. Fix $\lambda$.
On any finite block of coordinates, almost every fixed complement
admits a version of $f_\lambda$ satisfying
\[
 |f_\lambda(g+v)-f_\lambda(g)|
 \le\gamma\Big\|\sum_j v_j\phi_j\Big\|_\infty
\]
for all changes $v$ supported on the block. Indeed Fubini gives
a full set of block values on which the chaos construction of
Section~\ref{sec:local} works. Starting from any one such value,
continuous multiplication of the clock and \eqref{eq:concavity}
give the Lipschitz version on the whole block. It agrees with
the original version almost everywhere.

At a point of differentiability in coordinate $j$, hold any
maximizing start fixed. The fixed-start function
$\log((1-\log u_\lambda(x))/b(\lambda))$ touches $f_\lambda$
from above there. Differentiating that cost as in
Section~\ref{sec:var} gives
$\partial_j f_\lambda=\gamma\nu_*(\phi_j)$. Thus the same
measure works for all $j$ on a full set for this $\lambda$,
even if more than one start maximizes the survival probability.

Write $\mathcal F_N=\sigma(g_j:\omega_j\le N^2)$.
For $M>N$, condition on the coordinates outside the finite block
$N^2<\omega_j\le M^2$. Apply Gaussian Poincar\'e in the block
and integrate over its complement. As $M\to\infty$, the conditional
expectations given the complement converge in $L^2$ to
$\E[f_\lambda\mid\mathcal F_N]$. This holds eventually with
equality for functions of finitely many coordinates, hence in
the limit for $f_\lambda$ by $L^2$ approximation and contraction.
We obtain
\[
 \E|f_\lambda-\E[f_\lambda\mid\mathcal F_N]|^2
 \le\gamma^2\E\sum_{\omega_j>N^2}\nu_*(\phi_j)^2 .
\]

To estimate this tail let $p^0_t$ be the flat heat kernel for
$\Delta$, so its eigenvalues as an operator are $e^{-t\omega_j}$
on the nonconstant modes. We have
\begin{align*}
 (1-e^{-1})\sum_{\omega_j>N^2}\nu_*(\phi_j)^2
 &\le\sum_j(1-e^{-\omega_j/N^2})\nu_*(\phi_j)^2\\
 &=2\pi\int_0^{N^{-2}}\!
    \iint (p^0_t(z,w)-1)\,\nu_*(\dd z)\nu_*(\dd w)\,\dd t .
\end{align*}
For $t$ bounded away from zero the Fourier expansion converges
absolutely and uniformly. After integration against the two
copies of $\nu_*$ its nonconstant terms are nonnegative squares.
Monotone convergence of this sum justifies the lower endpoint
of the time integral. For an upper bound drop the subtraction
of one. Split at $\rho(z,w)=t^{1/4}$. On the near part
\eqref{eq:uniftail} at the next larger dyadic radius bounds
the expected mass by $Ct^{c'}$ for some $c'>0$. On the far
part use the Gaussian bound for the flat kernel. Thus, for
$0<t\le1$,
\[
 \sup_{\lambda\ge2}\E\iint p^0_t(z,w)\,\nu_*(\dd z)\nu_*(\dd w)
 \le C t^{-1}(t^{c'}+e^{-c'/\sqrt t}).
\]
Integrate this estimate from zero to $N^{-2}$. The first term
contributes $O(N^{-2c'})$ and the second decays faster than any
power. Thus by Tonelli's theorem and the conditional variance bound,
\begin{equation}\label{eq:lowapprox}
 \sup_{\lambda\ge2}
 \|f_\lambda-\E[f_\lambda\mid\mathcal F_N]\|_2
       \le C N^{-c'}\qquad (N\ge1).
\end{equation}
The constants may depend on the two disks. The cutoff $N$
can be chosen before the frequency.

\step{Compactness of the remaining functions}
For fixed $N$, the projections are functions of the vector
$G_N$ of retained Gaussian coordinates. Integrating the block
Lipschitz bound over the other modes gives a Lipschitz constant
$L_N=\gamma(\sum_{\omega_j\le N^2}\|\phi_j\|_\infty^2)^{1/2}$
independent of $\lambda$. To see that the integrated bound
gives a Lipschitz version, first note that it holds for almost
every pair of block values by Fubini. Choose a countable dense
sequence of values such that the bound holds between every two
and between each one and almost every other value. Such a
sequence is obtained almost surely by independent Gaussian
sampling. The Lipschitz extension from this sequence agrees
almost everywhere with the projection. The absolute value at zero is at most
$\E|f_\lambda|+L_N\E|G_N|$. Arzel\`a--Ascoli on increasing
closed balls, followed by dominated convergence using this
common linear growth bound, gives relative compactness in
Gaussian $L^2$. A finite net for these projections at a
sufficiently large fixed $N$ therefore gives a net for the
$f_\lambda$ on the original probability space.

\step{Shrinking the disks}
Fix distinct points $x,y$.
Let $I_*,K_*$ have radius $0<r<\rho(x,y)/4$ and centers
$x,y$, respectively. For all sufficiently large $\lambda$,
\[
 0\le A_\lambda(x,y)-(X^*_\lambda-1)
 \le C+
 \underbrace{\sup_{u\in I_*} A_\lambda(x,u)}_{\text{reach a good start}}
 +\underbrace{\sup_{w\in K_*} A_\lambda(w,y)}_{\text{finish from the hit}}.
\]
The lower bound holds since the target lies in $K_*$ and
$x\in I_*$. For the upper bound first hit the
$r_\lambda$-ball of an optimizer. There the discounted probability
of reaching $K_*$ is within a fixed factor of the optimum by
the local Harnack calculation of Lemma~\ref{lem:small}, since
$K_*$ stays a positive distance away. Continue to $K_*$ and
restart toward $y$. A hit of the final target before completing
these steps only improves the discount. This gives the upper
bound by the strong Markov property. By the torus
version of \eqref{eq:holder}, after division by $b(\lambda)$
the error is bounded eventually almost surely by
\[
 C/b(\lambda)+2W Y_\lambda(r^\zeta+\lambda^{-\theta}).
\]
The same $W,Y_\lambda$ work for every small $r$ and $WY_\lambda$
is uniformly tight. The error thus vanishes in probability as
$\lambda\to\infty$ followed by $r\downarrow0$.

Use $d(U,V)=\E[1\wedge|U-V|]$ for convergence in probability.
Given $\epsilon>0$, fix $r$ so small that for all large $\lambda$
the normalized point cost lies within $\epsilon/2$ in $d$ of
$(X^*_\lambda-1)/b(\lambda)=e^{f_\lambda}-1/b(\lambda)$.
By \eqref{eq:res} the normalized resolvent cost is within $\epsilon$.
At this fixed radius the approximants have a finite $\epsilon$-net
in $d$ by relative compactness of $f_\lambda$ in $L^2$, continuity of
exponentiation in probability and $1/b(\lambda)\in[0,1]$.
Adding the finitely many earlier terms gives a $2\epsilon$-net
for the point evaluations. The diagonal cost is zero.

\step{All pairs on the original space}
On a countable dense set of pairs extract a deterministic
subsequence along which $D_n=H^{\rm tor}_{\lambda_n}/b(\lambda_n)$
is pointwise Cauchy in probability. Choose a finite $\delta$-net
$E_\delta$ from this set in the maximum of the two flat
distances. With $\omega$ the modulus in that distance,
\[
 \|D_n-D_l\|_\infty\le
 \underbrace{\max_{z\in E_\delta}|D_n(z)-D_l(z)|}_{\text{finitely many pairs}}
 +\underbrace{\omega(D_n,\delta)+\omega(D_l,\delta)}_{\text{two changes of endpoints}} .
\]
By Proposition~\ref{prop:tor}, for each $\epsilon>0$ we can
first take $\delta$ so small that either modulus exceeds
$\epsilon$ with probability at most $\epsilon$ for all large
indices, by a union bound. With this net fixed, the first term
converges to zero in probability as $n,l\to\infty$. Hence the
subsequence is Cauchy in probability in the uniform norm.
Completeness for convergence in probability of random elements
of the space of continuous functions gives a limit on this
same probability space.

\step{A common subsequence for the frequencies}
Extract diagonally at $s\lambda_n$ over positive rationals $s$,
including the deterministic ratios $b(s\lambda_n)/b(\lambda_n)$
bounded above and away from zero by \eqref{eq:concavity}.
This gives convergence in probability in units $b(\lambda_n)$.
At step $j$ of a further deterministic extraction make the
probability of uniform error above $2^{-j}$ at any of the first
$j$ parameters at most $2^{-j}$. Almost surely all these limits
hold simultaneously. They are measurable in the original field
and, by Proposition~\ref{prop:tor} and positivity of the limiting
ratios, are geodesic metrics inducing the flat topology.

\step{All positive frequencies}
Fix $[1/m,m]$ for an integer $m\ge2$. The target used for
$A_{s\lambda_n}$ varies with $s$, so concavity does not apply
to this expression directly. Hold the target radius fixed and put
\[
 J_n(s,x,y)=-\frac{1}{b(\lambda_n)}
   \log\E_x\exp\big(-s\lambda_n A_{\tau_{\ba(y,\lambda_n^{-\kappa})}}\big).
\]
The ratio of the radii lies in $[m^{-\kappa},m^\kappa]$.
The near-target estimate is uniform since
$m\lambda_n(\lambda_n^{-\kappa})^\eta\to0$. Changing the radius
therefore costs $O_m(1)$ before dividing by $b(\lambda_n)$.
Together with \eqref{eq:res} this gives almost surely
\[
 \sup_{1/m\le s\le m}
 \big\|J_n(s,\cdot,\cdot)-H^{\rm tor}_{s\lambda_n}/b(\lambda_n)\big\|_\infty
 \longrightarrow 0 .
\]
Each $J_n$ is concave and nondecreasing in $s$. For $s'\ge s$
in this interval \eqref{eq:concavity} gives, at every pair,
\[
 0\le J_n(s')-J_n(s)\le\frac{s'-s}{s}J_n(s)
                     \le m(s'-s)J_n(m).
\]
Since $m$ is rational, $\|J_n(m)\|_\infty$ stays bounded.
The common modulus and a finite rational mesh give uniform
convergence in $s,x,y$. The limit is concave and nondecreasing
in $s$. Uniform convergence as rational parameters approach $s$
preserves the triangle inequality and, by compactness, the
midpoint property. Comparison with
$M_1$ by \eqref{eq:concavity} gives separation and the flat
topology. Thus the limit is a geodesic metric for every $s>0$.
\end{proof}

\Part{II}{Identifying the limiting metric}
\Sec{Joint limits as local length metrics}\label{sec:joint}

Suppose we change the field by a constant $c$ on a disk, leaving
the change outside the disk unspecified. For a path that stays in
the disk, we would like to know the new length. Changing the
frequency from $s$ to $s e^{\gamma c}$ will give exactly that
length. It takes more work to show that this change multiplies
the old length by $e^{\xi c}$. We first establish the local
frequency rule and a bound on how far its normalization can
deviate from a power.

Fix a deterministic sequence $(\lambda_j)$ furnished by
Proposition~\ref{prop:strong} and write
$M_s(h)$ for the limiting torus metric. All probability-one
assertions about the limits are for this choice of sequence.
Pass to a further deterministic subsequence so that
\[
 \Phi(s)=\lim_j b(s\lambda_j)/b(\lambda_j)
\]
exists locally uniformly for $s>0$. Indeed \eqref{eq:concavity}
bounds the ratios on compact intervals and makes their logarithms
$1$-Lipschitz in $\log s$. This deterministic profile need not
yet be a power of $s$. Since
$b(s\lambda_j)\to\infty$ for every $s>0$, dividing \eqref{eq:power}
by $b(s\lambda_j)$ at base frequency $s\lambda_j$ gives, together
with \eqref{eq:concavity},
\begin{equation}\label{eq:Bbounds}
 u\le \Phi(su)/\Phi(s)\le C u^\delta\quad(0<u\le1),\qquad \Phi(1)=1 .
\end{equation}
The constants in this estimate are independent of the subsequence.

\Sub{Locality and comparison before homogeneity}\label{sec:order}
The full torus kernel is a density against a measure that changes
with the field. To compare two kernels we must first express
both integrals against the same measure.

Fix the original speed measure $\mu$ and a continuous positive
multiplier $w$ on the torus. Write $g_{\lambda,w}$ for the full
resolvent kernel relative to $w\mu$. Apply the resolvent to $f/w$
for bounded nonnegative $f$. Changing back to Brownian time gives
\[
 \int g_{\lambda,w}(x,y) f(y)\,\mu(\dd y)
 =\E_x\!\int_0^\infty
    \exp\!\left(-\lambda\int_0^u w(B_v)\,\dd A_v\right)
    f(B_u)\,\dd A_u .
\]
The right side is bounded by $\|f\|_\infty/(\lambda\min w)$.
Only the discount still involves $w$. Consequently
$0<w_1\le w_2$ implies $g_{\lambda,w_1}\ge g_{\lambda,w_2}$
off the diagonal, first against test functions and then pointwise
by continuity and full support.

Here the kernel versions work for every such $w$ on the same
event. Indeed the clock remains strict and increasing,
and the power mass bound persists under multiplication by $w$.
The stopped equation and centered inverse in
Section~\ref{sec:spectral} therefore give continuous
transition kernels for all starts. On each fixed
annulus the clock dominates $\min w$ times the original clock.
The separated-set estimate of Lemma~\ref{lem:small} gives
integrability of the heat kernel at zero locally uniformly off
the diagonal, and exponential discount handles large times.
These are deterministic arguments at a fixed sample. The bounds
may depend on the sample and on the bounds on $w$ and $1/w$.

\paragraph{One event for all continuous changes of field.}
Adding a constant $c$ to $g$ replaces $\lambda$ in its resolvent
by $e^{\gamma c}\lambda$, by the preceding formula. Thus whenever
the joint limit exists for $g$, it exists for every constant
addition and
\begin{equation}\label{eq:freqshift}
 M_s(g+c)=M_{s e^{\gamma c}}(g).
\end{equation}
Start with the zero-mean field $h$. Apply Gaussian
quasi-invariance to a countable uniformly dense family of smooth
mean-zero shifts, including zero. On one event the joint limit
and the conclusions of Proposition~\ref{prop:strong} hold after
each such shift, hence also after adding any constant to it.
For every resulting field $g$, concavity and nonnegativity of
the limiting costs give
\begin{equation}\label{eq:lip}
 \min(1,u)\,M_s(g)\le M_{su}(g)\le\max(1,u)\,M_s(g)
 \qquad (s,u>0).
\end{equation}

Now fix any continuous $f$. Choose shifts $f_m$ from the enlarged
family with $\|f_m-f\|_\infty\le\epsilon_m\downarrow0$. The two
costs obtained from $h+f_m\pm\epsilon_m$ bound the cost for
$h+f$. Their normalized limits are
$M_{s\exp(\pm\gamma\epsilon_m)}(h+f_m)$. By \eqref{eq:lip}
their difference is at most $e^{2\gamma\epsilon_m}-1$ times
the smaller one. Both are bounded uniformly on compact
$s$-intervals by comparison with the original field at a larger
fixed frequency. Taking $j\to\infty$ first in these two bounds
shows that the normalized costs for $h+f$ are uniformly Cauchy
on each such interval and all pairs. The limit is also the
locally uniform limit of $M_s(h+f_m)$. It satisfies
\eqref{eq:lip}, is comparable to $M_s(h)$ and is geodesic by
the closed midpoint condition on a compact space.

This argument holds sample by sample for every continuous $f$,
including one chosen from the field. It also gives the same
conclusions for the law $\PP^+$ obtained by adding an independent
standard Gaussian constant. We will use that law in
Section~\ref{sec:surgery} to allow smooth shifts of arbitrary mean.

\paragraph{Reading a length from a killed kernel.}
Fix a disk $V$ in a flat chart and $K\Subset V$ compact. For
$g=h+f$ and $s>0$, the $M_s(g)$-distance from $K$ to $\partial V$
is positive. This gives a quantitative reason why killing has
little effect on sufficiently short trips. Cover $\partial V$
by polynomially many balls of radius $(s\lambda_j)^{-\kappa}$
centered on it, with $\kappa$ as in Lemma~\ref{lem:small}.
The discount up to exit is bounded in expectation by the sum
of the discounted probabilities of hitting these balls. By the
full torus convergence and \eqref{eq:res}, each hitting cost
is at least $b(\lambda_j)(M_s(g)(K,\partial V)-o(1))$ uniformly in the
starting point in $K$. Since $\log\lambda_j=o(b(\lambda_j))$, the exit
discount is at most $e^{-c b(\lambda_j)}$ for all large $j$, for some
sample-dependent $c>0$.

The full resolvent at frequency one is bounded between $\partial V$
and $K$. Stopping at exit therefore gives, off the diagonal on $K^2$,
\[
 0\le g^{\rm tor}_{s\lambda_j,g}-g^V_{s\lambda_j,g}
       \le C_g\exp(-c b(\lambda_j)).
\]
On a neighborhood of the compact diagonal,
$H^{\rm tor}_{s\lambda_j,g}<cb(\lambda_j)/2$ for all large $j$, by
continuity of $M_s(g)$ and uniform convergence. There the two
Green kernels have ratio tending uniformly to one off the
diagonal. Thus on this neighborhood
\[
 H^V_{s\lambda_j,g}/b(\lambda_j)\ \longrightarrow\ M_s(g)
\]
uniformly, including the diagonal by convention. We may use
a common neighborhood for $s$ in a compact interval and
$\|f\|_\infty$ bounded. For the exit discount compare with the
original clock at the smallest allowed multiplier. For the
upper bound on the short-trip cost compare with the largest.
This uses only convergence at the two bounding frequencies.

For a continuous path in an open set, subdivide into pieces
contained in smaller disks and use partitions fine enough for
this local agreement. Refinement can only increase metric
partition sums, so such partitions recover the whole length,
including infinite length. In particular a constant change
on the open set changes lengths there by \eqref{eq:freqshift}.
More generally, if a continuous clock multiplier lies in
$[u,v]$ there, the new length at frequency $s$ lies between
the old lengths at $su$ and $sv$, by comparison of killed
kernels. The same holds on a closed set for paths in it. Allow
an arbitrarily small slack in $u,v$ on a neighborhood of the
path and use \eqref{eq:lip} to remove it. This covers paths
touching the boundaries of the supports of our later shifts.

\Sub{Transferring the length rule to planar charts}
How do we assign a length to a planar path using the torus
limits? Embed a disk containing the path and a buffer into
a flat torus chart by a fixed similarity $\psi(w)=z+rw$.
Couple the planar and torus fields by matching their Dirichlet
parts on the buffer, as in Section~\ref{sec:local}. The remaining
difference is continuous on the smaller closed disk. Extend
this difference to the torus, including the constant coordinate
term, so that the modified torus field $g$ satisfies
$g\circ\psi+Q\log r=h$ there. This is allowed by the common
event for continuous shifts.

By \eqref{eq:similar}, the planar killed costs in the disk
are exactly the corresponding torus killed costs at the same
frequency. On each compact subset, their normalized limits
near the diagonal thus agree with the pullback of the ambient
torus metric. The same argument applies in every smaller disk.
Two embeddings therefore give identical lengths on their
overlap, by using the same killed costs on small disks in the
overlap and subdividing the path. We write $\mathcal L_s^h(P)$
for the resulting length, using the same notation on the torus,
and $M_s(h;x,y;O)$ for the infimum of these lengths over paths
in $O$ from $x$ to $y$. We suppress the field argument when
clear. On the torus this recovers the original internal distances.

For later rescalings it is useful to leave a constant $c$ out
of the new coordinate field. For $\psi$ mapping unit coordinates
to physical coordinates as above, the rule is
\begin{equation}\label{eq:phase}
 \mathcal L_s^g(\psi P)
   =\mathcal L_{s r^a e^{\gamma c}}^{\,g\circ\psi-c}(P).
\end{equation}
Indeed \eqref{eq:similar} includes $Q\log r$ in the field.
Removing this term and $c$ moves the frequency by
$\exp(\gamma Q\log r+\gamma c)$, by \eqref{eq:freqshift}.
This computation applies on short pairs first and hence on paths.
In particular it works when both charts are planar.

Use a countable exhaustion by buffered disks and all their
rational subdisks. In each coupling we need only the torus event for
the countable dense family of shifts, the continuous difference
on the closed disk and the transported measure identity of
Section~\ref{sec:local}. Each has conditional probability one
given almost every planar sample. Intersect these countably many
conditions on the planar sample to obtain a measurable set
$\Gamma$ of full law. For each sample in $\Gamma$ the preceding
deterministic arguments work for all $s>0$ and every continuous
addition. A change defined only on an open set can be extended
from each smaller closed disk separately. No choice of a torus
extension enters the length rule.

For any additional fixed deterministic similarity, intersect
also with the event for its image charts and measure identity.
On this full set \eqref{eq:phase} holds for all $s>0$, all
continuous additions and all $c$, even when chosen from the
field. We do not need a simultaneous assertion over similarities.

\paragraph{A single measurable rule.}
We detail why the internal distances just constructed are
functions of the restricted distribution, including when
the continuous addition depends on it. There are two steps.
First recover small distances from that distribution. Then
compute the infimum over paths using countably many chains.

In a rational disk $V$, use the local chaos of
Section~\ref{sec:local}. To make the circle averages Borel
functions of a distribution, one may approximate each averaging
circle by smooth radial densities in shrinking collars, testing
first at a countable dense set of centers and extending by
continuity. For the prescribed radii these recover the continuous
circle averages almost surely, since a radial smoothing is an
average of nearby circle averages. The same is true after every
continuous addition. Use only circles inside $V$ on each compact
exhaustion, omitting the finitely many initial radii that do not
fit. Vague limits against the fixed countable family of tests
therefore give a local Borel rule for $\mu$.

Apply the inverse series of Section~\ref{sec:local} to the
correction term in \eqref{eq:green}. Each partial sum pairs
two Green rows by integration against products of $\mu$.
These are finite Borel integrals by the $L^2$ row bounds.
Consequently
\[
 d_{s,V}(x,y)=\limsup_j H^V_{s\lambda_j}(x,y)/b(\lambda_j)
\]
is jointly measurable in the restricted field, $s$ and the
endpoints. One may assign default values for failed limits or
invalid measures, with finiteness and a power mass bound tested
on rational balls. On our common event, $d_{s,V}$ agrees near
the diagonal on each compact subset with the continuous ambient
metric in the chosen embedding. Only these short pairs will
enter the construction.

\paragraph{Computing intrinsic distances from short links.}
Let $d$ be a jointly Borel cost that agrees, near the diagonal of each
compact subset of $V$, with a metric $d_0$ inducing the
Euclidean topology there. Here $d=d_{s,V}$ and $d_0$ is the
ambient metric pulled back to $V$. Let $K\subset V$ be a finite
union of closed squares of positive side length with rational
vertices. For $x,y\in K$ write $d_K(x,y)$ for the infimum of
$d_0$-lengths of continuous paths in $K$ from $x$ to $y$,
possibly infinite. Then
\begin{equation}\label{eq:chainlimit}
 d_K(x,y)=\lim_{m\to\infty}
   \inf_{x=x_0,\ldots,x_l=y}
        \sum_{i=1}^l d(x_{i-1},x_i),
 \quad |x_i-x_{i-1}|<1/m,\quad x_1,\ldots,x_{l-1}\in K\cap\Q^2 .
\end{equation}
Each infimum is countable. For large $m$ every link costs its
$d_0$-distance and the strict step bound lets us approximate
arbitrary intermediate points by rational ones in $K$.
Subdividing any path shows that the limit is at most $d_K$.

Conversely, if the limit is finite, choose chains whose sums
tend to it. Use cumulative cost as time and extend the resulting
step paths by constants to a common bounded interval.
Their maximum jump in $d_0$ tends to zero by uniform continuity.
At times $u,v$ the $d_0$-distance between the values is at most
$|u-v|$ plus twice that maximum. Compactness gives a subsequence
converging at rational times. Extend the limit to a $1$-Lipschitz
path in $K$. It starts at $x$ and equals $y$ from the limiting
cost onwards. Its length is at most that cost, proving
\eqref{eq:chainlimit}.

Every compact path image in $V$ fits in one such $K$.
Taking the countable infimum over these sets gives the internal
distance in $V$. In an arbitrary deterministic open set $O$,
subdivide paths among rational disks relatively compact in $O$.
In successive overlaps we can use rational intermediate endpoints
without changing the infimum. Indeed nearby points in a smaller
disk can be joined there at arbitrarily small cost by short
ambient geodesics. This also proves continuity in the endpoints
within each component. The resulting countable rule uses only
the field on $O$ and is jointly Borel in the field and $s$.
In particular it applies when $O$ is the whole plane or the
torus. Rational evaluations determine the continuous metric
in the local uniform topology. We spell out the extension to
a metric-valued map in Section~\ref{sec:time}.

\begin{lemma}[Uniform local bounds]\label{lem:reg}
Let $V$ be a fixed round annulus, $K\Subset V$ a closed
subannulus and $h$ the circle-pinned whole-plane field. There
are $p_*>1$ and $0<z<1$ such that for every $\epsilon>0$ one
can choose $C_*<\infty$ with the following property. For each
deterministic $s>0$, with probability at least $1-\epsilon$,
\begin{equation}\label{eq:reg}
 C_*^{-1}|v-w|^{p_*}\le M_s(v,w;V)/\Phi(s)
                 \le C_*|v-w|^z,\qquad v,w\in K .
\end{equation}
The constant is independent of $s$ and of the subsequence.
The same conclusion holds on compact subsets of disks and
for the full distances on the torus, using flat distance there.
On the same event one may multiply $C_*$ by $e^{\gamma H}$ to
allow all continuous perturbations bounded by $H$ on the
domain of the internal distance, or on the whole torus for
the full distance. The exponent $p_*$ is unrelated to the heat
exponent $p$.
\end{lemma}
\begin{proof}
For the full torus use \eqref{eq:holder} at $s\lambda_j$ in
the proof of Proposition~\ref{prop:tor}. After division by
$b(s\lambda_j)$ the costs converge almost surely to $M_s/\Phi(s)$.
Choose $p_*$ at least as large as the lower-bound exponent there
and $z$ at most as large as the upper-bound exponent. By tightness
we can bound the random constants by a deterministic number
with probability at least $1-\epsilon$ for all sufficiently large
$j$, for this fixed $s$. The number is independent of $s$ and
the sequence. With probability at least $1-\epsilon$ this happens
for infinitely many $j$. Passing to the limit on those indices
removes the additive errors. The perturbation assertion follows
from the length comparison and \eqref{eq:lip}.

Embed the annulus with a buffer in the torus, matching the
fields as above. With arbitrarily high probability the required
continuous correction, including the fixed coordinate term, is
bounded by a deterministic constant. Extend it without increasing
the bound. The torus estimates thus apply to the modified ambient
distance, with the fixed Euclidean scale factor absorbed in $C_*$.
Its lower bound passes directly to the internal distance. For
nearby points of $K$ the ambient upper bound is smaller than the
lower bound for a trip to $\partial V$. An ambient geodesic
therefore stays in $V$. More distant pairs can be joined using a
bounded number of short links in a slightly larger compact
subannulus. The same argument works in a disk. For translates
of the pair $K\Subset V$ inside one buffered disk the same
correction bound and geometric constants suffice. The probability
bound is for each deterministic frequency separately.
\end{proof}

\Sub{Annular tests at a frequency chosen from circle averages}
When we zoom in on an annulus, the frequency in
\eqref{eq:phase} depends on the field. We cannot simply insert
this random value into Lemma~\ref{lem:reg}. We will condition
on the centered circle averages, leaving the angular field
unchanged in law. A fresh radial part will let us use the
estimate at a fixed frequency. We then compare back to the
original field by a bounded change of clock.

Let $h^p$ be a whole-plane GFF pinned by its radius-one
average at the origin. Fix a deterministic center $w$ and
$r_1>\cdots>r_n>0$ with $r_{k+1}/r_k\le1/128$. Put
\[
 \mathcal U=\{1/5<|z|<5\},\qquad
 g_k=h^p(w+r_k\cdot)-h^p_{r_k}(w).
\]
Each $g_k$ has the pinned law. Write
\[
 B_t^w=h^p_{e^{-t}}(w)-h^p_1(w),\qquad
 \mathcal B_w=\sigma(B_t^w:t\in\R).
\]
By orthogonality of radial and mean-zero angular functions
for the Dirichlet energy and the circle-averaged log covariance,
$B^w$ is a two-sided Brownian motion independent of the entire
angular field about $w$. This statement concerns increments
relative to radius one. We do not condition on $h^p_1(w)$ itself.

\begin{lemma}[Annular tests with radial parameters]\label{lem:radtests}
Given $A_1>0$, there are $H<\infty$ and $0<p_1<1$ with the
following property. For each $k$ let $\mathcal G_k(t)$ be a test
of the restriction to $\mathcal U$, jointly measurable in the
field and a parameter $t$, with success probability at least
$p_1$ under the pinned law for every deterministic $t$.
Let $T_k$ be $\mathcal B_w$-measurable parameters.
Fix also a measurable set of whole-plane fields of full pinned
law. Outside an event of probability at most $C e^{-A_1 n}$,
for at least $n/2$ indices there exists a whole-plane field
$\widetilde g_k$ in this set passing $\mathcal G_k(T_k)$ such
that $g_k-\widetilde g_k$ is continuous on the plane and bounded
in absolute value by $H$.
\end{lemma}
\begin{proof}
Write $g_k=Y_k+R_k$ on $\mathcal U$ for the angular and radial
parts. With $t_k=\log(1/r_k)$, $a_1=\log 5$ and $|t|\le a_1$,
\[
 R_k(e^{-t})=B^w_{t_k+t}-B^w_{t_k}.
\]
Here $R_k(r)$ denotes the value at radius $r$. The intervals
$[t_k-a_1,t_k+a_1]$ are disjoint. Hence the $R_k$ are independent
with the same law. Choose $H$ so large that fewer than $n/4$
of their sup norms exceed $H/2$ except with probability
$C e^{-A_1 n}$. This follows by summing the binomial bound
over subsets of size $\lceil n/4\rceil$.

\step{Conditioning on the radii}
Condition on $\mathcal B_w$. For each $k$ the parameter is now
fixed. Give the angular restriction $Y_k$ a success if, over an
independent copy $R'$ of the radial path pinned at log radius
zero, the event
\[
 \|R'\|_\infty\le H/2,\qquad
 Y_k+R'\text{ passes }\mathcal G_k(T_k)
\]
has probability greater than $1/2$. This is a measurable test of
the angular restriction by integration over the fresh path.
Conditionally on $\mathcal B_w$, $Y_k+R'$ has the pinned law
on $\mathcal U$. The conditional probability that the angular
test fails is consequently at most
\[
 p_{\rm bad}=2\big(1-p_1+\PP[\|R'\|_\infty>H/2]\big).
\]
Only this marginal bound uses the fresh path. We still have
to count successes for the dependent angular restrictions.

\step{Counting angular successes}
The centered radial process is independent of the joint
angular law. After conditioning, the angular events need
not be independent of one another. We use the elementary
Gaussian product inequality in Lemma~\ref{lem:purgaussian}. Its proof uses only the heat equation for finite
Gaussian vectors and approximation. Compare the annular
estimate for field events in \cite[Lemma 3.1]{Local}.

In log-radius coordinates the angular field has independent
sine and cosine modes of orders $m\ge1$. Each has covariance
proportional to $e^{-m|t-u|}$, by expanding the logarithmic
covariance in the angular difference. These modes on the
interval $[t_k-a_1,t_k+a_1]$ generate the $k$-th angular
restriction. Indeed one can use rational times for each
continuous mode and Fourier expansion of smooth tests. For two
such intervals separated by a gap $d>0$, linear observables
of one mode have absolute correlation at most $e^{-md}$.
To see this, condition at the two adjacent endpoints. By the
exponential covariance the residuals of the two linear
observables after projection on their respective endpoints
are uncorrelated across the gap and with both endpoints.
The two endpoint projections have correlation bounded by
$e^{-md}$. Independence of the modes and Cauchy--Schwarz
give the bound $e^{-d}$ for the two blocks.

The gap for $i\ne j$ is at least
$|i-j|\log128-2\log5\ge\log(128/25)$. The resulting correlation
bounds have row sums bounded by an absolute constant $P_0$,
including the diagonal. Applied to failure indicators,
Lemma~\ref{lem:purgaussian} bounds the conditional probability
of at least $n/4$ failures by
\[
 2^n p_{\rm bad}^{\,n/(4P_0)}.
\]
Here we summed over subsets of $\lceil n/4\rceil$ indices.
Increase $H$ and choose $p_1$ close enough to one that this
is at most $e^{-A_1n}$, uniformly in the specified parameters.
Integrating and discarding the indices with
$\|R_k\|_\infty>H/2$ leaves at least $n/2$ successes outside
the claimed exceptional event.

\step{Producing a whole-plane witness}
A restriction passing a test need not by itself supply the
whole-plane identities we want to use. For each $k$ construct
the extension before selecting a successful fresh path. In the
log-radius variable of $g_k$, set $W(t)=B^w_{t_k+t}-B^w_{t_k}$
and write $W'(t)=R'(e^{-t})$ on $[-a_1,a_1]$, so
$W(0)=W'(0)=0$. Replace $W$ by
\[
 \widetilde W(t)=
 \begin{cases}
   W'(t), & |t|\le a_1,\\
   W'(a_1)+W(t)-W(a_1), & t>a_1,\\
   W'(-a_1)+W(t)-W(-a_1), & t<-a_1 .
 \end{cases}
\]
Keep the entire angular field. Under the joint law of the
original field and the fresh path, the resulting field has
the pinned whole-plane law. Indeed the two exterior increment
processes are independent of the replacement and each other,
and the angular projection is independent of them all.
By Fubini, for almost every original field, almost every fresh
choice gives a field in the prescribed full set. This assertion
holds simultaneously for the finite list of indices. The full
set is fixed in advance. In our applications we take it inside
$\Gamma$, where the identities hold at every frequency and for
every continuous addition. Evaluating those identities at the
random $T_k$ therefore creates no new exceptional set.

For each retained index the successful fresh choices have
probability greater than $1/2$, so one can take a successful
choice in this full set. The radial difference is bounded by
$H$ on $[-a_1,a_1]$ and constant beyond either end. In spatial
coordinates it extends continuously through the origin. This
gives the required witness. The exceptional event was defined
by the measurable angular tests, radial bounds and the Fubini
exception, so no measurable selection of witnesses is needed.
\end{proof}

\Sub{A normalization estimate uniform in the starting frequency}
The next step compares two frequencies whose ratio may be
very small. On the same annular cover we estimate the length
of a trip in one metric by paying for it in the other. We do
this in both directions, using the established LQG metric $D_h$
for its known scaling under constant additions to the field.

\begin{lemma}\label{lem:profile}
There are $C,m<\infty$ independent of the subsequence such that for every $s>0$ and $0<u\le1$,
\begin{equation}\label{eq:profile}
 C^{-1}(1+|\log u|)^{-m}
 \le \frac{\Phi(su)}{\Phi(s)u^q}\le C(1+|\log u|)^m .
\end{equation}
\end{lemma}
\begin{proof}
Put $F(s)=\Phi(s)s^{-q}$. We claim that for some $0<l_1<l_2<1$
and all large $L$, uniformly for $s>0$,
\begin{equation}\label{eq:profile_recur}
 c\inf_{l_1L\le v\le l_2L} F(se^{-v})\le F(s)
 \le C\sup_{l_1L\le v\le l_2L} F(se^{-v}).
\end{equation}
This will let us traverse a fixed fraction of the interval of
log frequencies at each comparison. The inequalities are
deterministic. For each fixed $s,L$ it suffices to prove them
on an event of positive probability, with constants independent
of $s,L$.

Take $h=h^p$, $U=B(0,3)$, $J=\overline B(0,1)$ and distinct
fixed $x,y$ in $B(0,1/2)$. Use the internal metrics
\[
 d_s=M_s(\cdot,\cdot\,;U)/\Phi(s),\qquad
 d_D=D_h(\cdot,\cdot\,;U).
\]
On an event of probability at least $9/10$, both distances from
$x$ to $y$ exceed a deterministic $c_*>0$, and for each length
rule there is a competing path in $J$ of normalized length at
most a deterministic $C_*$. Indeed use Lemma~\ref{lem:reg}
in $U$ and $B(0,1)$, and the corresponding positivity and
finiteness for $D_h$. We can also require
$\sup_{w\in J}|h_1(w)|\le H_0$ for a fixed $H_0$ by continuity.
The moduli of both distances on $\overline B(0,2)$ at Euclidean
scale $\epsilon$ tend to zero in probability as $\epsilon\to0$,
uniformly in this marginal sense in $s$.

\step{The range of frequencies}
Choose $\nu>0$, then $\theta>0$, so small that
$\gamma(2+\nu)<a$ and $(2+\nu)^2/2>2(1+\theta)$.
Take $\tau>0$ so small that
\[
 l_1=\tau(a-\gamma(2+\nu))>0,\qquad
 l_2=(1+\theta)\tau(a+\gamma(2+\nu))<1.
\]
Use radii $r=128^{-k}$ with
$\tau L\le\log(1/r)\le(1+\theta)\tau L$.
Take a deterministic net in $J$ of mesh at most
$e^{-(1+\theta)\tau L}/4$, of size $O(e^{2(1+\theta)\tau L})$.
At each site $w$ and radius $r$ the increment $h_r(w)-h_1(w)$
is centered normal of variance $\log(1/r)$. The probability that
any of the increments exceeds $(2+\nu)\log(1/r)$ in absolute
value is at most
\[
 C L\exp\!\left\{-\tau L\big((2+\nu)^2/2-2(1+\theta)\big)\right\}.
\]
Consequently with probability tending to one the trial frequencies
at all sites and scales satisfy
\[
 T=s r^a e^{\gamma(h_r(w)-h_1(w))}
       \in[se^{-l_2L},se^{-l_1L}] .
\]

\step{The comparison on a successful annulus}
In $V=\{1/4<|z|<4\}$ use the two internal metrics $M_T/\Phi(T)$
and $D$ of the unit-chart field. For both require that the
distance between the circles of radii $1/2$ and $1$ be at
least $K_0^{-1}$, and that the diameter of the latter circle
be at most $K_0$. These tests use only the restriction to $V$.
For $M_T$ this follows from the measurable chain construction.
For $D$ use a local version of its internal distance by
\cite[Section 1.2]{GM}. In both tests countable dense evaluations
suffice by continuity. For deterministic $T$, Lemma~\ref{lem:reg}
and the metric properties of $D$ make the success probability
arbitrarily close to one, uniformly in $T$, by increasing $K_0$.

Apply Lemma~\ref{lem:radtests} separately at each site $w$.
The trial frequencies are $\mathcal B_w$-measurable. There
are at least $c_\tau L$ radii, so first take $A_1$ with
$A_1c_\tau>2(1+\theta)\tau$ and then choose $K_0$ for the
resulting $p_1$. A union bound gives a successful witness
at each site with probability tending to one. In the full set
of that lemma include agreement with the chosen local versions,
the simultaneous length comparison for $M_s$ and the Weyl rule
for $D$. These are full-law conditions on the spliced field.

Return from the witness to $g=h(w+r\cdot)-h_r(w)$. The bounded
continuous difference changes lengths by factors in
$[e^{-\gamma H},e^{\gamma H}]$ for $M_T$ and in
$[e^{-\xi H},e^{\xi H}]$ for $D$. In \eqref{eq:phase}
the physical frequency $s$ corresponds to
$T e^{\gamma h_1(w)}$ in $g$. On the event bounding $h_1$
this last change costs a bounded factor by \eqref{eq:lip}.
The corresponding scales for $d_s,d_D$ in $w+rV$ are
\[
 P_s(w,r)=\Phi(T)/\Phi(s),\qquad P_D(w,r)=(T/s)^q.
\]
For either metric the internal crossing distance is at least
$c$ times its scale and the diameter of $\partial B(w,r)$
in that annulus is at most $C$ times its scale. Here for $D$
the exact physical factor is
$r^{\xi Q}e^{\xi h_r(w)}=P_D(w,r)e^{\xi h_1(w)}$.
The scale ratio is
\[
 \frac{P_s(w,r)}{P_D(w,r)}
 =\frac{\Phi(T)/T^q}{\Phi(s)/s^q}=\frac{F(T)}{F(s)} .
\]

\step{Summing either way}
Choose one successful radius at each site. The half-balls
$B(w,r/2)$ cover $J$ by the mesh bound. Along either competing path
choose such a half-ball at the current point, then follow the
path up to the first exit of its radius-$r$ ball. Repeat until
the end or until there is no further exit. The number of steps
is finite by uniform continuity and positive minimum step
displacement. Each completed step contains a crossing between
the two circles in the corresponding annulus, as seen by taking
the last visit to the inner circle before the exit. Thus the
sum of the corresponding $P_s$ or $P_D$ for the completed steps
in this metric is at most
$C C_*$.

In the other metric we need only the diameters of a chain of
circles. The completed closed balls have connected union since
successive balls share an exit point. Discard contained balls
and duplicates without changing their union. Two remaining
intersecting balls have intersecting boundary circles. Hence
there is a simple chain of circles from a ball containing $x$
to one containing the last completed exit. There is at least
one completed step for large $L$, since $x\ne y$. The two end
gaps, including the unfinished step, are at most $4e^{-\tau L}$
in Euclidean distance. With probability tending to one their
combined cost is at most $c_*/2$ in either metric by the moduli
of continuity. The annuli lie in $U$ for large $L$, so we
can bound the rest of the cost in $U$ by summing their internal
circle diameters.

All events used here have positive intersection probability
for each sufficiently large $L$. Starting with the
$d_D$ competitor gives $c_*/2\le C C_*\sup F(T)/F(s)$
where the supremum is over the prescribed frequency interval.
Starting with the $d_s$ competitor gives
$c_*/2\le C C_* F(s)/\inf F(T)$. These are deterministic
inequalities and prove \eqref{eq:profile_recur}.

For the upper comparison of $F(s)$ to $F(se^{-L})$ take
a maximizing $v$ and restart at $se^{-v}$ with length $L-v$.
The remainder contracts by a factor at most $1-l_1$.
For the lower comparison use minimizers. After $O(\log(2+L))$
steps the remainder is bounded, where \eqref{eq:Bbounds}
suffices. The product of the fixed comparison factors is bounded
by a power of $1+L$ up to a constant. Taking $L=|\log u|$
proves \eqref{eq:profile}.
\end{proof}

\Sec{A local modification for two frequencies}\label{sec:surgery}
Fix the deterministic subsequence of Section~\ref{sec:joint} and
a frequency ratio $a_0>0$, $a_0\ne1$. We keep $a=\gamma Q$ for the
coordinate exponent. On the unit flat torus let $\mathbb P^+$ be
the law of the zero-mean field plus an independent standard Gaussian
constant, and set
\begin{equation}\label{eq:Cstar}
 C_0=\operatorname*{ess\,sup}_{h\sim\mathbb P^+}
      \sup_{x\ne y}\frac{M_{a_0}(h;x,y)}{M_1(h;x,y)}.
\end{equation}
The inner supremum can be taken over a countable dense set of
distinct pairs by continuity. By \eqref{eq:lip} it is at most
$\max(1,a_0)$. We prove $C_0\le a_0^q$. Suppose instead that
$C_0>a_0^q$ and choose
\[
 a_0^q<c_1<c_2<C_0.
\]
In this section and Section~\ref{sec:sharp} write $M=M_1(h)$ and
$\widetilde M=M_{a_0}(h)$. If $\widetilde M(x,y)$ nearly
attains $C_0 M(x,y)$, there is little room for a strict inequality
along an $M$-geodesic from $x$ to $y$. Indeed, for any partition
of the geodesic at points $x=x_0,\ldots,x_k=y$,
\[
 0\le\sum_{i=1}^k\big(C_0 M(x_{i-1},x_i)-\widetilde M(x_{i-1},x_i)\big)
       \le C_0M(x,y)-\widetilde M(x,y)
\]
almost surely. The upper bound is the triangle inequality for $\widetilde M$.

We will change the field on a small portion of the geodesic so
that \emph{every} new minimizing path has a subarc with a definite
deficit at the scale of the modification. We choose the change from
a finite list in each cell. Gaussian quasi-invariance then makes
$\widetilde M\le C_0M$ available on a common event for the original field
and all the translated fields in this countable construction.
Section~\ref{sec:sharp} will compare the expected deficits with
the lengths of the original portions.

The comparison by shifts is related to the argument of
\cite[Sections 4--5]{DGunique}. There, one builds events with
suitable pairs of points and counts collections of disjoint
balls under simultaneous shifts. Here the two metrics come from
the same family $M_s$. In each annulus satisfying the bounds
below, multiplying a finite list of ratios will supply a pair
of neighboring frequencies at which we gain. We can then shift
one cell at a time and sum with arclength weights.

\Sub{Regularity required in one annulus}
Use unit coordinates in a small torus chart $w\mapsto z_0+rw$.
All sets in the local argument are expressed in these coordinates.
Let
\[
 V=\{1/4<|w|<4\},\qquad K=\{1/2\le |w|\le 3\}.
\]
For each $s>0$ let $d_s$ be the internal metric of $M_s(h)$
in this copy of $V$. In particular $d_1$ bounds the ambient $M$
from above. A lower bound on $d_1$ for a pair of points controls
the length of any path joining them in $V$. To use it on a path
that may leave $V$, we first stop the path at a smaller circle.
We will repeatedly use this distinction.

Take $R_0>1$ and the exponents $p_*,z$ of Lemma~\ref{lem:reg}.
Let $J\ge2$ be an integer to be chosen. Put
\[
 \upsilon=\max(a_0,1/a_0)>1,\qquad
 u_i=J^{-P}\upsilon^{-i},\quad 0\le i\le J,
\]
where $Pq>p_*+3$. For a common scale $S>0$ we assume
\begin{align}
 R_0^{-1}|v-w|^{p_*} &\le d_1(v,w)/S\le R_0|v-w|^z ,
       \label{eq:gbase}\\
 R_0^{-1}u_i^q(1+|\log u_i|)^{-m}|v-w|^{p_*}
 &\le d_{u_i}(v,w)/S
 \le R_0 u_i^q(1+|\log u_i|)^m |v-w|^z,\quad i=0,J.
       \label{eq:gend}
\end{align}
These inequalities are for all $v,w\in K$, with $m$ from
\eqref{eq:profile}. Only the end frequencies $u_0,u_J$ need
quantitative estimates here. If every adjacent ratio of the connecting
distances violated the desired inequality, multiplying the ratios
would give an exponential discrepancy in $J$. The logarithmic factors
at the two ends cost at most a polynomial in $J$.

We will lower the clock along two disjoint portions of an old
geodesic, called the arms below. A final frequency $v_*>0$ will
make travel along either arm cheap. At this frequency we assume
\begin{equation}\label{eq:gwire}
 R_0^{-1}|v-w|^{p_*}\le d_{v_*}(v,w)/S_*\le R_0 |v-w|^z,\quad
 0<S_*\le R_0 v_*^\delta S.
\end{equation}
Again $v,w\in K$. Here $\delta$ is the exponent of
\eqref{eq:Bbounds} and $S_*$ may depend on the cell. We choose $R_0$ first. The integer
$J$ and the widths of the modified regions may depend on $R_0$.
Only then do we choose $v_*<u_J\min(1,1/a_0)$.

We work on the common full-probability event for the comparisons of
Section~\ref{sec:order}. In particular, on a path where
$u\le e^{\gamma f}\le v$, its length in $M_s(h+f)$ lies between
its old lengths in $M_{su}(h)$ and $M_{sv}(h)$. This applies
also to paths in closed sets. No exact scaling rule for these
lengths has been assumed.

\begin{lemma}[Local deficit]\label{lem:surgery}
Fix $a_0,C_0,c_1,c_2$ as above and $R_0>1$. With the exponents
$p_*,z,m,\delta,P$ fixed, one can choose $J,v_*$, constants
$C<\infty$, $\eta>0$ and a finite family $\mathcal F$ of smooth
functions $f\le0$ supported in the interior of $K$ as follows.
All these choices, including the deficit $\eta$, may depend on
the listed parameters. They are independent of the cell, the
field, the admissible scales $S,S_*$ and the endpoints.
Suppose \eqref{eq:gbase}--\eqref{eq:gwire} hold and an
$M$-geodesic from $x$ to $y$ meets $B(0,1/4)$, with both
endpoints outside $B(0,4)$. There exists $f\in\mathcal F$ such
that, writing $M',\widetilde M'$ for the metrics after adding the rescaled
function to the field, both conclusions below hold.
\begin{enumerate}
\item The changes in $M(x,y),\widetilde M(x,y)$ are bounded in absolute
value by $C S$.
\item Every $M'$-geodesic from $x$ to $y$ has a subarc in $K$
with endpoints $v,w$ such that
\begin{equation}\label{eq:gain}
 C_0 M'(v,w)-\widetilde M'(v,w)\ge\eta S .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Divide all distances and lengths by $S$ throughout this proof.
Thus the scale in \eqref{eq:gbase} and \eqref{eq:gend} is one
and the scale in \eqref{eq:gwire} is $S_*/S$. We first choose
the arms, then a pair of frequencies at which it is advantageous
to switch between them.

\paragraph{Two compact arms.}
Take a point $o$ of the old geodesic on the circle of radius $3/2$.
Recenter its unit-speed parameter there. For some deterministic
small $b_*>0$ the segment from $-b_*$ to $b_*$ exists and stays
inside $B(o,1/8)$. Indeed to leave this disk costs at least
$R_0^{-1}8^{-p_*}$, using \eqref{eq:gbase} up to first exit.
Take $b_*$ less than one fourth of this bound.
Choose a small deterministic $\rho_*>0$ so that $B(o,5\rho_*)$
lies inside $B(o,1/8)$ and has every point within $M$-distance
$b_*/20$ from $o$ by \eqref{eq:gbase}. From a fixed finite grid
choose a center $o'$ within $\rho_*/20$ of $o$. Fix
\[
 0<e<\min\{b_*/10,\,R_0^{-1}(\rho_*/4)^{p_*}\}.
\]
The same first-exit bound puts the points at times $\pm e$ in
$B(o,\rho_*/4)\subset B(o',\rho_*/3)$.

Thicken the two subarcs $[-b_*,-e]$ and $[e,b_*]$ to the
unions $A_-,A_+$ of the closed squares of a fixed fine grid
that meet them. These are the arms. Each is connected because
each of its squares meets the corresponding subarc. The subarcs
have Euclidean separation at least $(2e/R_0)^{1/z}$, by the
geodesic property and the upper bound in \eqref{eq:gbase}.
Take the squares small enough that the arms have Euclidean
separation at least $d_*=(2e/R_0)^{1/z}/2$ and each point of
an arm is within $M$-distance $b_*/40$ of its subarc. The number
of possible arms is finite, since the grid is fixed on $K$.

For $\omega>0$ let $F_\pm(\omega)$ be the closed Euclidean
$\omega$-neighborhoods of the arms, including the arms themselves.
For all sufficiently small deterministic $\omega$ their separation
is at least $d_*/2$, and each lies within $M$-distance $b_*/20$
of its subarc by \eqref{eq:gbase}. In particular
\[
 \diam_M\big(F_\pm(\omega)\cup\overline B(o',3\rho_*)\big)
 \le 5b_*/4 .
\]
This estimate is for \emph{one} arm at a time. Every point of the
union is within $b_*/20$ in $M$ of the corresponding half of the
geodesic segment, including $o$, and that half has length $b_*$.
Choose the grid and the upper bound on $\omega$ small enough
that all these sets lie in $B(o,1/4)$. Their closed
$1/8$-neighborhoods are then in the interior of $K$.

\paragraph{The connecting distances.}
For $0\le i\le J$ define closed disks $K_i$ centered at $o'$.
Their radii are $\rho_*(1+i/J)$ if $a_0>1$ and
$\rho_*(2-i/J)$ if $a_0<1$. Let $L_i$ be the infimum of
$M_{u_i}$-lengths of paths contained in $K_i$ joining the two
arms, with endpoints anywhere on the arms in the disk.
The infimum uses the local length rule in the unmodified field.
We claim
\begin{align}
 c u_i^q(1+|\log u_i|)^{-m}
 &\le L_i\le C u_i^q(1+|\log u_i|)^{m'},\qquad i=0,J,
      \label{eq:armlim}\\
 d_*^{p_*} R_0^{-1}u_J &\le L_i\le
       C J^{-Pq}(1+\log J)^{m'}=:E_J,\qquad 0\le i\le J .
       \label{eq:armall}
\end{align}
For the first lower bound use separation of the arms and
\eqref{eq:gend}. For the second, at \emph{every} index
the length in $M_{u_i}$ is at least $u_J$ times the length in
$M$ by \eqref{eq:lip}. The path stays in $V$, so its $M$-length
is at least $R_0^{-1}d_*^{p_*}$ by \eqref{eq:gbase}.

For $i=0,J$ write $b_i'=1+|\log u_i|$. Use the straight
segment between the two points at times $\pm e$ only to locate
a chain of points in $B(o',\rho_*/3)$ with Euclidean steps at
most $h_*=c'(b_i')^{-2m/z}$. By \eqref{eq:gend} each link admits
a path in $V$ of $M_{u_i}$-length at most
$2R_0u_i^q(b_i')^m h_*^z$. Exiting $B(o',\rho_*)$ from a link
endpoint would cost at least
$R_0^{-1}(2\rho_*/3)^{p_*}u_i^q(b_i')^{-m}$ by the same estimate
up to first exit. Choose $c'>0$ small enough that the former
bound is strictly smaller. The paths then stay in $B(o',\rho_*)$.
There are at most $C/h_*$ links, giving the first upper bound,
for example with $m'=m+2m/z$. Keep the path constructed at $u_0$.
It lies in every $K_i$ and by monotonicity its $M_{u_i}$-length
is at most its $M_{u_0}$-length. This proves the second upper
bound and gives a single competitor for all indices.

For $a_0>1$, if $L_{j-1}>c_1 L_j$ at every $1\le j\le J$,
multiplication gives $L_0/L_J>c_1^J$. For $a_0<1$, if
$L_{j+1}>c_1 L_j$ at every $0\le j<J$, it gives $L_J/L_0>c_1^J$.
In either case \eqref{eq:armlim} bounds the ratio in question by
$C J^{C'} a_0^{qJ}$, which is smaller than $c_1^J$ for large
$J$ since $c_1/a_0^q>1$. Thus for some $j$, putting $i=j-1$ in
the first case and $i=j+1$ in the second, we have
\begin{equation}\label{eq:adj}
 K_i\subset\operatorname{int} K_j,\qquad
 u_i=a_0u_j,\qquad L_i\le c_1 L_j .
\end{equation}
The direction of nesting in the definition of $K_i$ was chosen
to give this inclusion in both cases. The boundary gap is
$\rho_*/J$. We use it to interpolate smoothly without estimating
path lengths in the transition region. Fix $J$ sufficiently large
for the ratio comparison and for
\[
 E_J<b_*/100,\qquad
 2E_J<R_0^{-1}
 \min\big\{(\rho_*/(4J))^{p_*},(d_*/2)^{p_*},(1/8)^{p_*}\big\}.
\]
These choices are deterministic since $Pq>p_*+3$.

\begin{figure}[tb]
\centering\small
\setlength{\unitlength}{1pt}
\definecolor{guides}{HTML}{8A9DA7}
\definecolor{band}{HTML}{F9E7D4}
\definecolor{markband}{HTML}{A24A12}
\begin{picture}(416,112)
\color{band}
\put(262,24){\rule{59pt}{60pt}}
\color{guides}
\linethickness{.55pt}
\put(36,24){\vector(1,0){370}}
\put(36,24){\vector(0,1){80}}
\qbezier[45](36,84)(149,84)(262,84)
\qbezier[10](142,24)(142,34)(142,44)
\qbezier[26](262,24)(262,54)(262,84)
\qbezier[26](322,24)(322,54)(322,84)
\qbezier[26](382,24)(382,54)(382,84)
\color{navy}
\put(37,92){\makebox(110,12)[l]{$e^{\gamma f}$ off the collars}}
\put(11,38){\makebox(19,12)[r]{$u_j$}}
\put(11,78){\makebox(19,12)[r]{$1$}}
\put(28,5){\makebox(16,13){$0$}}
\put(96,5){\makebox(92,13){$R-\Delta_r$}}
\put(221,5){\makebox(82,13){$R-\Delta_r/2$}}
\put(281,5){\makebox(82,13){$R-\Delta_r/4$}}
\put(370,5){\makebox(24,13){$R$}}
\put(407,18){\makebox(8,12){$\varrho$}}
\color{deep}
\linethickness{1.65pt}
\put(36,44){\line(1,0){106}}
\qbezier(142,44)(174,44)(196,64)
\qbezier(196,64)(218,84)(250,84)
\put(250,84){\line(1,0){150}}
\put(69,49){\makebox(50,12){$K_i$}}
\color{markband}
\put(262,48){\makebox(60,14){$\Delta_r/4$}}
\put(229,92){\makebox(126,12){\footnotesize Unchanged clock}}
\end{picture}
\caption{A possible cutoff away from the two arm collars, drawn
schematically. Here $\varrho=|w-o'|$, $R=\operatorname{rad}(K_j)$ and
$\Delta_r=\rho_*/J$. The clock can change gradually outside $K_i$.
An arc avoiding the collars that crosses the shaded band pays
the original cost across a radial gap of $\Delta_r/4$.}
\label{fig:collar}
\end{figure}

\paragraph{Choosing the smooth change of clock.}
Put $L_{\min}=R_0^{-1}d_*^{p_*}u_J>0$. Choose a deterministic
$\epsilon>0$ so that for every $L\ge L_{\min}$,
\[
 c_1 L+4\epsilon\le c_2(L-2\epsilon),
 \qquad 2\epsilon\le L/2,
\]
and take $10\epsilon<E_J$. This is possible since $c_1<c_2$.
Write $R=\operatorname{rad}(K_j)$ and $F_\pm=F_\pm(\omega_*)$
for a width $\omega_*$ to be chosen. Let $\varphi$ be a smooth
cutoff equal to one on $K_i$ and supported in $B(o',R-\rho_*/(2J))$.
Let $\psi_\pm$ be smooth cutoffs equal to one on
$F_\pm(\omega_*/2)$ and supported in the interiors of $F_\pm$.
All cutoffs take values in $[0,1]$. They exist by compact
containment, even at corners of the arms. The two arm supports
are disjoint. Put $\psi=\psi_-+\psi_+$, $a_+=\max(1,a_0)$ and
$w_*=v_*/a_+$. Define $f$ by
\[
 \gamma f=(1-\psi)\varphi\log u_j+\psi\log w_* .
\]
Since $w_*<u_j<1$, the clock multiplier $e^{\gamma f}$ is at
most one everywhere and at most $u_j$ on $K_i$. Off the two
collar interiors it is at least $u_j$, and equals one there
outside $B(o',R-\rho_*/(2J))$. In the half-width neighborhoods
it is $w_*$. These bounds also specify what happens where a
collar meets the central disk. Figure~\ref{fig:collar} shows
why we keep an annulus with unchanged clock between the
transition and the boundary of $K_j$ away from the collars.

We need two kinds of short connections. First choose $\omega_*$
small enough for the geometric conditions above and for
\[
 2R_0\omega_*^z <
   \min\{\epsilon/a_+,\, R_0^{-1}(\rho_*/(4J))^{p_*}\}.
\]
By \eqref{eq:gbase} each point of $F_\pm$ can be joined to the
corresponding arm by a path in $V$ of $M$-length below the
left side. This costs at most $\epsilon$ in both modified
metrics by monotonicity and \eqref{eq:lip}. If the point is
within radius $R-\rho_*/(4J)$ of $o'$, this path stays in
$K_j$. An exit would contradict the second bound up to first
displacement $\rho_*/(4J)$.

Second, we want to move between any two points of the same arm
at cost at most $\epsilon$ in either modified metric. Fix a
Euclidean mesh size $h_0>0$ so small that
\[
 2R_0 h_0^z<R_0^{-1}(\omega_*/2)^{p_*}.
\]
Each arm is a connected finite union of squares. Following a
chain of adjacent squares and subdividing within each one gives
a chain on the arm of steps at most $h_0$, with at most $n_0$
links for a deterministic $n_0$ uniform over the finite list.
By \eqref{eq:gwire} each link admits a path of $M_{v_*}$-length
at most $2R_0 h_0^z S_*/S$. Leaving the half-width neighborhood
would cost at least $R_0^{-1}(\omega_*/2)^{p_*} S_*/S$.
The common scale cancels in this comparison. Both modified
lengths on these paths are bounded by their $M_{v_*}$-lengths,
since $w_*,a_0w_*\le v_*$. Now take $v_*$ small enough that
$2n_0R_0^2 h_0^z v_*^\delta\le\epsilon$, using
$S_*/S\le R_0 v_*^\delta$.

The list of grid centers, pairs of arms and indices $j$ is finite.
For each admissible geometric choice fix one set of cutoffs as
above. Include also the zero function. This defines a nonempty
family $\mathcal F$ before seeing the field.
Only the choice of its successful member depends on the geodesic.

\paragraph{Forcing the new geodesic through both collars.}
Replace the old geodesic between times $-b_*$ and $b_*$ by
travel along the arms and the common competitor in
$B(o',\rho_*)$ from \eqref{eq:armall}. On the entire competitor
the new multiplier is at most $u_j\le u_0$, so its modified
$M'$-length is at most $E_J$. The rest of the geodesic can only
decrease in cost. The saving is at least $2b_*-2\epsilon-E_J>3b_*/2$.
If an $M'$-geodesic missed one collar, all its changes would
occur in the union of the other collar and $\overline B(o',3\rho_*)$.
If it avoided this union too, its length would be unchanged. Otherwise
replace the portion between its first and last contacts with the
union by an old geodesic. This costs at most $5b_*/4$ by the
one-arm diameter estimate, and the two length rules agree on the
remaining portions. Either possibility contradicts the saving.
Thus every $M'$-geodesic hits both collars.

For the first assertion of the lemma start with a geodesic in
either modified metric. Replace the portion from first to last
contact with the support of $f$, if there is one, by a geodesic
in the corresponding old metric. The old diameter of the support
is at most $C=6^z a_+R_0$ for both metrics by \eqref{eq:gbase}
and \eqref{eq:lip}. Hence each endpoint distance decreases by
at most $C$ in the present units. Neither can increase.

\paragraph{Measuring the deficit.}
Take any $M'$-geodesic from $x$ to $y$. From the first of the
two collars it visits, take the last contact before the first
visit to the other collar. Denote the resulting segment by $\mathcal P$
and its endpoints by $v,w$. Its interior avoids both collars.
The geodesic property and the previous shortcuts give
\[
 \len_{M'}(\mathcal P)=M'(v,w)\le E_J+4\epsilon<2E_J .
\]
Here two connections take us back to the arms and two moves
along the arms reach the common competitor.

We claim that $\mathcal P$ stays within radius $R-\rho_*/(4J)$ of $o'$.
First, it must enter $B(o',R-\rho_*/(2J))$. Otherwise its
multiplier is one throughout, including its endpoints by
continuity. Since the collars are separated, the initial
segment up to Euclidean displacement $\min(d_*/2,1/8)$ lies in
$K$ and costs more than $2E_J$ by \eqref{eq:gbase}.
Next, if $\mathcal P$ also reached radius $R-\rho_*/(4J)$, it would
contain a crossing of the closed annulus between these two radii,
possibly in reverse order. On this subarc the multiplier is one.
The subarc lies in $K$ and therefore costs at least
$R_0^{-1}(\rho_*/(4J))^{p_*}>2E_J$, again impossible.
This proves the claim. In particular the two connections from
$v,w$ back to the arms can be taken inside $K_j$.

On $\mathcal P$ the multiplier is at least $u_j$. Appending the two
connections, each of $M_{u_j}$-length at most its old $M$-length,
gives a competitor for $L_j$. Thus
\[
 L_j\le\len_{M_{u_j}}(\mathcal P)+2\epsilon\le M'(v,w)+2\epsilon.
\]
For $\widetilde M'$ take the same two connections and move along the arms
to the endpoints of an arbitrary competitor for $L_i$. These
four moves cost at most $4\epsilon$. The competitor lies in
$K_i$, where $a_0e^{\gamma f}\le a_0u_j=u_i$. Taking the infimum
and using \eqref{eq:adj} gives
\[
 \widetilde M'(v,w)\le L_i+4\epsilon
 \le c_1 L_j+4\epsilon\le c_2(L_j-2\epsilon)\le c_2 M'(v,w).
\]
Since $M'(v,w)\ge L_j-2\epsilon\ge L_{\min}/2$, restoring $S$
gives \eqref{eq:gain} with $\eta=(C_0-c_2)L_{\min}/2$.
\end{proof}

\Sec{How a local improvement bounds the global ratio}\label{sec:sharp}
A change in a single small cell may save very little. We also
have no lower bound on the probability that a pair nearly attains
$C_0$. We will weight each cell by the length of the original
geodesic inside it. After translating the field we can bound this
weight by the deficit on the new geodesic. Summing over cells
will leave the probability of the near-maximizing event on both
sides of the comparison.

There are two places where the order of choices matters. The
same regularity constant must work as the list of frequencies
grows. Also, the cost of changing measure must be fixed before
we specify how close the pair is to the optimal ratio. Table~\ref{tab:ratiochoices}
records the order for fixed $a_0,C_0,c_1,c_2$ and exponents.

\begin{table}[tb]
\centering\small
\caption{Order of choices in Sections~\ref{sec:surgery}--\ref{sec:sharp}.
Each row may use the preceding rows.}
\label{tab:ratiochoices}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}p{.34\linewidth}@{\hspace{.03\linewidth}}p{.62\linewidth}@{}}
\hline
\textbf{Parameters in order} & \textbf{What they control}\\
\hline
$A_1$, then $H,p_1$, then $R_0$ &
The annular tests must survive a union bound over sites.
Four deterministic frequencies suffice for $R_0$, uniformly in $J,v_*$.\\
$b_*,\rho_*,e,d_*$, then $J$ &
The arms have positive separation. The ratio comparison in
\eqref{eq:adj} and the small upper bound on $E_J$ fix $J$.\\
$\epsilon,\omega_*,h_0,n_0$, then $v_*$ &
The width and mesh control the links before we make travel
along the arms cheap.\\
$\mathcal F$, then $L_{\rm CM}$ &
The finite list of shifts determines how large the Gaussian
pairing cutoff must be.\\
$C_3,C_4,C_5$, then $\epsilon_0$ &
The local gain, the change of measure and the overlap bound fix
the constants before the near-equality event is chosen.\\
$(x,y),d_0$, then $\alpha,s_0$ &
Choose a pair and distance interval of positive probability.
Leave room for one shift by restricting to a smaller event
and sufficiently small cells.\\
\hline
\end{tabular}
\end{table}

\Sub{Uniform coverage for the entire geodesic}
The geodesic is selected using the field. A high probability of
finding suitable cells near a fixed point would leave open the
possibility that the geodesic spends most of its length at
exceptional points. We therefore seek a covering of the whole
torus with bounded overlap at each scale.

For $k\ge1$ let $r_k=128^{-k}$ and take the periodic square mesh
of spacing $r_k/64$ on the torus. A cell is a pair $c=(z_0,r_k)$
with $z_0$ a mesh site. Write $B_{\rm in}(c),K_{\rm out}(c)$ for
the images of $B(0,1/4),K$ in this cell, suppressing $c$ when clear.
For $f\in\mathcal F$ put $f_c(z_0+r_kw)=f(w)$ on the chart
$|w|<4$, with zero extension. Denote the Cameron--Martin space
of $\mathbb P^+$ by $\mathcal H$ and the spatial mean by a bar.
The Gaussian functional in the translation formula is
\[
 Z_{f_c}(h)=\frac1{2\pi}\langle h,-\Delta f_c\rangle
                    +\overline h\,\overline{f_c}.
\]
Its variance is the squared Cameron--Martin norm
\[
 \|f_c\|_{\mathcal H}^2
 =\frac1{2\pi}\int_{\mathbb R^2}|\nabla f|^2\,\dd^2w
                +r_k^4\left(\int_{\mathbb R^2}f\,\dd^2w\right)^2.
\]
The planar Dirichlet energy is unchanged by rescaling. Thus these
norms are uniformly bounded for the fixed finite family.

\begin{lemma}[Coverage by eligible cells]\label{lem:coverage}
One can fix $R_0$ before choosing $J,v_*$ in
Lemma~\ref{lem:surgery}, and then choose a deterministic
$L_{\rm CM}<\infty$ for the resulting family, as follows. Say a cell is
eligible if \eqref{eq:gbase}--\eqref{eq:gwire} hold for some
$S,S_*>0$ and
\begin{equation}\label{eq:RN}
 |Z_{f_c}(h)|\le L_{\rm CM}
\end{equation}
for every member of the scaled family. Almost surely for every
large $n$, each point of the torus belongs to $B_{\rm in}$ of
an eligible cell on at least $n/3$ scales $n\le k<2n$.
At a fixed scale the multiplicity of $K_{\rm out}$ is bounded
by a deterministic constant.
\end{lemma}
\begin{proof}
Use finitely many buffered flat charts and choose a compact subset
of each chart so that the interiors of these sets cover the torus.
Work in one such chart. On the buffer write
$h=h^p+f^p$ for a pinned whole-plane field and a continuous
difference, as in Section~\ref{sec:joint}. The difference may
depend on the entire field.

Test all sites $w$ of a finer mesh of spacing $r_{2n}/64$ on
a slightly larger compact set inside the chart. For $n\le k<2n$
use the nearest scale-$k$ site $z_0$ to $w$, with deterministic tie breaking.
Put $r=r_k$ and $b'=(z_0-w)/r$, so $|b'|<1/32$.
The translated annulus $b'+V$ is contained in
$\mathcal U=\{1/5<|u|<5\}$. As in Lemma~\ref{lem:radtests}
write $g_k=h^p(w+r\cdot)-h^p_r(w)$. For a fixed integer $j_0$
take the trial frequency
\[
 T=r^a\exp\{\gamma(h^p_r(w)-h^p_1(w)+j_0)\}.
\]
It is measurable with respect to $\mathcal B_w$. Our use of an
integer here postpones the choice of the actual pinning constant
until after the probability estimates. Fix $A_1>4\log128+1$
and take $H,p_1$ from Lemma~\ref{lem:radtests}.

\step{Choosing constants before the modifications}
We first design a test for an arbitrary \emph{deterministic}
value of $T$. In a pinned field require the internal estimates
of Lemma~\ref{lem:reg} on $b'+K$ inside $b'+V$ at the four
frequencies $T,Tu_0,Tu_J,Tv_*$. Their scales are respectively
$\Phi(T),\Phi(Tu_0),\Phi(Tu_J),\Phi(Tv_*)$. A single constant makes the
total failure probability at most $(1-p_1)/2$, uniformly in
the four prescribed frequencies and in $|b'|<1/32$.
For the latter uniformity apply the disk version of
Lemma~\ref{lem:reg} on $\overline B(0,9/2)$ inside $B(0,5)$.
The lower bound passes to each internal metric. For the upper
bound all translated compact annuli have a common positive
margin in their open annuli. For close enough endpoints a path
in the disk within twice the upper bound cannot leave the open
annulus, by the lower bound up to first exit. For larger
separations use a bounded number of these links along a radial
and circular route in the compact annulus.
The disk is used only for the probability bound. The test itself
uses just the internal distances in $b'+V$.

Allow a continuous field perturbation of norm at most $H+2$ on
$\mathcal U$. The length comparison of Section~\ref{sec:order}
and \eqref{eq:lip} change each bound by at most the factor
$e^{\gamma(H+2)}$. With $S=\Phi(T)$ and $S_*=\Phi(Tv_*)$, the ratios
\[
 \frac{\Phi(Tu_i)}{S u_i^q}\quad(i=0,J),\qquad
 \frac{S_*}{S}
\]
have the bounds of \eqref{eq:profile} and \eqref{eq:Bbounds},
respectively. Thus a single $R_0$ gives
\eqref{eq:gbase}--\eqref{eq:gwire} in the perturbed field at
base frequency $T$, meaning that $d_s$ here is the internal
distance of $M_{sT}$ in $b'+V$ in translated coordinates.
The constant is independent of $J,v_*$. We can now fix these choices and $\mathcal F$
by Lemma~\ref{lem:surgery}.

\step{Controlling the Gaussian density}
For every $f\in\mathcal F$ add to the test a bound on the
absolute value of the pairing with
$-\Delta[f(\cdot-b')]/(2\pi)$. Each test function is supported
in $\mathcal U$ and integrates to zero. Its pairing with a
pinned field has variance $(2\pi)^{-1}\int|\nabla f|^2$, uniformly
in $b'$. Since $\mathcal F$ is now fixed, a sufficiently large
deterministic threshold makes the additional failure probability
at most $(1-p_1)/2$. A continuous perturbation of norm at most $H+2$
changes these pairings by at most
$(H+2)\|\Delta f\|_1/(2\pi)$, also unchanged by rescaling.

All tests are local to $\mathcal U$. For the metric tests one
can use countably many dense pairs and the measurable internal
distance rule of Section~\ref{sec:joint}. The tests have joint
success probability at least $p_1$ for every deterministic
parameter. Apply Lemma~\ref{lem:radtests} with the trial frequency
at each scale, taking the witnesses on the full set for the
simultaneous length comparisons. For fixed $j_0$, except with
probability at most $C\cdot128^{4n}e^{-A_1 n}$ after the union bound, every
fine site has at least $n/2$ successful indices. Summability
gives this conclusion eventually almost surely. Intersect these
events over integer $j_0$. The constants are independent of
$j_0$, although the first valid $n$ may depend on it.

Choose at each $w$ a nearest integer $j_0$ to
$h^p_1(w)+f^p(w)$. By continuity on the compact chart only
finitely many integers are needed in each sample. We can take
the maximum of their first valid indices. In unit coordinates
the actual field, including the coordinate term, is
\[
 h(w+r\cdot)+Q\log r
 =g_k+\gamma^{-1}\log T+
    \big(h^p_1(w)+f^p(w+r\cdot)-j_0\big).
\]
The term in parentheses has norm at most two on $\mathcal U$ eventually
by uniform continuity. The difference between $g_k$ and its
witness has norm at most $H$. By \eqref{eq:phase}, absorbing
$\gamma^{-1}\log T$ into the frequency turns the four tests into
\eqref{eq:gbase}--\eqref{eq:gwire} in the physical cell. This
step never conditions on $h^p_1(w)$ or on $f^p$.

The constant term does not affect the Dirichlet pairing. Indeed
under $z=w+ru$ the factor $r^{-2}$ in $\Delta f_c$ cancels the
Jacobian, leaving the pairing in the test above. The mean contribution to $Z_{f_c}$ is bounded by
$r^2|\overline h|\max_{f\in\mathcal F}\|f\|_1$, which tends
uniformly to zero in each sample. Take $L_{\rm CM}$ to be the fixed
pairing threshold plus the largest perturbation bound and one.
Thus \eqref{eq:RN} holds as well.

Every point within the fine mesh error of $w$ is within
$r/4$ of $z_0$, since its distance is at most
$\sqrt 2(r_{2n}+r)/128$. We have obtained at least $n/2$
eligible scales, which suffices for the claimed $n/3$. Take
the finite chart cover. Bounded overlap follows by counting
scale-$k$ mesh sites within $3r_k$ of a point.

Finally, eligibility is measurable. On a countable dense
set of distinct pairs the constraints give closed intervals
for $S$ and $S_*$ and the joint bound $S_*\le R_0v_*^\delta S$.
One fixed separated pair confines both scalars to compact
subintervals of $(0,\infty)$. By continuity and compactness
it suffices to test feasibility of every finite subsystem
including that pair. These are measurable tests of linear
inequalities, also if we impose an extra bound $S\le s$ for
fixed $s>0$.
\end{proof}

\Sub{Charging old geodesic length to a new deficit}
Write $\E^+$ for expectation under $\mathbb P^+$. Consider the
countable list of translated fields, one for each cell
and possible shift. By Gaussian quasi-invariance, on one event
of full $\mathbb P^+$-measure the bound $\widetilde M\le C_0 M$ holds for
all these fields and all pairs, as for the original field.

For a deterministic pair $x\ne y$ fix a Borel rule selecting an
$M$-geodesic $P_h$ from $x$ to $y$. One can select successive
midpoints from their compact sets by measurable selection, then
extend from dyadic times by continuity. Parametrize by $M$-length
and put $D=M(x,y)$ in this subsection. The function
$t\mapsto \widetilde M(x,P_h(t))$ is $C_0$-Lipschitz on $[0,D]$. Hence
\[
 G_h(t)=C_0t-\widetilde M(x,P_h(t))
\]
is continuous and nondecreasing. Push the Stieltjes measure
$\dd G_h$ forward by $P_h$ to obtain a nonnegative measure
$\Delta_h$ of total mass $C_0D-\widetilde M(x,y)$. If $v=P_h(s)$,
$w=P_h(t)$ with $s\le t$, then
\[
 \Delta_h(P_h([s,t]))=G_h(t)-G_h(s)
      \ge C_0 M(v,w)-\widetilde M(v,w).
\]
Here the geodesic is injective and the inequality is the
triangle inequality for $\widetilde M$. The measure is a measurable
function of the field, as seen by parametrizing on $[0,1]$
and testing against continuous functions by Stieltjes sums.
Set it to zero on exceptional samples.

For a cell $c$ let $a_c(h)$ be the $M$-arclength of $P_h$
inside $B_{\rm in}(c)$, obtained by integrating the indicator of
this ball over $[0,D]$. Set it to zero if the cell is ineligible
or either endpoint is in the closed disk of radius $4r$ about
the cell center, where $r$ is its scale. For any admissible $S$,
\begin{equation}\label{eq:acharge}
 a_c(h)\le C_3 S,\qquad C_3=2^z R_0 .
\end{equation}
Indeed if $a_c(h)>0$, the portion between the first and last
visits to the radius-$r$ circle contains all time spent in the
inner ball. Its length equals the ambient distance between the
two visits and is therefore at most $2^z R_0 S$ by
\eqref{eq:gbase}. This argument allows arbitrarily many visits.

Moreover all admissible $S$ tend to zero uniformly over cells
as $r\to0$ in each sample. In unit coordinates every path
from $1$ to $-1$ must first exit $B(1,1/8)$ and pay at least
$R_0^{-1}8^{-p_*}S$ up to that exit by \eqref{eq:gbase}.
The ambient distance between these two points is bounded above
by the modulus of continuity of $M$ at flat separation $2r$.

\step{Fixing the constants before the near-equality event}
Let $C_{\rm ov}$ bound the overlap of the $K_{\rm out}$ at
one scale, by Lemma~\ref{lem:coverage}. The constants needed
for the sum below can already be fixed. Put
\[
 R_{\max}=\sup_{c,\,f\in\mathcal F}\|f_c\|_{\mathcal H}^2,\qquad
 C_4=\frac{C_3}{\eta}\,|\mathcal F|\,e^{L_{\rm CM}+R_{\max}/2},
 \qquad C_5=C_4C_{\rm ov}.
\]
\noindent\emph{In particular, $C_5$ is independent of $\epsilon_0$.}

Choose $0<\epsilon_0<\min\{C_0-c_2,1/(12C_5)\}$. By \eqref{eq:Cstar} choose the
deterministic pair $x,y$ and a deterministic $d_0>0$ so that
\[
 E=\{\widetilde M(x,y)>(C_0-\epsilon_0)D,\ d_0<D<2d_0\}
\]
has positive probability. Indeed the event that the supremum
exceeds $C_0-\epsilon_0$ is covered by the countable union of
these events for a dense set of pairs and rational $d_0>0$.
The pair and $d_0$ may depend on $\epsilon_0$. The constants
in Lemmas~\ref{lem:surgery} and~\ref{lem:coverage} do not.

A modification can move a sample out of $E$. We therefore
start from the smaller event $E^-$ given by
\[
 \widetilde M(x,y)\ge(C_0-\epsilon_0+\alpha)D,\qquad
 d_0+\alpha\le D\le 2d_0-\alpha
\]
for a sufficiently small deterministic $\alpha>0$ so that
$\mathbb P^+(E^-)\ge\tfrac12\mathbb P^+(E)$. This follows by
continuity from below.

Let $C$ be the endpoint constant of Lemma~\ref{lem:surgery}.
Choose $s_0>0$ with $Cs_0<\alpha\min(1,d_0)$. Set $a_c$ to
zero also unless the cell admits a scale $S\le s_0$. Almost
surely this excludes no further eligible cells at sufficiently
small radii. If $h\in E^-$ and $a_c(h)>0$, use such an $S$
in Lemma~\ref{lem:surgery}. For the successful shift $h'=h+f_c$
let $D'=M'(x,y)$. Since $D-Cs_0\le D'\le D$, we have
$d_0<D'<2d_0$ and
\[
 \widetilde M'(x,y)-(C_0-\epsilon_0)D'
 \ge \alpha D-Cs_0>0 .
\]
Thus $h'\in E$. The lemma supplies a subarc in $K_{\rm out}(c)$
on \emph{every} new geodesic. In particular the one chosen by
our fixed rule in the translated field gives
\[
 \Delta_{h'}(K_{\rm out}(c))\ge\eta S\ge(\eta/C_3)a_c(h).
\]
This is why the local deficit had to hold for every minimizer.

\step{One shift at a time}
For each cell separately, \eqref{eq:RN} at the original field
now gives almost surely
\[
 \ind_{E^-}(h)a_c(h)\le
 \frac{C_3}{\eta}\sum_{f\in\mathcal F}
 \ind_{\{|Z_{f_c}(h)|\le L_{\rm CM}\}}
 \ind_E(h+f_c)\,\Delta_{h+f_c}(K_{\rm out}(c)).
\]
The sum removes the need to select a successful shift or a
witness scale measurably. For a fixed shift write $R_c$ for
$\|f_c\|_{\mathcal H}^2$. The Cameron--Martin density at the
translated field $h'$ is $\exp(Z_{f_c}(h')-R_c/2)$.
The cutoff in the display is evaluated at the \emph{source}
field. Since $Z_{f_c}(h')=Z_{f_c}(h)+R_c$, for any nonnegative
measurable $G$ we have
\begin{align*}
 \E^+\big[\ind_{\{|Z_{f_c}(h)|\le L_{\rm CM}\}}G(h+f_c)\big]
 &=\E^+\big[\ind_{\{|Z_{f_c}(h)-R_c|\le L_{\rm CM}\}}\,
              e^{Z_{f_c}(h)-R_c/2}G(h)\big]\\
 &\le e^{L_{\rm CM}+R_c/2}\,\E^+[G(h)] .
\end{align*}
Use $G(h)=\ind_E(h)\Delta_h(K_{\rm out}(c))$. Each term costs at
most $e^{L_{\rm CM}+R_{\max}/2}$ times the same expectation.
Summing over the $|\mathcal F|$ terms gives
\begin{equation}\label{eq:cellineq}
 \E^+[\ind_{E^-}a_c]\le
 C_4\E^+[\ind_E\Delta_h(K_{\rm out}(c))].
\end{equation}
The constant is independent of $x,y,d_0,\epsilon_0,\alpha,s_0$
and of the cell.

\step{Summing the lengths and the deficits}
Sum \eqref{eq:cellineq} over cells at scales $n\le k<2n$ and
divide by $n$. At each scale a point contributes to at most
$C_{\rm ov}$ terms on the right. On $E$ the total mass of
$\Delta_h$ is at most $\epsilon_0D$. Therefore
\[
 \E^+\!\left[\ind_{E^-}\frac1n\sum_c a_c\right]
    \le C_5\epsilon_0\,\E^+[D\ind_E] .
\]
For the reverse estimate integrate along the selected geodesic.
For every $t\in(0,D)$ the point $P_h(t)$ eventually lies in
eligible inner balls on at least $n/3$ scales, by
Lemma~\ref{lem:coverage}. That point has positive flat distance
from both endpoints by injectivity. Hence the endpoint exclusions
eventually do not apply to these cells, and the scale threshold
is eventually satisfied too. Fatou's lemma for arclength gives
$\liminf_n n^{-1}\sum_c a_c\ge D/3$ almost surely.
Applying Fatou's lemma again in expectation yields
\[
 \frac{d_0}{6}\mathbb P^+(E)
 \le \tfrac13\E^+[D\ind_{E^-}]
 \le C_5\epsilon_0\,\E^+[D\ind_E]
 \le 2C_5\epsilon_0 d_0\mathbb P^+(E).
\]
Cancel $d_0\mathbb P^+(E)>0$ to get $1/6\le2C_5\epsilon_0$,
contrary to the choice of $\epsilon_0$. This proves $C_0\le a_0^q$.

\Sub{Exact homogeneity}
For each positive rational $a_0$ the argument gives
$M_{a_0}\le a_0^q M_1$ almost surely, trivially also for $a_0=1$.
Apply the inequality for $1/a_0$ to the field shifted by
$\gamma^{-1}\log a_0$. Quasi-invariance and \eqref{eq:freqshift}
give $M_1\le a_0^{-q}M_{a_0}$ almost surely. Intersect over
positive rational $a_0$ and use continuity in the frequency to get
\begin{equation}\label{eq:hom}
 M_s(h)=s^q M_1(h)\qquad(s>0).
\end{equation}
By quasi-invariance this identity holds simultaneously for a
countable uniformly dense family of smooth additions. If a
continuous addition differs from one of these by at most $\rho$,
the corresponding metrics at any $s$ are within factors
$e^{\pm\gamma\rho}$ by the order comparison and \eqref{eq:lip}.
Taking $\rho\downarrow0$ proves \eqref{eq:hom} on the same event
for every continuous addition. Subtracting the independent
Gaussian constant gives the assertion for the mean-zero field
as well. The only quantitative input about the profile beyond
\eqref{eq:Bbounds} was the polynomial loss in \eqref{eq:profile},
used in the finite product of adjacent ratios.

\Sec{Identification, calibration and a single heat time}\label{sec:time}
\Sub{Identifying all subsequential lengths}
Which constant can be removed by taking a ratio? Uniqueness gives
a deterministic factor for the chosen subsequence. We then
measure a single annulus in two ways to remove that factor.
Neither step determines the limit in \eqref{eq:pureconstant}.

\step{From frequency to path length}
Work on the event of \eqref{eq:hom}, including its extension
to all continuous additions. Let $P$ be a path on the torus or
in a planar chart. If $m\le f\le M$ on a subarc of $P$,
the comparison in Section~\ref{sec:order} bounds its new
length between its old lengths at frequencies $e^{\gamma m}$
and $e^{\gamma M}$. By \eqref{eq:hom} these are its old
length at frequency one multiplied by $e^{\xi m}$ and
$e^{\xi M}$, respectively. On the plane this argument uses
\eqref{eq:phase} on each chart, where the same coordinate
factor multiplies both frequencies. Subdivide until the
oscillation of $f$ on each piece is at most $\epsilon$.
For a rectifiable path the two length sums differ by a factor of at most
$e^{\xi\epsilon}$. Letting $\epsilon$ decrease gives
\begin{equation}\label{eq:trueweyl}
 \mathcal L_1^{h+f}(P)=\int_P e^{\xi f}\,\dd\mathcal L_1^h .
\end{equation}
For a rectifiable path $\dd\mathcal L_1^h$ is arclength in the path parameter.
For a nonrectifiable path the integral is defined to be
infinite. The new length is then infinite too, since $e^{\xi f}$
has a positive minimum on the compact path image. The argument works for every continuous $f$
on the same event, even if $f$ depends on $h$.

\step{A metric on the plane}
Take the infimum of the local lengths of connecting paths,
subdividing a path into chart pieces. Compatibility on overlaps
makes its length independent of the subdivision. To see what
distance this defines, fix a small closed disk $K$ in a chart
$V$. Use the ambient geodesic metric from the coupled torus,
including the coordinate correction. The distance from $K$ to
$\partial V$ is positive. Two points in $K$ closer than this
distance in the ambient metric have an ambient geodesic in $V$.
A competitor leaving $V$ pays at least the exit distance on its
initial segment. Thus the new distance agrees locally with the
ambient one. The same exit argument separates any point from
the complement of each of its neighborhoods. Covering a line
segment by finitely many such neighborhoods gives finite distances.
Consequently we have a metric inducing the Euclidean topology.
Fine subdivision shows that its path lengths are exactly the
lengths used to define it, so $\mathcal L_1^h(P)=\len_{M_1(h)}(P)$.
In particular it is a length metric.

The construction by chains in Section~\ref{sec:joint} recovers the
internal distance in each deterministic open set from the restricted
field. It also gives a single measurable map on distributions.
For example, compute the distances $d_0$ on rational pairs by
exhaustion. Test the pseudometric axioms and uniform continuity on
each bounded rational box, and require for all integers $m,k\ge1$
\[
 \inf_{\substack{x,y\in\Q^2,\ |x|<m\\ |x-y|>1/k}}d_0(x,y)>0 .
\]
These are Borel tests. The last condition holds for every compatible metric
by compactness of the closed radius-$m$ disk and continuity of the
inverse identity map. It gives separation and continuity of the inverse
for the continuous extension, by taking $m,k$ with strict slack.
Use the extension when the tests pass and Euclidean distance otherwise.
Rational evaluations generate the Borel sigma field for local
uniform convergence. In particular the rule uses no information
about the choice of a continuous part of the field.

These countable constructions work for a pinned base field on
one full event for all continuous additions. Any whole-plane
GFF plus a continuous function can be represented in this way
by including its pinning constant in the addition. If a further
shift is made, apply the same path identity to the sum of the
two shifts and use multiplication of the weights.

Taking infima in \eqref{eq:trueweyl} gives the Weyl rule.
For each fixed $z\in\C$ and $r>0$, \eqref{eq:phase} gives
\[
 M_1(h)(z+ru,z+rv)
 = M_1\big(h(z+r\,\cdot)+Q\log r\big)(u,v),\qquad u,v\in\C .
\]
Indeed $e^{\gamma Q\log r}=r^a$, and the similarity takes all
connecting paths on one side to all connecting paths on the other.
Here one can take the full event separately for each fixed
similarity. On that event the identities extend to all continuous
additions by matching them in the two coordinates.

\step{Where uniqueness enters}
We have verified length, locality, Weyl scaling and coordinate
change for a whole-plane GFF plus a continuous function, as in
\cite[Section 1.2]{GM}. Let $D^\circ$ denote the LQG metric in
any fixed deterministic units for the moment. By
\cite[Theorem 1.2]{GM}, $M_1=c^\circ D^\circ$ on the plane
with a deterministic $c^\circ>0$ for this subsequence. The Weyl
rules give the equality after all continuous shifts at once.
On a buffered disk match a torus or zero-boundary field to the
planar field using the common Dirichlet part as in
Section~\ref{sec:local}. Equality of local lengths transfers to
that disk. A finite chart cover and the length property now give
$M_s=s^q c^\circ D^\circ$ on the torus, simultaneously for all
pairs, all $s>0$ and all continuous shifts.

\Sub{A deterministic choice of normalization}
Let $h^0$ be the reference zero-boundary field on $B_{16}$ and put
\[
 L^\circ=D^\circ_{h^0}(\overline B_1,\partial B_2).
\]
The reference unit is well defined independently of our
subsequence argument. In fact couple $h^0$ on $B_3$ to the
pinned whole-plane field $h$, with continuous difference $F$
on $\overline B_3$ from the Dirichlet decomposition on a larger
disk. By Weyl scaling,
\[
 0<L^\circ\le e^{\xi\|F\|_\infty}
      \diam_{D^\circ_h(\cdot,\cdot\,;B_3)}\overline B_2 .
\]
The supremum has Gaussian tails, including the pinning constant.
The internal diameter has a finite second moment by
\cite[Theorem 1.8]{Weak}, since $2<4d_\gamma/\gamma^2$.
Thus $m=\E L^\circ\in(0,\infty)$ by Cauchy--Schwarz.
No independence between these factors is needed.

We must still show that the normalized crossing cost tends
to $s^q c^\circ L^\circ$. Embed a neighborhood
of $\overline B_3$ into the torus by $\psi(z)=z_0+r z$.
Use the coupling above and add a continuous $f$ to the torus
field $g$ such that $(g+f)\circ\psi+Q\log r=h^0$ there.
This matches both lengths and clocks, up to the first exit,
by the similarity rules. A path from $\overline B_1$ to
$\partial B_2$ can always be stopped at its first contact, so
the extension outside $B_3$ cannot affect this set distance
or the first contact time. We claim that almost surely under
this coupling, for each fixed $s>0$,
\begin{equation}\label{eq:crosslimit}
 \x_{s\lambda_j}/b(\lambda_j)\ \longrightarrow\
 s^q c^\circ L^\circ .
\end{equation}

For the lower bound on cost, cover the radius-two circle by
polynomially many targets of radius $(s\lambda_j)^{-\kappa}$
in torus coordinates with centers on it. The discounted
probability to reach the circle is at most the sum of the
target discounts. Use uniform convergence of the normalized
hitting costs, which follows from \eqref{eq:res} even with the
chosen continuous addition. The logarithm of the cover size
divided by $b(\lambda_j)$ vanishes, as does the extra $1/b(\lambda_j)$ in
\eqref{eq:X}. For the other direction put targets of the same
radius at all points of the circle of radius $2+\epsilon$, $0<\epsilon<1/2$.
For large $j$ reaching any one of them requires first crossing
$\partial B_2$. Thus the infimum of the hitting costs from $\overline B_1$
to these targets bounds $\crs_{s\lambda_j}$ from above.
Apply uniform convergence, then let $\epsilon$ decrease to zero
by continuity of the full distance. This proves
\eqref{eq:crosslimit} under the coupling, hence convergence in
law on the reference space.

For fixed $s$, \eqref{eq:concavity} bounds the normalized cost
by $\max(1,s)\x_{\lambda_j}/b(\lambda_j)$. By \eqref{eq:tails} the
latter ratios have bounded second moments, so the normalized
costs in \eqref{eq:crosslimit} are uniformly integrable.
In the units of Theorem~\ref{thm:main} we therefore have
$D_h=D^\circ_h/m$ and $c_*=m c^\circ$. Taking expectations
in \eqref{eq:crosslimit} at $s$ and at $1$ gives
\[
 n(s\lambda_j)/b(\lambda_j)\to s^q c_*,
 \qquad n(s\lambda_j)/n(\lambda_j)\to s^q .
\]
Both the normalized resolvent and the mean crossing cost
carry the factor $c_*$. Thus on our event
\[
 \frac{H^{\rm tor}_{s\lambda_j,h}}{n(\lambda_j)}
 =\frac{H^{\rm tor}_{s\lambda_j,h}/b(\lambda_j)}{n(\lambda_j)/b(\lambda_j)}
 \longrightarrow \frac{s^q c_*D_h}{c_*}=s^q D_h .
\]
The subsequence may change $c_*$ but it cannot change the ratio.
Since every deterministic divergent
sequence has such a subsequence,
$n$ is regularly varying and \eqref{eq:mainres} holds in
probability on the original space, locally uniformly in $s$.
For the latter assertion, any sequence on which the error has
probability bounded below would contradict the almost sure
conclusion on a further subsequence. The hitting costs have
the same limit by \eqref{eq:res}. For $s$ in a fixed compact
subinterval of $(0,\infty)$ the target radii $\lambda^{-\kappa}$
and $(s\lambda)^{-\kappa}$ differ by bounded factors. The
near-target comparison of Section~\ref{sec:spectral} then
changes the hitting cost by $O_h(1)$ uniformly. This proves
the first part of Theorem~\ref{thm:main}.

\Sub{The fixed disk used in the normalization argument}\label{sec:diskinput}
For the lower bound we add a penalty outside the killing
domain. This leaves the killed kernel unchanged and makes
excursions beyond the larger domain too costly. For the upper
bound we show that sufficiently short trips are insensitive to
killing and then join them along a path in a smaller domain. We state the
argument for a general $N$ so it can also be used in the
converse of Theorem~\ref{thm:pure}.

\begin{prop}[Local comparison from torus limits]\label{prop:diskinput}
Let $N(T)\ge1$ be deterministic, with $\log T=o(N(T))$.
Suppose that along a deterministic subsequence of each deterministic
sequence $T\to\infty$, almost surely for the torus field $g$,
\[
 \sup_{x,y\in\mathbb T^2}
 \left|H_{T,g+f}^{\rm tor}(x,y)/N(T)-D_{g+f}(x,y)\right|
 \longrightarrow 0\quad\text{for every }f\in C(\mathbb T^2)
\]
on one common event. For the unit-circle-pinned planar field $h$,
write $D_h^O$ for internal distance in $O$.
Take nested concentric round disks or nested concentric round
annuli $O_0\Subset O\Subset O_+$ and a compact set $K\subset O_0$.
Then
\[
 \sup_{K^2}\big(D_h^{O_+}-H_{T,h}^O/N(T)\big)_+
 +\sup_{K^2}\big(H_{T,h}^O/N(T)-D_h^{O_0}\big)_+
 \xrightarrow[T\to\infty]{\mathbb P}0 .
\]
In particular one may take
$K=\overline B(0,3)$, $O_0=B(0,7/2)$, $O=B(0,4)$
and $O_+=B(0,5)$.
\end{prop}

\begin{proof}
Take the indicated subsequence. Embed a disk containing
$\overline O_+$ with a buffer by a fixed similarity into the
torus. Couple the zero-boundary parts and extend the continuous
difference including the coordinate term, so that the clocks
and all path lengths agree on a neighborhood of $\overline O_+$.
In detail, if the embedding is $\psi(z)=z_0+r z$, choose the
extension $f$ so that $(g+f)\circ\psi+Q\log r=h$ on this
neighborhood. Write $X$ for the modified torus process and $D_X$ for
its distance. We use planar labels on its embedded points.
Since the coordinate term has been included, \eqref{eq:similar}
identifies the killed resolvents at exactly the same frequency.
This is where the common event for all $f$ matters. Our choice
of $f$ depends on both fields.

Here are the kernel estimates used below. On the torus the
proof of Proposition~\ref{prop:tor} gives \eqref{eq:res} with
a finite additive environment constant. It works for $X$ as
well. Indeed the multiplier is bounded above and bounded away
from zero. Hence the local power mass estimate holds, and the
bound for $g^X_1$ on separated sets follows from resolvent
order in Section~\ref{sec:order} at the fixed positive frequency
$\min_{\mathbb T^2} e^{\gamma f}$. The killed version of \eqref{eq:res}
holds on compact subsets of $O$. These estimates use neither
a limiting exponent for $N$ nor convergence at other multiples
of $T$.

\step{Lower bound on cost}
Choose a smooth nonnegative function supported in
$O_+\setminus\overline O$ and equal to one on a closed separating
collar of positive width at each boundary component. Add $k$
times this function to the extension for $k\in\mathbb N$. For
each such change the full cost is at most the killed cost in $O$.
The modified full distance is at least $D_h^{O_+}(x,y)$ for
all $x,y\in K$ when $k$ is sufficiently large in the sample.
Indeed a path staying in $O_+$ has only increased its length.
Any path leaving it pays at least $e^{\xi k}$ times the positive
minimum original collar crossing distance, exceeding the finite
$D_h^{O_+}$-diameter of $K$ eventually. Use the simultaneous
full limits at these shifts. This controls the first supremum.

\step{Upper bound on cost}
Use $X$ without the collar penalty. Put $K'=\overline O_0$,
$d_0=D_X(K',\partial O)>0$ and let $\tau$ be the first exit
time from $O$ in the clock of $X$. Cover $\partial O$ by at
most $C T^{2\kappa}$ torus targets of radius $T^{-\kappa}$
with centers on $\partial O$. By \eqref{eq:res} and the assumed
full limit,
\[
 \sup_{x\in K'}\E_x e^{-T\tau}
 \le C T^{2\kappa}\exp\{-(d_0-o(1))N(T)\}
 \le e^{-c N(T)},\qquad c=d_0/2 ,
\]
eventually, since $\log T=o(N(T))$. Stopping at $\tau$ gives
for distinct $x,y\in K'$
\[
 0\le g_T^X(x,y)-g_T^O(x,y)
 =\E_x[e^{-T\tau} g_T^X(X_\tau,y)]
 \le C_X e^{-c N(T)} .
\]
Here the last kernel is bounded by $g^X_1$ on separated sets.
For $D_X(x,y)\le c/4$ the full kernel is at least
$e^{-c N(T)/2}$ eventually. Dividing the last bound by this
quantity shows that $g_T^O/g_T^X\to1$ uniformly on these
distinct pairs. Taking logarithms and positive parts gives
$H_T^O/N(T)=D_X+o(1)$ there, also on the diagonal by convention.

Take a path in $O_0$ from $x$ to $y$ of length at most
$D_h^{O_0}(x,y)+\epsilon$ with $0<\epsilon<1$ and divide it
into $m$ arcs of length at most $c/4$ with endpoints $z_i$.
One can take $m\le 1+4(\diam_{D_h^{O_0}}K+1)/c$, which is
finite by compactness and the internal topology. Concatenate
hitting costs using \eqref{eq:res}, changing back to $H$ on
each link. Uniformly on $K^2$,
\[
 \frac{H_T^O(x,y)}{N(T)}
 \le\sum_{i=1}^m D_X(z_{i-1},z_i)
   +m\,o(1)+O_h\!\left(\frac{m(1+\log\log T)}{N(T)}\right)
 \le D_h^{O_0}(x,y)+\epsilon+o(1).
\]
Here a full distance is at most the length of the chosen arc.
Let $\epsilon$ decrease to zero. We have both bounds almost
surely along the selected subsequence on the coupling. The
errors are functions of the planar field alone, which gives
the asserted convergence in probability by the subsequence criterion.
\end{proof}

For $N=n$ the common event in the hypothesis follows from
Proposition~\ref{prop:strong}, the extension to continuous
shifts and the preceding identification and calibration.
Indeed $n(\lambda_j)/b(\lambda_j)\to c_*$ along the selected subsequence.
The growth requirement follows from \eqref{eq:tails} and the
power lower bound for $b$. By \eqref{eq:X}, $n\ge1$ and $n$ is nondecreasing.
Thus the preceding argument gives \eqref{eq:diskintro} for
$n$ without assuming the existence of a pure power constant.

\Sub{Passing to a single time}
We now show why the same normalization determines the density
at a single time. We first bound the probability of reaching
a neighborhood of the destination too early. In the reverse
direction we choose the discount so that, after reweighting
paths, most of them arrive just before the prescribed time.

The logarithm of the torus density is well defined. Indeed
if $p_{t_0}(x,y)=0$ for some $t_0>0$, then for every $0<s<t_0$
the continuous nonnegative integrand
$p_s(x,z)p_{t_0-s}(z,y)$ in the semigroup formula vanishes for
all $z$ by full support. Taking $z=y$ gives $p_s(x,y)=0$ by
the diagonal lower bound. For $s>2u>0$ the kernel is
$\langle p_u(x,\cdot),P_{s-2u}p_u(y,\cdot)\rangle_{L^2(\mu_h)}$,
which is real analytic in $s$ by the spectral theorem. Hence
$p_s(x,y)=0$ for all $s>0$, contradicting positivity of the
resolvent off the diagonal by the small-target comparison.

The root $\lambda_t$ exists and is unique by the concavity
argument of Proposition~\ref{prop:single}. Put $\lambda=\lambda_t$
and $b_t=\beta(t)=\lambda t$. We have
$\log b_t/\log(1/t)\to q/(1-q)$ and $|\log t|=o(b_t)$.
For fixed $c>0$ monotonicity of $n(v)/v$ and regular variation
give
\[
 \lambda_{ct}/\lambda_t\to c^{-1/(1-q)},\qquad
 \beta(ct)/\beta(t)\to c^{-q/(1-q)}.
\]
The first assertion follows by testing constant multiples of
$\lambda_t$ on either side of the indicated limit.

Take an arbitrary deterministic sequence $t\downarrow0$ and
pass to a further subsequence along which the joint resolvent
and hitting cost convergences just proved hold almost surely
locally uniformly in the frequency multiplier. Work on this
event and let $l=D_h(x,y)$ on a fixed compact set $\mathcal K$ of separated pairs. For $s$ in any compact subinterval of $(0,\infty)$ and
$T$ the LBM hitting time of the $\lambda^{-\kappa}$ target
about $y$, we have
\begin{equation}\label{eq:LT}
 -b_t^{-1}\log \E_x e^{-s\lambda T}=s^q l+o(1)
\end{equation}
uniformly in $x,y,s$. Take $\kappa>1/\eta$ with
$\kappa\alpha>2(1-q)$ as in Section~\ref{sec:spectral}.
We may optimize over $s$ separately for each pair on this event,
since the convergence holds on every interval $[1/m,m]$ at once.

\step{Bounding early arrivals}
For a small closed flat ball $K$ of fixed radius $\rho_0$ about $y$, covering
as before gives a lower bound on normalized hitting cost to
$K$ by $s^q D_h(x,K)-o(1)$. Thus exponential Markov gives
\[
 -b_t^{-1}\log\PP_x(T_K\le t)
 \ge s^q D_h(x,K)-s-o(1).
\]
Optimize at $s=(qD_h(x,K))^{1/(1-q)}$. These multipliers are
in a sample-dependent compact subset of $(0,\infty)$ uniformly
for the separated pairs and sufficiently small fixed ball radii.
To pass to the density, test the transition law against
nonnegative functions supported in the concentric ball of
half the radius. Every path contributing to that integral has
hit $K$ by time $t$. Restarting at the first hit and using the
separated kernel bound of Lemma~\ref{lem:small}, as in
Section~\ref{sec:spectral}, gives
$p_t(x,y)\le C_{h,\rho_0}\PP_x(T_K\le t)$ by continuity and
full support. The constant is uniform in the center for a
fixed radius. Let that radius decrease after taking the time
limit. The optimized lower bound on the normalized logarithmic
cost tends uniformly to $c_q l^p$.

\step{Leaving time for the last short trip}
Apply \eqref{eq:tiltcommon}--\eqref{eq:tiltout} with
$\Lambda=\lambda_t$, $b=b_t$ and $l=D_h(x,y)$.
The input is \eqref{eq:LT}. The remaining density on the
arrival window is at least $1/(2\mu_h(\mathbb T^2))$ since
the H\"older error is at most
\[
 C_{h,\theta,\varepsilon} t^{-2}\lambda^{-\kappa\alpha}
 =\lambda^{2(1-q)-\kappa\alpha+o(1)}=o(1).
\]
This proves the matching upper bound for the heat cost. Hence
we obtain
\eqref{eq:mainheat} along the almost sure subsequence. Returning
to convergence in probability proves the full assertion.
After division by $b_t$, the denominator in \eqref{eq:rat}
converges in probability to an almost surely positive variable, so the
claimed ratio follows.

\begin{cor}[Eliminating the dimension input]\label{cor:noinput}
Even if the numerical value of $q$ is unavailable one may use
\[
 R_t=\max\{1,-\log p_t(x_0,y_0)\},\qquad
 \eta_t=\left(1+\frac{\log R_t}{\log(1/t)}\right)^{-1}.
\]
The same conclusion holds with exponent $\eta_t$ in
\eqref{eq:rat} and denominator $R_t$. On the torus it holds
uniformly on all pairs in probability, with the diagonal set
to zero.
\end{cor}
\begin{proof}
We have $\eta_t\to1-q$ in probability. For the uniform extension
it suffices to show that the scaled positive heat costs vanish
uniformly near the diagonal in the iterated limit. Along the above
almost sure subsequence, take a fixed $s>0$ small. For
$D_h(x,y)\le s^{1-q}/4$, \eqref{eq:LT} holds also there by the
all-pair hitting convergence, including zero hitting times.
Then
\[
 \PP_x[T\le t/2]\ge
 \exp\{-b_t(s/4+o(1))\}-\exp\{-b_t s/2\}.
\]
Restart as above to bound the limsup of the corresponding
normalized positive costs by $s/4$. At fixed field realizations
the complement of this small metric neighborhood is contained
in a compact set of flat-separated pairs. Let $s$ decrease to
zero and use the same subsequence argument. Uniform continuity
of the power map on bounded intervals with exponent in a compact
subset of $(0,\infty)$ completes the proof.
\end{proof}

\Sub{The remaining scalar problem}
In the normalization used here a finite positive constant
multiplying $D_h^{1/(1-q)}$ in the limit for
$t^{q/(1-q)}(-\log p_t)$ exists in probability if and only if
$n(\lambda)/\lambda^q$ tends to a finite strictly positive number.
Indeed
\begin{equation}\label{eq:scalar}
 t^{q/(1-q)}\beta(t)=
 \left(\frac{n(\lambda_t)}{\lambda_t^q}\right)^{1/(1-q)} .
\end{equation}
Suppose the heat limit for one fixed separated pair is
$C D_h(x,y)^p$ with $C>0$ deterministic. Divide the scaled cost
by the left side of \eqref{eq:mainheat}. Since $D_h(x,y)>0$
almost surely, the deterministic expression in \eqref{eq:scalar}
must converge to $C/c_q$. Every large $\lambda$
occurs as $\lambda_t$ with $t=n(\lambda)/\lambda$. This gives
necessity, and multiplication gives sufficiency. Regular variation
alone leaves this scalar question open. Even the conclusion \eqref{eq:slowlog} alone would allow,
for large $v$, a factor $\mathcal R(v)=e^{-qv}n(e^v)=\log(2+v)$.
Indeed $\log(2+w)-\log(2+v)$ stays bounded for $w/v$ bounded
above and away from zero, while $\log(2+v)$ diverges. Section~\ref{sec:pure} will compare all later
intervals with a common initial number.

\Part{III}{The coefficient and the heat kernel}

\Sec{Why the normalization is a pure power}\label{sec:pure}
The disk comparison tells us how to compare a crossing with
an LQG distance at a given frequency. We first compare the same
crossing at two frequencies of fixed ratio. The main task is to
control the accumulated error when the ratio grows without bound.

Let $h$ be the whole-plane GFF pinned on the unit circle,
$B_s=B(0,s)$, and $D_h^O$ the internal distance in $O$. Write
$n$ for the deterministic function $N$ in \eqref{eq:diskintro}
throughout this section. We use only that $n$ is nondecreasing,
$n\ge1$, and that uniformly on $\ba(0,3)^2$ we have
\begin{equation}\label{eq:purdisk}
 D_h^{B_5}(x,y)-o_{\PP}(1)
\ \le\ H_{T,h}^{B_4}(x,y)/n(T)
 \le\ D_h^{B_{7/2}}(x,y)+o_{\PP}(1) \qquad(T\to\infty).
\end{equation}
Precisely, the suprema of the positive parts of the two violations
converge to zero in probability, at one deterministic frequency
at a time. No rate is assumed. For $n(T)=\E\x_T$ the end of
Section~\ref{sec:diskinput} verifies this hypothesis.

\begin{prop}[Implication from one disk]\label{prop:pure}
Assume \eqref{eq:purdisk} for the LBM resolvent and the LQG metric.
Then $\mathcal R(v)=e^{-qv}n(e^v)$ has a limit strictly between zero
and infinity.
\end{prop}
The proof uses the GFF decomposition, the metric rules of
\cite{GM}, the diameter moment bound of \cite{Weak}, and estimates
for killed clocks. It also gives the local almost sure estimate
needed for Corollary~\ref{cor:purdirect}.

A comparison by a fixed factor at each doubling of $v$ would
still allow $\mathcal R(v)=v^\beta$ for any fixed $\beta$.
The same difficulty arises for the median crossing length
$a_\epsilon$ of Liouville first passage percolation (LFPP).
Ding and Gwynne \cite[Theorem 1.11 and Remark 3.10]{DGpoly}
bound $a_\epsilon/\epsilon^{1-\xi Q}$ up to powers of
$\log(1/\epsilon)$ and explain why an improvement would require
a wider range of scales or a comparison factor tending to one
in their argument.
In the subcritical case, Devlin \cite[Theorem 1.3 and Lemma 3.11]{DevLFPP}
obtains comparisons to within any fixed factor $1+\delta$ on
many scales, and bounds with every fixed positive logarithmic
exponent.

For LBM we will make the logarithms of the comparison factors
\emph{summable}. Suppose a single coefficient $A$ works on $[V/2,V]$.
To use it on $[V,2V]$, cover a large annulus by small ones whose
rescaled log frequencies lie in $[V/2,V]$. Three steps matter.
Lemma~\ref{lem:purpath} produces a path controlling costs on
subarcs selected after seeing the whole path. Trimming the
connections between annuli then lets us count each retained
piece only once. Increasing the annular width by one scale
at each doubling of $V$ makes the cost of the connections
summable. Finally, to start the iteration with a single $A$,
Lemma~\ref{lem:purseed} uses the two sides of a median to choose
separate covers for the two inequalities.

\Sub{The comparison to be propagated}
For $J\in\N$, $J\ge1$, put $\Delta=\log 128$, $\alpha_J=e^{-J\Delta}$
and write $\mathcal A(s,t)=\{s<|w|<t\}$. Set
\[
 \begin{split}
 K_J&=\{\alpha_J\le |w|\le1\},\qquad
 W_J^0=\mathcal A(3\alpha_J/4,3/2),\\
 W_J&=\mathcal A(\alpha_J/2,2),\qquad
 W_J^+=\mathcal A(\alpha_J/4,3).
 \end{split}
\]
Write $D_J^0,D_J^+$ for the two internal metrics in $W_J^0,W_J^+$.
The clearance of $K_J$ in $W_J$ permits the use of small targets.
The two buffers $W_J^0,W_J^+$ will allow us to compare paths
with different boundary conditions.
For $V>0$, $A>0$, $\omega,\zeta\ge0$, let $\mathcal E(V,J;A,\omega,\zeta)$
be the event that simultaneously for $v\in[V,2V]$ and $x,y\in K_J$,
\begin{equation}\label{eq:purtest}
 e^{-\omega}D_J^+(x,y)-\zeta
 \ \le\ \frac{H^{W_J}_{e^v,h}(x,y)}{A e^{qv}}
 \ \le\ e^\omega D_J^0(x,y)+\zeta .
\end{equation}
Thus $A$ is the deterministic coefficient, $\omega$ is the
logarithmic tolerance, and $\zeta$ is the additive tolerance.
We reserve the subscripted $A_s$ for the Brownian clock.
The event is measurable from the field on $W_J^+$ by locality of
internal metrics and killed kernels. The denominator in
\eqref{eq:purtest} is continuous even when $n$ has jumps. We may
therefore test a countable dense set of triples $(v,x,y)$.
Indeed \eqref{eq:green} gives joint continuity off the diagonal
and a locally bounded correction to the logarithmic singularity
for frequencies in a compact interval. Hence the truncated kernel
cost extends continuously by zero to the diagonal.

The absolute error $\zeta$ covers short pieces at the two endpoints.
When many annuli are joined, we must instead charge each local
error to the length of a crossing. The lemma records how the two
types of error change.
\begin{lemma}[Propagation]\label{lem:propagate}
Under \eqref{eq:purdisk} there are positive finite constants
$K_*,C_*,\nu,\sigma_*,\zeta_*,\epsilon_*$ and $V_*$,
\emph{all independent of the input and output widths $J,J'$},
with the following property. Take $V\ge V_*$ and integers
$1\le J,J'\le\sqrt V$.
Suppose $|\log A|\le\epsilon_* V$, $0\le\omega\le1$ and $0\le \zeta\le \zeta_*$.
If
\[
 \PP\big[\mathcal E(V/2,J;A,\omega,\zeta)^c\big]\le e^{-K_*(J+1)},
\]
then
\begin{equation}\label{eq:purstep}
 \PP\big[\mathcal E(V,J';A,\omega',e^{-\nu V})^c\big]\le e^{-\nu V},
 \qquad
 \omega'=\omega+C_*(\zeta+e^{-\sigma_* J}+e^{-\nu V}).
\end{equation}
\end{lemma}

The three terms added to $\omega$ in \eqref{eq:purstep}
pay for the local error on each crossing, the connection on
its inner circle, and the discretization of the path, respectively.
Only the two ends of the whole trip need a new absolute tolerance.

The bound is for each fixed choice of parameters. Independence of
the constants from $J,J'$ lets us increase the widths during the
iteration and use a fixed output width at the last step. We give
the order of choices here so that the required uniformity can be
checked as the proof proceeds.

\begin{center}
\begingroup\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}p{.32\linewidth}@{\hspace{.035\linewidth}}p{.64\linewidth}@{}}
\hline
\textbf{Choose in this order} & \textbf{What the choice controls}\\
\hline
$\eta_0$, then $B$, then $b_g,A_0$ &
The number of mesh sites and the probability of losing too
many scales at any one site (Lemma~\ref{lem:purcontact}).\\
$L$, then $c_0,\theta$, then $m,M_0$ &
The overshoot, the rise at each retained scale and the number
of choices left after the two fixed-width metric tests.\\
$K_*,\ \zeta_*=m/(4e)$ &
The loss in \eqref{eq:purcount} for blocks of width $J$
and the additive error allowed on one crossing.\\
$\eta,\kappa$, then $\epsilon_*,\sigma_*,C_*,\nu$ &
First fix the target radius. Use \eqref{eq:purabsorb} to
choose the range of $A$, set $\sigma_*=qc_0$, and bound the
errors in \eqref{eq:purresultU} and \eqref{eq:purresultL}.
Decrease $\nu$ last.\\
$\omega_0,\zeta_0,J_0$, then $V_0$ and $A_{V_0}$ &
Only now prescribe the desired total error. Fix the
tolerances and the starting width before taking the initial
interval large and using its median.\\
\hline
\end{tabular}
\endgroup
\end{center}

\Sub{Consequences of the single disk hypothesis}
\step{Forcing the exponent}
Fix $r=1/4$, put $g=h(r\,\cdot)-h_r(0)$ and
$Z=a\log r+\gamma h_r(0)$. The variable $Z$ is Gaussian of positive
variance for every $\gamma$ in our range. The field $g$ has the
unit-pinned law. Let $L_g$ be its metric distance between the
circles of radii $1/2$ and one. The internal distances between these
sets in both buffer disks equal $L_g$. Restrict any crossing to its
last visit to the first circle before its first visit to the second.
The same applies to the pair of circles scaled by $r$, whose distance
in the original field is $e^{q Z}L_g$.

Fix $s\in\R$ and $\eta'>0$.
Between the scaled circles, killing in $r B_4$ instead of $B_4$
increases the cost. Rescaling that smaller disk changes the
frequency from $T$ to $Te^Z$. The mass factor in the clock cancels
the mass factor in the reference measure of the resolvent.
On $\{s-\eta'\le Z\le s\}$ monotonicity therefore gives
\[
 \inf_{\partial B_{r/2}\times\partial B_r} H_{T,h}^{B_4}
 \le \inf_{\partial B_{1/2}\times\partial B_1} H_{Te^Z,g}^{B_4}
 \le \inf_{\partial B_{1/2}\times\partial B_1} H_{Te^s,g}^{B_4}.
\]
The first and last frequencies are deterministic. Applying
\eqref{eq:purdisk} at these frequencies gives, on this event,
\[
 n(T)(e^{qZ}L_g-o_{\PP}(1))
 \le n(Te^s)(L_g+o_{\PP}(1)).
\]
Since $L_g>0$ almost surely, the intersection with $\{L_g\ge c\}$
has positive probability for some $c>0$. For any $\epsilon>0$
and all sufficiently large $T$ the intersection still has positive
probability when both errors are required to be at most
$\epsilon L_g$. Thus the deterministic ratio $n(Te^s)/n(T)$ is
at least $(e^{q(s-\eta')}-\epsilon)/(1+\epsilon)$. Let
$\epsilon,\eta'\downarrow0$ and use $-s$ at base frequency $Te^s$
for the reverse estimate. This proves
\begin{equation}\label{eq:purrv}
 n(Te^s)/n(T)\longrightarrow e^{qs}.
\end{equation}
Monotonicity of the ratio in $s$ and continuity of the limit give
uniformity on compact intervals by a finite mesh. Summing the
log ratios for successive unit steps and bounding the last
fractional step gives $n(T)=T^{q+o(1)}$.

\step{From the disk to fixed annuli}
First, \eqref{eq:purdisk} holds with the same $n(T)$ after adding
a prescribed smooth function to $h$ on a neighborhood of
$\overline B_5$. Cut it off outside a larger disk and subtract
its unit-circle average. The resulting function belongs to the
Cameron--Martin space of the pinned field, so convergence in
probability transfers by absolute continuity. Restoring the
constant $c$ multiplies the frequency by $e^{\gamma c}$ and
the distances by $e^{\xi c}$. These factors agree in
\eqref{eq:purrv} since $q\gamma=\xi$.

We will need this estimate uniformly over fixed compact
families $\mathcal K$ of continuous additions in the supremum norm.
Use a finite smooth $\epsilon$-net. If $\|f-f_j\|_\infty\le\epsilon$,
monotonicity brackets the cost for $f$ by those for
$f_j-\epsilon$ and $f_j+\epsilon$. The corresponding internal
distances differ from those for $f$ by factors in
$[e^{-2\xi\epsilon},e^{2\xi\epsilon}]$. Over the whole family
the two internal diameters of $\ba(0,3)$ are bounded by a
deterministic multiple of their almost surely finite unperturbed
values. First take $T\to\infty$ for the finite collection of
shifts, then $\epsilon\downarrow0$.
All perturbed costs and distances may be defined by modifying
the clock and reweighting lengths, respectively. The comparison
uses one event for all members of $\mathcal K$ at a given $T$.

For each fixed $J$ we claim
\begin{equation}\label{eq:purann}
 D_J^+-o_{\PP}(1)\le H_T^{W_J}/n(T)
                 \le D_J^0+o_{\PP}(1)\quad\text{on }K_J^2 .
\end{equation}
For the lower bound take a smooth nonnegative penalty supported
in $W_J^+\setminus\overline W_J$, at least one on each of two
closed annular collars separating $W_J$ from the two boundaries
of $W_J^+$. Add $k$ times this function to the field for a
positive integer $k$. This leaves the killed cost in $W_J$
unchanged, so the $B_4$ cost for the modified field gives a
lower bound for the original cost in $W_J$.
In the modified metric a path from $K_J$ leaving $W_J^+$ must
pay at least $e^{\xi k}$ times the minimum of the two original
collar crossing distances. This minimum is positive almost
surely. For large enough $k$ the price exceeds the original
$D_J^0$-diameter of $K_J$. Paths staying in $W_J^+$ have only
increased in length. Thus with probability tending to one as
$k\to\infty$, the modified internal distance in $B_5$ dominates
$D_J^+$ on $K_J^2$. Apply \eqref{eq:purdisk} for fixed $k$
before sending $k\to\infty$.

For the upper bound use targets of radius $T^{-\kappa}$ as in
Lemma~\ref{lem:small}, with $\kappa$ sufficiently large. The compact
sets $\overline W_J^0$ and $\partial W_J$ have positive
$D_h^{B_5}$-distance almost surely. Fix a small deterministic $d_1>0$
so that this distance exceeds $4d_1$ with arbitrarily high probability.
Cover $\partial W_J$ by polynomially many targets centered on it.
Any exit hits one such target before leaving $B_4$.
By \eqref{eq:purdisk}, \eqref{eq:res} and $\log T=o(n(T))$,
the discounted exit probability from any point of
$\overline W_J^0$ is at most $e^{-3d_1 n(T)}$ with the
indicated high probability. On the same event, for pairs in
$\overline W_J^0$ at $D_h^{B_{7/2}}$-distance at most $d_1$,
the discounted chance $p_B$ to hit the target before exiting
$B_4$ is at least $e^{-2d_1n(T)}$. Requiring this hit before
exiting $W_J$ reduces $p_B$ by at most the exit discount,
leaving at least $p_B(1-e^{-d_1n(T)})$. By \eqref{eq:res},
uniformly for these pairs,
\[
 H_T^{W_J}\le H_T^{B_4}+o(n(T))
       \le n(T)\big(D_h^{B_{7/2}}+o_{\PP}(1)\big).
\]
Take paths within $\epsilon$ of the internal infimum in $W_J^0$
and cut at successive increments $d_1$ of length. Each piece
meets the short-pair condition, and the sum of the
$B_{7/2}$-internal distances is at most the path length.
The number of pieces is bounded by
$1+(\diam_{D_J^0} K_J+\epsilon)/d_1$, a tight random variable.
The triangle errors in \eqref{eq:res} divided by $n(T)$
therefore vanish in probability. Let $\epsilon$ and the
exceptional probability decrease to zero. This proves
\eqref{eq:purann}.
For prescribed smooth additions the proof is unchanged. Applying
the same finite net argument on $\overline W_J^+$, with smooth
approximants defined on $\overline B_5$, gives uniform errors
over each compact family of additions. For later use, if
$p_J(T)$ is the probability of a violation by more than a fixed
tolerance for some addition in this family, then
$\sup_{T\ge T_0}p_J(T)\to0$ as $T_0\to\infty$. The supremum here
is taken after computing a probability at each frequency.

\step{The upper strip tail required below}
We will also need an upper bound for the cost $\ttc_T$ of the
reference strip in the Dirichlet field on $B_{16}$. We derive
it directly from \eqref{eq:purdisk}, independently of the
variance argument. We claim
\begin{equation}\label{eq:purstrip}
 \sup_{T>0}\PP[\ttc_T>e^u n(T)]\le C e^{-c u^2},\qquad u\ge0 .
\end{equation}
First $\ttc_T/n(T)$ is tight. Join the centers of the end sets by
a fixed finite chain of points, each successive pair in a copy of
$B_3$ whose concentric copy of $B_4$ lies inside the strip.
In each disk the corresponding $H_T/n(T)$ is tight. To see this,
couple the Dirichlet patch with a rescaled unit-pinned field by
matching their zero-boundary parts on a slightly larger disk.
The continuous difference has tight supremum on the smaller disk.
Restrict to a large bound on it and use monotonicity, similarity,
\eqref{eq:purdisk} and \eqref{eq:purrv} with a fixed multiplier.
The positive margin of each pair inside its copy of $B_3$ makes
the bound uniform also for starts within $T^{-\kappa}$ of the
first point of each pair.
Apply Lemma~\ref{lem:small} in each disk at this common target
radius. The strong Markov property at successive hits concatenates
the estimates, since all the disks are contained in the strip.
Only finitely many errors occur, and $\log T=o(n(T))$. The final
target lies inside the terminal end set. Reversing the chain controls
the other orientation. Bounded frequencies use monotonicity and
$n\ge1$.

We have just shown that
$\sup_{T>0}\PP[\ttc_T>e^u n(T)]\to0$ as $u\to\infty$.
Apply the upper-tail recursion of Lemma~\ref{lem:tails}
with the deterministic function $a_{\rm ref}(T)=n(T)$.
It gives \eqref{eq:purstrip} without using either quantile
or a variance bound for the present normalization.

\Sub{Sites and changes of frequency}
Rescaling about a site changes both the frequency and the unit
of distance. We will use the relation between these changes when summing errors.
For a deterministic $z$ and integers $i\ge0$ put $r_i=e^{-i\Delta}$
and define
\begin{align*}
 g_i(w)&=h(z+r_iw)-h_{r_i}(z),&
 U_i&=ai\Delta-\gamma(h_{r_i}(z)-h_1(z)),\\
 w_i&=v+\gamma h_1(z)-U_i,&
 S_i&=r_i^{\xi Q}e^{\xi h_{r_i}(z)}=e^{q(w_i-v)} .
\end{align*}
The $g_i$ have the pinned whole-plane law. Under $u\mapsto z+r_i u$
the exact transformations are, for every $v\in\R$,
\begin{align}
 H^{z+r_i O}_{e^v,h}(z+r_i u,z+r_i u')
 &=H^O_{e^{w_i},g_i}(u,u'),\nonumber\\
 D_h(z+r_i u,z+r_i u'\,;z+r_i O)
 &=S_i D_{g_i}(u,u'\,;O).\label{eq:purscale}
\end{align}
The last argument of $D$ specifies the domain of the
internal distance. The first equality follows from the Green identity
and \eqref{eq:scale}. There is no additional density factor
in dimension two. The second follows from the similarity and
constant-shift rules of \cite{GM}. These statements hold
simultaneously in the frequency by continuity. For a given
$V$ we use only finitely many deterministic sites and scales.
Only the centered increment $h_{r_i}(z)-h_1(z)$ enters $U_i$.
We restore the absolute level through $v+\gamma h_1(z)$ after
testing the grid of frequencies.

The Gaussian product estimate of Lemma~\ref{lem:purgaussian}
controls overlapping annuli. We now compute the loss from
overlap in the present coordinates.

Fix one site $z$. For events $F_i$ measurable from
$g_i|_{W_J^+}$ and any finite set $I$ of distinct indices,
\begin{equation}\label{eq:purblock}
 \PP\left[\bigcap_{i\in I}F_i\right]
 \le \prod_{i\in I}\PP[F_i]^{1/(C_0(J+1))}.
\end{equation}
There is also a conditional version. Put
$\mathcal F_z=\sigma(h_{e^{-s}}(z)-h_1(z):s\in\R)$.
Given $\mathcal F_z$, the same inequality holds for events of
the angular blocks, with both probabilities conditional and
with the choice of events allowed to depend on $\mathcal F_z$.

To see this, use log radius coordinates. The restriction at $i$
is generated by radial increments and angular modes over
$[i\Delta-\log3,(i+J)\Delta+\log4]$. Subtracting the circle
average at the index removes the common additive constant.
The radial process relative to radius one is a two-sided Brownian
motion independent of the angular field. The independent angular
sine and cosine processes of order $k\ge1$ have covariance
proportional to $\exp(-k|u-u'|)$ by Fourier expansion of the
logarithmic kernel. The radial increments on disjoint intervals
are independent. For a single angular mode the covariance
kernel factors across any intervening time. Equivalently, the
Gaussian mode is Markov. Across a gap $l>0$, conditional
expectations of linear observables on the two sides given the
adjacent endpoint values are linear in the respective endpoint
values. Their covariance is the original covariance, and the
endpoint correlation is $e^{-kl}$. This bounds the absolute
correlation of unit observables by $e^{-kl}$. Independence across
modes and Cauchy--Schwarz give $e^{-l}$ for the blocks. For
overlapping intervals use one. At each index at most $2J+O(1)$
intervals overlap, and the remaining correlations are bounded
by a summable geometric progression. Thus the row sum in
Lemma~\ref{lem:purgaussian} is at most $C_0(J+1)$, proving
\eqref{eq:purblock}. Conditioning on $\mathcal F_z$ leaves the
angular law unchanged, giving the conditional version. We never
condition on $h_1(z)$ itself.

Here is the counting consequence used below. At one site take
at most $m'\le C_1V$ distinct indices, with one failure event
per index as in \eqref{eq:purblock}. Suppose each failure
probability is at most $e^{-K_*(J+1)}$. For $\theta,A_0>0$,
the probability of at least $\theta V$ failures is bounded by
\begin{equation}\label{eq:purcount}
 2^{m'} \exp(-K_*\theta V/C_0)\le e^{-A_0 V}
\end{equation}
provided $K_*\theta/C_0\ge A_0+C_1\log 2$. Indeed, sum
\eqref{eq:purblock} over subsets of $\lceil\theta V\rceil$
indices. In the conditional version the subset of indices to
be tested may be fixed by $\mathcal F_z$, provided the marginal
bound holds conditionally there. For fixed-width blocks the
required marginal failure probability is a fixed positive number.

The deterministic step in choosing a scale is to find an index
where every later value lies above a line of prescribed slope.
Large jumps can skip acceptable values. The following count
keeps their contribution explicit.

\begin{lemma}[Counting contacts]\label{lem:contacts}
Fix integers $m\le n$, numbers $U_i\in\R$ and $Z_i\ge0$
for $m\le i\le n$, and $c>0$. Put
\[
 F_i=\min_{i\le k\le n}\{U_k-Z_k-c(k-i)\},\qquad
 P_i=Z_i+|U_{i+1}-U_i|\quad(i<n).
\]
Call $i$ a contact if $F_i=U_i-Z_i$. For a measurable
$E\subset[F_m,F_n]$ and $L>0$, the number of contacts $i<n$
with $P_i\le2L$ and $[F_i,F_{i+1}]\cap E\ne\varnothing$ is
at least
\[
 \frac{|E|-c(n-m)-2\sum_{i=m}^{n-1}(P_i-L)_+}{2L}.
\]
At each such contact $U_k-Z_k\ge U_i-Z_i+c(k-i)$ for all
$i\le k\le n$.
\end{lemma}
\begin{proof}
The identity $F_i=\min(U_i-Z_i,F_{i+1}-c)$ shows that $F$
is increasing with increment $c$ at noncontacts. At a contact
its increment is at most $P_i$ since $Z_{i+1}\ge0$.
The total length lost at contacts with $P_i>2L$ is at most
$2\sum(P_i-L)_+$. The remaining contact intervals each
cover length at most $2L$. The final assertion follows
from the minimum defining $F_i$.
\end{proof}

The next lemma gives many choices of a scale at each site. We
will later discard scales where a kernel test fails. Two
properties must survive. We want the local log frequency near
a prescribed set $E$, with an overshoot bounded by $2L$. We
also want $U_{i+J}-U_i$ large, so that joining paths at radius
$r_{i+J}$ is inexpensive compared with crossing at radius $r_i$.
Fix $\eta_0>0$ with $a>\gamma(2+\eta_0)$.
\begin{lemma}[Many choices of a scale]\label{lem:purcontact}
There exist $B>1$, $b_g>0$, $c_0>0$, $\theta>0$, $L<\infty$
and $0<m<1<M_0$ with the following properties. Use a square mesh
of spacing $e^{-(B+2)V}$ in $B(0,3)$, and let
$i_{\max}=\lceil BV/\Delta\rceil$. For all large $V$, outside
an event of probability at most $e^{-cV}$, the following
assertions hold at every mesh site.
One has $|\gamma h_1(z)|\le .01V$. For any
$v'\in[.98V,2.02V]$, any measurable set
$E\subset[.65V,.85V]$ of length at least $.1V$, and any integer
$1\le J\le\sqrt V$, there are at least $2\theta V$ indices $i$ with
\begin{align}
 i\Delta&>b_g V,\qquad i+J\le i_{\max},\qquad U_{i+J}-U_i\ge c_0 J,\nonumber\\
 v'-U_i&\in [u,u+2L]\quad\text{for some }u\in E,\label{eq:purcontact}\\
 D_{g_i}(\partial B_{1/2},\partial B_1\,;\mathcal A(1/4,2))&\ge m,\qquad
 \diam_{D_{g_{i+J}}(\cdot,\cdot\,;\mathcal A(3/4,5/4))}
                       (\partial B_1)\le M_0 .\nonumber
\end{align}
Here $B_s=B(0,s)$. The statement for arbitrary $E$ follows
deterministically from the same finite list of bounds.
\end{lemma}

\begin{proof}
Choose $B$ so large that
\[
 (a-\gamma(2+\eta_0))B>5,\qquad
 (2+\eta_0)^2 B/2>2(B+2)+1 .
\]
There are $O(e^{2(B+2)V})$ sites. At each, the increments of $U_i$
are independent normals of mean $a\Delta$ and variance
$\gamma^2\Delta$. With $s=i_{\max}\Delta$, the probability at
one site of $U_{i_{\max}}\le4V$ is bounded by
$\exp(-(2+\eta_0)^2s/2)$, since $4V<(a-\gamma(2+\eta_0))s$.
The variance of $h_1(z)$ is uniformly bounded, so the pinning
bound fails with probability at most $C e^{-cV^2}$ per site.
For $i\Delta\le b_gV$ the mean and variance of $U_i$ are at most
$a b_g V$ and $\gamma^2 b_g V$. Choose $b_g>0$ so small that
$a b_g<.1$ and $(.1-a b_g)^2/(2\gamma^2 b_g)>2(B+2)+1$.
By a union bound, outside an event of probability at most
$e^{-cV}$, the pinning bound, $U_{i_{\max}}>4V$ and
$U_i<.1V$ at the early indices all hold at every site.

Fix $A_0>2(B+2)+10$. For a sufficiently large $L$ we have at
a single site, except with probability $e^{-A_0 V}$,
\[
 \sum_{0\le i<i_{\max}} (|U_{i+1}-U_i|-L)_+\le .001 V .
\]
Use exponential Markov with parameter larger than $2000A_0$.
The increments are independent and the log moment of one excess
tends to zero as $L\to\infty$. Choose $0<c_0<L$ small enough
that $c_0 i_{\max}\le .001 V$ for large $V$.
Apply Lemma~\ref{lem:contacts} on $[0,i_{\max}]$ with
$Z_i=0$, $c=c_0$ and the set of levels $v'-E$.
These levels lie in $[.13V,1.37V]$, between $F_0\le0$ and
$F_{i_{\max}}>4V$. Thus at least $.097V/(2L)$ contact
intervals of length at most $2L$ meet these levels.
Their left endpoints are $U_i$, so
$0\le v'-u-U_i\le2L$ for some $u\in E$.
Since $U_i\ge.13V-2L$, each has $i\Delta>b_g V$ eventually.
Each still needs a rise of more than $2V$ to reach $F_{i_{\max}}$.
Any stretch of at most $\lceil\sqrt V\rceil$ increments has sum
at most $(L+c_0)\lceil\sqrt V\rceil+.001V$, by the same excess
bound. This proves $i+J\le i_{\max}$ throughout the required
range of $J$. Moreover $F_i=U_i$ implies
$U_k\ge U_i+c_0(k-i)$ for every $i\le k\le i_{\max}$.
This gives the drift estimate simultaneously for all $J$.

Choose $\theta>0$ with $5\theta<.097/(2L)$. The crossing in
\eqref{eq:purcontact} is positive and the diameter is finite
almost surely. By \eqref{eq:purcount} for fixed-width blocks we may
choose $m$ small and $M_0$ large so that fewer than $\theta V$ of
the indices $0,\ldots,i_{\max}$ violate each respective test,
with failure probability at most $2e^{-A_0V}$ per site.
For the diameter test count failures on the full list before
translating by $J$. Thus for any given $J$ we lose fewer than
$2\theta V$ among more than $5\theta V$ candidate indices.
The bounds hold for all $J$ on the same event. A union bound
over sites proves the lemma.
\end{proof}

\Sub{Uniform estimates at the two ends of a chain}
In this section put $\rho=\rho_V=e^{-\kappa V}$ with
$\kappa>B+10$ and $\kappa\eta>5$ for a fixed
$0<\eta<\chi=(2-\gamma)^2/2$. The same target radius will work
for all frequencies and domains in a comparison. For an open disk
or round annulus $O\subset B(0,6)$ and $v\in[V,2V]$ let
\[
 P_v^O(x,y)=-\log\E_x\left[
 e^{-e^v A_{\tau_{\ba(y,\rho)}}}
 \ind_{\{\tau_{\ba(y,\rho)}<\sigma_O\}}\right].
\]
The estimates below are uniform in the placement and radii of
$O$, including the ratio of its two radii in the annular case.

\begin{lemma}[End pieces]\label{lem:purend}
For all large $V$, outside an event of probability at most
$e^{-cV}$, the following hold simultaneously for all $v\in[V,2V]$
and all such $O$. On this event the mass constant $M$ on
$B(0,7)$ satisfies $M\le e^V$.
\begin{enumerate}
\item For endpoints at distance at least $50\rho$ from $O^c$,
$|H^O_{e^v}-P_v^O|\le C V$. Moving either endpoint by at most
$3\rho$, with this clearance, changes either cost by at most $CV$.
The triangle inequality holds for each cost with additive error $CV$
when all three points have the same clearance.
\item If $x,y\in B(0,4)$, $|x-y|\le 10e^{-b_g V}$ and both
have distance at least $e^{-b_g V/2}$ from $O^c$, then
\begin{equation}\label{eq:pursmall}
 D_h(x,y\,;O)+e^{-qv}H^O_{e^v}(x,y)\le e^{-cV}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\step{Changing targets}
By \eqref{eq:mom} and its consequence for $M$ we can impose
$M\le e^V$ at the stated cost. The mean loss from discounting
up to exit from a ball of radius $20\rho$ is at most
$C e^{3V}\rho^\eta=o(1)$. We first work with endpoints of
clearance at least $20\rho$, leaving spare room to move them
later. At distance $\rho$ from the pole the discounted Green kernel lies
between $c$ and $CV$. The upper estimate follows by domain comparison
with a fixed large disk. For the lower estimate compare with the
disk of radius $4\rho$ about the pole and use \eqref{eq:green}
there. The correction is $O(e^{3V}\rho^\eta)$ by integrating
the two logarithms using Cauchy--Schwarz and the power mass bound.
Inside the target, stop on exiting it and use the same mean loss
bound to retain a positive lower bound. From outside the target,
stopping at its boundary gives
\[
 c e^{-P_v^O(x,y)}\le g^O_{e^v}(x,y)\le C V e^{-P_v^O(x,y)} ,
\]
where $g^O$ denotes the discounted Green kernel. Taking the
truncated negative logarithm gives the first comparison. Inside,
$P_v^O=0$ and $H_{e^v}^O=O(1)$. To move a target by $3\rho$,
restart on first entrance to the old target. There is a uniformly
positive discounted chance to reach the new one inside a
$10\rho$ neighborhood, by Brownian scaling and the mean loss bound.
Use symmetry of $H$ and the comparison just proved to move
the starting point. To concatenate, restart at the first hit of
an intermediate target. The next starting point then differs
from its center by at most $\rho$. With the stated $50\rho$
margins every use of the comparison has the required clearance.
These arguments use the Green representation \eqref{eq:green}
in each domain and a common bound on $M$. They require no
probabilistic union over the domains.

\step{The metric on short pieces}
Take $s=20e^{-b_gV}$ and a mesh of spacing $s$. Write $p_0=2/\xi$.
At each mesh point $z$ in a fixed compact neighborhood of $B(0,4)$
we claim
\begin{equation}\label{eq:purdiam}
 \E\left[\left(\diam_{D_h(\cdot,\cdot\,;B(z,4s))}\ba(z,2s)\right)^{p_0}\right]
 \le C s^{2Q-2}.
\end{equation}
In fact
$p_0<4d_\gamma/\gamma^2$, so the unit internal diameter has a
finite $p_0$-moment by \cite[Theorem 1.8]{Weak}. Call the
diameter in the unit coordinates $Z$, computed from the
recentered field $h(z+s\,\cdot)-h_s(z)$. By scaling, the
expectation on the left is
\[
 s^{2Q}\E[e^{2h_s(z)} Z^{p_0}]
 =s^{2Q} e^{2\Var h_s(z)}\E_{\rm tilt}[Z^{p_0}],
\]
where the tilted law has density $e^{2h_s(z)-2\Var h_s(z)}$.
Under this law the recentered field changes by the deterministic
function $2\operatorname{Cov}(h_s(z),h(z+s\,\cdot)-h_s(z))$.
The log part of this covariance is $-\log\max(1,|\cdot|)$
and the pinning terms are bounded and continuous on $B(0,4)$.
The Weyl rule therefore bounds the tilted moment by a constant
times the original one. Since $\Var h_s(z)=\log(1/s)+O(1)$,
this proves \eqref{eq:purdiam}. There are $O(s^{-2})$ sites
and $2Q-4>0$.
Markov's inequality at threshold $e^{-c'V}$ gives total failure
probability at most $C e^{p_0c'V}s^{2Q-4}$, exponentially small
for $c'>0$ sufficiently small. Taking a site nearest $x$ puts
both endpoints in $\ba(z,2s)$ and $B(z,4s)$ in $O$.

\step{The kernel on short pieces}
At sites of $r\mathbb Z^2$ in $B(0,5)$ use both orientations
of the strip in Section~\ref{sec:quant}, for dyadic scales
\[
 \rho/256\le r\le C e^{-b_g V},
\]
where $C$ is a sufficiently large fixed constant. In the decomposition
of \eqref{eq:alpha}, require $\sup L\le(2+\eta_0)\log(1/r)$
on each strip. For one strip the center variance is
$\log(1/r)+O(1)$ and the oscillation has a uniform Gaussian tail.
Using coefficient $2+\eta_0/2$ at the center gives failure
probability $O(r^{2+c})$ per copy for some $c>0$, even after
including the oscillation. Summing over $O(r^{-2})$ copies and
the dyadic scales gives a bound $e^{-c'V}$. The physical strip
cost at log frequency $v$ is
bounded by the fresh strip cost at $e^{\lceil v\rceil}r^{\chi'}$,
where $\chi'=a-\gamma(2+\eta_0)>0$.
For fixed $\eta_1>0$ to be chosen below, \eqref{eq:purstrip}
bounds the latter by
\[
 C e^{\eta_1 V} n(e^{\lceil v\rceil}r^{\chi'})
 \le C_{\eta_1} e^{\eta_1 V}
 \left(1+e^{(q+\eta_1)v}r^{(q+\eta_1)\chi'}\right)
\]
simultaneously, except with probability $e^{-c_{\eta_1} V^2}$.
Here the number of copies times the number of integer frequencies
is at most $e^{C'V}$. We used regular variation for the last bound.
After division by $e^{qv}$ the two terms are bounded by constants
times $e^{-(q-\eta_1)V}$ and $e^{(3\eta_1-q b_g\chi')V}$.
Choose $0<3\eta_1<q\min(1,b_g\chi')/2$ so both are exponentially small.
If $|x-y|\le\rho$ the first part of the lemma suffices.
Otherwise use the chain \eqref{eq:striproute} in
Figure~\ref{fig:chain} with target radius $\rho$ and
finest scale in $[\rho/200,\rho/100]$. The mean loss bound
gives the required final discount. This use of the chain
requires only \eqref{eq:purstrip} for the sizes of the costs.
All strips lie within $C'e^{-b_g V}$ of the pair, hence in $O$ by
the assumed clearance. The potential at $x$ is bounded below by
a fixed positive constant times the exponential of minus the
sum of the $O(V)$ strip costs. Thus $e^{-qv}P_v^O(x,y)$ is
exponentially small in $V$. The comparison in part 1 proves
\eqref{eq:pursmall} after reducing $c$.
\end{proof}

\Sub{Ordered paths inside a killed domain}
For a lower bound we must compare the cost of one trip with the
sum of costs of selected subarcs in different killed domains.
The subarcs may depend on the whole trip. We construct a path on
which this comparison holds for all choices of subarcs at once.

\begin{lemma}[A path for the lower bound]\label{lem:purpath}
Fix an integer $1\le J'\le\sqrt V$, $O=W_{J'}$, $v\in[V,2V]$ and
$x,y\in K_{J'}$. Let $(K_l',O_l')$ be a family of at most $e^{C_2 V}$
compact sets with open disk or annulus neighborhoods contained
in $B(0,6)$, with $\dist(K_l',(O_l')^c)\ge100\rho$.
On the event of Lemma~\ref{lem:purend},
there is a continuous path in $O$ from $x$ to $\ba(y,\rho)$ such
that for \emph{every} finite list of $k$ time-ordered subarcs with
disjoint interiors in time, the $j$-th in $K'_{l_j}$ with endpoints
$u_j,u'_j$, one has
\begin{equation}\label{eq:purpath}
 \sum_{j=1}^k H^{O'_{l_j}}_{e^v}(u_j,u'_j)
 \le H^O_{e^v}(x,y)+C(k+1)V .
\end{equation}
The constant can depend on $C_2$. The family may be chosen from
the field before selecting the path.
\end{lemma}

\begin{proof}
All probabilities in this proof are for ordinary Brownian motion
at the fixed field. Put $\tau=\tau_{\ba(y,\rho)}$, and give
paths mass $e^{-e^v A_\tau}\ind_{\{\tau<\sigma_O\}}$ against the
Brownian law. Total mass is $e^{-P}$, $P=P_v^O(x,y)$.
If $x$ lies in the target use the constant path. Otherwise,
$P\le e^{B_0V}$ for a deterministic $B_0$. Indeed, inside $K_{J'}$
one can follow two radial segments and a circular arc of bounded
total Euclidean length. This route is at distance at least
$\alpha_{J'}/2\gg\rho$ from $O^c$, uniformly in $J'$.
Divide the route into at most $C/\rho$ steps of size at most
$\rho/2$. Starting anywhere within $\rho/8$ of the current
point, the discounted probability of reaching the $\rho/8$-ball
of the next point before moving $5\rho$ is bounded below by
a fixed positive constant, by Brownian scaling and the mean
loss bound. Multiplying these probabilities gives $P\le C/\rho$.

Take $B_1>B_0+1$, $B_2>B_0+2\kappa+2$, a horizon
$T=e^{B_1 V}$ and time mesh $d_V=e^{-B_2V}$. We can discard
paths with $\tau>T$ or with displacement greater than $\rho/20$
over any interval of length at most $2d_V$ up to $\tau$, losing
mass less than $e^{-P}/4$. Indeed, on paths with positive weight,
$\tau>T$ requires survival in a fixed disk until $T$, of
unweighted probability at most $C e^{-cT}$. Up to $T$ the
unweighted displacement error is at most
$C(1+T/d_V)e^{-c\rho^2/d_V}$ by a union over overlapping
mesh intervals. Both bounds are $o(e^{-P})$.

Round each subarc time interval inward to the mesh. If it
contains fewer than two grid times, its duration is at most
$2d_V$ and the endpoints differ by at most $\rho/20$, so its
cost is $O(V)$. For each remaining interval record its first
and last grid times, its domain label and the positions at
these times rounded
to spatial mesh accuracy $\rho/10$. Spatial labels have clearance
at least $50\rho$ in the recorded domains. For an ordered list of
$j$ records let $h_a$ be the cost $H^{O'_{l_a}}_{e^v}$ between
the two spatial labels in record $a$. All paths giving this
list are contained in a measurable event of weighted mass at most
\[
 \exp\left(-\sum_{a=1}^j h_a+CjV\right).
\]
Indeed the recorded intervals lie before or up to $\tau$. Their
interiors are disjoint, so dropping all discounts outside them
only increases the weight. We can now drop the terminal condition
and the constraint on $\tau$ as well. On each recorded interval
we keep just the requirements that the path start within
$\rho/10$ of its first label, stay in its recorded domain and
end within $\rho$ of its final label. Its discount is at most
the discount up to first hitting the $\rho$-ball of the final
label during the interval. By Lemma~\ref{lem:purend}, the
expected discount on this event is at most $e^{-h_a+CV}$,
uniformly over the allowed starting positions. The Markov
property at the \emph{deterministic} mesh times multiplies
these bounds, even for adjacent intervals. We have avoided
stopping at the original subarc times, which can depend on
the future.

There are at most $e^{C_3jV}$ lists, since each record uses a fixed
number of labels from sets of at most exponential size in $V$.
Take $C_4>C+C_3+1$. The total mass of the covering events
for lists with $\sum h_a>P+C_4(j+1)V$ is bounded by
$e^{-P}\sum_{j\ge1} e^{-jV}<e^{-P}/4$ for large $V$.
Choose a path outside these events and the time and displacement
errors. Undoing the rounding costs $O(V)$ per subarc, including
those omitted, by Lemma~\ref{lem:purend}. Replacing $P$ by
$H^O_{e^v}(x,y)$ costs another $O(V)$. This proves
\eqref{eq:purpath} for every list on that same path.
The argument is deterministic in the environment and the pair,
so no union bound over pairs or continuous frequencies is needed.
\end{proof}

\Sub{The error in one comparison}
We now compare the costs on $O=W_{J'}$ with distances on
$O^0=W_{J'}^0$ and $O^+=W_{J'}^+$. This part is deterministic
on the event of Lemma~\ref{lem:purend}. It will be used both to
begin the iteration and to advance it. Fix $v\in[V,2V]$ and
$1\le J,J'\le\sqrt V$. A copy at $(z,i)$ consists of
\[
 K'=z+r_i K_J,\quad W'=z+r_i W_J,\quad
 W'{}^0=z+r_i W_J^0,\quad W'{}^+=z+r_i W_J^+ .
\]
Write $D'{}^0,D'{}^+$ for internal distances in the indicated
physical domains. Abbreviate $F^U=H^U_{e^v}/(Ae^{qv})$.
Use $0\le\omega\le1$ and $0\le \zeta\le \zeta_*=m/(4e)$.
For an upper comparison suppose we have copies satisfying
\begin{equation}\label{eq:purcopyU}
 F^{W'}\le e^\omega D'{}^0+\zeta S_i \quad\hbox{on }(K')^2,
\end{equation}
and for a lower comparison suppose we have copies satisfying
\begin{equation}\label{eq:purcopyL}
 F^{W'}\ge e^{-\omega} D'{}^+-\zeta S_i \quad\hbox{on }(K')^2.
\end{equation}
The two collections may differ. For each comparison we require
that the disks $B(z,r_i\alpha_J/2)$ cover $B(0,2)$. Use only
the mesh of Lemma~\ref{lem:purcontact}, with indices satisfying
the size and drift bounds and both metric tests there, and with
$w_i\ge V/2$. By scaling, in each copy
\begin{equation}\label{eq:purjoin}
 D'{}^+(\partial B(z,r_i\alpha_J),\partial B(z,r_i))\ge m S_i,
 \qquad
 \diam_{D'{}^0}\partial B(z,r_i\alpha_J)
       \le M_0 e^{-q c_0 J} S_i .
\end{equation}
For the first inequality, a crossing contains a subpath from
radius $1/2$ to radius one in the closed annulus between them,
in unit coordinates. For the second, the annulus in the diameter
test at $i+J$ lies in $W'{}^0$ in physical coordinates, and
$S_{i+J}/S_i=e^{-q(U_{i+J}-U_i)}$. The important point is that
joining on the inner circle costs an exponentially small fraction
of the lower bound for a full crossing.

Whenever $B(z,r_i\alpha_J/2)$ contains a point of $O^0$, the
entire $W'{}^+$ lies in $O$. If it contains a point of $O$,
then $W'{}^+\subset O^+$. In fact all points of $W'{}^+$ are
within $4r_i\le4e^{-b_g V}$ of the covered point, whereas the
two margins are at least $\alpha_{J'}/4\ge e^{-\Delta\sqrt V}/4$.
In either case $K'$ has clearance at least
$r_{i+J}/2\ge r_{i_{\max}}/2$ in $W'$, greater than $100\rho$
for large $V$. The number of copies is at most $e^{C_2 V}$
for fixed $C_2$, even using all sites and indices.
Choose $0<\epsilon_*<q/4$ smaller also than half the exponent
in \eqref{eq:pursmall}.
Since $w_i\ge V/2$, for $|\log A|\le\epsilon_*V$ we have
\begin{equation}\label{eq:purabsorb}
 \frac{CV}{Ae^{qv}}\le e^{-cV},\qquad
 \frac{CV}{Ae^{qv} S_i}=\frac{CV}{Ae^{qw_i}}\le e^{-cV}.
\end{equation}
Hence the error for one triangle or one recorded subarc is
exponentially small even when measured in units of $S_i$.
Both end costs in \eqref{eq:pursmall}, with the kernel now
divided by $Ae^{qv}$, are bounded by $e^{-cV}$ after reducing $c$.
All these exponents are uniform in $J,J'$.

\begin{figure}[tb]
\centering
\setlength{\unitlength}{1pt}
\definecolor{rim}{HTML}{86A4AD}
\definecolor{joinarc}{HTML}{AD5321}
\newcommand{\trimpanel}{%
  \color{rim}\linethickness{0.7pt}%
  \qbezier(82,52)(82,63.6)(90.2,71.8)
  \qbezier(90.2,71.8)(98.4,80)(110,80)
  \qbezier(110,80)(121.6,80)(129.8,71.8)
  \qbezier(129.8,71.8)(138,63.6)(138,52)
  \qbezier(138,52)(138,40.4)(129.8,32.2)
  \qbezier(129.8,32.2)(121.6,24)(110,24)
  \qbezier(110,24)(98.4,24)(90.2,32.2)
  \qbezier(90.2,32.2)(82,40.4)(82,52)
  \color{navy}\linethickness{1.8pt}%
  \qbezier(15,43)(27,70)(48,58)
  \qbezier(48,58)(66,46)(82,52)
  \put(15,43){\circle*{3.9}}\put(82,52){\circle*{3.9}}
  \put(3,36){\makebox(9,10){$x$}}\put(69,58){\makebox(10,9){$u$}}
  \color{deep}\linethickness{1.8pt}%
  \qbezier(110,24)(134,9)(152,24)
  \qbezier(152,24)(170,39)(188,31)
  \put(110,24){\circle*{3.9}}\put(188,31){\circle*{3.9}}
  \put(100,9){\makebox(10,10){$v$}}\put(191,27){\makebox(10,10){$w$}}}
\begin{picture}(418,106)
\put(0,89){\makebox(202,14){\small\bfseries\color{navy}Before trimming}}
\put(216,89){\makebox(202,14){\small\bfseries\color{navy}After trimming}}
\put(0,0){\trimpanel}
\put(216,0){\trimpanel}
\color{rim}\linethickness{1.2pt}
\qbezier[14](82,52)(99,72)(108,57)
\qbezier[15](108,57)(120,46)(110,24)
\put(108,57){\circle*{3.8}}
\put(111,58){\makebox(11,10){\color{navy}$z'$}}
\color{joinarc}\linethickness{2pt}
\qbezier(298,52)(298,40.4)(306.2,32.2)
\qbezier(306.2,32.2)(314.4,24)(326,24)
\put(298,52){\circle*{3.9}}\put(326,24){\circle*{3.9}}
\end{picture}
\caption{One step when $x$ lies outside the next inner disk.
The old chain first touches the disk at $u$ and ends at $z'$.
The dotted path from $u$ to $z'$ is discarded from the old chain.
The next step has an uncontrolled portion from $z'$ to $v$ and
a candidate arc from $v$ to $w$. Replace the two dotted
pieces by a circle arc from $u$ to $v$. The arc specifies where
a later cut can fall. We charge only a distance between its
surviving endpoints. The outer circle through $w$ is omitted.}
\label{fig:trim}
\end{figure}

\step{Path decomposition}
For the upper bound start with a continuous path in $O^0$ from
$x$ to $y$, and for the lower bound take the path in $O$ from
Lemma~\ref{lem:purpath} with the lower collection. At the
current point choose a covering disk $B(z,r_i\alpha_J/2)$.
Follow the path to its first subsequent hit of $\partial B(z,r_i)$.
If there is no such hit, stop. The remaining displacement is
at most $2e^{-b_g V}$. For each completed step retain the arc
from the last hit of $\partial B(z,r_i\alpha_J)$ before this outer
hit up to the outer hit itself. Call this the candidate arc.
The candidates are ordered, have disjoint interiors in time,
and lie in their respective $K'$. Each step moves at least
$r_{i_{\max}}/2$, so uniform continuity gives only finitely
many steps. Denote their number by $k$ and put
$\Sigma=\sum_{j=1}^k S_{i_j}$, counting repeated uses of a copy
with multiplicity. The notation $i_j$ includes its center.

There is no cost estimate for the portion of a step preceding
its candidate. We avoid including that portion by trimming a
chain already constructed from $x$. Start with the constant
chain at $x$. Before each step, the chain ends at the current
point, inside the next inner disk $B(z,r_i\alpha_J)$.
\begin{enumerate}
\item If $x$ lies outside the closed inner disk, truncate the
chain at its first contact with the disk. Join this contact
to the candidate start by any continuous arc on the inner
circle, and append the candidate, as in Figure~\ref{fig:trim}.
\item If $x$ belongs to the closed inner disk, discard the
whole chain. Use the straight segment from $x$ to the candidate
start, followed by the candidate.
\end{enumerate}
In both cases the new chain ends at the outer hit, as required
for the next step. Each later truncation keeps only a prefix of
the current chain. Thus at the end each candidate contributes
at most one subarc, and the surviving subarcs are still ordered
on the original path. Each step also contributes at most one
circle arc. Even after a truncation, its two endpoints remain
on the same circle. We charge the internal distance of these
endpoints, so the circle arc itself need not be rectifiable.

There is at most one straight initial piece, possibly truncated.
Its endpoints are within $4e^{-b_g V}$ of $x$. The last outer
hit is within $2e^{-b_g V}+\rho$ of $y$, allowing for the
target error in the lower bound. Use \eqref{eq:pursmall} for
these two end pieces, in $O$ for the upper bound and $O^+$ for
the lower bound. This is possible since
$\alpha_{J'}/4>e^{-b_g V/2}+4e^{-b_g V}$ for large $V$.
With no completed steps the whole displacement is a single
end piece.

\step{Upper estimate}
For $x,y\in K_{J'}$ take an arbitrary finite-length path from $x$
to $y$ in $O^0$ of $D_h$-length $\mathcal L$. By the first inequality
of \eqref{eq:purjoin} on the original disjoint candidates,
$m\Sigma\le\mathcal L$. Each surviving subarc has $D'{}^0$ distance
at most its original length, since $K'\subset W'{}^0$. For the
circle connections use the second inequality of \eqref{eq:purjoin}.
The copy used at each step has $W'\subset O$. Hence domain
monotonicity permits us to apply \eqref{eq:purcopyU} to every
surviving subarc and circle connection. There are at most two
charges of $\zeta S_{i_j}$ per step. All their endpoints have at least
$50\rho$ clearance in $O$, so Lemma~\ref{lem:purend} gives
\[
 F^O(x,y)\le e^\omega\mathcal L+
 (2\zeta+e^\omega M_0 e^{-q c_0 J})\Sigma+
 \frac{C(k+1)V}{Ae^{qv}}+C e^{-cV}.
\]
The number $k$ may be large. By \eqref{eq:purabsorb} the
total triangle error from the completed steps satisfies
\[
 \sum_{j=1}^k\frac{CV}{Ae^{qv}}\le
 e^{-cV}\sum_{j=1}^k S_{i_j}=e^{-cV}\Sigma .
\]
Taking the infimum over paths gives
\begin{equation}\label{eq:purresultU}
 F^O(x,y)\le
 \big(e^\omega+C(\zeta+e^{-q c_0 J}+e^{-cV})\big)D_{J'}^0(x,y)
 +C e^{-cV}.
\end{equation}

\step{Lower estimate}
For the lower collection apply \eqref{eq:purpath} first to all
the full candidates before any trimming. By \eqref{eq:purcopyL}
and \eqref{eq:purjoin},
\[
 (e^{-\omega}m-\zeta)\Sigma
 \le F^O(x,y)+\frac{C(k+1)V}{Ae^{qv}}.
\]
Since $\omega\le1$ and $\zeta\le m/(4e)$, the coefficient on the
left is at least $3m/(4e)$. Absorb the term with $k$ by
\eqref{eq:purabsorb} to get
\begin{equation}\label{eq:pursum}
 \Sigma\le C(F^O(x,y)+e^{-cV}).
\end{equation}
Apply \eqref{eq:purpath} a second time, on the \emph{same} path,
to the surviving subarcs alone. For the endpoints $u,u'$ of
such an arc, $W'{}^+\subset O^+$ and \eqref{eq:purcopyL} give
\[
 D_h^{O^+}(u,u')\le D'{}^+(u,u')
       \le e^\omega\big(F^{W'}(u,u')+\zeta S_i\big).
\]
The circle links need not occur on the original path. Bound
their distances directly in $D'{}^0$ via \eqref{eq:purjoin},
since $W'{}^0\subset O^+$. The triangle inequality in $O^+$
and the end piece estimates give
\[
 D_{J'}^+(x,y)\le e^\omega F^O(x,y)
   +C(\zeta+e^{-q c_0 J}+e^{-cV})\Sigma+C e^{-cV}.
\]
In particular, after \eqref{eq:pursum},
\begin{equation}\label{eq:purresultL}
 D_{J'}^+(x,y)\le
 \big(e^\omega+C(\zeta+e^{-q c_0 J}+e^{-cV})\big) F^O(x,y)
 +C e^{-cV}.
\end{equation}
The coefficient of $e^\omega$ in both estimates is exactly one.
The distinction between the two uses of \eqref{eq:purpath}
is essential. The first pays for the errors via \eqref{eq:pursum}.
The second bounds the main term by the cost of the original trip,
counted just once. A fixed factor greater than one on this term
would accumulate at every doubling.

\begin{proof}[Proof of Lemma~\ref{lem:propagate}]
Take the event of Lemma~\ref{lem:purcontact}. At each site
discard every index where $g_i$ fails
$\mathcal E(V/2,J;A,\omega,\zeta)$. The hypothesis bounds the
failure probability at each index since $g_i$ has the pinned
law. Choose $K_*$ in \eqref{eq:purcount} with
$C_1 V\ge i_{\max}+1$, the $\theta$ of Lemma~\ref{lem:purcontact}
and $A_0>2(B+2)+10$. By a union bound, except with probability
$e^{-cV}$, fewer than $\theta V$ indices are discarded at every
site. This uses the unconditioned block inequality on the full
list before any selection.

For $v\in[V,2V]$ take $v'=v+\gamma h_1(z)\in[.98V,2.02V]$
and $E=[.65V,.85V]$. At every site a remaining index satisfies
$w_i\in[.65V,.85V+2L]\subset[V/2,V]$ for large $V$.
The same event works for every $v$, since the local test holds
on the entire input interval. The disks $B(z,r_i\alpha_J/2)$
cover $B(0,2)$ because $r_{i+J}\ge r_{i_{\max}}$ and the mesh
is $o(r_{i_{\max}})$. By \eqref{eq:purscale}, multiplying
the local bounds by $S_i=e^{q(w_i-v)}$ gives both
\eqref{eq:purcopyU} and \eqref{eq:purcopyL}. Apply
\eqref{eq:purresultU} and \eqref{eq:purresultL} on the
event of Lemma~\ref{lem:purend}.
For $s\ge0$ we have $\log(e^\omega+s)\le\omega+s$.
In particular we may invert the lower comparison with the same
increase of the logarithmic error, since division by
$e^\omega+s\ge1$ can only decrease the additive error.
This gives \eqref{eq:purstep} with $\sigma_*=q c_0$. Decrease $\nu$
to absorb all fixed constants in the additive errors and failure
probabilities.
\end{proof}

\Sub{An initial comparison without a convergence rate}
We still have to find a single coefficient $A_V$ that works
throughout $[V,2V]$. Regular variation only compares
$\mathcal R$ at arguments a bounded distance apart. Why should
one coefficient work even approximately over this long interval?

For an upper bound it is enough to find many smaller annuli
where the local coefficient is \emph{at most} $A_V$. For the
lower bound we are free to use different annuli where it is
\emph{at least} $A_V$. A median gives both sets of log
frequencies the required size, even if $\mathcal R$ oscillates
widely. Lemma~\ref{lem:purcontact} then turns positive Lebesgue
measure into many candidate radii at every site.
\begin{lemma}[Initial interval]\label{lem:purseed}
For every fixed $0<\omega_0<1$, $\zeta_0>0$ and integer $J'\ge1$,
there are deterministic numbers $A_V>0$ with $\log A_V=o(V)$
such that
\[
 \PP[\mathcal E(V,J';A_V,\omega_0,\zeta_0)]\longrightarrow1 .
\]
\end{lemma}
\begin{proof}
Let $I_V=[.65V,.85V]$. Take $A_V$ to be the lower median of
$\mathcal R(U)$ for $U$ uniform on $I_V$. This is a deterministic
number. Both sets
\[
 E_-=\{u\in I_V:\mathcal R(u)\le A_V\},\qquad
 E_+=\{u\in I_V:\mathcal R(u)\ge A_V\}
\]
have length at least $.1V$. Regular variation gives
$\sup_{u\in I_V}|\log\mathcal R(u)|=o(V)$, hence
$\log A_V=o(V)$. Also, for the fixed $L$ of Lemma~\ref{lem:purcontact},
\begin{equation}\label{eq:purshift}
 \sup_{u\in I_V,\ 0\le s\le2L}
 |\log\mathcal R(u+s)-\log\mathcal R(u)|\longrightarrow0.
\end{equation}
Indeed \eqref{eq:purrv} holds uniformly on compact intervals
of the shift, even if $n$ has jumps.

Choose $0<\omega_{\rm in}<\log 2$ small, $0<\zeta_{\rm in}\le \zeta_*$ small, and then
a large \emph{fixed} width $J$ so that
\[
 \omega_{\rm in}+C_*(\zeta_{\rm in}+e^{-\sigma_*J})<\omega_0 .
\]
We produce two covers satisfying \eqref{eq:purcopyU} and
\eqref{eq:purcopyL}, respectively, with parameters
$A_V,\omega_{\rm in},\zeta_{\rm in}$. Constants in the preceding path estimates
are independent of $J$ and of the accuracy of the kernel tests.

For a deterministic $w$ the test on $g_i$ is
\begin{equation}\label{eq:purseedtest}
 D^+_{J,g_i}-\zeta_{\rm in}/2\le
 H^{W_J}_{e^w,g_i}/n(e^w)
 \le D^0_{J,g_i}+\zeta_{\rm in}/2\quad\text{on }K_J^2 .
\end{equation}
At a particular site the frequency will be random. In
Section~\ref{sec:joint} a bounded factor sufficed when changing
the radial part. Here we must keep the prescribed accuracy.
We use \eqref{eq:purann} for a compact family of radial corrections
to control failure conditionally on the centered circle averages.

\step{Conditioning at one site}
Fix $z$ and recall $\mathcal F_z$ from the proof of
\eqref{eq:purblock}. Write $R_i$ for the radial part of $g_i$
in the variable $s=-\log|u|$ on the interval
$I=[-\log 3,J\Delta+\log 4]$ corresponding to $\overline W_J^+$.
It is a two-sided Brownian path pinned at $s=0$.
By tightness on this fixed interval, choose a compact
$\mathcal K\subset C(I)$ making $\PP[R_i\notin\mathcal K]$
as small as desired. For any $p_1>0$, for all sufficiently large
$V$ and each $\mathcal F_z$-measurable $w\ge V/2$ we claim
\[
 \PP[\text{\eqref{eq:purseedtest} fails at }w\mid\mathcal F_z]
       \le p_1 \quad\text{a.s.\ on }\{R_i\in\mathcal K\}.
\]

Replace $R_i$ on $I$ by an independent path $R'$ of the same law.
On either side of $I$ retain the original increments from the
respective endpoint. Keep the angular part unchanged. The
resulting field $\widetilde g_i$ has the pinned whole-plane law,
since the increments outside $I$ were independent of those in
$I$. Its restriction to $W_J^+$ is independent of $\mathcal F_z$.
The difference $g_i-\widetilde g_i$ is continuous on the plane,
constant on each complementary radial range. Hence the simultaneous
Weyl rule of \cite{GM} identifies the internal distances after this
random addition. For the clock use common circle-average
approximations. Both fields have the pinned marginal law, so
one may pass to a simultaneous almost sure subsequence on each
compact set, and the exponential of the continuous difference
converges uniformly there. This gives the required multiplication
identity for the two chaos measures.

Choose compact $\mathcal K'$ with $\PP[R'\notin\mathcal K']<p_1/2$.
For every fixed frequency parameter $s\ge V/2$, the probability
that $\widetilde g_i$ fails \eqref{eq:purseedtest} at $s$ for
some addition in $\mathcal K-\mathcal K'$ is at most $p_1/2$,
by \eqref{eq:purann} for this fixed compact family of radial
functions on $\overline W_J^+$. The event is local and jointly
measurable in the fresh restriction and $s$. Test a countable
dense set of additions and pairs for a strict violation.
For each of those additions take smooth approximants on the same
chart. Uniform approximation gives convergence of internal
distances by the Weyl rule and of killed costs by monotonicity
and continuity in frequency. The function $n$ is Borel by
monotonicity.

Given $\mathcal F_z$, the failure probability for the fresh
restriction at $s=w$ is the same deterministic probability
function evaluated at $w$, by independence. Thus it is bounded
by $p_1/2$ without taking a union over frequencies. On
$\{R_i\in\mathcal K,\,R'\in\mathcal K'\}$ the required addition
is in the tested family. Including the conditional probability
of $R'\notin\mathcal K'$ proves the claim. We used the fresh
radial path only to bound one conditional probability. For
joint estimates we return to the original angular blocks.

\step{Choosing the two covers}

Choose $s_0>0$ with $qs_0<\omega_{\rm in}/3$ and a deterministic
equally spaced grid in $[.98V,2.02V]$ of mesh in
$[s_0/2,s_0]$, including both endpoints. We first make two
exclusions at each site.
\begin{enumerate}
\item Remove indices with $R_i\notin\mathcal K$. Their number
is less than $\theta V/2$ except with probability $e^{-A_0V}$,
by \eqref{eq:purcount}. Indeed the radial path on the closed
interval is determined by its restriction to the interior.
\item For each grid value $\widehat v$, test the remaining
indices for which $w=\widehat v-U_i\in[V/2,V]$. Remove for
this grid value any index failing \eqref{eq:purseedtest}.
Conditional on $\mathcal F_z$, the index set and frequencies
are fixed. The claim gives the marginal failure bound $p_1$.
By the conditional version of \eqref{eq:purcount}, fewer than
$\theta V/2$ additional indices are removed except with
probability $e^{-A_0V}$ per grid value.
\end{enumerate}
Here $A_0>2(B+2)+10$. For the fixed $J$ we first choose
$\mathcal K$ large and $p_1$ small enough for these counting
bounds, then take $V$ large. Integration and a union bound
over the $O(V)$ grid values and all sites leave total failure
probability at most $e^{-cV}$.

Intersect with the events of Lemmas~\ref{lem:purcontact}
and~\ref{lem:purend}. For the upper cover round
$v+\gamma h_1(z)$ upwards to $\widehat v$ and take
$v'=\widehat v$, $E=E_-$ in Lemma~\ref{lem:purcontact}.
For the lower cover round downwards and use $E=E_+$.
In either case at least one index survives with
$w=\widehat v-U_i\in[.65V,.85V+2L]$. In particular $w$ and
$w_i$ are in $[V/2,V]$ for large $V$. The chosen half-radius
disks cover $B(0,2)$ as in the proof of Lemma~\ref{lem:propagate}.

For the upper bound, by monotonicity, \eqref{eq:purscale} and
\eqref{eq:purseedtest},
\[
 F^{W'} \le \frac{\mathcal R(w)}{A_V} e^{q(w-w_i)}
                \big(D'{}^0+(\zeta_{\rm in}/2)S_i\big).
\]
Indeed $w_i\le w\le w_i+s_0$ and $w\in[u,u+2L]$ for some
$u\in E_-$. Thus $\mathcal R(w)/A_V\le e^{o(1)}$ by
\eqref{eq:purshift}, and the prefactor is at most $e^{\omega_{\rm in}}$.
Since $e^{\omega_{\rm in}}\zeta_{\rm in}/2\le \zeta_{\rm in}$, this gives \eqref{eq:purcopyU}.
For the lower case the corresponding bound is
\[
 F^{W'} \ge \frac{\mathcal R(w)}{A_V} e^{q(w-w_i)}
                    \big(D'{}^+-(\zeta_{\rm in}/2)S_i\big)_+ .
\]
We used nonnegativity of the cost before multiplying.
Now $w_i-s_0\le w\le w_i$ and $u\in E_+$, so the prefactor is
at least $e^{-\omega_{\rm in}}$ by \eqref{eq:purshift}. The positive
part allows us to use this lower bound even when the distance
is very small. This gives \eqref{eq:purcopyL}.

The rounding took place after the grid estimates and required
no independence of $h_1(z)$. Both covers work for every $v$
on the same event. Apply \eqref{eq:purresultU} and
\eqref{eq:purresultL} as in Lemma~\ref{lem:propagate}. Since
$|\log A_V|=o(V)$, the bounds on the two errors for large $V$
are $\omega_{\rm in}+C_*(\zeta_{\rm in}+e^{-\sigma_*J}+e^{-\nu V})<\omega_0$
and $e^{-\nu V}<\zeta_0$, as claimed.
\end{proof}

\Sub{Iteration and identification of the number}
\begin{proof}[Proof of Proposition~\ref{prop:pure}]
Fix $\varepsilon\in(0,1)$. We use widths $J_j=J_0+j$ and
log-frequency scales $V_j=2^j V_0$ for $j\ge0$. First choose
$\omega_0>0$ and $0<\zeta_0\le \zeta_*$ small, and $J_0$ a large integer,
so that
\[
 \omega_0+C_*\left(\zeta_0+
       \frac{e^{-\sigma_*J_0}}{1-e^{-\sigma_*}}\right)
 <\varepsilon/2 .
\]
Keep these numbers fixed. Apply Lemma~\ref{lem:purseed} with
\emph{output} width $J_0$. Choose $V_0$ so large that the
coefficient $A=A_{V_0}$ satisfies $|\log A|\le\epsilon_*V_0$
and the initial failure probability is at most $e^{-K_*(J_0+1)}$.
By increasing $V_0$ in this choice we can also require
\[
 J_j\le\sqrt{V_j},\quad e^{-\nu V_j}\le
 \min(\zeta_*,e^{-K_*(J_j+1)})\quad(j\ge1),\qquad
 2C_*\sum_{j\ge1}e^{-\nu V_j}<\varepsilon/2.
\]
The last conditions hold for all $j$ at once because $V_j$
doubles at every step while $J_j$ grows linearly. For $j\ge1$ set
$\zeta_j=e^{-\nu V_j}$ and
\[
 \omega_j=\omega_0+C_*\sum_{k=1}^j
          (\zeta_{k-1}+e^{-\sigma_*J_{k-1}}+\zeta_k).
\]
The choice above gives $\omega_j<\varepsilon$ for every $j$.
Apply Lemma~\ref{lem:propagate} with $V=V_j$, $J=J_{j-1}$,
$J'=J_j$ and input tolerances $\omega_{j-1},\zeta_{j-1}$.
Its hypothesis on failure probability holds at $j=1$ by the
choice of $V_0$ and thereafter by the preceding step. Thus
for the \emph{same} $A$,
\begin{equation}\label{eq:purall}
 \PP\big[\mathcal E(V_j,J_j;A,\varepsilon,e^{-\nu V_j})^c\big]
 \le e^{-\nu V_j}\qquad(j\ge1).
\end{equation}
Only the laws of the events enter this induction. We will also
use the following freedom in the final step. At index $j$ we
may substitute any fixed output width $J'$ for $J_j$ as soon
as $J'\le\sqrt{V_j}$, keeping the input width $J_{j-1}$.
The same estimate then holds for $\mathcal E(V_j,J';A,
\varepsilon,e^{-\nu V_j})$.

We read off the scalar by a fixed annular crossing. Write $L_h$
for the LQG distance between the circles of radii $1/2$ and one.
It is strictly positive and finite almost surely. All the internal
metrics $D_{J_j}^0,D_{J_j}^+$ give exactly $L_h$ for this set
distance. Indeed a path may be restricted to its last hit of the
first circle before its first hit of the second, hence to the
closed annulus between the two. Write $L_v^{(j)}$ for the infimum
of $H^{W_{J_j}}_{e^v}$ between these circles. Then
\begin{equation}\label{eq:purread}
 L_v^{(j)}/n(e^v)\ \longrightarrow\ L_h
 \quad\text{in probability as }v\to\infty,
\end{equation}
even for $j$ depending on $v$. In fact $W_1\subset W_{J_j}\subset B_4$.
Domain monotonicity sandwiches the cost between the corresponding
infima for the two fixed domains. Their limits agree by
\eqref{eq:purann} and \eqref{eq:purdisk}, with the
same restriction of crossing paths.

For any $v\to\infty$ take $j$ with $V_j\le v\le 2V_j$. On the
event in \eqref{eq:purall},
\[
 e^{-\varepsilon}L_h-e^{-\nu V_j}
 \le \frac{\mathcal R(v)}{A}\frac{L_v^{(j)}}{n(e^v)}
 \le e^\varepsilon L_h+e^{-\nu V_j}.
\]
Divide by $L_h>0$. By \eqref{eq:purread}, for each
$0<\eta<e^{-\varepsilon}$ and all sufficiently large $v$, there
is positive probability that the displayed bounds hold, that
$L_v^{(j)}/(n(e^v)L_h)$ is within $\eta$ of one, and that
$e^{-\nu V_j}/L_h\le\eta$. On this intersection the deterministic
ratio $\mathcal R(v)/A$ lies between
$(e^{-\varepsilon}-\eta)/(1+\eta)$ and
$(e^\varepsilon+\eta)/(1-\eta)$. Letting $\eta$ decrease to
zero proves
\[
 0<A e^{-\varepsilon}\le\liminf_{v\to\infty}\mathcal R(v)
 \le\limsup_{v\to\infty}\mathcal R(v)\le A e^\varepsilon<\infty .
\]
One choice of $\varepsilon$ gives positive finite bounds. Their
limsup-to-liminf ratio is at most $e^{2\varepsilon}$ for every
$\varepsilon$, even though $A$ may depend on $\varepsilon$.
This proves the proposition.
\end{proof}

\begin{remark}[Regularity of the normalization]
Even the monotonicity assumption on $n\ge1$ can be dispensed
with for the scalar conclusion. Let $Y_T$ be the infimum of
$H^{B_4}_{T,h}$ between the circles of radii $1/2$ and one.
By \eqref{eq:purdisk}, $Y_T/n(T)\to L_h$ in probability.
Choose $u\in(0,1)$ at which the quantile function of $L_h$ is
continuous, and denote the lower $u$-quantile by $Q_u$.
Then $0<Q_u(L_h)<\infty$ and
$Q_u(Y_T)/n(T)\to Q_u(L_h)$ by convergence in law at this
continuity point. Since $Y_T$ is nondecreasing in $T$, so is
\[
 \widetilde n(T)=1\vee\big(Q_u(Y_T)/Q_u(L_h)\big).
\]
We have $\widetilde n(T)/n(T)\to1$ since $n(T)\ge1$. The two
internal diameters in \eqref{eq:purdisk} are finite almost
surely, so the same comparison holds with $\widetilde n$.
The proposition for $\widetilde n$ now gives the limit for $n$.
\end{remark}

\paragraph{Which step would change for LFPP?}
The step that trims a path uses only geometry. In fact, for an LFPP
length the sum of the internal distances along ordered disjoint
subarcs is bounded by the length of the path itself, provided
each subarc lies in its assigned domain. The difficulty in using
this proof for LFPP occurs earlier, in the choice of scales.

To see it, take heat-kernel LFPP as in \cite[Section 1]{DGpoly}
and let $v=\log(1/\epsilon)$. Pulling a path back by
$u\mapsto z+r_i u$ changes its mollification radius to
$\epsilon/r_i$ and multiplies its length in the field $g_i$ by
$r_i e^{\xi h_{r_i}(z)}$. After dividing the two lengths by
$\epsilon^{1-\xi Q}$ and $(\epsilon/r_i)^{1-\xi Q}$, respectively,
the multiplier is $S_i$. Thus the scale of the metric is the
same as in \eqref{eq:purscale}, but the new log inverse radius
is $v-i\Delta$. For LBM the relation $w_i=v+q^{-1}\log S_i$
lets us select a favorable rise of $U_i$ and a suitable frequency
in a single step.

Here is a failure of the literal requirement at every mesh site.
Take $\gamma=\sqrt{8/3}$ and $v=2V$. For LFPP, having
$v-i\Delta\in[V/2,V]$ requires $V\le i\Delta\le3V/2$.
At one site require $U_{k+1}-U_k\le0$ at every integer $k$ from
$\lceil V/\Delta\rceil$ through
$\lfloor 3V/(2\Delta)\rfloor+\lceil\sqrt V\rceil$.
This rules out $U_{i+J}-U_i\ge c_0J$ for every eligible $i$
and every $1\le J\le\sqrt V$. For a standard normal $Z$ the
probability of one such increment is
\[
 \pi_-=\PP[Z\ge Q\sqrt{\Delta}]
 \ge\PP[4.5\le Z\le4.6]>128^{-3},
\]
since $Q^2=25/6$, $\Delta=\log128$ and the normal density
at $4.6$ exceeds $10\cdot128^{-3}$. Independence of the
increments gives probability $\pi_-^{V/(2\Delta)+O(\sqrt V)}$
for this obstruction at a site.

Fix at least $c e^{2V}$ deterministic mesh sites in $B(0,1)$ separated by
$3e^{-V}$. The obstructions there are independent. Each uses
only differences of circle averages in a closed disk of radius
$e^{-V}$. For two disjoint disks these differences have zero
covariance by the harmonic mean value property of the log
kernel, and pinning constants cancel. Since
$-\log \pi_- /(2\Delta)<3/2$, with probability tending to one
some site admits no such scale. This rules out carrying over
the selection at every site with the same frequency intervals
and drift condition. It leaves open the possibility of a cover
using other centers, and gives no counterexample to a pure-power
asymptotic for LFPP.

\Sec{From the local comparison to one heat time}\label{sec:direct}
To finish Theorem~\ref{thm:pure} we need two passages between
domains. The torus has no absorbing boundary. A planar path, on
the other hand, may leave every chart used in the comparison and
then come back. We first bound the contribution of such returns.
\Sub{Planar extensions and returns}\label{sec:plane}
\step{The metric at infinity and local extensions}
The pinned whole-plane metric is proper. In fact the cost to
cross between circles of radii $r,2r$ is $r^{\xi Q}e^{\xi h_r(0)}$
times a positive variable whose law does not depend on $r$.
This follows by scaling and recentering. The product diverges
in probability since $\Var h_r(0)=\log r$ for $r\ge1$.
Choose a deterministic sequence of radii tending to infinity
along which it diverges almost surely. Every path from a fixed
compact set to outside one such doubled disk pays that crossing
cost for large indices. This proves the claim by compatibility
of the topologies. For a continuous addition we use this argument only when
the resulting metric is proper.

For each disk $V$ in a countable concentric exhaustion, put
a slightly larger disk into a flat torus using a fixed similarity.
Couple the fields using the same Dirichlet part on a buffer,
with a continuous difference as in Section~\ref{sec:joint}.
In coordinates $z+ru$ from the torus into the plane the desired
torus field on the disk is $h(z+r\cdot)+Q\log r$. Extend the
continuous difference to the whole torus. By \eqref{eq:scale}
both stopped processes have the same law in the corresponding
coordinates, and their densities against the corresponding
speed measures agree. Their local lengths also agree. These
statements hold simultaneously over the exhaustion. If
$D_h(K,\partial V)>\diam_{D_h} K$, the extended torus metric
equals the planar one on $K^2$ and has the same distances from
$K$ to $\partial V$, by cutting paths at their first exit.

\step{Returning from a distant circle}
We justify estimates on the full-plane density. The clock is
conservative. Indeed ordinary Brownian motion makes infinitely
many successive trips from a fixed small closed disk to the
boundary of a larger disk. By Section~\ref{sec:local} the expectation of the
exponential of minus the clock for such an outward trip is a
continuous function of the start, strictly below one. Its
supremum on the small disk is less than one, so iteration proves
divergence of the clock. The same proof applies to continuous
additions.

Fix closed disks $K\subset\operatorname{int}K'\subset K'\Subset V$
and a larger disk $W$ with $\overline V\subset W$. For a disk $O$
containing $\overline W$, put
\[
 M_O=\sup_{s>0,\,z\in\partial V,\,y\in K'}
          e^{-s}p_s^O(z,y),\qquad
 \rho_W=\sup_{z\in\partial V}\E_z e^{-\tau_W}<1
\]
where $\tau_W$ denotes LBM exit time. The supremum $M_O$ is
finite for each $O$ by the separated-set argument of
Lemma~\ref{lem:small}. Let $M_W$ have the analogous meaning.
Stop first at exit from $W$ and then upon returning to $\partial V$.
Paths ending inside $K'$ which have left $W$ must make this
return. The strong Markov property gives
\[
 M_O\le M_W+\rho_W M_O .
\]
For the density inequality, apply the stopped formula to
nonnegative tests supported in the interior of $K'$ and use
continuity and full support, then take closures. The residual
discount through both stops is bounded by that through the
first. This proves a bound independent of $O$.

The increasing limit of the killed densities is a density of
the full process. It is locally uniform for $s$ in compact
subintervals of $(0,\infty)$. Indeed, for $O'\supset O$ compare
$p_s^{O'}$ with $p_s^O$ on $K^2$ by stopping at exit from $O$
and return to $\partial V$. The difference is at most
$e^s M_W(1-\rho_W)^{-1}\sup_{x\in K}\E_x e^{-\tau_O}$.
The last supremum tends to zero by Dini's theorem, Section~\ref{sec:local}
and nonexplosion. The resulting continuous version satisfies
the semigroup identity by monotone convergence. Stopping at
exit from $V$ alone now gives, for $0<t\le1$,
\begin{equation}\label{eq:exiterror}
 0\le p_t(x,y)-p_t^V(x,y)
       \le C_{V,K}\PP_x(\tau_V\le t),\qquad x,y\in K .
\end{equation}
The same inequality on the extension follows from the separated
torus kernel bound. We also obtain
$\sup_{z\in\C,\,y\in K}p_t(z,y)\le C_K t^{-2}$ for $0<t\le1$.
For $z$ outside $V$ stop at $\partial V$, and for $z$ in $V$
use the killed bound there and the bound from $\partial V$.

\Sub{The uniform limit}

We return to the summable failure probabilities in \eqref{eq:purall}.
For the heat limit we need the cost at every sufficiently large
frequency on one fixed annulus. We get this by changing only the
output width of the last step.
Write $\ell$ for the limit in
Proposition~\ref{prop:pure}, $p=1/(1-q)$ and $c_q=(1-q)q^{q/(1-q)}$.

\begin{cor}[Uniform logarithmic asymptotic from one disk]\label{cor:purdirect}
Under \eqref{eq:purdisk}, almost surely on the flat torus and
on compact subsets of the plane, uniformly in $x,y$,
\begin{equation}\label{eq:purcompact}
 t^{p-1}[-\log p_t(x,y)]\ \longrightarrow\
 c_q\ell^p D_h(x,y)^p .
\end{equation}
On the torus, if $A_\lambda(x,y)$ is the full discounted hitting
cost of a ball of radius $\lambda^{-\kappa}$ at $y$, then for
sufficiently large $\kappa$ one has almost surely
$\lambda^{-q}A_\lambda\to\ell D_h$ uniformly.
\end{cor}

\begin{proof}
\step{Almost sure local comparison}
For each of the iterations producing \eqref{eq:purall}, at the
last step one can also take output width $J'=1$ at every $j\ge1$.
Use the same input at $j-1$, without changing the iteration.
Summability and Borel--Cantelli give \eqref{eq:purtest} for
$J=1$ on all sufficiently late intervals with the same $A$
and tolerance $\varepsilon$. The scalar proof gives
$e^{-\varepsilon}\ell\le A\le e^\varepsilon\ell$.
Thus the two coefficients after division by $\lambda^q$ are
bounded below by $e^{-2\varepsilon}\ell$ and above by
$e^{2\varepsilon}\ell$, respectively. Take a countable sequence
$\varepsilon\downarrow0$. Almost surely
\begin{equation}\label{eq:puras}
 \ell D_1^+-o(1)\le \lambda^{-q}H_\lambda^{W_1}
                    \le\ell D_1^0+o(1)\quad\hbox{uniformly on }K_1^2.
\end{equation}
The diameters here are finite. By quasi-invariance for countably
many smooth shifts, constant frequency changes, and uniform
approximation as in the proof of \eqref{eq:purann}, the limit
holds on one event for all continuous additions. Each addition,
possibly selected from the field, is held fixed while the frequency
tends to infinity. We need no uniformity over unbounded sets of shifts.
The full real frequency limit is important for this step.

Transfer \eqref{eq:puras} to a finite family of translated and
scaled charts on the torus so the interiors of the copies of
$K_1$ cover it. Couple the zero-boundary parts on a buffer and
absorb the continuous difference into the field addition. The
fixed coordinate term $Q\log r$ is included in the addition.
Locality and \eqref{eq:purscale} give the same coefficient $\ell$.
The event on the torus also works after all continuous additions.

\step{From local to global hitting probabilities}
Work at a fixed such torus sample, with metric $D$. Use a finite
cover by smaller open sets compactly contained in the interiors of
the chart copies of $K_1$. On each of these smaller sets the
two internal distances agree with $D$ for sufficiently close pairs.
Indeed a path of sufficiently small length cannot leave the
smaller buffer domain, by compactness. For each chart the discounted
probability of leaving its $W_1$ from the smaller set is at most
$\exp(-c_h\lambda^q)$ for large $\lambda$ and some common
$c_h>0$. To see this, first cross the boundary of a compact
neighborhood still inside the interior of $K_1$. Cover that boundary
by polynomially many target balls centered there. Use
\eqref{eq:puras}, the positive distance to the boundary and
Lemma~\ref{lem:small} in the chart. Deterministic constant multiples
of the target radius change the cost by $O(1)$.

Thus for sufficiently small fixed $d_*>0$, uniformly on pairs
with $D(x,y)\le d_*$,
\[
 \lambda^{-q} A_\lambda(x,y)=\ell D(x,y)+o(1).
\]
In fact take $d_*$ below a Lebesgue number of the smaller cover
and small enough that $\ell d_*<c_h/2$. The difference between
the full and killed discounted hitting probabilities is bounded
by the exit discount just estimated. To bound the full cost
from above on all pairs, subdivide a geodesic into boundedly
many pieces and concatenate. For clarity, a restart within the
preceding target changes the next starting point by at most
$\lambda^{-\kappa}$, hence its metric displacement by $o(1)$.
Taking pieces of length $\le d_*/2$ therefore suffices.

For the reverse bound take any $0<d'<d_*/2$. At any point $z$
the discounted probability of leaving its open $D$-ball of radius
$d'$ is at most $\exp\{-\lambda^q(\ell d'-o(1))\}$, uniformly in
$z$. Cover the metric sphere by polynomially many flat target balls
centered on the sphere and use the local result. Before hitting
the target at $y$, a path from $x$ must complete at least
$(\lfloor D(x,y)/d'\rfloor-1)_+$ such exits, successively recentered
at their exit points, since the target has $D$-diameter $o(1)$.
Use the strong Markov property at these exits. The resulting
uniform lower bound on the scaled cost is
$\ell(D(x,y)-2d')-o(1)$. Let $d'$ decrease to zero.

\step{The heat kernel}
The implication \eqref{eq:missing}--\eqref{eq:varadhan} now applies
with $L=\ell D$. The coefficient simplifies to
$c_q\ell^p=(d_\gamma-1)(\ell/d_\gamma)^{d_\gamma/(d_\gamma-1)}$. We record the additional diagonal argument.
For $w>0$ set $\lambda=w t^{-p}$ and let $T_y$ be the hitting
time of the corresponding small target. Then
\[
 \PP_x[T_y\le t/2]\ge
   \exp\{-\lambda^q(\ell D(x,y)+o(1))\}-e^{-\lambda t/2}.
\]
If $\ell D(x,y)\le w^{1-q}/4$, the second term is negligible
compared to the first as $t\downarrow0$ for fixed $w$.
The remaining heat kernel after the hit is bounded below by
a positive constant by the spatial estimate in Section~\ref{sec:spectral},
taking $\kappa$ large. Thus the limsup of the scaled log cost
on this neighborhood is at most $w/4$. The opposite error is
controlled by $p_t\le C_h t^{-2}$ and
$c_q(\ell D)^p\le c_q w/4^p$ there. Send $w$ to zero to prove
the compact assertion on the torus.

For the plane apply the extension and return estimate
\eqref{eq:exiterror} from Section~\ref{sec:plane}. At frequency
$\lambda=t^{-p}$ the torus hitting estimate on the common chart,
a polynomial cover of $\partial V$ and exponential Markov give
\[
 \sup_{x\in K}\PP_x(\tau_V\le t)
 \le \exp\{-t^{-(p-1)}(\ell D_h(K,\partial V)-1-o(1))\}.
\]
By properness choose a disk $V$ with $D_h(K,\partial V)$ larger
than $\diam_{D_h}K$ and $\ell D_h(K,\partial V)>2+
 c_q(\ell\diam_{D_h}K)^p$. The common killed kernel differs from
both full kernels by an amount exponentially small relative to
the full torus kernel on $K^2$. The two metrics agree there.
This proves \eqref{eq:purcompact}.
\end{proof}

\Sub{The converse and the choice of units}\label{sec:converse}
It remains to show that local comparison loses no information at
the level of the logarithmic limit. We obtain it from an all-pair
estimate on the torus. This direction also checks the value of the
constant in \eqref{eq:optim}.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:pure}]
Proposition~\ref{prop:pure} and Corollary~\ref{cor:purdirect} give the
forward direction. Conversely, take a torus sample on which the
asserted uniform limit holds with $C_\gamma=C>0$. Put $b(x,y)=CD_h(x,y)^p$
and $m(b)=\inf_{s>0}\{s+b/s^{p-1}\}=(b/c_q)^{1/p}$ for $b\ge0$.
The equality follows by differentiation for $b>0$ and by taking
$s\downarrow0$ at zero. We claim that
\begin{equation}\label{eq:converse}
 \sup_{x,y}\left|\lambda^{-q}H^{\rm tor}_{\lambda,h}(x,y)
                   -m(b(x,y))\right|\longrightarrow0 .
\end{equation}
Fix $\epsilon>0$. Up to a time $\delta>0$ uniform in both endpoints,
the density lies between $\exp(-(b+\epsilon)/t^{p-1})$ and
$\exp(-(b-\epsilon)/t^{p-1})$. After $\delta$ the semigroup property
and compactness bound the density by $\sup p_\delta$.
For $b\ge\epsilon$ the substitution $t=\lambda^{q-1}s$ gives
\[
 g^{\rm tor}_\lambda(x,y)\le
 \delta e^{-\lambda^q m(b-\epsilon)}
 +(\sup p_\delta)e^{-\lambda\delta}/\lambda .
\]
For $b<\epsilon$ use $H\ge0$. Since $b$ is bounded this gives the
required lower estimate on $H/\lambda^q$ as $\epsilon\downarrow0$.

For the opposite estimate, the minimizer for $b+\epsilon$ lies in a
fixed compact subinterval of $(0,\infty)$, even for points arbitrarily
close together. Uniform continuity gives a common width $w>0$ such
that on the interval of length $w$ just to the right of this minimizer,
$s+(b+\epsilon)/s^{p-1}\le m(b+\epsilon)+\epsilon$. Thus, off the
diagonal, for all sufficiently large $\lambda$,
\[
 g^{\rm tor}_\lambda(x,y)\ge
 w\lambda^{q-1}\exp\{-\lambda^q(m(b+\epsilon)+\epsilon)\}.
\]
Take logarithms and let $\epsilon$ decrease. The two terms in
\eqref{eq:converse} agree identically on the diagonal by convention.

Write $\ell=(C/c_q)^{1/p}$. We have proved uniform convergence of
$H^{\rm tor}_{\lambda,h}/(\ell\lambda^q)$ to $D_h$. To apply
Proposition~\ref{prop:diskinput} we must use a single event for all
continuous additions to $h$. By Cameron--Martin absolute continuity we
may first intersect the events for a countable uniformly dense family
of smooth mean-zero shifts. For a constant $u$ we have
$H^{\rm tor}_{\lambda,h+u}=H^{\rm tor}_{e^{\gamma u}\lambda,h}$
and $D_{h+u}=e^{\xi u}D_h$. The two scalings agree since $\xi=\gamma q$.
For an arbitrary continuous addition, approximate its centered part
uniformly to within $\epsilon$ and use the two bounding shifts obtained
by adding back its mean plus or minus $\epsilon$. Use the
resolvent order from Section~\ref{sec:order}, with each kernel taken
relative to its own speed measure. This order and Weyl scaling
squeeze the limit between
$e^{\pm2\xi\epsilon}$ times the desired metric. Sending $\epsilon$ to
zero proves the simultaneous assertion. Proposition~\ref{prop:diskinput}
now gives \eqref{eq:diskintro} with $N=1\vee\ell\lambda^q$.
\end{proof}

\Sub{What follows for the reference crossing}\label{sec:as}
\begin{proof}[Proof of Theorem~\ref{thm:varadhan}]
By \eqref{eq:X}, $n(\lambda)=\E\x_\lambda$ is nondecreasing
and at least one. Section~\ref{sec:diskinput} proves
\eqref{eq:diskintro} for $N=n$ in the reference units.
The forward implication of Theorem~\ref{thm:pure} now gives
\eqref{eq:pureheat} with $C_\gamma=c_q\ell_\gamma^p$.
Multiplying the metric by a deterministic factor $b>0$ in
both settings changes this coefficient to $C_\gamma/b^p$.
\end{proof}

The same argument upgrades the earlier convergence in
probability. We return to the reference units.
\begin{cor}[Almost sure convergence in the reference units]\label{thm:as}
The convergences of Theorem~\ref{thm:main} and
Corollary~\ref{cor:noinput} hold almost surely as continuous
parameters tend to their indicated limits. In addition, with
\[
 \mathcal R(v)=e^{-qv} n(e^v),
\]
for each $0<c<C<\infty$ one has
\begin{equation}\label{eq:slowlog}
 \sup_{c\le w/v\le C}\left|\frac{\mathcal R(w)}{\mathcal R(v)}-1\right|
       \longrightarrow0 \quad(v\to\infty).
\end{equation}
In particular $n(\lambda)\sim\ell_\gamma\lambda^q$.
\end{cor}

\begin{proof}
We have $\mathcal R(v)\to\ell_\gamma>0$ by Theorem~\ref{thm:pure},
which implies \eqref{eq:slowlog}. Dividing \eqref{eq:converse}
at frequency $s\lambda$ by $n(\lambda)/(s\lambda)^q$ proves
\eqref{eq:mainres} almost surely, locally uniformly in $s>0$.
Since $t\lambda_t=n(\lambda_t)$, \eqref{eq:scalar} gives
$t^{p-1}\beta(t)\to\ell_\gamma^p$. Apply \eqref{eq:pureheat}
and then \eqref{eq:best}.
\end{proof}

The same change of units gives the planar conclusion, for which
one only needs estimates on compact sets.
\begin{cor}[Planar convergence in the reference units]\label{thm:plane}
For the whole-plane field pinned as in Section~\ref{sec:intro}, almost surely
on each compact set $K\subset\C$,
\begin{equation}\label{eq:plane}
 \sup_{x,y\in K}\left|
 -\frac{\log p_t(x,y)}{\beta(t)}-c_q D_h(x,y)^p
 \right|\ \longrightarrow\ 0 .
\end{equation}
Here $p_t$ is the continuous transition density of conservative
LBM against $\mu_h$. In particular \eqref{eq:best} holds with
the supremum on $K^2$ for any reference pair of distinct points
in the plane. The same assertions hold after a continuous addition
provided the resulting metric is proper.
\end{cor}

\begin{proof}
Apply \eqref{eq:purcompact} and $t^{p-1}\beta(t)\to\ell_\gamma^p$.
For continuous additions the simultaneous torus argument in
Section~\ref{sec:converse} gives the resolvent limit. The comparison
\eqref{eq:res}, the heat argument in Section~\ref{sec:spectral}
and the diagonal estimate in Corollary~\ref{cor:purdirect} yield
the torus formula for the extended field. For a proper planar metric
the exit comparison \eqref{eq:exiterror} then applies on arbitrarily
large disks as in the proof of that corollary.
\end{proof}

\Part{IV}{Applications of the heat kernel formula}
\Sec{A consequence for short bridges}\label{sec:bridges}
We spell out the implication for the conditioned paths in
\cite[Remark 2.9]{Gwy}. This section is a deduction from the
uniform heat and exit estimates. It does not give an independent
proof of those estimates.

In the reference units, use the torus or plane as in
Corollaries~\ref{thm:as}
and \ref{thm:plane}, with $D=D_h$, and write $X$ for LBM.
For a continuous path $\omega$ on $[0,1]$ put
\[
 I(\omega)=c_q\sup_{\pi}
 \sum_{i=1}^{m}\frac{D(\omega(u_{i-1}),\omega(u_i))^p}
                       {(u_i-u_{i-1})^{p-1}},
 \qquad \pi=\{0=u_0<\cdots<u_m=1\}.
\]
In particular, for any endpoints $x,y$, the minimum of $I$
is $c_q D(x,y)^p$ over paths joining them. The equality cases
are exactly the constant-speed geodesics. Indeed apply the
triangle inequality and strict convexity to every partition,
and use existence of a geodesic in a proper length space.

\begin{cor}[Large deviations for short paths and bridges]\label{cor:bridges}
Almost surely in the field, the laws of $(X_{tu})_{0\le u\le1}$
started from $x$ satisfy a large deviation principle in uniform
distance with speed $\beta(t)$ and good rate $I$ on paths
starting at $x$. For a bridge from $x$ to $y$ in time $t$ the
rate on paths with these endpoints is
\begin{equation}\label{eq:action}
 I_{x,y}(\omega)=I(\omega)-c_q D(x,y)^p .
\end{equation}
In both statements the rate is infinite outside the indicated
path space. In particular, for every $\delta>0$ there is a
$c>0$ depending on the field, endpoints and $\delta$ such that
for all small $t$ the bridge has probability at most
$e^{-c\beta(t)}$ of being at uniform distance at least $\delta$
from the set of constant-speed geodesics.
\end{cor}
\begin{proof}
The assertions are quenched. Work on the full event above.
For any given endpoints and sufficiently small $t$ the density
$p_t(x,y)$ is positive. Use the Markov bridge specified on the
initial segment through time $at$, $0<a<1$, by the density
$p_{(1-a)t}(X_{at},y)/p_t(x,y)$ with respect to LBM from $x$.
Consistency follows from the semigroup identity. Reversal follows
from symmetry of the kernel against $\mu_h$. The resulting
finite-dimensional laws admit a continuous version including
both endpoints, by absolute continuity on the initial and
time-reversed final halves.

For a fixed partition the joint density of the free locations
against product speed measure is the product of the transition
densities along the partition, divided by $p_t(x,y)$ for a
bridge. Write $J_\pi$ for the displayed partition cost in $I$
including $c_q$, with $c_qD(x,y)^p$ subtracted for a bridge.
Set $J_\pi=+\infty$ on tuples violating the prescribed endpoints.
By \eqref{eq:plane} and its torus version, and
$\beta(at)/\beta(t)\to a^{1-p}$, the logarithm of the joint
density divided by $\beta(t)$ tends to $-J_\pi$ uniformly on
compact sets of locations. Thus the upper bound for compact
sets follows by finite mass, and the lower bound for open sets
by full support and continuity, testing a relatively compact
neighborhood of any given tuple.

Here are the controls between partition points. For a compact
set $K$ and a fixed $l>0$,
\begin{equation}\label{eq:excursion}
 \limsup_{s\downarrow0}\frac1{\beta(s)}
 \log\sup_{z\in K}\PP_z\!\left[\sup_{0\le u\le s}D(X_u,z)\ge l\right]
 \le -c_q l^p .
\end{equation}
In the plane take a sufficiently large torus extension containing
the closed $l$-neighborhood of $K$, with agreement of distances
on that compact set. The process hits the distance-$l$ sphere
before leaving the extension. Cover the sphere by polynomially
many small targets centered on it, uniformly over $z$, and
apply exponential Markov as in Section~\ref{sec:time} with
multiplier $(ql)^{1/(1-q)}$. This also works on the torus,
with an empty hitting event if the sphere is empty.

For a bridge the first-half density is bounded by
$C_h t^{-2}/p_t(x,y)$ by Section~\ref{sec:spectral} or Section~\ref{sec:plane}.
Its logarithm divided by $\beta(t)$ is bounded above in the
limit by $c_qD(x,y)^p$. The same holds on the reversed half.
Consequently for every $A>0$ there is a compact ball $K_A$ such
that leaving $K_A$ has upper logarithmic rate at most $-A$
for either law, by \eqref{eq:excursion} with arbitrarily large
$l$. For a compact ball fixed in this way, subdivide into $2^k$
equal intervals. For the free law, the probability of staying in
the ball and having oscillation above $\delta$ on at least one
interval has upper rate at most
\[
 -c_q(\delta/2)^p\,2^{k(p-1)} .
\]
Indeed use the Markov property at the left endpoints and
\eqref{eq:excursion}, then a finite union bound. For a bridge
use the two halves, obtaining the same bound plus $c_qD(x,y)^p$.
In particular the oscillation error on this ball can be made
arbitrarily small on the exponential scale for any fixed $\delta$.

For clarity we conclude directly on path space. The partition
cost increases under refinement by convexity. Dyadic partitions
suffice in its supremum by continuity. The rate is lower
semicontinuous and has compact sublevels by properness and
the bound $D(\omega(v),\omega(u))\le
(I(\omega)/c_q)^{1/p}|v-u|^{1-1/p}$ for finite $I$.
For a uniform neighborhood of a finite-rate path, choose first
an oscillation tolerance less than one fourth of its radius.
Take $A$ above the path rate, choose a compact ball controlling
escape at that rate, then choose a fine enough dyadic partition.
Require both that the proposed path oscillates by less than the
tolerance on every interval and that exceeding the tolerance has
upper rate below $-A$ on the ball. If all tuple locations are within
the tolerance of their prescribed values, the path is in the given
neighborhood outside the two error events.
Subtracting the errors from the tuple lower bound
proves the open-set lower bound.

For a closed set $F$, take $0<A<\inf_F J$, with $J$ denoting
the appropriate path rate. The case of zero infimum is immediate.
Choose an escape bound strictly larger than $A$ and tolerances
$\delta_j\downarrow0$ with dyadic levels $k_j\uparrow\infty$
so that both errors have upper rate below $-A$ at each $j$.
Consider the compact closure of all grid tuples from paths
in $F$ staying in the chosen compact ball with oscillations
at most $\delta_j$ on the grid intervals. Eventually the
infimum of $J_{\pi_j}$ on this closure is at least $A$.
Otherwise approximate tuples by realized ones with costs
at most $A+o(1)$ on a subsequence. The realizing paths are
equicontinuous along this subsequence since the grid points
satisfy a common H\"older bound by refinement and the
oscillations tend to zero. A uniform limit along a further
subsequence lies in $F$ and has rate at most $A$ by testing
each fixed dyadic level, a contradiction. The compact tuple
upper bound now proves the closed-set inequality. Finally the
closed complement of any uniform neighborhood of the minimizing
set has strictly positive infimum by goodness. This gives the
claimed exponential concentration.
\end{proof}

In particular, if the large deviation speed is written as
$t^{-(p-1)}$ instead of $\beta(t)$, the two rate functions
are multiplied by $\ell_\gamma^p$. This follows from
\eqref{eq:scalar}. The minimizing paths are unchanged.
\Sec{Relative errors for moving endpoints}\label{sec:moving}
The uniform error in \eqref{eq:plane} is additive. We now give a further
argument for a relative error, down to any fixed power above the
distance scale $t^q$. It is separate from the argument for fixed
or compactly separated endpoints.

\begin{theorem}[Moving endpoints]\label{thm:moving}
In the reference units on the torus and the pinned plane,
for each $0<\sigma<q$, almost surely on each compact $K$,
\begin{equation}\label{eq:moving}
 \sup_{\substack{x,y\in K\\ D_h(x,y)\ge t^{q-\sigma}}}
 \left|\frac{-\log p_t(x,y)}
 {c_q\beta(t)D_h(x,y)^p}-1\right|\longrightarrow0 .
\end{equation}
On the torus the ratio $H^{\rm tor}_\lambda/(n(\lambda)D_h)$ tends to one uniformly on
$D_h\ge\lambda^{-q+\sigma}$.
\end{theorem}
No assertion about relative error at $D_h\asymp t^q$ is intended.
We prove the torus resolvent statement first. A uniform
additive error at macroscopic scale can exceed the entire
distance under consideration. Instead we find a smaller annulus
near each endpoint where the local comparison applies, with a
cheap connection back to the endpoint. We will need the annuli
at all sites of a mesh of polynomial size in $\lambda$.

\Sub{A path controlling ordered subarcs}
We record the torus version of Lemma~\ref{lem:purpath}.
Write $\rho=\lambda^{-\kappa}$ with $\kappa\eta>1$ for a fixed
mass exponent $\eta$ in Lemma~\ref{lem:small}.

\begin{lemma}\label{lem:certificate}
Almost surely for all large $\lambda$, let $(K_l',O_l')$
be any list of at most $\lambda^{C_6}$ compact sets with open
round disk or annulus neighborhoods in torus charts, with
$\dist(K_l',(O_l')^c)\ge100\rho$. The list may depend on the field.
For every $x,y$ there is a continuous path from $x$ to $\ba(y,\rho)$
such that for every list of $k$ time-ordered subarcs with disjoint
interiors in time, the $j$-th in $K'_{l_j}$ with endpoints $u_j,w_j$,
\begin{equation}\label{eq:certificate}
 \sum_{j=1}^k H_\lambda^{O'_{l_j}}(u_j,w_j)
 \le H_\lambda^{\rm tor}(x,y)+C_7(k+1)\log\lambda .
\end{equation}
The constant is deterministic and can depend on $\kappa,C_6$.
\end{lemma}
\begin{proof}
Here are the changes to the recording argument of
Lemma~\ref{lem:purpath}. In a ball of radius $20\rho$ the
discount loss before exit is at most $C_h\lambda\rho^\eta=o(1)$.
For points at distance $\rho$ the full Green kernel lies between
$c$ and $C_h\log\lambda$. For the upper bound, at frequency one
stop on exiting a fixed disk about the pole and use boundedness
of the full kernel on separated pairs. For the lower bound use
a disk of radius $4\rho$ as in Lemma~\ref{lem:small}.
These bounds apply to the killed kernels with $50\rho$ clearance
as well. Thus conversion to hitting costs and endpoint movements
by at most $3\rho$ cost $O(\log\lambda)$ uniformly, by the first
part of Lemma~\ref{lem:purend} and its proof.

Give torus Brownian paths up to the first entrance $\tau$ in
$\ba(y,\rho)$ weight $e^{-\lambda A_\tau}$. The total mass
$e^{-P}$ has $P\le\lambda^B$ for a deterministic $B$ eventually,
uniformly in $x,y$, by joining points along a flat segment in
$O(1/\rho)$ steps as in Lemma~\ref{lem:purpath}. At unit time
the flat torus Brownian density is bounded below, so
$\PP_x(\tau>T)\le C\exp(-c\rho^2 T)$. Choose $B'>B+2\kappa+2$,
a horizon $\lambda^{B'}$ and mesh $\lambda^{-B'}$.
The unweighted mass lost beyond this horizon or to displacements
greater than $\rho/20$ in any interval of twice the mesh is
$o(e^{-P})$, by the preceding bound and the Brownian maximum
tail on overlapping grid intervals.

Now round the subarcs inward and record their times, domain
labels and endpoint locations to accuracy $\rho/10$.
Each record has at most $\lambda^{C}$ possible values.
For any ordered list of $j$ records with costs $h_a$ at the
rounded positions, the mass realizing the list is at most
$\exp(-\sum_a h_a+Cj\log\lambda)$ by dropping the other
discounts and using the Markov property at deterministic times.
Summing over all $j\ge1$ excludes lists with
$\sum_a h_a>P+C'(j+1)\log\lambda$ at cost less than $e^{-P}/2$
for large $C'$. A remaining path works after undoing the rounding,
including arcs too short to record, and replacing $P$ by the full
cost. This is an existence argument at each pair at fixed field.
\end{proof}

\Sub{Crossing costs with Gaussian logarithmic tails}
For this argument a bound on a full annular diameter would be
wasteful. We need a connected set with small distances, and can
choose where it runs. The Gaussian tail of its log price will
let us work at every site of a very fine mesh.

Use a fixed finite family of the strips of
Section~\ref{sec:quant} in the unit annulus
$\mathcal A=\{1/4096<|w|<64\}$. In addition to $\ttc_T$ for
each strip let $L_{\rm str}$ be the infimum of $D_g$ lengths of paths
between its end sets in the strip enlarged by a factor $1.01$
about its center. Here $g$ is a
unit-circle-pinned whole-plane field. Then, uniformly for $T>0$,
\begin{equation}\label{eq:oneexp}
 \PP\left[\max_{\rm strips}
       \big(1+L_{\rm str}+\ttc_T/n(T)\big)>e^u\right]\le C e^{-c u^2},
 \qquad u\ge0 .
\end{equation}
For the strip cost use \eqref{eq:purstrip}, fixed-scale
harmonic comparison and \eqref{eq:concavity}. For the metric
part couple the strip and its enlargement to an embedded torus
patch as in Proposition~\ref{prop:diskinput}, with the coordinate
term included. Add integer multiples of a smooth nonnegative
penalty vanishing on the closed strip and equal to one on a
separating collar inside the enlargement. For each fixed penalty
the one-direction strip cost divided by $n(T)$ has lower limit
at least the modified distance between the end sets. Indeed
a successful path stays in the strip. Cover the terminal set
by polynomially many targets centered in it. Use the hitting-cost
limit in Corollary~\ref{cor:purdirect}, valid on a common event
for continuous additions by the chart argument in its proof, and
$n(T)/T^q\to\ell_\gamma$. The logarithm of
the cover size is $o(n(T))$. The penalized distance is at least
$L_{\rm str}$ for large enough penalties, since leaving the enlargement
costs more than $L_{\rm str}$ and paths inside it have only increased
in length. This proves the metric tail by the strip tail and
Fatou's lemma. 

The right panel of Figure~\ref{fig:chain} illustrates the list.
Use the four strips
at the sides of $[-3,3]^2$ and a copy of that ring at scale
$1/128$. At each upper right corner $(3s,3s)$, $s=1/128,1$,
place a horizontal strip of scale $s$ to intersect the
right-hand side. At this same corner reduce to scale
$s_0=2^{-14}$ by successive halvings, changing orientation
each time. Insert a perpendicular copy when needed to obtain
the desired final orientation. Join the small corner to the
large one by a horizontal then vertical chain at scale $s_0$,
with steps of size at most $5s_0$ and perpendicular copies at
their midpoints. Continue from $(3,3)$ to $(16,3)$ by a
horizontal chain at that same fine scale.
All strips, including the enlargements,
are now compactly contained in $\mathcal A$.
The longitudinal crossings still intersect after the slight
enlargement, since at the corners $3+1.01<5$ and a scale
change by two has ample transverse reach. For the original
strips the transverse transfers are those of
Lemma~\ref{lem:transfer}. At a corner the horizontal strip
centered at $(3s,3s)$ can be reached from the top side via the
right side, and conversely. At changes of scale the perpendicular
crossing spans the wider strip since $5>2$, and the long
coordinate of the transferred subarc is at most two in units of
the narrower strip. Intermediate straight chains at
fixed fine mesh are as in Section~\ref{sec:quant}.
Thus at successive scales $r_k=128^{-k}$ the two rings of
adjacent lists coincide at their common scale. As in the
four-strip construction in Section~\ref{sec:quant}, join the
four corner intersections within their respective strips.
Straightening the four subarcs and moving the corners gives a
square of winding number one about the disk of radius $1.9$
in ring units. The homotopy and the walk stay outside that disk
and within radius $9$ even for enlarged strips, since $3-1.01>1.9$.
For potential estimates, the graph of transverse
transfers is connected in both directions. Starting with any
longitudinal crossing one can propagate along a spanning tree
of this finite graph at cost bounded by a constant times the
sum of the strip costs.

\Sub{Controlling the sum of exceptional log prices}
Fix $0<\sigma<q$, write $v=\log\lambda$ on a fixed arithmetic
progression, and set $a_*=\sigma/(5q)$. Denote
\[
 H^\circ=H^{\rm tor}_\lambda/n(\lambda),\qquad D=D_h .
\]
As in Lemma~\ref{lem:coverage} work in finitely many compact
chart interiors, writing $h=h^p+f^p$ on each buffer for a
unit-circle-pinned planar field and a continuous difference.
At a deterministic mesh center $z$ use
\[
 \begin{split}
 \Delta&=\log128,\quad r_k=e^{-k\Delta},\quad
 B_s=h^p_{e^{-s}}(z)-h^p_1(z),\\
 U_k&=ak\Delta-\gamma B_{k\Delta},\qquad
 g_k(w)=h^p(z+r_kw)-h^p_{r_k}(z).
 \end{split}
\]
Take $N=\lceil L v/\Delta\rceil$, with $L$ deterministic and
large, and use a mesh of spacing $r_N/100$.
Use $k_0\le k\le N$ with $k_0$ fixed large enough to fit the
lists on the buffers. We require $L\eta>1$, $L\omega>q$ for a
H\"older exponent $\omega$ of $D$ from \cite[Theorem 1.7]{Weak}, and
$(a-\gamma(2+\eta_0))L>3$ with a sufficiently small $\eta_0>0$.
Work for each integer $M$ bounding $|h^p_1(z)|$ and the absolute
value of the continuous chart difference throughout the buffers.
All probability estimates are taken under the original field law
before restricting to this event. We will use, almost surely for
large $k$, uniformly on each compact chart interior,
\[
 |B_{k\Delta}|\le(2+\eta_0)k\Delta .
\]
Indeed on a mesh of spacing $r_k$ the Gaussian tail with coefficient
$2+\eta_0/2$ is summable after the union bound. The oscillation
of the radius-$r_k$ averages on each ball of radius $2r_k$ has
a uniform Gaussian tail. In rescaled coordinates the variance
of an increment is bounded by $C|w-w'|$ by the circle-averaged
log kernel. Chaining on dyadic meshes, with thresholds
$u 2^{-j/4}$ at level $j$, gives a tail $Ce^{-cu^2}$ for
oscillation exceeding $Cu$, for $u\ge1$. Take $u$ a sufficiently
small positive multiple of $k$ and sum over the balls.
Radius-one averages and finitely many early levels have a bounded
random supremum.

Put $T_k=e^{v-U_k}$, $S_k=e^{-qU_k}$. There are nonnegative
variables $Z_k$ such that the sums of the metric and strip prices
of a list in \emph{physical} coordinates obey, on the indicated
event for $M$,
\begin{align}
 \sum_{\rm list}L_{\rm str}^{\rm phys}
   &\le e^{-q U_k+q Z_k},\label{eq:shell1}\\
 \sum_{\rm list}\ttc^{\rm phys}_\lambda/n(\lambda)
   &\le e^{q Z_k} n(T_k)/n(\lambda),\label{eq:shell2}\\
 \PP\left[\sum_{k=k_0}^N(Z_k+|U_{k+1}-U_k|-K_0)_+>b v\right]
   &\le C e^{-A v}\label{eq:sumexc}
\end{align}
for arbitrary fixed $b>0,A>0$ upon choosing $K_0$ sufficiently
large independently of $v$ and the site. We construct the prices using only ordinary pinned fields.
Write $g_k=Y_k+R_k$ for its angular and radial parts on
$\mathcal A$. For a fixed $T$ let $L_T$ be the nonnegative
logarithm of the maximum in \eqref{eq:oneexp}.
At fixed angular restriction $Y_k$ let $Q_k(T)$ be the lower
median of $L_T(Y_k+R')$ over a fresh independent radial path
$R'$ of the usual law on this annulus. This can be taken jointly
measurable by testing rational thresholds. For deterministic $T$,
\[
 \PP[Q_k(T)>u]\le 2\PP[L_T(g_k)>u]\le C e^{-c u^2}.
\]
Since $Y_k$ is independent of the centered radial process $B$,
the same bound holds for $Q_k(T_k)$ conditionally on $B$.
In particular we have no need to evaluate a metric on the
angular projection alone.

Choose $H$ with $\PP(\|R'\|_\infty\le H)>3/4$. There is a set
of fresh choices of probability at least $1/4$ with this bound
and price at most $Q_k(T_k)$. As in Lemma~\ref{lem:radtests}
we splice the radial replacement into the full field, keeping
the exterior increments, and use Fubini to make a choice
satisfying all full-law length and clock rules. The physical
chart has an additional bounded field correction on the
event for $M$. Thus scaling as in \eqref{eq:purscale}, Weyl
comparison and \eqref{eq:concavity} give
\eqref{eq:shell1}--\eqref{eq:shell2} with
\[
 qZ_k=C_M+C_{\rm rad}\|R_k\|_\infty+Q_k(T_k)
\]
for suitable constants, including the number of strips and
the bound $H$. The multiplicative frequency effect of the
omitted pinning constant is absorbed by $C_M$.

Use Lemma~\ref{lem:purgaussian} on the angular blocks,
conditionally on $B$. The log-radius ranges of $\mathcal A$
are of fixed width, so the argument of \eqref{eq:purblock}
gives a fixed finite exponent $P$. The radial quantities
$\|R_k\|_\infty, |U_{k+1}-U_k|$ have Gaussian tails and use
independent increments after splitting into a bounded number
of residue classes. For variables $Y$ with these uniform tails
and fixed $D_0>0$, $\E\exp(D_0(Y-K)_+)$ tends uniformly to one
as $K\to\infty$. Split the positive excess at $K_0$ into
excesses of the individual summands, giving each a fixed
fraction of $K_0$. Apply the Gaussian product bound first to
the angular terms conditionally, then H\"older to the radial
classes. The log moment of the sum in \eqref{eq:sumexc} at
any fixed exponential parameter is at most $o_{K_0}(1)N$.
Exponential Markov with a sufficiently large fixed parameter
now proves \eqref{eq:sumexc}.
\Sub{Choosing an annulus with cheap connections to its center}
Take $A>2L+3$ and $0<b<a_*/20$ in \eqref{eq:sumexc}.
Almost surely its exceptional event fails eventually at all mesh
sites by the union bound and Borel--Cantelli. Also
$\max_{z,k} Z_k=o(v)$ almost surely by the individual Gaussian
tails. Take a small deterministic $c>0$ with
$c(N+1)<a_*v/10$ for all large $v$. We want every finer
connection to be cheap relative to the chosen crossing. Subtracting
$Z_k$ from $U_k$ accounts for both the frequency change and the
random cost of making the connection. Define at each site
\[
 V_i=\min_{i\le k\le N}\big\{U_k-Z_k-c(k-i)\big\}.
\]
We have $V_{k_0}<(1-2a_*)v$ and $V_N>2v$. Apply
Lemma~\ref{lem:contacts} with $F_i=V_i$, $L=K_0$ and
$E=[(1-2a_*)v,(1-a_*)v]$. By \eqref{eq:sumexc}, at least
\[
 \frac{a_*v-cN-2bv}{2K_0}
\]
of the counted intervals meet $E$. At most one of these starts
strictly to the left of $E$. Thus there are at least $c_1v$
contacts with $V_i\in E$ and $Z_i\le2K_0$ for some fixed
$c_1>0$. At each such contact
\begin{equation}\label{eq:future}
 U_k-Z_k\ge U_i-2K_0+c(k-i)\quad(i\le k\le N),\qquad
 (1-2a_*)v\le U_i\le (1-a_*)v+2K_0 .
\end{equation}
These indices are between two positive multiples of $v$, with
the upper one strictly below $N/v$, by the circle average
bounds and our choice of $L$.

Write $s_i=S_i e^{\xi(h^p_1(z)+f^p(z))}$, which is comparable
to $S_i$ with deterministic factors for fixed $M$.
For any fixed integer $J\ge0$, the sum over $i+J\le k\le N$ of the
right sides of \eqref{eq:shell1} and \eqref{eq:shell2} is at most
\begin{equation}\label{eq:connectprice}
 C_* e^{-qcJ}s_i+o(s_i)
\end{equation}
uniformly at these contacts with $C_*$ independent of $J$.
For the metric prices this is a geometric sum. For the strip
prices use \eqref{eq:slowlog} when $\log T_k\ge a_* v/2$.
Indeed $\log T_k\le v$ eventually by \eqref{eq:future}.
For all remaining indices $n(T_k)\le n(e^{a_*v/2})$.
Since $\max Z_k=o(v)$ and $s_i\ge C_M^{-1}e^{-q(1-a_*)v}$,
even their total contribution is $o(s_i)$.

\paragraph{The tests at the two selected circles.}
Choose a fixed small tolerance $\epsilon>0$. We may discard
fewer than $c_1 v/2$ indices in imposing the following conditions.
First require in $g_i$ that the internal distance between the
circles of radii $1/2$ and one in $\{1/4<|w|<2\}$ be at least
$2m_0$. In $g_{i+J}$ require that the radius-one circle have
diameter at most $C_8$ in $\{3/4<|w|<5/4\}$. Choose $m_0>0$
small and $C_8$ large so that fewer than $c_1v/4$ indices are
lost to these two tests together, with failure probability
$Ce^{-Av}$ per site. This follows from \eqref{eq:purcount}
with fixed-width blocks since the first price is positive
and the second finite almost surely. Count failures of the
second test on the whole list before translating the indices
by $J$, so this choice is independent of $J$.

Enlarge $C_*$ in \eqref{eq:connectprice} to include the fixed
multiplicity of strip transfers and the choice of paths within
twice their infima. Choose $J\ge1$ large enough that
\[
 (C_*+2C_8 e^{2qK_0})e^{-qcJ}<\epsilon m_0 .
\]
Use $K_J,W_J^0,W_J,W_J^+$ of Section~\ref{sec:pure} and
$\alpha=128^{-J}$. For brevity write $K_\alpha=K_J$,
$W_0=W_J^0$, $W=W_J$, $W_+=W_J^+$, with corresponding internal
distances $D^0,D^+$ on the two buffers.

\step{A test uniform over the remaining frequencies}
For each fixed $J$, in a unit-pinned field almost surely
\begin{equation}\label{eq:sandlocal}
 D^+-o(1)\le H_T^W/n(T)\le D^0+o(1)
 \quad\text{uniformly on }K_\alpha^2,\qquad T\to\infty .
\end{equation}
Indeed use the iteration proving \eqref{eq:purall}, taking
output width $J$ at the last step for every sufficiently late
interval. The input widths are unchanged. The failure probabilities
are summable and the scalar $A$ is within a factor $e^\delta$
of the limiting scalar for an iteration with tolerance $\delta$.
Apply Borel--Cantelli and take countably many $\delta\downarrow0$,
using finite internal diameters on the compact set. This gives
\eqref{eq:sandlocal} over the entire real frequency axis.

At index $i$ test \eqref{eq:sandlocal} in $g_i$ with both errors
at most $\epsilon m_0/4$ for \emph{all}
$T\ge\exp(a_*v/2)$. This is a local measurable event by testing
rational frequencies and pairs. Here $n(T)=\E\x_T$ is continuous
by concavity. The probability tends to one.
By \eqref{eq:purcount} for this now fixed $J$ we lose fewer
than $c_1v/4$ indices with failure probability at most $e^{-Av}$
per site. We counted failures on the full list before restricting
to contacts. Thus the dependence of a contact on angular data
and of its frequency on circle averages causes no conditioning
issue. The union bound over the mesh and Borel--Cantelli apply
as before.

Select a surviving $i$ at each mesh site. In the physical annulus
$K'=z+r_iK_\alpha$ and $W'=z+r_iW$, every crossing of $K'$ pays
at least $m_0s_i$ in $D$ and the inner circle has diameter at
most $\epsilon m_0s_i$ even in the rescaled internal metric
of $W_0$. The latter follows from \eqref{eq:future} at $i+J$
and the thin-annulus test. For clarity, in unit coordinates the exact local frequency is
$\widehat T_i=T_i e^{\gamma(h^p_1(z)+f^p(z))}$, with
$\widehat T_i/\lambda=s_i^{1/q}$. The remaining field addition
$f^p(z+r_i\cdot)-f^p(z)$ has norm at most $\delta_v=o(1)$
uniformly by continuity. Use the kernel test at
$\widehat T_i e^{\pm\gamma\delta_v}$ on either side by monotonicity.
Both frequencies exceed $\exp(a_*v/2)$ eventually. The ratios
of their $n$ values to $n(\lambda)$ are $(1+o(1))s_i$ by
\eqref{eq:slowlog}, and the physical internal distances are
within factors $e^{\pm\xi\delta_v}$ of $s_i$ times the unit ones.
The fixed-width tests at the two radii therefore give the
claimed metric bounds, using the subcrossing from radius $1/2$
to one for any connecting path in $W_+$. For the kernel upper
bound use also domain monotonicity. We obtain
\begin{align}
 H^\circ(u,w)&\le (1+\epsilon)
       \big(\len_D(P)+\epsilon m_0s_i\big),\label{eq:movupper}\\
 H_\lambda^{W'}(u,w)/n(\lambda)&\ge(1-\epsilon)
       \big(D(u,w)-\epsilon m_0s_i\big),\label{eq:movlower}
\end{align}
for endpoints of a path $P$ in $K'$. In the lower bound one
may use $m_0s_i$ in place of $D(u,w)$ on opposite circles,
and in the upper bound the internal distance in the copy of
$W_0$ can replace the path length. In particular $H^\circ$
on the inner circle is bounded by $3\epsilon m_0s_i$.

\paragraph{Connections to and from a mesh point.}
Let $x$ be within $r_N/50$ of the mesh point $z$. We claim
that for every point $w$ of its chosen inner circle,
\begin{equation}\label{eq:incost}
 D(x,w)+H^\circ(x,w)\le C\epsilon m_0s_i .
\end{equation}
In the metric, choose the strip connections within twice their
infimum. At the finest ring connect $x$ at cost $O_h(r_N^\omega)$
by H\"older continuity. The connected lists through scale $i+J$
reach the inner circle by continuity and have total length at
most \eqref{eq:connectprice} up to a fixed factor. Use the
circle diameter to finish. For the kernel use the excessive
potential $g^{\rm tor}_\lambda(\cdot,x)$ truncated at a sufficiently
small positive constant. It exceeds this constant before truncation
on the entire finest ring of strips by the small-ball Green
bound, since $\lambda r_N^\eta\to0$. The truncated
potential is excessive by concavity of truncation. For the
untruncated potential this follows by stopping the occupation
formula, first averaging the pole over shrinking neighborhoods
and then using Fatou's lemma. Propagate longitudinal
crossings by Lemma~\ref{lem:transfer} from there through the
successive lists to the inner circle. This yields a point on
the circle with $H^\circ$ from $x$ at most
$C/n(\lambda)$ plus a fixed multiple of \eqref{eq:connectprice}.
Use \eqref{eq:movupper} for the last link and \eqref{eq:res}
for concatenation. Both $r_N^\omega$ and
$(\log\lambda)/n(\lambda)$ are uniformly $o(s_i)$.
This proves \eqref{eq:incost}.

One more variant controls the last gap. Suppose $x,x'$ are
within the same mesh tolerance of their respective centers
$z,z'$ with chosen radii $r_i,r_{i'}$, and each point is
within the other's outer disk. Then
\begin{equation}\label{eq:gap}
 D(x,x')+H^\circ(x,x')\le C(s_i+s_{i'}).
\end{equation}
Here and below an index on $s$ indicates its corresponding
center as well. Assume $r_i\le r_{i'}$. Use the ring about
$z$ at scale $r_i$, with axes on the sides of the square of
radius $3r_i$ in maximum norm. The connected metric crossings
contain a barrier outside the disk of radius $1.9r_i$ and inside
the disk of radius $9r_i$. Both points are inside it. The
metric lists from $x$ reach this barrier. The lists from $x'$
reach distance greater than $12r_{i'}$ from $z'$ by the last
horizontal strip. They therefore meet the barrier. Use
\eqref{eq:connectprice} at $J=0$ for the metric claim.

For the kernel, propagate from the pole at $x$ as above to
obtain a barrier in the same ring with the Green potential
at least $\exp(-C n(\lambda)s_i)$. The price from $x'$ to
exit the disk about $z'$ of radius $12r_{i'}$ is at most
$C n(\lambda)s_{i'}$. Indeed extend its discounted exit
potential by one outside that disk. This function is excessive by stopping
at the earlier of the test time and the exit, since after
exit the discounted payoff cannot exceed its value at exit.
Continuity at the boundary follows by regularity of the disk
and the mean clock bound on small balls. Transfer backwards from
the terminal strip of the list, which lies wholly outside,
to the finest barrier. The mean clock bound gives the remaining
factor from $x'$ at bounded cost. Every such exit crosses the
first barrier, so excessivity gives the required Green bound
at $x'$. This proves \eqref{eq:gap}. Only one such gap will
remain, so a fixed constant in its bound is harmless. In contrast,
\eqref{eq:incost} is used once for each completed step and needs
the small factor $\epsilon$.

\Sub{Starting from both ends}
For any continuous path take steps from the start using the
chosen cell at a nearest mesh point. A step goes to first exit
from the outer disk, retaining its last crossing of $K'$.
When a step cannot be completed, apply the same rule backwards
from the end on the remaining part until a step is impossible
in that direction too. The final gap satisfies \eqref{eq:gap}
since the remainder stayed in the first stopping disk and then
also in the second one. The path has only finitely many completed
steps by uniform continuity. Their candidate crossings are disjoint
in time. The estimates \eqref{eq:incost} and \eqref{eq:gap} now
allow us to use each of them without trimming any returns.
By \eqref{eq:future}, uniformly over sites,
\[
 e^{-qv+(\sigma/5)v-O_M(1)}\le s_i
   \le e^{-qv+(2\sigma/5)v+O_M(1)},
 \qquad g_v=e^{-qv+(2\sigma/5)v}.
\]

For the upper bound use a $D$-geodesic.
By \eqref{eq:movupper} each candidate costs in $H^\circ$ at
most $(1+\epsilon)$ times its $D$-length plus
$2\epsilon m_0s_i$. Connections to the respective step starts
are bounded by \eqref{eq:incost}. Each candidate has $D$-length
at least $m_0s_i$. The triangle errors per step are
$O((\log\lambda)/n(\lambda))=o(s_i)$ uniformly. Summing and
adding the gap gives
\[
 H^\circ(x,y)\le (1+C\epsilon)D(x,y)+O(g_v).
\]
For the lower bound use the path of Lemma~\ref{lem:certificate}
with $\kappa>L+2$ sufficiently large to ensure also
$\kappa\omega>q$ and $\kappa\eta>1$. The selected annuli
have the required clearance since $\alpha$ is fixed and
$r_i\ge r_N$. Their number is polynomial in $\lambda$.
Write $m$ for the number of completed steps,
$\delta_\lambda=C_7\log\lambda/n(\lambda)$ and $d_j$ for the
$D$-distance between the ends of the $j$-th retained crossing.
Put $h_j=H_\lambda^{W'_j}/n(\lambda)$ on the same pair.
Although some steps were chosen backwards, each crossing may be
oriented in the original time order by symmetry. The subarcs
have disjoint interiors in time. By \eqref{eq:certificate}
and \eqref{eq:movlower},
\[
 (1-\epsilon)^2m_0\sum_{j=1}^m s_{i_j}
 \le \sum_{j=1}^m h_j
 \le H^\circ(x,y)+(m+1)\delta_\lambda,\qquad
 d_j\le h_j/(1-\epsilon)+\epsilon m_0s_{i_j}.
\]
Each term $\delta_\lambda$ is $o(m_0s_{i_j})$ uniformly.
Thus for large $\lambda$,
\[
 (1-3\epsilon)m_0\sum_{j=1}^m s_{i_j}
 \le H^\circ(x,y)+\delta_\lambda .
\]
Connect the retained crossings to the step starts using
\eqref{eq:incost}, and close the remaining gap by \eqref{eq:gap}.
The displacement between the path endpoint and $y$ costs
$O_h(\lambda^{-\kappa\omega})$. The triangle inequality gives
\[
 D(x,y)\le \sum_{j=1}^m (d_j+C\epsilon m_0s_{i_j})+O(g_v)
          \le(1+C'\epsilon)H^\circ(x,y)+O(g_v).
\]
Here $C'$ in front of $\epsilon$ is independent of the tests,
since the small connections cost $C\epsilon m_0s_i$ and a
completed step pays for $m_0s_i$. Constants in $O(g_v)$ may
depend on all the fixed choices.

Take a countable intersection over $\epsilon\downarrow0$ and
use $g_v=o(\lambda^{-q+\sigma})$. To remove the progression restriction, first work at a
slightly smaller $\sigma$ and intersect over progressions
of spacing $1/m$ for positive integers $m$. Bracket each
frequency by consecutive values on this grid in $\log\lambda$.
The smaller exponent ensures the pair is admissible at both
ends for large $\lambda$. Monotonicity of $H$ and
$n(e^{1/m}\lambda)/n(\lambda)\to e^{q/m}$ permit $m\to\infty$.
One countable collection of positive rational exponents suffices.
For continuous additions use quasi-invariance for countably many
smooth mean-zero shifts and the exact change of frequency for
constants. A uniform approximation within $\delta$ sandwiches
each cost between two such shifted costs. The distances are
within factors $e^{\pm2\xi\delta}$ by Weyl scaling, and a
slightly smaller exponent again permits these fixed factors in
the separation threshold. Sending $\delta$ to zero gives a
common event for all continuous additions.
The lower and upper limits also hold for hitting costs by
\eqref{eq:res}, including changes to the target radius by
polynomial factors as long as all radii are at most a sufficiently
large inverse power of the frequency. The price difference is
$O(\log\lambda)$ by iterating the fixed-ratio comparison.

\Sub{The moving saddle point}
Write $\lambda=\lambda_t$, $r=D_h(x,y)\ge t^{q-\sigma}$ and
$\Lambda=\lambda r^p$. Put $b=\beta(t)r^p=t\Lambda$.
Uniformly in these pairs,
\[
 b\ge t^{-p\sigma+o(1)},\qquad
 \log\Lambda\asymp\log\lambda,\qquad
 r\Lambda^q=\lambda^q r^p=b/\mathcal R(\log\lambda).
\]
Thus $r\ge\Lambda^{-q+\sigma'}$ for some deterministic
$\sigma'>0$, even after fixed factors. By \eqref{eq:slowlog}
and the relative resolvent assertion, with $T$ the hitting
time of the $\lambda^{-\kappa}$ target around $y$,
\[
 -b^{-1}\log\E_x e^{-s\Lambda T}=s^q+o(1)
\]
uniformly for $s$ in any compact subinterval of $(0,\infty)$.
Indeed $n(s\Lambda)r/b\to s^q$ uniformly, by the identity
above and $\mathcal R(\log(s\Lambda))/\mathcal R(\log\lambda)\to1$.
The target radius differs by at most polynomial factors from
$(s\Lambda)^{-\kappa}$ and is sufficiently small since
$s\Lambda=O_h(\lambda)$. The error $O(\log\lambda)$ is $o(b)$.
Take $\kappa$ large enough that $t^{-2}\lambda^{-\kappa\alpha'}\to0$
for a spatial heat-kernel H\"older exponent $\alpha'>0$.
Apply \eqref{eq:tiltcommon}--\eqref{eq:tiltout} with this
$\Lambda$, $b=t\Lambda$ and $l=1$. On every fixed arrival
window for $T/t$ compactly contained in $(0,1)$, the remaining
kernel is at least $1/(2\mu_h(\mathbb T^2))$ by the choice
of $\kappa$. Thus $-\log p_t(x,y)/b\le c_q+o(1)$.

For the opposite bound, a set at distance at least $ar$ from
either endpoint has probability of being reached from that
endpoint by time $ut$ at most
\[
 \exp\{-b(c_q a^p u^{1-p}-o(1))\}
\]
for fixed $a,u>0$. Use the same multiplier calculation with a
polynomial cover and optimize $s^q a-su$.
Split the semigroup at $(1-\rho)t$ for fixed $0<\rho<1$.
Every intermediate point is at distance at least
$(1-\delta)r$ from the start or $\delta r$ from the end.
Use the last estimate on one factor and the polynomial heat
bound on the other. For a fixed $0<\delta<1/2$ take $\rho$
so small that $\delta^p\rho^{1-p}>1$. The lower limit is at
least $c_q(1-\delta)^p$, uniformly. Send $\delta\downarrow0$.
This proves \eqref{eq:moving} on the torus, including the
continuous additions by the deterministic heat argument.
The exponentially small relative kernel error of
Section~\ref{sec:plane} gives the same result on planar compact
sets. This concludes the proof of Theorem~\ref{thm:moving}.

\Sec{Calibrating the unit from spatial averages}\label{sec:self}

In \eqref{eq:best} a long reference distance makes every recovered
distance small. We now ask whether we can choose the same distance
unit for every sample. The logarithm of a typical crossing at spatial
scale $s$ has a term proportional to $\log s$. Measuring it at $r$
and $r^2$ will remove that term since $2\log r-\log(r^2)=0$.
What remains will determine the unit.
In the pinned plane let $\nu_0$ be uniform
probability on the unit circle, and on the zero-mean torus use
flat area of total mass one. For small $t$ take
$k=\lfloor\sqrt{\log(1/t)}\rfloor$ and $r=2^{-k}$. Both $r$ and $r^2$ go to zero more slowly
than any power of $t$. This will keep the crossings within the
range of Section~\ref{sec:moving}. Using ordinary coordinate
circles put
\begin{align}
 A_t(s)&=\int\log\!\left(1\vee
       \inf_{\substack{|u-z|=s\\ |w-z|=2s}}Y_t(u,w)\right)
                  \nu_0(\dd z),\label{eq:observable}\\
 C_t&=\exp\big([2A_t(r)-A_t(r^2)]_+\big),\qquad
 e_t=\frac{\log(1/t)}{\log(1/t)+\log C_t} .\label{eq:calCt}
\end{align}
Only two spatial scales at the same heat time are used.
These expressions need no parameter, dimension, or reference
pair. The coordinate system and the pinning convention matter.

\begin{theorem}[One-time reconstruction in deterministic units]\label{thm:self}
For the pinned whole-plane field or zero-mean torus field,
let $D_h^\natural$ have units in which the geometric mean
of the distance between the radius-one and radius-two circles
for the pinned whole-plane law is one. Then for every fixed
$0<\gamma<2$, almost surely, on every compact $K$,
\begin{equation}\label{eq:self}
 \boxed{\quad\sup_{x,y\in K}
 \left|\left(Y_t(x,y)/C_t\right)^{e_t}
            -D_h^\natural(x,y)\right|\longrightarrow0 .\quad}
\end{equation}
\end{theorem}

\Sub{The random crossing to be averaged}
Throughout this section
$D_h$ without a superscript retains the units of
Theorem~\ref{thm:main}. Write
\[
 L_h(z,s)=D_h(\partial B(z,s),\partial B(z,2s)),\qquad
 m_\gamma=\E\log L_g(0,1)
\]
for $g$ with the unit-circle-pinned whole-plane law. A path
joining the two circles can be cut at the first visit to the
outer circle and the last preceding visit to the inner circle.
Hence this functional depends only on local lengths on the
closed annulus and can be computed by the internal distance
in any slightly larger annulus. In particular the same crossing
is obtained if one starts in the closed inner disk.
The two circles are disjoint compact connected sets, neither a
singleton. By \cite[Theorem 1.9]{Weak}, applied in a slightly
larger annulus, $L_g(0,1)$ has moments of every real order.
In particular its logarithm is square integrable.

\Sub{A spatial average in fixed coordinates}
For $s\downarrow0$ along $s=2^{-k}$ we claim, almost surely,
\begin{equation}\label{eq:spavg}
 \int \log L_h(z,s)\,\nu_0(\dd z)
      =\xi Q\log s + m_\gamma+o(1).
\end{equation}
First take the plane and put
\[
 B(z,s)=\log L_h(z,s)-\xi Q\log s-\xi h_s(z).
\]
By scaling and recentering its law is that of $\log L_g(0,1)$.
We detail why its fluctuations average out. For $z,z'$ at
distance $l>24s$, decompose the GFF modulo constants on
disjoint disks of radius $l/3$ about the two centers.
Replace $h$ in $B$ at each center by its own fresh Dirichlet
part. The two replacements are independent. The change in
each $B$ has $L^2$ norm at most $Cs/l$. Indeed any constant
part cancels, and the Weyl rule bounds the change by $\xi$
times the oscillation of the harmonic part on the disk of
radius $2s$. The $L^2$ norm of the supremum of its gradient
on the disk of radius $l/6$ is at most $C/l$. To see this,
rescale to a unit disk and subtract the center value. Its
covariance is the difference of the log and Dirichlet kernels
with both arguments recentered, smooth on interior compact
sets with bounded mixed derivatives. The gradient has bounded
second moments there, and the interior mean value estimate
on a slightly larger compact bounds its supremum in $L^2$.
The normalization of the original field can contribute only a
constant. By Cauchy--Schwarz and the uniform second moments,
\[
 |\operatorname{Cov}(B(z,s),B(z',s))|
      \le C\min(1,s/l),
\]
increasing the constant also for $l\le24s$.
Consequently the variance of the spatial integral over the
unit circle is $O(s(1+|\log s|))$. This is summable on the
dyadic scales. Finally the average of $h_s(z)$ over $|z|=1$
tends almost surely to $h_1(0)=0$. Interchanging the two
circle averages gives the average of $h_1(w)$ over $|w|=s$,
which converges by continuity. The interchange follows by
testing regularized fields and passing in $L^2$ at the countably
many radii. This proves \eqref{eq:spavg} in the plane.

On the torus use a finite partition into small Borel pieces,
each compactly contained in a buffered coordinate chart.
Couple in each chart to a whole-plane field plus a continuous
function, with flat coordinates unchanged. The same covariance
estimate for the planar field integrated on a piece against
flat area gives variance $O(s)$. Adding a continuous function
changes $B(z,s)$ by at most $\xi$ times its oscillation on
the radius-$2s$ disk, uniformly tending to zero on the piece.
Thus the integrated centered variables give the same limit
$m_\gamma$. The spatial integral of $h_s$ is zero for every
dyadic $s$ by the mean-zero normalization. This proves
\eqref{eq:spavg} in both settings. No independence between
different charts or between successive scales is required.

\Sub{Two radii cancel the spatial exponent}
By the inverse H\"older bound of \cite[Theorem 1.7]{Weak}
on a compact buffer, all pairs of points on the two circles
in \eqref{eq:observable} have $D_h$ separation at least
$c_h s^b$ for some deterministic finite $b$, simultaneously
for all centers and small $s$. On the torus one can use a
finite cover and local agreement of distances for close
pairs. For $s=r$ and $r^2$ this is larger than every fixed
positive power of $t$ eventually. Thus \eqref{eq:moving}
applies, and the lower cutoff in \eqref{eq:observable} is
eventually inactive, since $\log\beta(t)$ is of order
$\log(1/t)$. Taking infima, logarithms and integrals yields
\[
 A_t(s)=\log(c_q\beta(t))+p\,\xi Q\log s+p\,m_\gamma+o(1)
       \qquad(s=r,r^2).
\]
In particular
\begin{equation}\label{eq:calib}
 \frac{C_t}{c_q\beta(t)}\longrightarrow e^{p m_\gamma},
 \qquad e_t\longrightarrow 1-q .
\end{equation}
By the uniform additive limit \eqref{eq:plane} and its torus
version, $Y_t/C_t$ tends to $(e^{-m_\gamma}D_h)^p$ uniformly
on compact sets, including the prescribed zero diagonal.
The power map is jointly continuous on bounded nonnegative
intervals and exponents in a compact subset of $(0,\infty)$.
This gives \eqref{eq:self} with $D_h^\natural=e^{-m_\gamma}D_h$.
Multiplying the original metric by any deterministic constant
adds its logarithm to $m_\gamma$, leaving $D_h^\natural$
unchanged. The estimator uses only the observed density and flat
coordinates. The cancellation in \eqref{eq:calib} needs the
moving-endpoint estimate, but the computation itself never needs
the value of $\ell_\gamma$.

\Part{V}{The quantum sphere}
\Sec{The unit-area quantum sphere}\label{sec:sphere}

Fix $\gamma=\sqrt{8/3}$. Miller and Sheffield ask in
\cite[Problem 9.4]{MSII} how the Liouville heat kernel is related
to the QLE metric. The logarithmic limit on the unit-area
sphere has the same coefficient as on the torus when the two
metrics have the same local units. To see why, first compare
paths stopped on leaving a small coordinate disk. Their laws
are determined by local data. A finite chain of disks then
gives the global limit. The volume argument in
Section~\ref{sec:obstruction} will show why a uniform lower
bound on the density itself can still fail.

\Sub{Two forms of the limit}
Write $S$ for the unit-area quantum sphere and $T$ for the unit
flat torus with its zero-mean GFF and Liouville area of random
total mass. On either surface let $\mu$ denote area, $D$ the LQG
distance and $p_t$ the continuous density of Liouville Brownian
motion against $\mu$. In each conformal chart we use Brownian generator $\Delta/2$
and the clock with Revuz measure $\mu$ \cite{GRV,GRV2}. Use
the same deterministic units for the metric in every chart,
for instance the units of Theorem~\ref{thm:main}. We distinguish
Euclidean balls $B$ from metric balls $B_D$.

On $S$ the distance $D$ agrees up to a deterministic factor
with the $\mathrm{QLE}(8/3,0)$ distance \cite[Corollary 1.4]{GM}.
In the Brownian map normalization $D_Q=\kappa_Q D$, the metric
measure space has the law of the unit-area Brownian map
\cite[Theorems 1.3 and 1.4]{MSII}. A coefficient $C$ in front
of $D^{4/3}$ becomes $C\kappa_Q^{-4/3}$ in front of $D_Q^{4/3}$.

For $C>0$ and $X=T,S$, let $\mathcal A_X(C)$ be the assertion
that almost surely
\begin{equation}\label{eq:sphereabs}
 \lim_{t\downarrow0}\sup_{x,y\in X}
 \left|-t^{1/3}\log p_t(x,y)-C D(x,y)^{4/3}\right|=0 .
\end{equation}
The supremum includes the diagonal. Write $\mathcal R_X(C)$
for the assertion that almost surely, for every $0<\sigma<1/4$,
\begin{equation}\label{eq:sphererel}
 \lim_{t\downarrow0}
 \sup_{\substack{x,y\in X\\D(x,y)\ge t^{1/4-\sigma}}}
 \left|\frac{-t^{1/3}\log p_t(x,y)}{C D(x,y)^{4/3}}-1\right|=0 .
\end{equation}
It suffices to take a countable intersection over rational $\sigma$,
since decreasing $\sigma$ enlarges the set of pairs for $t<1$.

\begin{theorem}[Transfer with unchanged coefficient]\label{thm:sphere}
For each deterministic $C>0$,
\[
 \mathcal A_T(C)\ \Longleftrightarrow\ \mathcal A_S(C),
 \qquad
 \mathcal R_T(C)\ \Longleftrightarrow\ \mathcal R_S(C).
\]
\end{theorem}

Why can the same coefficient work on surfaces with different
total areas? Multiplication of the area by a constant $m>0$
gives
\begin{equation}\label{eq:spherescaling}
 \mu'=m\mu,\qquad D'=m^{1/4}D,\qquad
 p'_t(x,y)=m^{-1}p_{t/m}(x,y).
\end{equation}
Here $d_{\sqrt{8/3}}=4$ by \cite[Theorem 1.2]{DG}.
The distance changes by Weyl scaling. The density changes twice,
once through the clock and once through the reference measure.
Consequently
\[
 -t^{1/3}\log p'_t
   =m^{1/3}(t/m)^{1/3}[-\log p_{t/m}]+t^{1/3}\log m .
\]
The factor $m^{1/3}$ is exactly the one in $(D')^{4/3}$.
In \eqref{eq:sphererel}, the new threshold amounts to
$D\ge m^{-\sigma}(t/m)^{1/4-\sigma}$, which implies
$D\ge(t/m)^{1/4-\sigma/2}$ for sufficiently small $t$. On this
range the additive term divided by $(D')^{4/3}$ is
$O_m(t^{4\sigma/3})$. The argument is samplewise. In particular
we can change and then restore the mass by a finite positive
random factor.

\Sub{A local criterion on compact spaces}
A short path from one point of a chart to another might leave
the chart in between. We first show that such excursions have
negligible effect on the kernel for sufficiently close pairs.
We then pass from short distances to arbitrary distances by
splitting the available time into a fixed number of pieces.

Within this subsection put $a=1/3$, $b=4/3=1+a$. Let $(X,D,\mu)$
be a compact geodesic metric space with finite full-support measure.
Suppose a conservative symmetric strong Markov process on $X$
has continuous paths and a jointly continuous density $p_t$ for
$t>0$ such that
\begin{equation}\label{eq:spheregrowth}
 \lim_{t\downarrow0}t^a\log^+\sup_{x,y\in X}p_t(x,y)=0 .
\end{equation}
Assume $X$ is covered by open sets $U$, each identified by a
homeomorphism with an open subset of a compact model space $Y$
satisfying the same hypotheses. The identification preserves
measure and internal distances in $U$ and identifies the killed
transition operators on $U$ at every positive time. Equality of
these operators on $L^2$ suffices. The models may differ from
one patch to the next.

\begin{lemma}[Local transfer and gluing]\label{lem:sphereglue}
If every model satisfies \eqref{eq:sphereabs} with the same $C>0$,
then so does $X$. If the models satisfy \eqref{eq:sphererel} as
well, that conclusion also holds on $X$.
\end{lemma}
\begin{proof}
We work in fixed environments. Write $d,\nu,k_t$ for the metric,
measure and kernel in a model, and $Z$ for the process in the
space specified by its law.

\step{Exiting a ball in the model}
For every $r>0$ there is $\alpha_r>0$ such that for all small $s$,
\begin{equation}\label{eq:sphereexit}
 \sup_{z\in Y}\PP_z^Y\!\left[\sup_{u\le s} d(Z_u,z)\ge r\right]
 \le \exp(-\alpha_r s^{-a}) .
\end{equation}
Stop at the first hit of distance $r$ from $z$. On a hit by $s$,
the time remaining until $2s$ lies in $[s,2s]$. By the strong
Markov property and the lower kernel bound in \eqref{eq:sphereabs},
the conditional probability of ending within $\eta=r/4$ of
the hit point is at least
\[
 \inf_{w\in Y}\nu(B_d(w,\eta))
             \exp\{-(C\eta^b+o(1))s^{-a}\}.
\]
The infimum is positive by full support and a finite cover by
balls of radius $\eta/2$. Every such endpoint is at distance at
least $r-\eta$ from $z$, an event of unconditional probability
at most
$\nu(Y)\exp\{-(C(r-\eta)^b-o(1))(2s)^{-a}\}$.
Dividing proves \eqref{eq:sphereexit}, since
$2^{-a}(r-\eta)^b>\eta^b$.

\step{Comparing the two full kernels}
Take $V\Subset U$ open with compact closure in both charts.
Its distance in $Y$ from $Y\setminus U$ is positive. Thus the
model probability of exiting $U$ by $s$ from $V$ is at most
$e^{-\alpha s^{-a}}$ for some $\alpha>0$ and all small $s$.
Apply the common killed operator to $1$ and subtract from $1$.
The same bound holds on $X$ for $\mu$-almost every start in $V$.

Let $p_s^U$ be a killed density, extended by zero outside $U$.
It exists by domination and is symmetric almost everywhere by
time reversal under the stationary law, since staying in $U$
throughout an interval is invariant under reversal. Write $\tau_U$
here for the exit time. With $s=t/2$, for almost every pair in $V$,
\begin{equation}\label{eq:spherekilled}
 0\le p_t(x,y)-p_t^U(x,y)
 \le\|p_s\|_\infty
     \big(\PP_x[\tau_U\le s]+\PP_y[\tau_U\le s]\big).
\end{equation}
Indeed expand the difference in the two convolutions as
$(p_s-p_s^U)p_s+p_s^U(p_s-p_s^U)$, with the common intermediate
point integrated out. Each difference integrates to the lost mass.
The same inequality holds on $Y$, and the killed densities agree
almost everywhere. By \eqref{eq:spheregrowth} on both spaces
there is $\lambda_V>0$ such that for all small $t$,
\begin{equation}\label{eq:spherecomparison}
 |p_t(x,y)-k_t(x,y)|\le e^{-\lambda_V t^{-a}},\qquad x,y\in V .
\end{equation}
The bound extends to every pair by continuity of the two full
kernels and full support on the open patch. We may likewise use
rational times first and then continuity. This avoids any
pointwise regularity assumption on the killed kernels.

\step{From an additive to a relative error}
The ambient distances agree for pairs in $V$ sufficiently close
in $D$. Indeed a geodesic in $X$ shorter than both distances
from $V$ to the chart complements stays in $U$. Thus the model
distance is at most its length. The model geodesic also stays
in $U$, giving the reverse inequality. Choose $r_V$ smaller than
both margins with $Cr_V^b<\lambda_V/4$. For $D(x,y)\le r_V$
in $V$, \eqref{eq:sphereabs} on the model gives
$k_t(x,y)\ge e^{-\lambda_V t^{-a}/2}$ for small $t$. Therefore
\begin{equation}\label{eq:sphereratio}
 \left|p_t(x,y)/k_t(x,y)-1\right|\le e^{-\lambda_V t^{-a}/2}.
\end{equation}
Take a finite subcover by such $V$'s and choose $r_0>0$ below
a Lebesgue number and all the $r_V$'s. This proves
\eqref{eq:sphereabs} for $D\le r_0$. In that range the relative
statement transfers as well whenever assumed, since
$t^{-a}D^b\ge t^{-4\sigma/3}$ on its set of pairs.

\step{Controlling a long step}
The newly proved local limit implies that for some $\lambda_0>0$
and all small $s$,
\begin{equation}\label{eq:spherelong}
 \sup_{x\in X}\int_{D(x,z)>r_0}p_s(x,z)\,\mu(\dd z)
       \le e^{-\lambda_0 s^{-a}} .
\end{equation}
Repeat the proof of \eqref{eq:sphereexit}, stopping at distance
$r_0/2$ and observing at $2s$ within $r_0/8$ of the hit point.
Now all those possible endpoints lie at distances between
$3r_0/8$ and $5r_0/8$ from $x$, so both kernel estimates are
local. Since $2^{-a}(3r_0/8)^b>(r_0/8)^b$, even the probability
of a hit by $s$ is bounded by the right hand side of
\eqref{eq:spherelong}. Path continuity gives the assertion.

\step{The global upper bound on the density}
Set $L=\diam_D X$. Fix an integer $N\ge2$ so large that
\[
 L/N<r_0/3,\qquad \lambda_0N^a>CL^b+1 .
\]
Put $s=t/N$, $z_0=x$, $z_N=y$ and $d_j=D(z_{j-1},z_j)$.
Integrate the product of the $N$ kernels $p_s(z_{j-1},z_j)$
against $\mu^{\otimes(N-1)}$. The contribution from tuples with
some $d_j>r_0$ is at most
$N\|p_s\|_\infty e^{-\lambda_0 s^{-a}}$.
For $j<N$ use the semigroup property to bound the remaining
kernel on the right by $\|p_s\|_\infty$, integrate the long
step by \eqref{eq:spherelong} and use conservation on the left.
For $j=N$ reverse the order by symmetry. For the other tuples
convexity and the local estimate give
\[
 N^a\sum_{j=1}^N d_j^b\ge D(x,y)^b,\qquad
 \prod_{j=1}^N p_s(z_{j-1},z_j)
 \le\exp\{-(CD(x,y)^b-o(1))t^{-a}\}.
\]
Here $N$ is fixed as $t\downarrow0$. By \eqref{eq:spheregrowth}
the long-step contribution is exponentially smaller than the
required upper bound. The remaining integral costs at most the
fixed volume factor $\mu(X)^{N-1}$.

\step{The global lower bound on the density}
Divide a minimizing geodesic into $N$ equal parts. Integrate
each intermediate location over the open ball of radius
$0<\delta<r_0/4$ about its division point. Every step has length
at most $D(x,y)/N+2\delta<r_0$. The product of the ball masses
is bounded below by $(\inf_z\mu(B_D(z,\delta)))^{N-1}>0$
independently of $x,y$. The local lower estimate gives
\[
 -t^a\log p_t(x,y)\le C(D(x,y)+2N\delta)^b+o(1).
\]
First send $t$ to zero and then $\delta$ to zero. This proves
\eqref{eq:sphereabs} globally. On $D\ge r_0$ we can divide by
$CD^b$, completing also the proof for \eqref{eq:sphererel}.
\end{proof}

\paragraph{It suffices to start off the diagonal.}
On a nontrivial space satisfying the analytic hypotheses,
\eqref{eq:sphereabs} restricted to $D\ge\epsilon$ for each
fixed $\epsilon>0$ implies the all-pairs limit. Indeed take
$0<r<\diam_D X/4$. For every $x$ one endpoint of a diameter
lies at distance at least $\diam_D X/2$ from $x$, so there is
a point $w$ at distance $r$ along a geodesic. If $D(x,y)\le r/4$,
integrate the two half-time kernels over $B_D(w,r/4)$. Both
step lengths lie in $[r/2,3r/2]$ and the ball has a positive
uniform mass bound for this fixed $r$. Thus on the near pairs
\[
 -o(1)\le -t^a\log p_t(x,y)\le 2^{1+a}C(3r/2)^b+o(1),
\]
where the left inequality follows from \eqref{eq:spheregrowth}.
Use the assumed estimate on $D\ge r/4$, then let $r\downarrow0$.
In particular $\mathcal R_X(C)$ implies $\mathcal A_X(C)$ on
either surface. This is why the second equivalence of
Theorem~\ref{thm:sphere} requires no separate absolute-error
assumption.

\Sub{Matching quantum charts}
A unit-area constraint on the sphere and a zero-mean constraint
on the torus are quite different global conditions. We can
remove their effect on the local comparison by adding one
independent Gaussian constant to the field on each surface.
We have already checked that this operation preserves both
limits with their original coefficient.

\begin{lemma}[Equivalence on a buffered coordinate disk]\label{lem:spherechart}
Embed the sphere by placing three independent area marks at
$0,1,\infty$. Let $U\Subset G\Subset\C\setminus\{0,1\}$
be deterministic concentric round disks, with $G$ small enough
to fit isometrically in a flat torus chart. On each surface add
an independent standard real Gaussian constant to the coordinate
field. The two resulting laws on $U$ are mutually absolutely
continuous.
\end{lemma}
\begin{proof}
For three independent area marks, Aru, Huang and Sun
\cite[Theorem 1.1 and Remark 1.2]{AHS} identify the law in
this embedding, including the field. Use a smooth round background. Before the unit-area
normalization the field $H$ consists of a whole-plane GFF with
a choice of additive constant, deterministic background terms
and three insertions of weight $\gamma$. The deterministic
terms are smooth on $G$. The hypotheses of \cite[Eq.~(7) and
Definition 2.2]{AHS} hold since
\[
 Q=\frac2\gamma+\frac\gamma2=\frac54\gamma,\qquad
 \gamma<Q,\qquad Q-\frac32\gamma=-\frac14\gamma<0.
\]
Writing $Z$ for the total chaos mass of $H$, one shifts $H$ by
$-\gamma^{-1}\log Z$ under the probability law tilted by
$Z^{-(3\gamma-2Q)/\gamma}=Z^{-1/2}$ and normalized to mass one.
Here $Z$ is positive and finite almost surely and the tilt has
finite expectation.

For any random distribution $F$, any finite random scalar $c$
on the same space and an independent standard normal $Z_0$,
the laws of $F+c+Z_0$ and $F+Z_0$ are equivalent. Condition on
$(F,c)$ and use equivalence of translated normals. A strictly
positive integrable tilt also preserves null sets. We may
therefore drop both the tilt and the random area shift and use
any convenient pinning on either surface.

By the GFF Markov decomposition modulo constants, on $G$ we
can now write either field as a zero-boundary GFF plus an
independent harmonic function, a smooth deterministic function
and a possibly dependent scalar. Indeed project the Dirichlet
energy space onto the closure of the smooth functions compactly
supported in $G$. The orthogonal complement is harmonic in $G$,
and choosing representatives modulo constants only changes the
scalar. Discard that scalar as above. On $U$ the sum of the
harmonic and smooth terms agrees with a function of finite
Dirichlet energy compactly supported in $G$, by cutting off
between the two boundaries. Conditional on the harmonic part,
Cameron--Martin equivalence gives the same null sets on $U$
as for the zero-boundary field plus $Z_0$. Integrating the
conditional laws proves both directions of equivalence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sphere}]
\step{The analytic hypotheses}
Both surfaces are compact geodesic spaces with finite full-support
area measures and conservative symmetric diffusions. On the
torus the mass bound following \eqref{eq:mom} holds in each
buffered chart with any exponent $0<\eta<(2-\gamma)^2/2$.
It holds almost surely in any smaller spherical chart away from
the marks by Lemma~\ref{lem:spherechart} and constant scaling.
Thus we may use local logarithmic potential bounds on either
surface. No separate estimate at the center of an insertion is
needed.

On the sphere, Andres, Kajino, Kavvadias and Miller
\cite[Theorem 1.1 and Section 3]{AKKM} give a continuous
kernel with
$\sup_{x,y}p_t(x,y)\le C_h t^{-1}(1+|\log t|)^k$ for small
$t$. The proof of their Theorem 1.1 treats the unit-area law
explicitly. On the torus Section~\ref{sec:spectral} gives
continuity and $\sup p_t\le C_h t^{-2}$ for $0<t\le1$.
These bounds imply \eqref{eq:spheregrowth}, also after
\eqref{eq:spherescaling}.

\step{Which data are local}
The area and the internal metric of a coordinate disk are
measurable functions of the field in that disk, with the usual
LQG coordinate rules \cite{GM,GMCC,SW,DevCC}. The killed
operators are determined there as well. Indeed, the zero
resolvent is the ordinary Dirichlet Green kernel integrated
against $\mu$ by \eqref{eq:occupation} and clock substitution
\cite[Section 3]{AKKM}. Write $G$ for this operator, bounded
on $L^2(\mu)$ by the mass estimate. As in Lemma~\ref{lem:small},
the killed resolvent is $G(I+\alpha G)^{-1}$ at $\alpha>0$,
so it determines the killed semigroup irrespective of how the
field is extended outside the disk.

\step{From the torus to the sphere}
Assume the torus assertion under consideration. It still holds
after the independent Gaussian shift by \eqref{eq:spherescaling}
with $m=e^{\gamma Z_0}$. Fix one disk as in
Lemma~\ref{lem:spherechart}. Almost every shifted sphere
restriction on this disk admits a shifted torus extension with
the asserted limit and exactly matching local data. Indeed
disintegrate the shifted torus law over its field on $U$.
For almost every restriction the conditional law gives
probability one to good extensions. This set of restrictions
has full shifted sphere law by equivalence. The full event may
include all the local identities just proved. Measurability
follows from countable tests on distributions, dense sets of
points for continuous kernels and internal distances, and
rational times for the semigroups. For the moving threshold one
can test strictly above the threshold and decrease $\sigma$
slightly. Different disks may use different extensions.

A countable family of these disks covers the complement of the
three marks. Conditional on the same unmarked sphere, sample a
second triple independently from its area measure. Each marked
sphere separately has the three-mark law of
\cite[Theorem 1.1]{AHS}. The area is nonatomic, so almost surely
the two triples are disjoint. Repeat the construction in the
second embedding with the \emph{same} scalar shift of the sphere.
Both full events hold by their marginal laws. Each family of
charts covers the three points omitted by the other.

To see that these are charts on one space, recall that the QLE
metric is intrinsic \cite[Theorem 1.4 and the discussion following
it]{MSII}, the area transforms conformally, and the planar
Dirichlet energy is conformally invariant. Thus both embeddings
describe the same metric measure space and Brownian time change.
At the level of field versions, the simultaneous coordinate
rules of \cite[Theorem 1.4]{SW} and \cite[Theorem 1.1]{DevCC}
apply on the buffered disks away from the insertions by the
local absolute continuity in Lemma~\ref{lem:spherechart}.
This accommodates the random change of coordinates between
markings without intersecting exceptional sets over all
conformal maps.

Apply Lemma~\ref{lem:sphereglue} to the shifted sphere, using
the off-diagonal argument after the lemma in the relative case.
Undo the shift by \eqref{eq:spherescaling} and forget the marks.

\step{From the sphere to the torus}
Cover the torus by small deterministic coordinate disks, each
matched by translation with a disk away from the three insertions
of a spherical model. Disintegrate the good shifted sphere law
this time. The reverse absolute continuity in
Lemma~\ref{lem:spherechart} supplies the required model extensions
for the shifted torus. The same gluing argument and removal of
the scalar give the converse.
\end{proof}

\Sub{The coefficient and short bridges}
We can now transfer both estimates from the torus in the
reference units. The absolute estimate alone suffices for
reconstruction and for the short bridge principle.

\begin{cor}[The sphere formula]\label{cor:sphere}
Set $C=C_{\sqrt{8/3}}$ and write $\ell_{\sqrt{8/3}}$ for the
constant in \eqref{eq:pureconstant} with the reference
normalization $N=n$. Almost surely on the unit-area quantum sphere,
\begin{equation}\label{eq:sphereheat}
 \lim_{t\downarrow0}\sup_{x,y\in S}
 \left|-t^{1/3}\log p_t(x,y)
      -3(\ell_{\sqrt{8/3}}/4)^{4/3}D(x,y)^{4/3}\right|=0 .
\end{equation}
The relative limit \eqref{eq:sphererel} also holds with this
$C$, and the distance can be recovered uniformly by
\[
 \sup_{x,y\in S}
 \left|\left(\frac{t^{1/3}[-\log p_t(x,y)]_+}{C}\right)^{3/4}
                     -D(x,y)\right|\longrightarrow0 .
\]
\end{cor}
\begin{proof}
Since $q=1/4$,
$C=c_{1/4}\ell_{\sqrt{8/3}}^{4/3}=3(\ell_{\sqrt{8/3}}/4)^{4/3}$.
Theorem~\ref{thm:varadhan} gives $\mathcal A_T(C)$.
From $t\lambda_t=n(\lambda_t)$ and
$n(\lambda)/\lambda^{1/4}\to\ell_{\sqrt{8/3}}$ we get
$t^{1/3}\beta(t)\to\ell_{\sqrt{8/3}}^{4/3}$. Multiplication by
this convergent factor in \eqref{eq:moving} gives
$\mathcal R_T(C)$. Apply Theorem~\ref{thm:sphere} to both
limits. The reconstruction follows from
$|u_+^{3/4}-v_+^{3/4}|\le|u-v|^{3/4}$.
\end{proof}

\begin{cor}[Short bridges on the sphere]\label{cor:spherebridge}
With the same $C$, almost surely in the environment,
for fixed endpoints $x,y$ the laws of duration-$t$ LBM bridges
rescaled to $[0,1]$ satisfy a large deviation principle in the
uniform topology with speed $t^{-1/3}$. The good rate on
continuous paths from $x$ to $y$ is
\[
 C\left(
 \sup_\pi\sum_{j=1}^m
 \frac{D(\omega(u_{j-1}),\omega(u_j))^{4/3}}
      {(u_j-u_{j-1})^{1/3}}
 -D(x,y)^{4/3}\right),
 \qquad \pi=\{0=u_0<\cdots<u_m=1\},
\]
and it is infinite off that path space. The bridges concentrate
exponentially on the set of constant-speed geodesics.
\end{cor}
\begin{proof}
For $r>0$ stop on hitting distance $r$ before time $s$, and
observe at $(1+\delta)s$, $0<\delta<1$. The argument for
\eqref{eq:sphereexit}, using a ball of radius $0<\eta<r$
about the hit point, gives
\begin{align*}
 &\limsup_{s\downarrow0}s^{1/3}
   \log\sup_z\PP_z\!\left[\sup_{u\le s}D(Z_u,z)\ge r\right]\\
 &\hspace{28mm}\le
 -C(r-\eta)^{4/3}(1+\delta)^{-1/3}+C\eta^{4/3}\delta^{-1/3}.
\end{align*}
Let $\eta\downarrow0$ before $\delta\downarrow0$. This gives
\eqref{eq:excursion} with speed $s^{-1/3}$ and coefficient $C$.
The finite-dimensional densities follow from the semigroup
identity and their uniform logarithmic limits from
\eqref{eq:sphereabs}. Compactness removes the escape event.
By \eqref{eq:spheregrowth}, the density on each half of the
bridge relative to the unconditioned path in the corresponding
direction contributes at most $CD(x,y)^{4/3}$ to the upper
logarithmic rate. The dyadic oscillation bounds and path-space
argument of Corollary~\ref{cor:bridges} therefore apply with
$p=4/3$, $c_q$ replaced by $C$ and $\beta(t)$ by $t^{-1/3}$.
\end{proof}

\Sec{Why the lower bound cannot hold for all destinations}\label{sec:obstruction}
On the unit-area $\sqrt{8/3}$-quantum sphere use Brownian map
distance units $D_Q$ and write $R_t(x,y)=D_Q(x,y)/t^{1/4}$ in this
section. In \cite[Problem 9.4 and (9.1)]{MSII}, Miller and
Sheffield record the conjecture that for some $c_0,c_1>0$,
\begin{equation}\label{eq:MS}
 \frac{c_0}{t}e^{-R_t(x,y)^{4/3}/c_0}
 \le p_t(x,y)\le
 \frac{c_1}{t}e^{-R_t(x,y)^{4/3}/c_1}.
\end{equation}
They leave the quantifiers on the points open. The reading in
which one lower bound holds for \emph{all destinations} is false.
Indeed, almost surely for $\mu$-almost every $x$, no $c_0>0$ and
$t_0>0$ work for all $y$ and $0<t<t_0$, even if both constants
can depend on the surface and $x$. Removing a neighborhood
of the start of radius $u t^{1/4}$ still leaves a contradiction.
We only need conservation of probability and the volume law of
the Brownian map for this conclusion.

\begin{theorem}[Failure on a distance annulus]\label{thm:obstruction}
Almost surely, for $\mu$-almost every $x$ and every $0<u<v<\infty$,
\[
 \liminf_{t\downarrow0}\ t\inf_{u<R_t(x,y)\le v}p_t(x,y)=0 .
\]
Along a sequence $t_j\downarrow0$, this product is at most
$K(x,u,v)/\log\log(1/t_j)$. For every $\delta>0$, the fraction of
the annulus by area on which $t_j p_{t_j}(x,y)\ge\delta$ tends to zero
along this same sequence.
\end{theorem}

\begin{proof}
One input concerns the geometry of the sphere. The only property of
the transition density we will need is that it integrates to one.
Set $V_x(r)=\mu(\overline B_{D_Q}(x,r))$ and
$g(r)=r^4\log\log(1/r)$ for $0<r<1/4$. By the Brownian map
identification \cite[Theorem 1.4]{MSII} and
\cite[Theorem 1 and Propositions 12--13]{LeGall}, almost surely
for $\mu$-almost every $x$,
\begin{equation}\label{eq:LG}
 0<L_x:=\limsup_{r\downarrow0}V_x(r)/g(r)<\infty .
\end{equation}
Proposition 12 gives the finite upper bound. Proposition 13 gives
positivity outside a set of zero $g$-Hausdorff measure, and Theorem 1
identifies this measure with a positive multiple of area. Comparing
radii $r$ and $(1+\epsilon)r$ and then sending $\epsilon$ to zero
shows that open and closed balls have the same limsup.

\step{Why a single ball suffices}
Set $t=r^4$. If the lower bound held throughout this ball, integration
would give $1\ge c_0 e^{-1/c_0}r^{-4}V_x(r)$ for all small $r$.
But along radii attaining the limsup in \eqref{eq:LG} the right hand
side grows like a positive multiple of $\log\log(1/r)$.

\step{Why removing the center does not help}
Choose $r_j\downarrow0$ realizing the limsup at such an $x$. For
each $0<\theta<1$ the same sequence satisfies
\[
 \liminf_j\frac{V_x(r_j)-V_x(\theta r_j)}{g(r_j)}
 \ge (1-\theta^4)L_x>0.
\]
Indeed $g(\theta r_j)/g(r_j)\to\theta^4$ and
$\limsup_j V_x(\theta r_j)/g(\theta r_j)\le L_x$.
Take $\theta=u/v$ and $t_j=(r_j/v)^4$. For the annulus
$E_j=\{y:u<R_{t_j}(x,y)\le v\}$ we obtain
\[
 t_j\inf_{E_j}p_{t_j}(x,\cdot)
 \le\frac{t_j}{\mu(E_j)}
 \le\frac{2}{v^4(1-\theta^4)L_x\log\log(1/r_j)}
\]
eventually. Moreover the fraction in the theorem is at most
$t_j/(\delta\mu(E_j))$. Since $\log\log(1/r_j)\sim\log\log(1/t_j)$,
both conclusions follow. On this annulus \eqref{eq:MS} would instead
give $t_jp_{t_j}\ge c_0 e^{-v^{4/3}/c_0}>0$.
\end{proof}

Does the obstruction disappear as soon as $R_t$ tends to infinity?
The same volume calculation answers this question when the ratio
diverges sufficiently slowly.

\begin{cor}[Destinations beyond the diffusion scale]\label{cor:receding}
For the same $x$ there are $t_j\downarrow0$ and $y_j$ with
$R_{t_j}(x,y_j)\to\infty$ for which, simultaneously for every fixed
$B>0$,
\[
 t_j p_{t_j}(x,y_j)\exp\{B R_{t_j}(x,y_j)^{4/3}\}\longrightarrow0 .
\]
\end{cor}
\begin{proof}
Keep the radii above and take $\theta=1/2$. Put
$L_j=\log\log(1/r_j)$, $A_j=\sqrt{\log L_j}$ for large $j$ and
$t_j=(r_j/A_j)^4$. By integration over the same distance annulus of
radii $r_j/2,r_j$, we can choose $y_j$ there with
$t_jp_{t_j}(x,y_j)\le K/(A_j^4 L_j)$.
Now $A_j/2<R_{t_j}(x,y_j)\le A_j$ and
$BA_j^{4/3}=B(\log L_j)^{2/3}=o(\log L_j)$.
\end{proof}

\paragraph{What happens for fixed endpoints?}
The counterexamples use moving destinations. They leave the
fixed-pair reading of \eqref{eq:MS} untouched. In fact, set
$C_Q=C_{\sqrt{8/3}}\kappa_Q^{-4/3}$ in Brownian map units.
By Corollary~\ref{cor:sphere}, for every $0<\sigma<1/4$,
\[
 \frac{-\log(t p_t(x,y))}{R_t(x,y)^{4/3}}\longrightarrow C_Q
 \qquad\text{uniformly for }D_Q(x,y)\ge t^{1/4-\sigma}.
\]
Indeed a constant change of distance units is absorbed by using
$\sigma/2$ in the relative limit, and
$\log(1/t)=o(t^{-4\sigma/3})$. Choose $c_0,c_1$ with
$1/c_1<C_Q<1/c_0$. The positive gaps absorb
$|\log c_i|/R_t^{4/3}$, so \eqref{eq:MS} holds on this range
for all sufficiently small $t$. Every fixed distinct pair
eventually lies in the range, with a threshold that may depend
on the pair. The examples in Corollary~\ref{cor:receding}
eventually lie outside it since $A_jt_j^\sigma\to0$.

\appendix
\Part{Appendices}{Recovery by averaging and a normalization check}
\Sec{Deterministic averaging and local compatibility}\label{sec:filter}

There is a way to recover path lengths that avoids comparing two
individual frequencies. It uses a weighted average of the resolvent
and needs only the initial bounds through Section~\ref{sec:point}.
Here the field is the pinned whole-plane GFF, possibly with a
continuous addition, and $U$ ranges over disks.
\begin{theorem}[Averaged recovery]\label{thm:recover}
There are deterministic finite positive measures $w_n$ on the log-frequency
axis, supported on intervals tending to $+\infty$, depending only on $\gamma$
and the choice of units, with the following property. Almost surely, on
each disk $U$ with rational center and radius, the limits
\begin{equation}\label{eq:avg}
 F_h^U(x,y)=\lim_{n\to\infty}\int H^U_{\exp v}(x,y)\,w_n(\dd v)
\end{equation}
exist locally uniformly on $U^2$ and are continuous metrics. The length of a
continuous path compactly contained in $U$, computed with $F_h^U$, is its
$D_h$-length, including the value $+\infty$. In particular,
\[
 D_h(x,y)=\inf_{U\ni x,y}\ \inf_{P\subset U:\,x\to y}\len_{F_h^U}(P).
\]
\end{theorem}
\noindent
One may exhaust by disks. Before calibration the answer is a
deterministic positive multiple of $D_h$.
The measures are selected by a deterministic compactness argument in
Appendix~\ref{sec:filter}. They need not have total mass one.
In particular the theorem makes no claim that every averaging rule works.
We use the Ding--Zeitouni--Zhang exponent
\cite{DZZ,DG} and the uniqueness theorem of Gwynne and Miller \cite{GM}.
The latter is invoked only after constructing a length metric.

Adding a constant $c$ to the field replaces $\lambda$ by
$e^{\gamma c}\lambda$. We want this translation by $\gamma c$
in log frequency to multiply the limiting cost by $e^{\xi c}$.
At this stage we know only the exponent of $b$, so the ratio of
the two normalizations at an individual frequency is still
unknown. We first solve the translation problem for averages.
The density $e^{-qv}$ has exactly the required transformation
law. We must truncate it without allowing either endpoint of
the window to carry a substantial fraction of the cost.
\Sub{Weight selection}
Choose $\epsilon_j\downarrow0$ with $\epsilon_j<1/4$ and deterministic
$t_j\uparrow\infty$ so large that $\epsilon_jt_j\ge j^2$ and
\[
 |\log b(e^v)-qv|\le\epsilon_j v/100
 \qquad (v\ge t_j/3).
\]
Only Corollary~\ref{cor:point} is needed for this choice.
Write $I_j=[t_j/2,3t_j/2]$,
and set
\begin{equation}\label{eq:filter}
 K_j(v)=e^{-qv-\epsilon_j|v-t_j|},\quad
 Z_j=\int_{I_j}K_j(v)b(e^v)\,\dd v,\quad
 w_j^0(\dd v)=Z_j^{-1}K_j(v)\ind_{I_j}\,\dd v .
\end{equation}
Thus $\int b(e^v)w_j^0(\dd v)=1$. Use also $\widehat w_j^0$
with the same denominator and $I_j$ enlarged at each end by $j$.
The masses against $b(e^v)$ are bounded, and the masses in both
edge bands of width $2j$ tend to zero exponentially in $\epsilon_jt_j$.
Indeed the interval $[t_j,t_j+1]$ gives a lower bound
$c\exp(-2\epsilon_jt_j/100)$ for $Z_j$, whereas at the edges
the exponential taper costs at least $\epsilon_j(t_j/2-2j)$
in the exponent.

The taper controls translations. To obtain almost sure
convergence we will also take convex combinations of the
windows. The same coefficients must work on every chart, for
all pairs of points and for perturbations of the field. We make
a countable selection first and then use the comparison rules
to remove the countability restrictions.

We work first with the pinned whole-plane field. Use all disks and
round annuli with rational data, countable compact exhaustions,
and a countable family of smooth real functions dense for local
uniform convergence, including zero. We use all estimates above
on this countable list and all nested subcharts in it.
For a fixed chart and compact set the random bounds $Y_{e^v}$
can be chosen jointly measurable by the grid construction.
For the diagonal selection we use two families of coordinates.
\begin{enumerate}
\item Include among the coordinates, for every positive integer $p$,
$\int b(e^v)Y_{e^v}^p\,\widehat w_j^0(\dd v)$.
They are bounded in $L^2$ uniformly in $j$ by Jensen's inequality.
The edge contributions go to zero almost surely by the edge mass
estimate, Fubini and summability.
\item For each rational pair and smooth shift on the list, include
$\int H^U_{\exp v}(x,y) w_j^0(\dd v)$ for the shifted field, divided
by a fixed positive finite random weight to make it bounded in
$L^2$. More precisely, first omit frequencies below the random
threshold in Proposition~\ref{prop:bounds}, and divide by $1+W$.
This omission is eventually void almost surely. Use the bounds
for the shifted field, or the deterministic comparison to constant
shifts on $\overline U$. The weights and thresholds are used only
to select deterministic averages.
\end{enumerate}
Take a diagonal subsequence converging weakly in every one
of these Hilbert spaces. In the product of the first $n$ spaces
the vector of weak limits lies in the norm closure of the convex
hull of every tail of the subsequence. Choose a deterministic
finite convex combination after index $n$ with error at most
$2^{-n}$ in that product. The resulting coordinates converge almost
surely simultaneously by Chebyshev and Borel--Cantelli. Apply these
same coefficients to the measures in \eqref{eq:filter} and label the
result $w_n$, with $\widehat w_n$ defined using the enlarged windows.
In particular for each fixed listed bound and every $p$,
\begin{equation}\label{eq:yavg}
 \limsup_n\int b(e^v)Y_{e^v}^p\,\widehat w_n(\dd v)<\infty
 \quad\hbox{almost surely}.
\end{equation}
The supports need not be connected, but their infima go to infinity.
All choices of coefficients are made in the law of the pinned field,
before observing a particular input.

\begin{lemma}[Charts and shifts]\label{lem:charts}
With these weights, the limits in \eqref{eq:avg} exist locally
uniformly for all the listed charts, simultaneously for all continuous
additions $f$ to the sample. On compact subsets of each chart they
obey almost sure bounds
\begin{equation}\label{eq:localbounds}
 c_K |x-y|^{b_0}\le F^U_{h+f}(x,y)\le C_K |x-y|^\zeta .
\end{equation}
Adding a constant $c$ multiplies $F^U$ by $e^{\xi c}$.
\end{lemma}
\begin{proof}
For a listed shift, the averaged upper modulus follows from
\eqref{eq:holder}, the approximate triangle inequality
\eqref{eq:res}, and \eqref{eq:yavg}. The averaged additive errors
tend uniformly to zero since $b(\lambda)\ge c\lambda^\delta$.
Convergence of dense evaluations therefore gives local uniform
convergence. The lower bound uses Jensen's inequality for
$1/Y$ under $b(e^v)w_n(\dd v)$, a probability measure.
Symmetry and the limiting triangle inequality give a metric.
For points outside a neighborhood of a compact set use the exit
argument of Corollary~\ref{cor:point} with Jensen again, so that
each metric induces the original topology.

For any constant $c$ the transformed resolvent is $g^U_{e^{\gamma c}\lambda}$
because the speed measure is multiplied by $e^{\gamma c}$.
In a single window, changing variables by $s=\gamma c$ changes
the interior weight by a factor between
$e^{qs-\epsilon_j|s|}$ and $e^{qs+\epsilon_j|s|}$. The discarded
and added edges have vanishing contribution uniformly for $s$
in bounded sets by the preceding edge estimate and
\eqref{eq:holder}. This proves the constant shift assertion even
for sample-dependent bounded shifts, and then for all finite
constants by exhaustion. For $f$ uniformly within $b'$ of a listed
shift $f_0$ on $\overline U$, monotonicity bounds its integrals by
those for $f_0\pm b'$. Approximation proves convergence simultaneously
for all continuous $f$ and gives
\begin{equation}\label{eq:sandwich}
 e^{\xi\inf_U f}F^U_h\le F^U_{h+f}\le e^{\xi\sup_U f}F^U_h .
\end{equation}
The same argument compares any two shifts. This proves the lemma.
\end{proof}

\Sub{Locality of path lengths}
A single path may travel through many charts. The triangle
inequality alone gives no reason why an average computed in a
large chart should assign the same length to the path as one
computed piece by piece. We will show that on a short piece the
effect of leaving a smaller chart is negligible even after
division by the distance between its endpoints.
\begin{lemma}[Agreement to high order]\label{lem:flat}
If $K\Subset V\Subset U$ are on the above list, then for every $m>0$
\begin{equation}\label{eq:flat}
 0\le F^V_{h+f}(x,y)-F^U_{h+f}(x,y)
       \le C(K,V,U,f,m,h)|x-y|^m,\qquad x,y\in K .
\end{equation}
This holds simultaneously for all continuous additions.
\end{lemma}
\begin{proof}
Stop the Green kernel at exit from $V$. The undiscounted kernel
$G_U$ is bounded from $\partial V$ to $K$. If $E_\lambda(x)$ is
the negative log of the exit discount for $V$, it follows that
\[
 0\le H^V_\lambda-H^U_\lambda
 \le C+(H^V_\lambda-E_\lambda(x))_+ .
\]
This is the elementary bound for the log of a sum, with truncation
at zero. First take a listed shift. By enlarging $W,Y$ to cover
both estimates in Proposition~\ref{prop:bounds}, for each integer $p>1$
\[
 \frac{(H^V_\lambda-E_\lambda)_+}{b(\lambda)}
 \le \left(\frac{H^V_\lambda}{b(\lambda)}\right)^p
             \left(\frac{b(\lambda)}{E_\lambda}\right)^{p-1}
 \le (WY_\lambda)^{2p-1}
        (|x-y|^\zeta+\lambda^{-\theta})^p .
\]
Averaging proves \eqref{eq:flat}. To keep the estimates simultaneous
for arbitrary $f$, bound $H^V_\lambda$ from above by the cost with a
positive integer constant added to $h$, and $E_\lambda$ from below
by the cost with the opposite shift. Include these countably many
joint bounds in the diagonal selection. Choose $p\zeta\ge m$.
\end{proof}

By \eqref{eq:localbounds}--\eqref{eq:flat}, the ratio of two chart
metrics for nearby distinct points tends locally uniformly to one
on their overlap. Use smaller rational disks relatively compact in
both charts. The length of a continuous path therefore agrees in
every such chart by comparison of partition sums of arbitrarily
small mesh. This defines a consistent path
length $\cL_h(P)$ by finite subdivision. In fact a large rational
disk containing the entire path can always be used. The length
so defined is additive under concatenation. Also
\begin{equation}\label{eq:pathweyl}
 \cL_{h+f}(P)=\int_P e^{\xi f}\,\dd\cL_h.
\end{equation}
For finite length, subdivide in small charts where the oscillation
of $f$ tends to zero and use \eqref{eq:sandwich}. For infinite
length a positive lower bound on the compact image suffices.

\Sub{Changes of coordinates}
Use the similarity $\psi(w)=z+rw$ from \eqref{eq:similar}.
The field $h\circ\psi-h_r(z)$ has the pinned whole-plane law.
Consequently for each fixed similarity the conclusions apply also
on the image atlas, using the very same weights, almost surely.
For clarity, compatibility with the original atlas does not require
a new selection. For a small rational disk inside an image chart,
the proof of \eqref{eq:flat} uses only estimates for the smaller
disk and a bound on the ordinary Green function of the larger
domain. Hence the two atlases give the same lengths on overlaps.
By \eqref{eq:similar}, lengths transform with the shift $Q\log r$.

\Sec{Why the resulting length is finite}\label{sec:length}
Let $\dt_h(x,y)=\inf_{P:x\to y}\cL_h(P)$. Even if each of a
family of metrics admits short paths, these paths may differ
from one metric to the next. Why should any path have finite
length for the average? We will show that \emph{every} path of
finite $D_h$-length does. The key is to find small circles whose
diameters we can pay for with the $D_h$-length spent crossing
the annuli inside them. We use the field version of the annulus
estimate in \cite[Lemma 3.1]{Local} and the covering argument
of \cite[Lemmas 4.1--4.3]{Local}.

Take $\cA(z,r)=\{r/2<|w-z|<2r\}$. Let $D_h$ be the established
LQG metric, with its locality and coordinate rules. Write
$L_r(z)$ for the $D_h$ distance between the circles of radii $r/2,r$.
This crossing distance can be computed using only the field on
$\{r/4<|w-z|<3r\}$ by cutting paths at their last inner and first
subsequent outer contact. It is positive almost surely.
For the event
\begin{equation}\label{eq:good}
 \diam_{F^{\cA(z,r)}_h}(\partial B(z,r))\le K_0 L_r(z)
\end{equation}
the probability tends to one as $K_0\to\infty$, uniformly in the
rational centers and dyadic radii. Indeed both sides have the same
scaling factor $r^{\xi Q}\exp(\xi h_r(z))$, and the normalized pair
has the unit-scale joint law by \eqref{eq:similar} and the exact LQG
coordinate change. The event is measurable from the restriction
of $h-h_{4r}(z)$ to the indicated larger annulus by constant shift
invariance. In particular no locality property of $\dt_h$ is being
assumed in \eqref{eq:good}.

Apply \cite[Lemma 3.1]{Local} with outer radii $4r$,
$s_1<1/16$ and $3/4<s_2<1$. The required annuli contain
$\{r/4<|w-z|<3r\}$. Fix a dyadic ratio between successive
radii smaller than $s_1$. We may choose $K_0$ so large that
the probability of no success among $m$ trials is bounded
by $Ce^{-Am}$ for any prescribed $A$. For dyadic
$\varepsilon\downarrow0$, almost surely
eventually every point of a fixed compact set belongs to a ball
$B(z,r/2)$ with \eqref{eq:good} and $\varepsilon^2\le r\le\varepsilon$.
Indeed test a mesh of spacing $\varepsilon^2/4$ on an enlarged
compact. There are $O(\varepsilon^{-4})$ centers, and at each there
are at least $c\log\varepsilon^{-1}$ trials with a fixed separation
ratio. The failure bound is summable after the union bound. Take
a countable exhaustion of the plane. This probability-one assertion
can be used for paths selected from the field.

Fix a $D_h$-rectifiable path $P\subset U$ compactly inside a chart.
Use the finite cover from the mesh for $\varepsilon$ small
enough that all annuli under consideration lie in $U$. At the
current point select, among balls containing it in their
half-ball, the earliest exit along the remaining path.
Stop if no such exit exists. Every completed interval pays at least
$L_r(z)$ in $D_h$-length, so the sum of the $F_h^U$-diameters of
the selected circles is at most $K_0\len_{D_h}(P)$, by domain
monotonicity. There are finitely many balls for the fixed mesh and
each completed step has positive minimum Euclidean displacement.
The last uncompleted part ends within $2\varepsilon$ of its start.
The closed selected balls cover the completed path.
If there is no completed step, the endpoints are within
$2\varepsilon$ and continuity suffices. Otherwise take a minimal
subcover of the completed path. Every remaining closed disk
meets that connected path. Thus the union is connected, and
minimality excludes containment of one disk in another. Hence
the intersection graph of their boundary circles is connected since
intersecting closed disks with no containment have intersecting
circles. There is a chain of circles from within $2\varepsilon$
of the initial point to within $4\varepsilon$ of the final point.
The triangle inequality for $F_h^U$ and its continuity give
\[
 F_h^U(P(0),P(1))\le K_0\len_{D_h}(P)
\]
upon taking $\varepsilon\downarrow0$. The same proof applies to
every subpath. Summing over partitions gives
$\cL_h(P)\le K_0\len_{D_h}(P)$. This step used ordinary diameters
in the chart metrics, without requiring rectifiable circles in them.
Taking the infimum gives $\dt_h\le K_0 D_h$. For a continuous
addition, the length comparison on all subpaths gives domination
of the corresponding length measures on the parameter interval.
Integrating against $e^{\xi f}$ and using \eqref{eq:pathweyl}
and the Weyl rule for $D_h$ gives the same comparison after
the addition.

Conversely, to move from $x$ to outside any small closed disk
around $x$ costs at least the positive $F_h^U$-distance to its
boundary in a larger disk. Thus $\dt_h$ is nondegenerate and gives
the Euclidean topology. The upper bound above gives continuity
in that topology. Finally
\begin{equation}\label{eq:equal}
 \len_{\dt_h}(P)=\cL_h(P)
\end{equation}
for every continuous path. One inequality follows from the infimum
definition. For the other take a compact path image inside a large
disk $U$. Exiting a slightly larger compact neighborhood within $U$
from that image has a uniform positive cost measured by $F_h^U$.
For sufficiently close points on the path the infimum defining
$\dt_h$ can therefore be restricted to paths staying in $U$.
It then dominates $F_h^U$ for these pairs. Pass to fine partitions.
In particular $\dt_h$ is a length metric.

\Sub{Identification and measurability}
All chart quantities are measurable from the field restricted to their
open domains. To realize the chaos as a single local map, choose
a deterministic subsequence of circle-average radii giving almost
sure vague convergence on a countable exhaustion. Such a sequence
exists by convergence in probability on a countable
convergence-determining family of tests. For any fixed continuous
addition, the new multiplicative factors converge uniformly on
compact sets. Thus on this same event the map works for
\emph{all} continuous additions, including random ones.
The Green kernel off the diagonal
is measurable by \eqref{eq:green} and its $L^2$ inverse formula
(equivalently by bounded finite-rank approximations of the Green
operator). The limits are specified by a deterministic sequence.
The Green formulas apply unchanged to the multiplied measures.

For path infima apply \eqref{eq:chainlimit} to the continuous
chart metric on compact unions of closed rational squares
inside the chart. Each compact path image lies in some such
union. Taking the countable infimum of the resulting intrinsic
distances gives measurability in a disk. For a general open set, paths
can instead be subdivided into such compact pieces within rational
disks contained in the open set. The intermediate endpoints may be
taken rational by continuity of the local intrinsic distances, using
overlapping open disks. This continuity follows from
\eqref{eq:equal} and the induced topology since nearby points can be
joined by arbitrarily short paths which cannot leave a fixed
neighborhood. This also proves locality for the internal distance
in an arbitrary deterministic open set. On the exceptional set
where the construction does not yield a continuous metric one
may use a fixed default. For a Borel realization use rational
evaluations, checking uniform continuity, separation on compact
sets and positive separation of each compact from the complement
of any larger rational neighborhood by countably many tests.

By \eqref{eq:pathweyl} and \eqref{eq:equal} we have the Weyl rule
for the resulting length metric, simultaneously for all continuous
functions. Formula \eqref{eq:similar} gives the translation and
dilation rules for each fixed change of coordinates. Thus we have
the four strong metric axioms of \cite[Section 1.2]{GM}.
By \cite[Theorem 1.2]{GM},
$\dt_h=c_\gamma D_h$ for a deterministic $0<c_\gamma<\infty$.
In this proof the previously constructed metric was used to bound lengths
and to apply uniqueness. It does not enter the definition of the
averaged kernels. Dividing the weights by $c_\gamma$ fixes the
units, for example by matching a chosen quantile of the distance
from zero to one. This completes the proof of
Theorem~\ref{thm:recover}.

\Sub{Using the full resolvent on a flat torus}
Let $h$ be the zero-average torus GFF, use the same circle-average
convention in flat charts and write $D_h$ for the intrinsic metric
obtained by patching the planar internal LQG metrics in these
charts. Denote by $H^{\rm tor}_\lambda$ the cost \eqref{eq:input}
from the full conservative torus kernel. In this paragraph use
calibrated weights and set
\[
 B_h(x,y)=\liminf_n \int H^{\rm tor}_{\exp v}(x,y)\,w_n(\dd v).
\]
For a continuous path $P$ on $[0,1]$ use its nested dyadic partitions.
We claim that
\begin{equation}\label{eq:torus}
 D_h(x,y)=\inf_{P:x\to y}\lim_{j\to\infty}
     \sum_{i=1}^{2^j} B_h(P((i-1)2^{-j}),P(i2^{-j})) .
\end{equation}
The order of operations matters. We will compare $B_h$ to a
metric on short pieces, so the formula needs no triangle
inequality for the pointwise liminf.

To verify this, first work in a small coordinate ball with a
strictly larger flat buffer. Couple the field with a planar GFF
by using the same zero-boundary part on this buffer and continuous
harmonic remainders and additive constants inside. This follows
from the GFF Markov decomposition modulo a constant. The statements
simultaneous in continuous additions therefore hold locally on
the torus. The deterministic weights are the same. Work on a
countable cover by such balls and their rational subcharts.
For the comparison with the full kernel we need
$g_1^{\rm tor}$ bounded off each neighborhood of the diagonal.
The semigroup estimate of Section~\ref{sec:spectral}
gives $p_t\le C_h t^{-2}$ for $0<t\le1$ and hence $p_t\le C_h$ for
$t\ge1$. The separated-set argument of Lemma~\ref{lem:small}
gives integrability at zero away from the diagonal, and $e^{-t}$
gives integrability at infinity. For $\lambda\ge1$ the same
bound follows by monotonicity.
Thus the stopping comparison in Lemma~\ref{lem:flat} works with
$H^{\rm tor}$ as the larger-domain cost. For $K\Subset V$ in
a coordinate chart and any $m>0$ it yields
\[
 0\le F^V_h(x,y)-B_h(x,y)\le C_m |x-y|^m,\qquad x,y\in K .
\]
In particular $B_h/F_h^V\to1$ locally uniformly near the diagonal
off it. A finite cover and uniform continuity of $P$ give
\eqref{eq:torus} since the nested dyadic partitions recover metric
length. More explicitly one can first subdivide at a sufficiently
fine dyadic level into chart pieces and then take refinements.
The limit is allowed to be infinite for individual paths.

\clearpage
\Sec{The Brownian normalization check}\label{sec:brownian}
Take $\gamma=0$ for this calculation only. The reference clock is
ordinary time, $d=2$, $q=1/2$, $p=2$, and the reference distance
unit is Euclidean. This case falls outside Theorem~\ref{thm:pure}.
It allows us to check the coefficients by three direct calculations.

\step{The crossing normalization}
Put $k=\sqrt{2\lambda}$. Inside $B_2$ the discounted exit probability
$u$ solves $\Delta u/2=\lambda u$ with boundary value one. By
rotational symmetry and regularity at zero,
\[
 u(x)=\frac{I_0(k|x|)}{I_0(2k)},\qquad
 I_0(s)=\frac1\pi\int_0^\pi e^{s\cos\theta}\,\dd\theta .
\]
Indeed the angular integral is the average of the solutions
$e^{k x\cdot v}$ over unit vectors $v$. Pairing opposite vectors
shows that the radial solution increases with the radius. The
maximizer in \eqref{eq:X} is therefore on the unit circle.
For $s>1$, integration over $[0,1/\sqrt{s}]$ gives
$e^{s-1/2}/(\pi\sqrt s)\le I_0(s)\le e^s$. It follows that
\[
 \x_\lambda=1+\log I_0(2k)-\log I_0(k)=k+O(\log k).
\]
The coefficient of $\lambda^{1/2}$ in the mean crossing cost is
$\sqrt2$.

\step{The point-to-point cost}
For $r=|x-y|>0$ the planar Brownian resolvent is
\[
 \int_0^\infty \frac{e^{-\lambda t-r^2/(2t)}}{2\pi t}\,\dd t
 =\frac1\pi\int_0^\infty e^{-kr\cosh u}\,\dd u .
\]
Use $t=(r/k)e^u$ and symmetry in $u$. Since $\cosh u\ge1+u^2/2$,
the last integral is at most a constant times $e^{-kr}/\sqrt{kr}$.
For $kr\ge1$ the reverse bound up to a constant follows by integrating
over $0\le u\le1/\sqrt{kr}$. Thus the leading cost is $kr$.
The coefficient obtained by \eqref{eq:optim} is
$c_{1/2}(\sqrt2)^2=1/2$, agreeing with the density in the introduction.

\step{Recovering the unit without a reference pair}
The minimum separation between concentric circles of radii $s,2s$
is $s$. At both prescribed radii the minimum logarithmic heat cost
is $s^2/(2t)+\log(2\pi t)$ for all sufficiently small $t$. Since
$s^2/t$ dominates $|\log t|$ at both scales, we have
\[
 A_t(s)=\log(1/(2t))+2\log s+o(1),\qquad
 2A_t(r_t)-A_t(r_t^2)=\log(1/(2t))+o(1),
\]
where $r_t=2^{-\lfloor\sqrt{\log(1/t)}\rfloor}$. Consequently
$C_t\sim1/(2t)$ and $e_t\to1/2$. The recovered distance in
\eqref{eq:self} is exactly Euclidean in the limit.

\clearpage
\phantomsection\addcontentsline{toc}{section}{External results}
\markright{External results}
\section*{Where the external results enter}
\begingroup
\small\linespread{1.06}\selectfont
\newcommand{\entry}[2]{\noindent\begin{minipage}[t]{.275\linewidth}\raggedright #1\end{minipage}\hfill
\begin{minipage}[t]{.685\linewidth}#2\end{minipage}\par\medskip}
\entry{\textbf{Result}}{\textbf{Hypotheses and use in the proof}}
\hrule\medskip
\entry{\cite[Thm.~1.1]{DZZ}, \cite[Thm.~1.1]{DG},
\cite[Cor.~1.7]{GP}}{Section~\ref{sec:point} uses the almost sure
heat exponent for two fixed interior points of a square with
zero boundary data and killing. The graph distance exponent
is $2/d_\gamma$. The dimension of the LQG metric is $d_\gamma$.
Uniformity over the endpoints is proved separately here.}
\entry{\cite[Sections 2.2--2.3, Lem.~4.4]{MRVZ}}{On the zero-mean
flat torus the clock is available from every start. The uniform
limsup for early exit is at most $1/4$. Increasing the power
absorbs a deterministic clock factor and gives the eventual
bound $1/3$ in Section~\ref{sec:point}.}
\entry{\cite[Thms.~1.7--1.9]{Weak}}{For a pinned whole-plane field
use local H\"older exponents below $\xi(Q-2)$ for the metric
and below $1/(\xi(Q+2))$ for its inverse. The internal diameter
of a nontrivial connected compact set inside an open set has
moments of order $p<4d_\gamma/\gamma^2$. We use $2$ in
Section~\ref{sec:time} and $2/\xi=2d_\gamma/\gamma$ in
Section~\ref{sec:pure}. Both are strictly below the threshold.
For distances between disjoint nontrivial connected compact
sets in a connected domain, all real moments are available
in Section~\ref{sec:self}.
}
\entry{\cite[Section 1.2, Thm.~1.2]{GM}}{For the whole-plane
GFF plus a continuous function, Sections~\ref{sec:joint}--\ref{sec:time}
construct a measurable length metric with locality, Weyl scaling
and the translation and dilation rules. Only then is uniqueness
up to a deterministic factor used.}
\entry{\cite[Thm.~1.4]{SW}, \cite[Thm.~1.3]{GMCC}}{The area rule
holds simultaneously under conformal changes of coordinates.
For the metric, the fixed-map rule suffices for deterministic
charts.}
\hrule\medskip
\entry{\cite[Thm.~1.1]{DevCC}}{For changes of chart chosen using
the field in Section~\ref{sec:sphere}, use the simultaneous metric
rule in a fixed planar domain for a whole-plane GFF plus a
continuous function, with subcritical parameter $\xi$.}
\entry{\cite[Cor.~1.4]{GM}, \cite[Thms.~1.3--1.4]{MSII}}{At
$\gamma=\sqrt{8/3}$ choose QLE units. The unit-area sphere
with its metric and area then has the Brownian map law.
The volume argument needs the joint law.}
\entry{\cite[Thm.~1.1, Rem.~1.2, Def.~2.2 and (7)]{AHS}}{Place three
conditionally independent area samples at fixed marks. The
insertion weights are $\gamma<Q$ and $3\gamma>2Q$. At
$\gamma=\sqrt{8/3}$, $Q-3\gamma/2=-\gamma/4$, giving the
weight $Z^{-1/2}$ before normalizing the total area.}
\entry{\cite[Thm.~1.1, Section 3]{AKKM}}{On the unit-area
$\sqrt{8/3}$-sphere the continuous density has a uniform bound
$C_h t^{-1}\log^\kappa(1/t)$ for $0<t\le 1/2$.
Section~\ref{sec:sphere} uses it to control the diagonal.}
\entry{\cite[Thm.~1, Props.~12--13]{LeGall}}{For the Brownian map,
the upper volume density for the gauge $r^4\log\log(1/r)$
is positive and finite at area-almost every center. The
identification of the gauge Hausdorff measure turns the
exceptional null set into an area-null set.}
\endgroup
\clearpage
\markright{References}\phantomsection\addcontentsline{toc}{section}{References}
\begingroup\linespread{1.02}\selectfont
\endgroup
\end{document}